\documentclass[11pt,twoside]{article}
\usepackage{amsmath,amssymb,amsthm,mathrsfs,txfonts,indentfirst}
\usepackage[paper=a4paper,textwidth=15cm,textheight=24.129cm,centering,headheight=14pt]{geometry}
\usepackage{enumitem}
\usepackage[hyperfootnotes=false]{hyperref}
\hypersetup{colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue,linktoc=all,
pdftitle={Local smoothing for Fourier integral operators of arbitrary signature},
pdfauthor={Ziming Wang},pdfsubject={Research draft in harmonic analysis}}
\setlist[enumerate,1]{label=(\roman*)}
\setlist[enumerate,2]{label=(\alph*)}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb R}

\newcommand{\Z}{\mathbb Z}

\newcommand{\eps}{\varepsilon}
\newcommand{\la}{\lambda}
\newcommand{\wh}{\widehat}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\LL}{\mathcal L}
\newcommand{\rd}{\operatorname{RapDec}}
\newcommand{\one}{\mathbf 1}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\diam}{diam}
\DeclareMathOperator{\sgn}{sgn}

\DeclareMathOperator{\Id}{Id}
\DeclareMathOperator{\Span}{span}
\begin{document}
\title{\bfseries\Large Local smoothing for Fourier integral operators\\
of arbitrary signature}
\author{Ziming Wang\thanks{E-mail: \texttt{Zimingwang@bupt.edu.cn}.}}
\date{}
\maketitle
\begingroup
\renewcommand{\thefootnote}{}
\endgroup
\vspace{-0.65cm}
\begin{center}
\begin{minipage}{13cm}
\small
\textbf{Abstract}\quad
We distinguish two formulations of local smoothing for Fourier integral
operators with cinematic curvature. We propose a proof of the invariant
estimate for every signature. If $m$ is the larger curvature index, the
threshold for a gain of every $\sigma<1/p$ is $2+4/(\lfloor n/2\rfloor+m)$.
This extends \cite{Wfirst} to intermediate signatures in odd dimensions.
For the spatial Sobolev norm on a fixed slicing in
\cite[Conjectures~24 and~28]{BHS}, we give counterexamples at every
positive symbol order and every signature. With the two rank conditions
on the closure of the normalized high frequency support, we obtain the
spatial estimate at nonpositive orders, and at all orders if the spatial
output covector never vanishes on that closure.
\end{minipage}
\end{center}
\tableofcontents

\section{Introduction}\label{sec:intro}
\subsection{Background and motivation}

Consider a Fourier integral operator
\begin{equation}\label{eq:introop}
 Tf(z)=(2\pi)^{-n}\int_{\R^n} e^{i\phi(z,\xi)} A(z,\xi)\wh f(\xi)\dd\xi,
 \quad z=(x,t)\in\R^n\times\R .
\end{equation}
For $\phi=x\cdot\xi+t|\xi|$ and $A=1$ this is the Euclidean half-wave.
At a fixed time, the theorem of Seeger, Sogge and Stein \cite{SSS}
for canonical graphs gives a loss of $\bar s_p=(n-1)(1/2-1/p)$ derivatives
at symbol order zero for $2\le p<\infty$. Sogge \cite{Sog} proposed that
averaging the half-wave in time saves every $\sigma<1/p$ for
$p\ge2n/(n-1)$. Guth, Wang and Zhang \cite{GWZ} obtained the two-dimensional
estimate by a sharp square function inequality for the cone. The preprint
\cite[Theorem~1.1]{Eucl} treats the Euclidean wave equation in all dimensions.

The cinematic curvature condition of Mockenhaupt, Seeger and Sogge
\cite[\S2]{MSS} allows more general families of rays. For each output point
$z$, the frequency gradients $\phi_z(z,\xi)$ parametrize a cone with $n-1$
nonzero principal curvatures. How the signs of these curvatures affect the
gain in regularity is the subject of \cite[Conjecture~28]{BHS}, numbered
Conjecture~2.12 in the preprint. In dimension five, for example, the predicted
lower thresholds for the pairs of curvature indices $(2,2)$, $(3,1)$ and $(4,0)$
are $3$, $14/5$ and $8/3$, respectively. The middle case requires a better
estimate than the general theorem for cones with four nonzero curvatures.
For the phase
$$
 x\cdot\xi+t\frac{\xi_1^2+\xi_2^2+\xi_3^2-\xi_4^2}{2\xi_5}
$$
the section $\xi_5=1$ contains the line
$(\xi_1,\xi_2,\xi_3,\xi_4)=(r,0,0,r)$ at time frequency zero.
At any two points of this line the covector at one point pairs to zero
with the normal at the other. Separation along the line therefore gives
no lower bound in \eqref{eq:transverse}.

Beltr\'an, Hickman and Sogge \cite[Theorem~1.2]{BHSW} proved the invariant
local smoothing estimate for $p\ge 2+4/(n-1)$ without a sign restriction.
Gao, Liu, Miao and Xi \cite{GLMX} proved the full range in dimension two.
For cones with curvatures of one sign the work of Gan, He, Li and Wu
\cite[Theorem~1.7]{GHLW} gives the predicted range in odd dimensions.
Their argument uses a density of wave packets together with refined decoupling
and a two-ends argument. X.~Wang \cite{XW} developed a transverse covering
estimate for the local $L^2$ mass. For results measuring the input in
Hardy spaces adapted to Fourier integral operators, see Liu, Rozendaal, Song
and Yan \cite{LRSY}.

This is an expanded version of the author's manuscript \cite{Wfirst}.
We retain its even dimensional argument, including the estimate for the sum of
squared ray masses. The extension to odd dimensions concerns in particular
the mixed signatures strictly between the balanced and the definite cases.
We give one proof in odd dimensions starting from the packet estimates,
without the slicing argument needed in even dimensions.
In odd dimensions we group packets by a common ball. At each step
we choose a ball with the largest remaining incident mass. Each packet is assigned only
the time strip of its group and the neighboring strips. When a packet
meets a second ball outside these strips, the two incidences locate its
direction. Transversality to a fixed ray also locates the time of that
second incidence. This bounds the mass contributed by one group
along the ray, up to arbitrarily small powers of the scale. To find transverse pairs even on a cone
containing lines, we count the caps whose centers project into a given
cube in the variables of the less frequent sign.

The exponents below the threshold follow by interpolation. The two necessary
conditions have antecedents in the oscillatory integral examples of
Bourgain \cite{Bou,Bou2}, Bourgain and Guth \cite{BG} and Hickman and
Iliopoulou \cite[Proposition~1.3 and \S2]{HI}. See also the passage from
smoothing to oscillatory estimates in \cite[\S4]{BHSW} and
\cite[Theorem~47]{BHS}. We give tests directly on homogeneous operators,
with fixed cutoffs, using second moments for the contribution of the
definite blocks.

The formulation of the norm matters here. Conjectures~2.8 and~2.12 of
the preprint of Beltr\'an, Hickman and Sogge are Conjectures~24 and~28
in \cite{BHS}. The first uses (2.16) of the preprint, and the second
uses the same inequality by Definition~2.9. In the published version
these are (30) and Definition~25. The derivatives in that inequality act
only in the spatial output variables. Hypothesis (H1) concerns the full
space-time mixed matrix. In particular, (H1) allows the spatial output
covector to vanish. Choosing a different set of spatial rows can change
the norm in the conclusion.

Proposition~\ref{prop:literal} shows that, under (H1) and (H2) alone,
the two assertions with this prescribed spatial norm fail at every
positive symbol order. The proof is independent of the upper bounds.
The example in \cite[\S1.2]{Wfirst} treats a definite cone. We give a
single construction for every signature and study the full range of
orders on a fixed slicing.
The endpoint of this range, symbol order zero, requires a bound for an
entire sum of frequency bands. Near a vertical covector, write $x=(u,v)$
with $n-1$ suitable spatial variables in $u$. At input frequency $\Lambda$
we project in $u$ to frequencies of size at most $C\sqrt\Lambda$, holding
$v$ fixed. The kernel is then localized to an input box with one short
side. As $u$ varies, the velocity of its center has zero component in
the short direction. We use this identity to bound the mean oscillation
of the sum on parabolic rectangles in $(u,t)$.

\subsection{Main results}

Let $n\ge2$, $d=n-1$, $s=\lfloor n/2\rfloor$. We take the larger and
smaller numbers of principal curvatures of a given sign to be $m$ and $b$,
respectively. Let $\iota=m-b$ be the absolute signature, so that
$m+b=d$ and $m\ge s$. Define
\begin{equation}\label{eq:crit}
 p_\iota=2+\frac{4}{s+m}
 =\begin{cases}
  2+8/(2n-2+\iota) & \text{if $n$ is odd},\\
  2+8/(2n-1+\iota) & \text{if $n$ is even}.
 \end{cases}
\end{equation}
We write
\begin{equation}\label{eq:beta}
 B_\iota=b+\frac{m-s}{2},\quad
 \beta_\iota(p)=\max\left\{\frac d2-\frac np,\
 B_\iota\left(\frac12-\frac1p\right)\right\}.
\end{equation}
Since $d-B_\iota=(s+m)/2$, the two terms agree precisely at $p_\iota$.
Equivalently,
$$
 \bar s_p-\beta_\iota(p)
 =\min\left\{\frac1p,\frac{s+m}{2}\left(\frac12-\frac1p\right)\right\}.
$$

Let $Y,Z$ be smooth manifolds of dimensions $n,n+1$ with fixed smooth
positive densities.
We use the order convention of H\"ormander \cite{Hor}. Let
$\mathcal C\subset (T^*Z\setminus 0)\times(T^*Y\setminus 0)$ be a homogeneous
canonical relation. Thus $\mathcal C$ is Lagrangian for the difference of the two
symplectic forms and is invariant under simultaneous positive dilations of the
covectors. For $F\in I^{\mu-1/4}(Z,Y;\mathcal C)$ the kernel is associated to
the relation with the input covector negated. The order $\mu-1/4$ corresponds
to symbol order $\mu$ in \eqref{eq:introop}.

We impose the cinematic curvature condition of \cite[\S2]{MSS} and
\cite[\S3]{BHSW}. Write $P(z,\zeta,y,\eta)=z$ and
$R_Y(z,\zeta,y,\eta)=(y,\eta)$ on $\mathcal C$. The two rank conditions are
\begin{equation}\label{eq:submersions}
 \rank dP=n+1,\quad \rank dR_Y=2n .
\end{equation}
At each $z$, the map $(z,\zeta,y,\eta)\mapsto\zeta$ on $P^{-1}(z)$
parametrizes an immersed conic hypersurface in $T_z^*Z$. On each local branch
we require its second fundamental form to have rank $n-1$. The absolute difference
of its positive and negative indices is denoted by $\iota$. Neither the rank
nor this difference depends on which normal or linear coordinates are used.

\begin{theorem}\label{thm:intrinsic}
Let $F\in I^{\mu-1/4}(Z,Y;\mathcal C)$ satisfy the cinematic curvature
condition with absolute signature $\iota$. For $2\le p<\infty$ and
$\mu<-\beta_\iota(p)$ one has
\begin{equation}\label{eq:global}
 F:L^p_{\mathrm{comp}}(Y)\longrightarrow L^p_{\mathrm{loc}}(Z).
\end{equation}
More precisely, for any $\chi\in C_c^\infty(Z)$ and $\psi\in C_c^\infty(Y)$,
$\|\chi F(\psi f)\|_{L^p(Z)}\le C_{\chi,\psi,F,p}\|f\|_{L^p(Y)}$.
In particular, $\mu<1/p-\bar s_p$ suffices for $p_\iota\le p<\infty$.
\end{theorem}

Without a fixed signature one can take the largest $\beta_\iota(p)$
among the branches in the support. This quantity is largest at $m=s$.
The corresponding threshold
\begin{equation}\label{eq:pn}
 p_n=\begin{cases}
  2(n+2)/n &\text{if $n$ is even},\\
  2(n+1)/(n-1)&\text{if $n$ is odd}
 \end{cases}
\end{equation}
is the threshold in \cite[Conjecture~24]{BHS}. This comparison concerns
the exponents. We address the prescribed spatial norm separately below.
For $m=d$ one recovers the exponents for wave propagators on compact
Riemannian manifolds in \cite[Conjecture~23]{BHS}. Theorem~\ref{thm:intrinsic}
uses the mapping spaces of \cite[Theorem~1.2]{BHSW}.

In \eqref{eq:introop} we assume that $\phi$ is real, smooth for $\xi\ne0$ on a conic neighborhood of
the working set and positively homogeneous of degree one in $\xi$. Write
$\Sigma_z(\xi)=\partial_z\phi(z,\xi)$. We require
\begin{equation}\label{eq:rank}
 \rank\partial_\xi\Sigma_z(\xi)=n.
\end{equation}
For either unit normal $g_z(\xi_0)$ to the image of $\Sigma_z$ at $\Sigma_z(\xi_0)$
we require
\begin{equation}\label{eq:curvature}
 \rank\left.\partial_{\xi\xi}^2
 \langle\Sigma_z(\xi),g_z(\xi_0)\rangle\right|_{\xi=\xi_0}=n-1.
\end{equation}
The radial vector is in the kernel by homogeneity. The absolute difference
of the positive and negative indices on a complement of the radial line gives
the same $\iota$ as above. Both conditions are imposed on a fixed compact set of base
points and directions containing the closure of the projected high frequency
support. In particular the nonzero singular values are uniformly bounded below.
We use a finite subdivision into smaller patches when necessary.

Let $A_\Lambda$ be supported at $|\xi|\sim\Lambda$ for $\Lambda\ge1$,
with base points and directions in this compact set. Assume
$$
 |\partial_z^\alpha\partial_\xi^\nu A_\Lambda(z,\xi)|
 \le C_{\alpha,\nu}\Lambda^{\mu-|\nu|}
$$
with constants independent of $\Lambda$. Write $T_\Lambda$ for
\eqref{eq:introop} with this amplitude.

\begin{theorem}\label{thm:main}
Suppose \eqref{eq:rank} and \eqref{eq:curvature} hold with absolute signature
$\iota$. For $2\le p<\infty$ and every $\eps>0$ we have
\begin{equation}\label{eq:target}
 \|T_\Lambda f\|_{L^p(\R^{n+1})}
 \lesssim_\eps \Lambda^{\mu+\beta_\iota(p)+\eps}\|f\|_{L^p(\R^n)}.
\end{equation}
One may take $\eps=0$ for $p=2$. For $n\ge3$ the constants are uniform for
fixed bounds on finitely many normalized phase and amplitude derivatives, fixed lower
bounds on the nonzero singular values in the rank conditions and fixed compact
coordinate patches with a common margin. The power $\mu+\beta_\iota(p)$
cannot be decreased for the class of this signature.
\end{theorem}

For instance, in dimension five with indices $(3,1)$ the estimate at
$p=14/5$ has power $\mu+3/14+\eps$. In dimension four with indices
$(2,1)$ the power at $p=3$ is $\mu+1/6+\eps$.
The endpoint in $p$ is included. We make no general assertion about removing
the small positive loss at $p>2$.

For $w=x,y,z$ let $J_w=(1-\Delta_w)^{1/2}$. For the full operator in the
following results suppose $A$ in \eqref{eq:introop} belongs to $S^\mu_{1,0}$ with
compact base support. We impose the preceding hypotheses on the closure of the
base points and directions of its high frequency support. For the part below
unit frequency we assume the homogeneous phase is smooth on a neighborhood
of all the directions used, including their limits. The statements also apply
when a smooth cutoff removes low frequencies.

\begin{corollary}\label{cor:sob}
Let $2\le p<\infty$, $a,h\in\R$. If $h>\mu+a+\beta_\iota(p)$, then
$$
 \|J_z^a Tf\|_{L^p(\R^{n+1})}\lesssim\|J_y^h f\|_{L^p(\R^n)}.
$$
If $|\phi_x(z,\xi)|\gtrsim|\xi|$ on the high frequency support, one also has
\begin{equation}\label{eq:spatial}
 \|J_x^a Tf\|_{L^p_{x,t}}\lesssim\|J_y^h f\|_{L^p_y}.
\end{equation}
For $p=2$ equality in the condition on $h$ is allowed.
\end{corollary}

With $a=0$, $h=\mu+\bar s_p-\sigma$ and $p\ge p_\iota$, the first
estimate gives the input Sobolev formulation for every $\sigma<1/p$.
In this case no choice of spatial variables enters the conclusion.
To discuss \eqref{eq:spatial}, we call a point vertical if
$\phi_x(z,\xi)=0$ there. At such a point $\phi_t(z,\xi)\ne0$ by
\eqref{eq:rank} and Euler's identity.

\begin{theorem}\label{thm:slice}
Allow vertical points and fix the original splitting $z=(x,t)$.
For $2\le p<\infty$, $a,h\in\R$ and every $\eps>0$,
\begin{equation}\label{eq:sliceband}
 \|J_x^a T_\Lambda J_y^{-h}\|_{L^p_y\to L^p_{x,t}}
 \lesssim_\eps
 \Lambda^{\mu-h+\max\{0,a+\beta_\iota(p)\}+\eps}.
\end{equation}
The exponent before $\eps$ is sharp for the class.
The full estimate \eqref{eq:spatial} holds if
\begin{equation}\label{eq:slicefull}
 h\ge\mu,\quad h>\mu+a+\beta_\iota(p).
\end{equation}
For \eqref{eq:spatial} to hold throughout this class it is necessary that
$h\ge\mu$ and $h\ge\mu+a+\beta_\iota(p)$. For $p=2$ they suffice and the
loss in \eqref{eq:sliceband} can be omitted.
\end{theorem}

\begin{corollary}\label{cor:bhs}
Assume $p_\iota\le p<\infty$. For every $\sigma<1/p$ consider
\begin{equation}\label{eq:bhs}
 \|J_x^{-\mu-\bar s_p+\sigma}Tf\|_{L^p_{x,t}}\lesssim_\sigma\|f\|_{L^p_y}.
\end{equation}
Under the uniform support hypotheses above, for a given signature and
symbol order, \eqref{eq:bhs} holds on a prescribed slicing throughout
the class if and only if $\mu\le0$. It holds at every order on patches
where $|\phi_x|\gtrsim|\xi|$. The same conclusions hold without a sign
restriction for $p_n\le p<\infty$.
\end{corollary}

\begin{proof}
Set $h=0$ and $a=-\mu-\bar s_p+\sigma$. Since $\beta_\iota(p)=\bar s_p-1/p$,
the second condition in \eqref{eq:slicefull} reduces to $\sigma<1/p$.
The first one is exactly $\mu\le0$. Apply Theorem~\ref{thm:slice} and
Corollary~\ref{cor:sob}. Without a sign restriction take a finite partition
into patches of constant signature and use $p_n=\max_\iota p_\iota$.
Proposition~\ref{prop:literal} proves necessity even on $1<t<2$.
\end{proof}

At a point of
\eqref{eq:rank} an invertible spatial mixed matrix can always be arranged
by choosing $n$ independent output rows. Indeed invertibility of $\phi_{x\xi}$ in those coordinates gives
$|\phi_x|\gtrsim|\xi|$ by homogeneity on a compact patch.
Thus the estimate holds at every order if one requires the usual
fixed-time graph condition. The choice of rows can change the
prescribed spatial Sobolev norm. We also distinguish curvature on the
normalized support closure from pointwise tests at finite frequencies
in Remark~\ref{rem:compact}.

\subsection{Organization}
Section~\ref{sec:packets} reduces the kernel to \eqref{eq:introop}
and proves the packet estimates. In even dimensions at least four,
Sections~\ref{sec:slices}--\ref{sec:geometry} give a square sum bound for
ray masses using slices and sampling on sparse sets.
Section~\ref{sec:proof} gives a different counting argument in odd dimensions
and combines both cases with weighted decoupling. This proves the upper
bounds in Theorems~\ref{thm:main} and~\ref{thm:intrinsic} and
Corollary~\ref{cor:sob}. Section~\ref{sec:spatial} proves the upper
bounds for a fixed slicing. Section~\ref{sec:examples} proves the necessary
conditions and discusses the closure of the directional support.
Appendices~\ref{app:sumproduct} and~\ref{app:planar} give two alternative
proofs of the radial projection estimate used in Section~\ref{sec:slices}.

\subsection{Notation}
We use the following conventions.
\begin{itemize}
\item Write $d=n-1$, $N=n+1$ and $s=\lfloor n/2\rfloor$. In
Sections~\ref{sec:slices}--\ref{sec:geometry} let $c=s-1$. After choosing the normal let
$m$ be the number of positive curvatures and $b$ the number of negative
curvatures, with $m\ge s$, $m+b=d$. Then $p_\iota=2+4/(s+m)$.
Symbols for dimensions and cutoffs local to a lemma will be specified there.
\item $A\lesssim B$ means $A\le CB$ and $A\sim B$ means $A\lesssim B$ and
$B\lesssim A$. Unless indicated, constants may depend on dimension, fixed
exponents, compact patches, finitely many smooth bounds and the lower bounds
in the rank assumptions. In dimension two, constants in the local smoothing
estimate may also depend on the fixed phase. They are independent of the large scale, the
coefficients and all admissible selections. The letter $C$ can change between
occurrences. We use $\LL$ for a fixed power of $1+\log D$ and $\rd(R)$
for a quantity bounded by $C_L R^{-L}$ for every prescribed $L>0$.
\item We take $\wh f(\xi)=\int e^{-ix\cdot\xi} f(x)\dd x$. Sobolev norms
are defined using $(1-\Delta)^{a/2}$ for order $a$. We identify frequency
slopes with points on a compact subset of the section $\xi_n=1$, and
write $\wh\omega=(\omega,1)$.
\end{itemize}

\section{Coordinates and packet estimates}\label{sec:packets}

\subsection{From the canonical relation to a local phase}

We first record the reduction used in \cite[\S2]{MSS} and
\cite[Remark~3.1]{BHSW}. We include the details to distinguish the two
projections in \eqref{eq:submersions} and to track the symbol order. This
subsection applies to every $n\ge2$.

\begin{lemma}\label{lem:relation}
With the hypotheses of Theorem~\ref{thm:intrinsic}, localize the kernel by
compactly supported smooth functions of the two base variables. Modulo a smooth
kernel, the resulting operator is a finite sum of operators of the form
\eqref{eq:introop} in local coordinates, applied to localized inputs.
Each symbol belongs to $S^\mu_{1,0}$ and vanishes at low frequency.
Conditions \eqref{eq:rank} and \eqref{eq:curvature} hold on a neighborhood of
the compact set of base points and directions used in each term, with the
absolute signature of the corresponding branch of $\mathcal C$.
\end{lemma}

\begin{proof}
Write $L_Z(z,\zeta,y,\eta)=(z,\zeta)$. Since the pullbacks by $L_Z$ and
$R_Y$ of the two symplectic forms agree and $dR_Y$ is onto, $dL_Z$ is
injective. Indeed, a vector in its kernel has image under $dR_Y$
symplectically orthogonal to all of $T_{(y,\eta)}T^*Y$, so both images vanish.
This proves the immersion assertion preceding Theorem~\ref{thm:intrinsic}.

At a fixed point of the relation let $K=\ker dP$. This space has dimension
$n$. If $u\in K$ and $dR_Y(u)=0$, the same symplectic identity gives
$\langle d\zeta(u),dP(v)\rangle=0$ for every tangent vector $v$.
Hence $d\zeta(u)=0$ by surjectivity of $dP$, and $u=0$.
The space $dR_Y(K)$ is isotropic since $dz=0$ on $K$, and is therefore
Lagrangian by its dimension.

We can make the input covector a coordinate on this fiber by changing
coordinates on $Y$ alone. In coordinates centered at the input point,
write $dR_Y(K)=\{(Ah,Bh):h\in\R^n\}$. The columns of the combined matrix
are independent and $A^\top B=B^\top A$, so
$$
 (B+iA)^*(B+iA)=B^\top B+A^\top A>0.
$$
Choose a real $t$ for which $\det(B+tA)\ne0$, possible since this polynomial
is nonzero at $i$. For the input covector $\eta_0\ne0$ at the point, choose
$w$ with $\eta_0\cdot w=t$. The base change and its cotangent coordinates are
$$
 y=\kappa(\widetilde y)=\widetilde y+\tfrac12|\widetilde y|^2w,\quad
 \widetilde\eta=D\kappa(\widetilde y)^\top\eta .
$$
At the point, $d\widetilde\eta=d\eta+t\,dy$, which is invertible on $K$.
Thus $(z,\widetilde\eta)$ gives local coordinates on the relation.
This gives the required coordinates by a change of base variables on
the input alone, as in the local parametrization of conic Lagrangians
in \cite{Hor}. The change is fixed on a patch and acts on input $L^p$
with bounded Jacobian factors.

Drop the tildes. Invert first on $|\eta|=1$ and then extend by homogeneity.
Write the relation as $(z,S(z,\eta),Y_0(z,\eta),\eta)$.
Contracting the symplectic identity with the vector field generating the
dilations gives $S\cdot dz=\eta\cdot dY_0$. Consequently
$$
 \phi(z,\eta)=\eta\cdot Y_0(z,\eta),\quad
 d\phi=S\cdot dz+Y_0\cdot d\eta .
$$
The function $\phi$ is homogeneous of degree one. In these coordinates
$\rank dR_Y=n+\rank\phi_{\eta z}$, proving \eqref{eq:rank}. The normal
component of the second derivative of $\eta\mapsto S(z,\eta)$ gives exactly
\eqref{eq:curvature}. Under a change of parameters the extra terms in the
second derivative are tangent. An invertible linear map in the output fiber
transforms the normal by the inverse transpose up to normalization and sign.
This proves invariance of the rank and the absolute signature.

It remains to identify the full amplitude. Use the locally finite oscillatory
integral representation in the definition of $I^{\mu-1/4}(Z,Y;\mathcal C)$
in \cite{Hor}.
After base localization we have finitely many terms
$$
 K_0(z,y)=\int e^{i\Psi(z,y,\theta)}a_0(z,y,\theta)\dd\theta,\quad
 \theta\in\R^k,\quad a_0\in S^{m_0}_{1,0},\quad
 m_0=\mu-\tfrac14+\tfrac{2n+1-2k}{4}=\mu+\tfrac{n-k}{2}.
$$
Here $\Psi$ is a nondegenerate homogeneous phase. Smooth density factors are
included in $a_0$. We can assume $|\theta|\ge1$ on its support, up to a smooth
kernel. On the critical manifold $\Psi_\theta=0$ the map
$(z,y,\theta)\mapsto(z,\Psi_z,y,-\Psi_y)$ is locally a diffeomorphism onto a
branch of $\mathcal C$. The intersection of the closed conic support with
$|\theta|=1$ is compact in the phase domain. Cover its critical points by
finitely many patches as above and use a partition in base points and directions.
Off this cover, integration by parts in $\theta$ gives a smooth kernel. On each
remaining patch $(z,-\Psi_y)$ is a coordinate system on the critical manifold.
We take the supports strictly inside these patches.

Take the partial Fourier transform with positive sign in the input,
$$
 B_0(z,\eta)=\int e^{iy\cdot\eta}K_0(z,y)\dd y.
$$
For $\rho=|\eta|\ge1$ write $\eta=\rho\omega$. On $|\theta|\sim H$ set
$\theta=Hv$. If $H\ll\rho$, the gradient in $y$ has length $\gtrsim\rho$.
If $H\gg\rho$, the gradient in $(y,v)$ has length $\gtrsim H$, since
$|\Psi_y(z,y,v)|+|\Psi_v(z,y,v)|$ is bounded below on the compact patch.
Simultaneous vanishing would give a zero input covector on the relation.
When $H\sim\rho$, away from a fixed neighborhood of the joint critical set
the same gradient has length $\gtrsim H+\rho$. In all three cases, after
$\partial_z^\alpha\partial_\eta^\gamma$ the integral on this annulus is
bounded by
$$
 C_{\alpha,\gamma,M}H^{m_0+k+|\alpha|}(H+\rho)^{-M}
$$
by $M$ integrations by parts. The $y$ support is compact. Taking $M$ as
large as needed gives rapid decrease after summation. For bounded $\eta$
the same argument for large $H$ gives smoothness.

In the remaining part set $\theta=\rho v$. The critical equations for
$\Psi(z,y,v)+y\cdot\omega$ are $\Psi_v=0$ and $-\Psi_y=\omega$.
The Hessian in $(y,v)$ is invertible. A null vector would be tangent to
$\{\Psi_v=0\}$ with $dz=0$ and $d\Psi_y=0$, hence zero by the coordinate
property just proved. The critical value is $\phi(z,\omega)$ since
$\Psi=v\cdot\Psi_v=0$ there. Localize $(z,\omega)$ by a smooth cutoff equal
to one near the compact image of the critical support and supported inside
the graph chart. The complementary part is rapidly decreasing by the preceding
estimates.

After removing $e^{i\phi(z,\eta)}$, the resulting amplitude, with a smooth
high frequency cutoff, has order
$$
 m_0+k-(n+k)/2=\mu .
$$
For the derivative estimates use the Morse lemma with parameters near the
unique critical point. After subtracting the critical value the phase becomes
a fixed nondegenerate quadratic form $Q(u)$ in $n+k$ variables. Apart from
the Jacobian $\rho^k$, the transformed amplitude and all its derivatives
in $u,z,\omega$ and $\rho\partial_\rho$ are $O(\rho^{m_0})$ on a fixed
compact set. A radial derivative on the exponential can be transferred to
the amplitude by
$$
 \rho\partial_\rho e^{i\rho Q(u)}=\tfrac12 u\cdot\nabla_u e^{i\rho Q(u)} .
$$
Quadratic stationary phase thus gives the same bound $O(\rho^\mu)$ after
all these parameter derivatives. Each Cartesian covector derivative costs
$\rho^{-1}$, since it is $\rho^{-1}$ times a combination of
$\rho\partial_\rho$ and spherical derivatives. The nonstationary errors
remain rapidly decreasing after removal of the phase. Fourier inversion in
$y$ now gives \eqref{eq:introop} and a smooth remainder. We can insert an
input cutoff equal to one on the original base support before extending the
coordinate input by zero. This also localizes the remainder.
\end{proof}

\subsection{The charts and the two-point estimate}

For the rest of this section take $n\ge3$. Both parities use these estimates.
We retain the coordinates and normalization of \cite[\S2]{Wfirst}.
The estimates are uniform for phases with fixed bounds on the indicated
derivatives, lower bounds in \eqref{eq:rank} and \eqref{eq:curvature} and fixed
margins around the normalized support. In particular we will use them for the
rescaled phases in Section~\ref{sec:spatial}.
We give the changes of scale explicitly. Two different parameters occur in this part
of the proof. The large parameter in the phase is $\la$ and the ball under
consideration has radius $R$ in wavelength coordinates. Fix $\eps_0>0$ and work with
$$
 1\le R,\quad R^{1+\eps_0}\le\la .
$$
The separation of these scales makes it possible to freeze the directions of rays on
a small part of the angular range. The restriction on $R$ will be removed at the cost
of a small power in Section~\ref{sec:proof}.

Work locally on a patch on which $\phi_{x\xi}$ is invertible. Such patches exist by
\eqref{eq:rank} after a rotation of the output coordinates, which preserves the
space-time norm. The rotations are fixed for a finite cover. After a linear change
of the input frequency coordinates take $\xi_n>0$. In the definition of the chart
we use $y=(y_x,y_t)$ for the original \emph{output} point. Elsewhere we use $y$
for the input when writing an integral kernel. For an angular center $\omega$,
a magnification $A$, a base point $y_0$ and the original parameter $\Lambda$ set
$$
 M_{\omega,A}\xi=(\xi'/A+\omega\xi_n,\xi_n),
 \quad \la=\Lambda/A^2.
$$
Write $M=M_{\omega,A}$. We use the coordinates of \cite[Section~2]{W6} in the form
\begin{equation}\label{eq:normal-coordinates}
 \begin{aligned}
 Z_x&=\Lambda M^\top(\phi_\xi(y,\wh\omega)-\phi_\xi(y_0,\wh\omega)),\\
 Z_t&=\la(y_t-y_{0,t}),\\
 \Phi(Z,\xi)&=\Lambda(\phi(y,M\xi)-\phi(y_0,M\xi)).
 \end{aligned}
\end{equation}
We also allow an output translation and subtraction of the phase at the new origin.
When $\Phi(0,\xi)=0$ set
$$
 \varphi(z,\xi)=R^{-1}\Phi(Rz,\xi),\quad
F_z(\theta)=\partial_\xi\varphi(z,\wh\theta),\quad
 \Sigma_z(\theta)=\partial_z\varphi(z,\wh\theta).
$$
Here $z$ ranges over a bounded set. The variable $\theta$ is a slope in
the new chart, whose center in the original slope coordinates is $\omega$.
We write the normal to the image of $\xi\mapsto\partial_z\varphi(z,\xi)$ as
$G_z(\theta)=(v_z(\theta),1)$, with $g_z(\theta)=G_z(\theta)/|G_z(\theta)|$.
The sign of time on the initial patch is chosen so that the angular form with this
normal has $m$ positive eigenvalues.

\begin{lemma}\label{lem:charts}
Fix $\upsilon>0$ small and take $A\ge\Lambda^\upsilon$.
The initial patch can be chosen so that the following estimates are uniform
on sets whose fixed enlargements lie within the chart, for $\Lambda$
sufficiently large. The margin estimates following the proof ensure this
condition at every use in the induction. Frequency derivative estimates
are on a fixed enlarged annular patch with $\xi_n\sim1$. The ray parameters
range over bounded sets for which the enlarged chart is used.
\begin{enumerate}
\item The spatial mixed derivative of $\Phi$ is $I+O(A^{-1})$. For $|\alpha|\ge1$,
$$
 |\partial_Z^\alpha\partial_\xi^\gamma \Phi(Z,\xi)|\lesssim_{\alpha,\gamma}
                  \la^{1-|\alpha|}.
$$
The spatial covector $\zeta=\partial_{z_x}\varphi(z,\xi)$ is a frequency coordinate
and the time covector is $\zeta_n h_z(\zeta'/\zeta_n)$. The Hessian $h_z''$ and its
inverse are close to a fixed invertible symmetric matrix and its inverse, respectively.
The slope change and the map from slope to velocity are bi-Lipschitz.
\item Let $1\le D\le\sqrt R$ and fix $0<c_0<\min(2\eps_0,2\upsilon,1/10)$.
Derivatives of $v_z$ in $z$ are $O(D^{-c_0})$ to every fixed positive order.
There is a linear
isomorphism $\mathfrak A_z$ with uniformly bounded norm and inverse norm such that
$$
G_z(\theta)=\mathfrak A_z\Sigma_z(\theta)+O(D^{-c_0}).
$$
The ray $z_T(t)=(x_T(t),t)$ of slope $\omega_T$ and parameter $b_T$ solves
$F_{z_T(t)}(\omega_T)=b_T$. On the bounded sets under consideration its speed is
bounded, $\dot x_T=v_{z_T}(\omega_T)$ and $|\ddot x_T|\lesssim D^{-c_0}$.
The spatial distance to the ray at time $z_t$ is comparable to
$|F_z(\omega_T)-b_T|$.
\item For a fixed sufficiently large $C$ and points with
$0<|x-y|\le C|x_t-y_t|$ write
$f_{xy}(\omega)=\varphi(x,\wh\omega)-\varphi(y,\wh\omega)$.
The Hessian of $f_{xy}/(x_t-y_t)$ is uniformly close to a fixed invertible matrix
of signature difference $\iota$. Its gradient is bi-Lipschitz on the enlarged slope
patch. A sufficiently small gradient in the inner patch gives a unique critical point
in the enlarged patch. The slopes of rays passing within distance $u$ of two points
separated by $l\gg u$, at their respective times, lie in a cap of radius $O(u/l)$.
\item A further angular magnification $L$ at slope $\alpha$ gives total
magnification $AL$ and center $\omega+\alpha/A$. The parameter becomes $\la/L^2$.
The absolute Jacobian from the current to the new wavelength coordinates is
comparable to $L^{-N}$.
\end{enumerate}
\end{lemma}

\begin{proof}
In the variable $u=Z/\la$, let $Y(u)$ denote the inverse map in
\eqref{eq:normal-coordinates}. The defining equation for the spatial component is
$$
 \phi_\xi(Y(u),\wh\omega)-\phi_\xi(y_0,\wh\omega)
   =(u'/A,u_n/A^2-\omega\cdot u'/A),
 \quad Y_t(u)=y_{0,t}+u_t.
$$
The inverse function theorem gives uniform bounds for the derivatives of $Y$.
A derivative in $u_x$ introduces at least a factor $A^{-1}$. Set
$H(y,\theta)=\partial_\theta^2\phi(y,\wh\theta)$ and
$\omega_v=\omega+v\xi'/(A\xi_n)$. Taylor's formula and homogeneity give
\begin{equation}\label{eq:chart-taylor}
 \la^{-1}\Phi(\la u,\xi)=u_x\cdot\xi+
 \frac1{\xi_n}\int_0^1(1-v)\xi'^\top
 [H(Y(u),\omega_v)-H(y_0,\omega_v)]\xi'\dd v .
\end{equation}
The linear term includes the constant term of the angular expansion by Euler's
identity. The vector $\partial_{u_t}Y$ is orthogonal to all columns of
$\phi_{y\xi}(Y(u),\wh\omega)$ and has last coordinate one. Hence the matrix
$C(u)=\partial_{u_t}Y\cdot\partial_y H(Y(u),\omega)$ is a nonzero scalar multiple
of the second fundamental form on the angular section. This restriction has rank
$d$, since the only null direction of the full Hessian is radial. In particular
$$
 \partial_Z\Phi(Z,\xi)
 =\left(\xi,\frac{\xi'^\top C(u)\xi'}{2\xi_n}\right)+O(A^{-1})
$$
with the same error in any fixed number of frequency derivatives. This proves the
bounds in (i). By reducing the original patch and increasing the lower bound for
$A$ we can make the perturbations of both the matrix and its inverse smaller than
one tenth of the corresponding least singular values. All angular comparisons
are made on convex neighborhoods with fixed margins.

With $\theta=\zeta'/\zeta_n$, the velocity equals
$(-\nabla h_z(\theta),-h_z(\theta)+\theta\cdot\nabla h_z(\theta))$.
The first $d$ components give the lower Lipschitz bound by integrating the Hessian
along a segment. In the model on the right of the last display the map from covector
to normal at $\xi_n=1$ is
$(\xi',r,\tau)\mapsto(-C(u)\xi',\tau,r)$. This proves the approximation in (ii)
since $A^{-1}\le D^{-2\upsilon}$. The variation in the base variables is bounded by
$O(R/\la)$ from \eqref{eq:chart-taylor}. The equation for $x_T$ can be solved on each
fixed enlargement by contraction using the bound for the spatial mixed derivative,
with the original chart enlarged first. Differentiation along the solution gives
the velocity identity and hence the acceleration bound.

For (iii), integrate the formula for $\partial_Z\Phi$ between $x$ and $y$ in
normalized coordinates. After two slope derivatives and division by $x_t-y_t$
the error is $O((1+C)/A)$. The average of $C(u)$ is still close to the same
invertible matrix $C_*$. If the normalized gradient is small, the map
$\omega\mapsto\omega-C_*^{-1}\nabla f_{xy}(\omega)/(x_t-y_t)$ contracts a ball
within the enlarged patch into itself. The lower Lipschitz estimate also implies
uniqueness. For a ray near both points the bounded speed gives $|x_t-y_t|\gtrsim l$,
and the angular gradient is $O(u)$ there. These facts imply the last assertion.

For (iv), use
$M_{\omega,A}M_{\alpha,L}=M_{\omega+\alpha/A,AL}$. With center $Z_c$ in the
current ball the new coordinates are
\begin{equation}\label{eq:rescale}
 X=M_{\alpha,L}^{\top}
       (\Phi_\xi(Z,\wh\alpha)-\Phi_\xi(Z_c,\wh\alpha)),
 \quad T=(Z_t-Z_{c,t})/L^2 .
\end{equation}
The spatial determinant is comparable to $L^{-d}$ by (i). The chain rule gives the
composition formula, including the subtraction at the new center.
\end{proof}

For incidence estimates a ray $T$ meets a cube $Q$ of center $(x_Q,t_Q)$ when
$|x_T(t_Q)-x_Q|\le C_{\rm hit}\ell(Q)$, where $\ell(Q)$ is its side length.
We choose $C_{\rm hit}$ once, large compared with the dimension and the speed
bound. The spatial parameters $b_T$ and the observation region are bounded and
the rays are defined on a fixed enlargement of the time interval.

In normalized coordinates the corresponding angular change at width $u=1/L$
has spatial coordinate $u^{-2}M_{\alpha,L}^\top(F_z(\alpha)-F_{z_c}(\alpha))$
and leaves normalized time unchanged up to translation. It replaces $R,\la$ by
$Ru^2,\la u^2$ and preserves $R/\la$. We only use nontrivial angular changes
with $L\ge2$. The displacement of the slope in the original chart is summable
since it is bounded at each step by a constant times the reciprocal of the current
magnification. A change of the center by $O(R)$ in wavelength coordinates costs
$O(R/\la)$ in the original variables. In the analytic induction, each new radius
is at most half its predecessor and $R/\la$ does not increase. The total displacement
from a starting radius $R_0$ is $O((1+\log R_0)R_0^{-\eps_0})$. The geometric
induction has bounded depth for fixed exponents, as shown in
Section~\ref{sec:geometry}. These estimates allow all the enlargements above.
Constants for the bounded position sets required after angular changes may depend
on the depth, but there is a fixed margin in the original chart before rescaling.
At each node the product identity for the matrices $M$ and subtraction
at the current origin give exactly \eqref{eq:normal-coordinates} with the
total magnification and the new centers. We take the derivative bounds
directly from the original patch each time. Thus the bounds on the phase
do not accumulate over the analytic induction.

\subsection{Thin packets and the density}

In wavelength coordinates, for $g\in L^2(\R^n)$ let
$$
 U g(Z)=\int e^{i\Phi(Z,\xi)}\beta(\xi)g(\xi)\dd\xi,\quad
 \beta(\xi)=\beta_0(\xi_n)\beta_1(\xi'/\xi_n),
$$
where the smooth cutoffs take values in $[0,1]$, the radial support is a compact
subinterval of $(0,\infty)$ and $\beta_0$ equals one on a smaller closed interval
with nonempty interior. We take $\beta_1=1$ on a fixed neighborhood of the zero
slope, with a fixed margin to the edge of the working patch.
Write $D_0=\sqrt R$ and take a real smooth square partition $\psi_\theta$ at angular
width $D_0^{-1}$, with separated slope centers $\theta$, satisfying
$\sum_\theta\psi_\theta^2=1$ on $\supp\beta$ and $\sum_\theta\psi_\theta^2\le1$
everywhere. We choose all the windows inside a common compact radial interval in
$(0,\infty)$ and with a fixed angular margin in the enlarged patch. This applies
also to the windows used before the operator cutoff is inserted.
Each window is supported inside a box $P_\theta$ which in the coordinates
$(D_0(\xi'-\xi_n\theta),\xi_n)$ is a fixed box. All its derivatives in these
coordinates are bounded uniformly. For the Fourier basis of $P_\theta$ use the atoms
$$
 a_T^{\rm fr}=|P_\theta|^{-1/2}\psi_\theta e^{-iv_T\cdot\xi},\quad
 T=(\omega_T,v_T),\quad \omega_T=\theta .
$$
The position vectors $(v_T'/D_0,\wh\omega_T\cdot v_T)$ form a lattice of fixed mesh.
Let $c_T=\langle g,a_T^{\rm fr}\rangle$, $e_T=|c_T|^2$, $w_T=D_0^{-d}e_T$.
Both analysis and synthesis are contractions by Parseval. Synthesis after analysis
multiplies $g$ by $\sum\psi_\theta^2$, which preserves $Ug$.
The expansion converges in $L^2$ and hence after application of $U$
pointwise by Cauchy--Schwarz on the compact frequency support.

Following \cite[Section~4]{GHLW} and \cite[Section~2]{W6}, define
\begin{equation}\label{eq:packetdensity}
 W_R(g)^2=\sup_{\rho,\alpha,v}
 \frac{1}{R^n\rho^N}
 \sum_{\substack{|\omega_T-\alpha|\le\rho,\ |(v_T-v)'|\le R\rho\\
                  |\wh\alpha\cdot(v_T-v)|\le R\rho^2}} e_T ,
 \quad R^{-1/2}\le\rho\le1 .
\end{equation}
Position and slope centers are arbitrary. A constant enlargement of a test costs only
a constant by first covering the enlarged slope range, then the position box.
Changing the slope center by $O(\rho)$ changes the short coordinate of differences in
the box by $O(R\rho^2)$. The smallest test gives $w_T\le W_R(g)^2$. For later use set
$$
 d_T(Z)=D_0^{-1}|(\Phi_\xi(Z,\wh\omega_T)-v_T)'|
      +|\wh\omega_T\cdot(\Phi_\xi(Z,\wh\omega_T)-v_T)|.
$$
Writing $F_T=U(c_Ta_T^{\rm fr})$, we have for $|Z|\le C R$
\begin{equation}\label{eq:packet-decay}
 |F_T(Z)|\lesssim_L \sqrt{w_T}(1+d_T(Z))^{-L},
 \quad \int_{|Z|\le C R}|F_T|^2\lesssim R e_T .
\end{equation}
For the first estimate subtract the linear part of the phase at $\wh\omega_T$.
In window coordinates the remainder has bounded derivatives since its angular Taylor
formula has two factors $D_0^{-1}$, the radial variable is bounded away from zero
and the frequency derivatives of the centered phase are $O(R)$. Fourier decay of the
window integral gives the estimate. For the second one, at fixed time the kernel
of the spatial Gram operator is bounded by
$C_L R^n(1+R|\xi-\tilde\xi|)^{-L}$ by integration by parts against a smooth spatial
cutoff. The mixed matrix is close to the identity throughout the segment between the
frequencies. Schur's test therefore gives a uniform fixed-time bound for any input.

Only labels with $|v_T|\le C_0 R$ need be kept on a fixed enlargement of $B_R$.
Denote these by $\mathcal T$ and set $E=\sum_{\mathcal T}e_T$. Then
\begin{equation}\label{eq:active}
 E\le\|g\|_2^2,\quad E\lesssim R^n W_R(g)^2,\quad
 \sum_{\mathcal T}w_T=D_0^{-d}E .
\end{equation}
Use the unit tests for the second bound. The tail is bounded by
$\rd(R)\min(W_R(g),\|g\|_2)$, since $d_T(Z)\gtrsim |v_T|/\sqrt R$
there and \eqref{eq:packet-decay} can be summed using either the individual
coefficient bound or Cauchy--Schwarz. The active set has polynomial cardinality.
For any subfamily $I$ write $g_I=\sum_{T\in I}c_Ta_T^{\rm fr}$ and
$e(I)=\sum_{T\in I}e_T$.

\subsection{Transfer of the density}

We state the estimate in a form which includes a change of the time scale and a
change of the angular scale. The two will be used separately.
\begin{lemma}\label{lem:transfer}
Let $I\subset\mathcal T$. Suppose either $L=1$ and $1\le J_0\le R^{1/4}$,
or $2\le L\le R^{1/4}$ and $J_0=1$. In the second case assume that the
slopes of $I$ lie in a cap of diameter $c'/L$ centered at $\alpha$, with
$c'$ sufficiently small. Set
$R'=R/L^2$, $S=R'/J_0$ and $M=M_{\alpha,L}$. For $L=1$ take $\alpha=0$.
For $|Z_c|\lesssim R$ let
$$
 g_c(\xi)=|\det M|\,e^{i\Psi(\xi)}m_0(\xi)g_I(M\xi),
 \quad \Psi(\xi)=\Phi(Z_c,M\xi),
$$
where $m_0=1$ for $L=1$ and $m_0(\xi)=\beta_1((M\xi)'/\xi_n)$ otherwise.
Then for all $\delta_{\rm tr}>0$,
\begin{equation}\label{eq:transfer}
 \|g_c\|_2^2\le L^{-d} e(I),\quad
 W_S(g_c)^2\lesssim_{\delta_{\rm tr}}
 R^{C_n\delta_{\rm tr}} J_0^d W_R(g)^2.
\end{equation}
\end{lemma}

\begin{proof}
The first inequality follows from synthesis and the determinant. The angular cutoff
of the new operator is one on the transformed windows for $L>1$ and
large $R$, since $L/\sqrt R\le R^{-1/4}$ and $c'$ is small. The radial
cutoff is unchanged. For bounded $R$ the two inequalities follow directly
from the norm bound and $e(I)\lesssim R^n W_R(g)^2$. We use the transformed
cutoff identity only at large $R$. Write
$\theta_*=L(\omega_T-\alpha)$. An old atom in the new frequency variables has
width $(R')^{-1/2}$ and position $M^\top v_T$. The identity
$\wh{\theta_*}\cdot M^\top v=\wh{\omega_T}\cdot v$ preserves the short coordinate.
After subtracting a linear function, the phase $\Psi$ has derivatives $O(R')$
on the transformed patch by Taylor expansion at the central angle. For $L=1$
this follows directly from centering. For slopes $\theta$ within distance $u$ of
$\theta_0$ it follows that
\begin{equation}\label{eq:translation}
 \begin{aligned}
 |\nabla\Psi(\wh\theta)-\nabla\Psi(\wh{\theta_0})|&\lesssim R'u,\\
 |\wh{\theta_0}\cdot(\nabla\Psi(\wh\theta)-\nabla\Psi(\wh{\theta_0}))|
 &\lesssim R'u^2.
 \end{aligned}
\end{equation}
The second line uses $\Psi''(\wh{\theta_0})\wh{\theta_0}=0$.

For a row $V$ of the new analysis at radius $S$, the old and new windows must
intersect, so $|\theta_*-\omega_V|\lesssim S^{-1/2}$. Except for matrix
entries of size $\rd(R)$ we also have
$$
 |a'|/\sqrt{R'}+|\wh{\theta_*}\cdot a|\le R^{\delta_{\rm tr}},
 \quad a=M^\top v_T-v_V-\nabla\Psi(\wh{\theta_*}).
$$
Indeed, after removal of the linear part of $\Psi$ in the old window coordinates
the phase remainder has bounded derivatives. The new cutoff in those coordinates
has transverse coefficients $\sqrt{S/R'}$ and $\sqrt S(\theta_*-\omega_V)$.
Both are bounded, so the assertion follows by integration by parts. Each test
contains polynomially many rows uniformly in its translate. Together with
\eqref{eq:active} this absorbs the discarded entries.

Consider a test of width $\rho\ge S^{-1/2}$ at the new scale.
The eligible $\theta_*$ can be covered by $O(J_0^{d/2})$ caps of width
$u=\rho/\sqrt{J_0}$. In each cap use \eqref{eq:translation} to translate the
test by the central gradient. Reorienting the short coordinate there costs
$O(S\rho^2)$. The bounds
$$
 S\rho\le R'u,\quad S\rho^2=R'u^2,\quad
 \sqrt{R'}\le R'u,\quad 1+u\sqrt{R'}\le 2R'u^2
$$
show that the old positions after applying $M^\top$ fit in a box with transverse
and short dimensions $O(R^{\delta_{\rm tr}}R'u)$ and
$O(R^{\delta_{\rm tr}}R'u^2)$. This pulls back to $O(R^{C_n\delta_{\rm tr}})$
old tests of width $u/L\ge R^{-1/2}$. Apply the analysis and synthesis bounds
once to the union of the corresponding old columns. The ratio of the two test volumes is
$$
 \frac{R^n (u/L)^N}{S^n\rho^N}=L^d J_0^{d/2}.
$$
The number of caps and the energy factor $L^{-d}$ now give the second estimate.
\end{proof}

\subsection{Decoupling with the packet weights}

In this subsection $m$ and $b$ are the curvature counts and $q=2+4/m$.
We need decoupling with a weight on the original thin packets. For comparison,
the exponent and power in the first part of the proof also occur for fully curved
graphs in \cite[Section~3.3]{BHLRX}. In the conic problem we retain the radial
variable, and the weight in \eqref{eq:localmass} below tests the short coordinate
as well as the transverse coordinates. We use the weighted iteration of
\cite[Lemma~4.5]{W6} and \cite[Lemma~6.8]{W4}.

\begin{lemma}\label{lem:cone}
Let $h$ be smooth on an enlarged convex patch in $\R^d$, with $h''$ uniformly
invertible and of indices $(m,b)$. Take $\theta_j$ in a fixed compact subset
of this patch. Let $V_j\in L^q(\R^{d+2})$ have Fourier support in
the $CH^{-2}$-neighborhood of
$$
 \{(r\theta,r,rh(\theta)):\ |\theta-\theta_j|\le C/H,\ r\sim1\},
$$
where $r$ stays in a fixed compact interval in $(0,\infty)$ and the centers are
$c'/H$-separated. Then for $H\ge2$ and any $\chi>0$,
\begin{equation}\label{eq:cone}
 \left\|\sum_j V_j\right\|_q
 \lesssim_\chi H^{b(1/2-1/q)+\chi}
 \left(\sum_j\|V_j\|_q^2\right)^{1/2}.
\end{equation}
\end{lemma}

\begin{proof}
It suffices to work with Schwartz functions. For general $L^q$ data one
can multiply by a Schwartz function of the physical variables tending
boundedly to one, with Fourier support in a ball shrinking to zero.
For each fixed $H$ the supports still satisfy the assumptions with a fixed
enlargement, and the products converge in $L^q$ by dominated convergence.
For a quadratic graph a bounded linear change of variables reduces the equation to
$2r\tau=|u|^2-|v|^2$, with $u\in\R^m$ and $v\in\R^b$.
Group the sectors according to the $H^{-1}$-cube containing the central value of
$v/r$. Write $V_\alpha$ for the sum in the cube centered at $\alpha$. Insert
multipliers of the form $\chi_0(r)\chi_1(H(v-r\alpha))$ equal to one on the
corresponding groups, with bounded overlap. Their convolution kernels are measures
of uniformly bounded variation, by a linear change of variables. Orthogonality
gives a bounded summation operator from $\ell^2(L^2)$ to $L^2$ and the triangle
inequality gives an $O(H^{b/2})$ bound from $\ell^2(L^\infty)$ to $L^\infty$.
Interpolation gives
$$
 \left\|\sum_\alpha V_\alpha\right\|_q
 \lesssim H^{b(1/2-1/q)}
 \left(\sum_\alpha\|V_\alpha\|_q^2\right)^{1/2}.
$$
Within one group make the shear
$\tilde\tau=\tau+\alpha\cdot v-r|\alpha|^2/2$. On the Fourier support we have
$$
 2r\tilde\tau=|u|^2-|v-r\alpha|^2+O(H^{-2})=|u|^2+O(H^{-2}).
$$
The projection onto $(u,r,\tilde\tau)$ lies near the positive cone in $\R^{m+2}$.
The linear change $(r,\tilde\tau)\mapsto
((r-\tilde\tau)/\sqrt2,(r+\tilde\tau)/\sqrt2)$ gives the circular cone.
For bounded $H$ the triangle inequality suffices. For large $H$ use a finite
smooth radial subdivision and fixed dilations to stay inside the truncation
of the circular cone. These fixed cutoffs have bounded convolution norms.
The map from $u/r$ to the circular direction on the model cone is inverse
stereographic projection up to fixed scalings and a reflection. It is
bi-Lipschitz on the compact patch. Thus the projected angular diameters are
$O(H^{-1})$ and any angular ball of that radius meets only $O(1)$ pieces.
Indeed the original centers are separated, and in this group the $v/r$
coordinates vary by $O(H^{-1})$.

Apply Bourgain--Demeter decoupling \cite[Theorem~1.2]{BD} in these $m+2$
variables with the remaining physical variables fixed. The critical exponent
is $2(m+2)/m=q$. We describe the passage to the spherical partition in
that theorem. Work on finitely many patches where one signed spatial
frequency coordinate is positive and comparable to the radius. Partition
the ratios of the other spatial coordinates to this coordinate into cubes
of side comparable to $H^{-1}$. These are angular caps at the required
scale. The corresponding conic sectors are intersections of a bounded
number of half-spaces. One can use the faces of a cube centered at the
origin for the patches, resolving their common boundaries up to null sets.
On the support of the sum, restriction to a plate requires only these
angular cuts, since the sum already lies in the prescribed neighborhood
of the truncated cone. Each half-space multiplier is bounded on $L^q$
uniformly in its orientation, by the one-dimensional Hilbert transform
and Fubini. Thus restriction to each sector costs a fixed factor in
$L^q$. Each sector meets a bounded number of pieces and conversely.
Cauchy--Schwarz in these finite sums gives the required square sum.
Minkowski's inequality in $L^{q/2}$ over the remaining variables now
proves \eqref{eq:cone} for the quadratic graph.

For varying $h$, fix a sufficiently large integer $L$ and start by grouping
the centers in cubes of side $L^{-2}$. For a parent of width $\rho\le L^{-2}$
centered at $\omega$ and $H\rho\ge L$, subdivide it into cubes of side $\rho/L$.
For frequency coordinates $(y,r,\tau)$ use
$$
 \tilde y=\frac{y-r\omega}{\rho},\quad
 \tilde\tau=\frac{\tau-rh(\omega)-\nabla h(\omega)\cdot(y-r\omega)}{\rho^2}.
$$
The new graph differs from
$2r\tilde\tau=\tilde y^\top h''(\omega)\tilde y$ by
$O(\rho+(H\rho)^{-2})=O(L^{-2})$, including the possible excess over the
boundaries of the angular cubes. The quadratic estimate with loss $\chi/2$
therefore applies to the child sums. Its constant is absorbed by $L^{\chi/2}$
if $L$ is large enough. At $H\rho<L$ each remaining cube contains $O_L(1)$
centers. Combining the square sums and using the same Jacobian on both sides
at each step gives the result.
\end{proof}

\begin{lemma}\label{lem:weighted}
Suppose $W_R(g)=1$ and $I\subset\mathcal T$ is fixed. For $0<\nu_1<1/100$,
let $Y\subset 2B_R$ be measurable and assume for some $M_0\ge1$ that
\begin{equation}\label{eq:localmass}
 \sum_{T\in I} w_T\one_{\{d_T(Z)\le R^{5\nu_1}\}}\le M_0
 \quad (Z\in Y).
\end{equation}
For every $\chi>0$,
\begin{equation}\label{eq:weighted}
 \int_Y |Ug_I|^q\lesssim_{\chi,\nu_1}
 R^{1+b/m+\chi+C_n\nu_1} M_0^{2/m}E.
\end{equation}
\end{lemma}

\begin{proof}
We may assume $M_0\le 1+\sum_{\mathcal T}w_T$ and $E>0$. On a bounded
range of radii the synthesis bound and Cauchy--Schwarz on the frequency
support give $|Ug_I|\lesssim\sqrt E$. This suffices since $E\lesssim R^n$
and $M_0\ge1$. Henceforth take $R$ sufficiently large in terms of $\nu_1$.
Take an integer $H\in[R^{\nu_1},2R^{\nu_1}]$, let $A_j=H^j$ and let $j_*$ be
the largest integer for which $A_j\le R^{1/2-4\nu_1}$. In each of a fixed number
of small initial angular cubes, subdivide each edge into $H$ equal parts at
every step. Assign each original label to the unique half-open cube at each
level containing its center. Denote this by $T\prec\alpha$ and set
$$
 F_\alpha=\sum_{T\prec\alpha}F_T,\quad
 V_\alpha(Z)=R^{-10n}A_j^{-d}+
 \sum_{T\prec\alpha}w_T\one_{\{d_T(Z)\le(2j_*+2-j)R^{4\nu_1}\}} .
$$
All sums are over $I$. In particular the child waves sum exactly to their parent.

Here is the local form of \eqref{eq:cone} that we use. In a chart with parameter
$\la'$ let $B$ have radius $H^2$ and let $B^+=R^{\nu_1} B$. Assume the chart
covers $B^+$ and $H^4R^{2\nu_1}/\la'\lesssim R^{-\nu_1}$. In this
chart all the waves have the same phase $\Phi'$ and are of the form
$$
 F_i(Z)=\int e^{i\Phi'(Z,\xi)}f_i(\xi)\dd\xi,\quad
 \sum_i\|f_i\|_1\le C R^{C_n}\sqrt E .
$$
Here the $f_i$ are supported on the fixed annulus in sectors of angular
width $O(H^{-1})$ with centers separated at scale $H^{-1}$. The input
bound holds at every use below. In fact, before the change of variables
the children correspond to disjoint sets $I_i$ of packet labels. Hence
$$
 \sum_i\|\beta g_{I_i}\|_1
 \lesssim (\#\{i\})^{1/2}\left(\sum_i e(I_i)\right)^{1/2}
 \le C R^{C_n}\sqrt E
$$
by compact frequency support, synthesis and the polynomial bound on the
number of children. The frequency Jacobian preserves the $L^1$ norms
under substitution and the modulation has modulus one. We have
\begin{equation}\label{eq:freeze}
 \begin{aligned}
 \int_B\left|\sum_i F_i\right|^q
 &\lesssim_\chi H^{b\gamma+\chi}\left(\sum_i X_i^2\right)^{q/2}
        +\rd(R)E^{q/2},\\
 X_i^q&=\int_{B^+}|F_i|^q(1+|Z-Z_B|/H^2)^{-10N}\dd Z,\quad
 \gamma=q/2-1=2/m .
 \end{aligned}
\end{equation}
Indeed multiply the waves by a Schwartz function at scale $H^2$ whose modulus
is bounded below on $B$ and whose Fourier support lies in a ball of radius
$O(H^{-2})$. Subtract the constant and linear terms of the phase at $Z_B$.
The remainder is $O(R^{-\nu_1})$ on $B^+$. Its Taylor error after order $j$ is
$O_j((H^2R^{\nu_1})^{j+1}(\la')^{-j})$. Approximating first this remainder and
then its exponential to sufficiently high order gives a polynomial in $Z-Z_B$
to any prescribed accuracy $O_L(R^{-L})$. The preceding input bound
makes the integrated errors $O_L(R^{-L})E^{q/2}$ after taking sufficiently
many terms to absorb all polynomial losses. The polynomials times
the Schwartz cutoff have arbitrarily small tails outside $B^+$, by taking the
decay order after the polynomial degrees. Multiplication by the polynomials
only differentiates the Fourier transform of the cutoff. The resulting Fourier
supports lie in the enlarged sectors at the frozen gradient, to which we apply
\eqref{eq:cone} with $\chi/q$ in place of $\chi$. The sector centers remain
separated by Lemma~\ref{lem:charts}. The same approximation works for other
fixed powers in place of $q$ when only orthogonality of the enlarged sectors
is needed.

Let $\Omega_j=B(0,2R+jR^{1-4\nu_1})$. For a parent at level $j<j_*$ use
\eqref{eq:rescale} at its central angle $\omega$ with factor $A_j$, or the
identity for $j=0$. Take a maximal $H^2$-separated net in the image
of $\Omega_j$ and cover the image by the $H^2$-balls about its points.
For each ball we may translate the coordinates and recenter the phase at the
preimage of its center. In these local coordinates the inverse image of $B^+$
lies in $\Omega_{j+1}$. To see this, for two points in the inverse image set
$\Delta(\xi)=\Phi(Z,\xi)-\Phi(\widetilde Z,\xi)$. We have
$$
 |\Delta(\wh\omega)|\lesssim H^2R^{\nu_1},\quad
 |\partial_{\xi'}\Delta(\wh\omega)|\lesssim A_j H^2R^{\nu_1},\quad
 |Z-\widetilde Z|\lesssim A_j^2H^2R^{\nu_1}\lesssim R^{1-7\nu_1}.
$$
These bounds follow from the coordinate formula and the uniform spatial inverse.
For $|\omega_T-\omega|\lesssim A_j^{-1}$ the angular expansion of $\Delta$
and Euler's identity give
$$
 |d_T(Z)-d_T(\widetilde Z)|\lesssim
 H^2R^{\nu_1}(1+A_j/\sqrt R)<R^{4\nu_1}.
$$
Consequently
\begin{equation}\label{eq:weighttransfer}
 \sum_{\alpha'\text{ child of }\alpha}\sup_{B^+}V_{\alpha'}
        \le\inf_B V_\alpha .
\end{equation}
In this formula we identify balls with their inverse images. The positive
constant terms on the left sum to the corresponding parent term. Each label
entering a child weight anywhere in $B^+$ enters the parent weight everywhere in $B$.

The parameter $\la'=\la/A_j^2$ satisfies the condition of \eqref{eq:freeze}
since $A_j H\le R^{1/2-4\nu_1}$. The original windows can cross the edges of
their assigned cubes by $O(A_j/\sqrt R)$ in the new variables, which is
$O(H^{-1})$. Choose the initial cubes small enough to keep them inside the
enlarged frequency chart. Returning both sides of \eqref{eq:freeze} to the
original volume measure costs only a uniform factor. With $b_i=\sup_{B^+}V_{\alpha'_i}$
H\"older gives
$$
 \left(\sum_i X_i^2\right)^{q/2}\le
 \left(\sum_i b_i\right)^\gamma\sum_i X_i^q b_i^{-\gamma}.
$$
Divide by $(\inf_B V_\alpha)^\gamma$ and use \eqref{eq:weighttransfer}.
The weights on the enlarged balls sum to a bounded function for a fixed parent,
and each child has a unique parent. It follows that
$$
 J_j:=\sum_{\alpha\text{ at level } j}
 \int_{\Omega_j}|F_\alpha|^q V_\alpha^{-\gamma}
 \lesssim_\chi H^{b\gamma+\chi}J_{j+1}+\rd(R)E^{q/2}.
$$
All inverse weights and all counting factors in the error are polynomially bounded.

At level $j_*$ a cube contains $O(R^{5d\nu_1})$ original slopes. At each point
and slope at most $O_{\nu_1}(R^{4n\nu_1})$ positions pass the test in the weight.
The other terms are negligible by \eqref{eq:packet-decay}. Applying Cauchy--Schwarz
and then the preceding weighted H\"older inequality to the remaining terms yields
$$
 |F_\alpha|^q V_\alpha^{-\gamma}
 \lesssim R^{C_n\nu_1}\sum_{T\prec\alpha,\ w_T>0}|F_T|^q w_T^{-\gamma}
 +\rd(R)E^{q/2}.
$$
The factor $w_T^{-\gamma}$ is canceled by the pointwise bound in
\eqref{eq:packet-decay} since $q-2=2\gamma$. Thus
$J_{j_*}\lesssim R^{1+C_n\nu_1} E$. The number of levels is bounded in terms of
$\nu_1$ and $H^{j_*}\le\sqrt R$. On $Y$ the initial weights are at most $1+M_0$
for sufficiently large $R$. These observations prove \eqref{eq:weighted}.
\end{proof}

\section{Directions and slices}\label{sec:slices}

Throughout Sections~\ref{sec:slices}--\ref{sec:geometry} assume $n=2s\ge4$.
These three sections give the even dimensional estimate used in
Section~\ref{sec:proof}. We include the argument of \cite[\S\S3--5]{Wfirst}
to make the two parity cases independent of any results from that manuscript.
The proof in odd dimensions resumes in Section~\ref{sec:proof} and uses only
Section~\ref{sec:packets}.

We adapt the averaging over normals and the four-linear estimate of
Wang \cite[\S\S 3.1--3.2]{W4}. In $\R^N$ the slices have dimension $s+2$ and their
normal spaces have dimension $c=s-1$. For $s>2$ the spans of $s+2$ sampled directions
can concentrate on a proper submanifold of the Grassmannian even if the directions
have small mass near every $(s+2)$-plane. Indeed, normalized surface measure on the
unit sphere of a fixed $(s+3)$-plane gives mass $O(r)$ to each such band of width $r$,
and all the spans lie in that fixed plane. We first project onto a random
$(c+4)$-plane. There we sample four directions and take the orthogonal complement
of their span within the plane. This construction allows us to use a four-linear
estimate in every dimension.

\subsection{A finite-scale estimate for radial projections}\label{sec:radial}

For a set $F$ in a metric space write $N_r F$ for its open $r$-neighborhood.
An $l$-plate of width $r$ in $\R^q$ is the $r$-neighborhood of an affine $l$-plane.
We call a $1$-plate of width $r$ an $r$-tube. Our estimate is related to the
radial projection theorem of Ren \cite[Theorem~1.13]{Ren}, also stated in
\cite[Theorem~42]{BRW}. For quantitative bounds outside plates of large
mass see Du, Ou, Ren and Zhang \cite[Theorem~3.1 and Lemmas 3.3--3.4]{DORZ}.
Our division into pairs concentrated on a short segment of a tube and
pairs spread along the tube follows the thin tube method of Orponen,
Shmerkin and Wang \cite{OSW}. See also \cite[Theorem~1.9]{Liang} for thin
tubes in higher dimensions. We need a version allowing atoms, with a ball
condition only down to the working scale and a loss exponent independent of
the rate of decay in the hyperplane test. For diffuse tubes the proof below
uses the incidence bound of Ren \cite[Theorem~1.8]{Ren}.
Appendix~\ref{app:sumproduct} proves the bound needed here by a sum-product
argument. Appendix~\ref{app:planar} gives a second proof of the radial
estimate when $t>c-1/c$, which suffices for Lemma~\ref{lem:spans}.

\begin{lemma}\label{lem:finite-radial}
Let $q,c$ be integers with $q\ge c+1$ and $c\ge1$, and fix $c-1/4<t'<t\le c$.
Let $\nu$ be a Borel probability supported in a fixed bounded region of $\R^q$.
For $D^{-1}\le\kappa\le1$ and fixed $b,k,g>0$ suppose that
$$
 \nu(B(x,r))\le CD^b r^t\quad(\kappa\le r\le1),\quad
 \sup_L\nu(N_{D^{-k}}L)\le CD^{-g},
$$
where $L$ ranges over affine hyperplanes. There is a constant $C_*$ depending
only on $q,c,t,t'$ and a symmetric Borel set $G\subset(\supp\nu)^2$ disjoint
from the diagonal such that $(\nu\otimes\nu)(G^c)=o(1)$ as $D\to\infty$ and
\begin{equation}\label{eq:ren-tube}
 \nu(G_x\cap N_r\ell)\lesssim D^{C_*(b+k)}r^{t'}
 \quad(x\in\ell,\ \kappa\le r\le1)
\end{equation}
for every line $\ell$, where $G_x=\{y:(x,y)\in G\}$. The error is uniform in
$\nu,\kappa$ for fixed parameters. The lower bound on $D$ may depend on $g$.
\end{lemma}

\begin{proof}
By a fixed translation and contraction we may take the support in a compact
subset of $(0,1)^q\cap B(0,1)$ with diameter less than one. The ball bound persists up to a
fixed factor since every radius in the new coordinates pulls back to a larger
radius. A hyperplane band of width $O(D^{-k})$ is covered by a bounded number
of translates of a band of width $D^{-k}$. At the end we may enlarge any
transformed test radius below $\kappa$ to $\kappa$, since the contraction is fixed.

We first obtain decay for $c$-plates on a large set of pairs. We then improve
the exponent for tubes in finitely many steps, maintaining symmetry in the two
points. This symmetry will let us reverse the order in which we count triples
of points on a tube.

\medskip
\noindent\textit{Pairs in plates of large mass.}
Set
$$
 \alpha=t-c+1>3/4,\quad \tau=1/16,\quad p_0=100(b+k).
$$
If $\kappa>D^{-p_0}$, remove only the diagonal. Its mass is $O(D^{-g})$ by
the hyperplane bound on each atom, and $D^{p_0t'}r^{t'}\ge1$ for $r\ge\kappa$.
Suppose henceforth that $\kappa\le D^{-p_0}$. Remove pairs at distance less
than $D^{-p_0}$, at a cost of $O(D^{b-tp_0})=o(1)$.

Fix a dyadic width $\kappa\le r\le D^{-p_0}$. Call a $c$-plate of width $r$
heavy if it has mass at least $A=r^\tau$. We can cover a $(c-1)$-plate of width
$\kappa\le u\le1$ on the support by $O(u^{1-c})$ balls of radius $O(u)$.
Its mass is thus $O(D^bu^\alpha)$, a bound valid also for $u>1$ by total mass.
Choose a maximal collection of heavy plates with pairwise intersections of mass
at most $A^2/2$. For any $l$ of them let $f$ be the sum of their indicators and
$B=\int f\dd\nu$. Then
$$
 (lA)^2\le B^2\le\int f^2\dd\nu\le B+l^2A^2/2\le B+B^2/2.
$$
Thus $l\le2/A$, so successive selection terminates.

For two $c$-plates of width $r$ write $P,P'$ for their linear direction spaces
and $\theta=\|\pi_P-\pi_{P'}\|$. If $\theta>0$, their intersection lies in a
$(c-1)$-plate of width $O(r/\theta)$. Indeed, for the difference $z$ of two points
of the intersection we have $|\pi_{P^\perp}z|,|\pi_{(P')^\perp}z|\le2r$.
By the principal angles between the two spaces there is a unit vector
$e\in(P')^\perp$ with $|\pi_Pe|=\theta$. Hence $|z\cdot\pi_Pe|\le4r$, which
gives the desired plate with direction $P\cap e^\perp$.

Each unselected heavy plate intersects a selected one in mass greater than
$A^2/2$. The intersection estimate gives
$\theta\lesssim r(D^b/A^2)^{1/\alpha}$. Using a common point and the bounded
diameter of the support, we see that each heavy plate on the support lies in
a single selected plate enlarged to width
$$
 w=C' r(D^b/A^2)^{1/\alpha}.
$$
This includes the parallel case. For any fixed sufficiently large $C'$ we have
$$
 D^kw\lesssim D^{k+b/\alpha-p_0(1-2\tau/\alpha)}=o(1).
$$

Remove the union of the Cartesian squares of the enlarged plates.
To bound its mass, first consider points $x$ in two enlarged plates whose
directions are at distance at least $D^{-k}$. Their total mass is at most
$$
 C A^{-2}D^b(wD^k)^\alpha
 \lesssim D^{2b+\alpha k}r^{\alpha-4\tau}.
$$
For every other $x$, the enlarged plates through $x$ all lie, on the support,
within $O(D^{-k})$ of the central plane of any one of them. Extend that plane to
an affine hyperplane. The union of the corresponding fibers at $x$ has mass
$O(D^{-g})$. In particular this term is paid only once at each width.
The total mass removed over all widths is $o(1)$ since $\alpha-4\tau>1/2$,
$r\le D^{-p_0}$ and there are $O(\log(2D))$ widths.

The resulting symmetric Borel set $G_0$ satisfies
\begin{equation}\label{eq:radial-plate}
 \nu(G_{0,x}\cap H)\lesssim D^{p_0}\rho^\tau
 \quad(\kappa\le\rho\le1)
\end{equation}
for every $c$-plate $H$ of width $\rho$ containing $x$. Indeed, for
$\rho\le D^{-p_0}/2$ enlarge to a dyadic width $\rho\le r<2\rho$.
Either the enlarged plate has mass less than $r^\tau$ or we removed
every pair of its points on the support. For $\rho>D^{-p_0}/2$ use total mass.

\medskip
\noindent\textit{The incidence bound and the choice of exponents.}
For each small dyadic $r$ use the family $\mathcal T^r$ of $r$-tubes from
\cite[\S 2.2]{Ren}. Take the axes from a maximal separated net at a sufficiently
small fixed multiple of $r$ in the space of lines meeting $B(0,C_q)$,
where $C_q>10+2\sqrt q$. With the separation constant sufficiently small
in terms of $q$, this net also covers the unit cube in the convention of
\cite[\S 2.2]{Ren}. On the fixed ball the displacement of a line at
distance $c'r$ in line space is at most $C(1+C_q)c'r$. The
distance between two lines is the sum of the projection distance between their
directions and the distance between their closest points to the origin.
All tube containment tests in this argument are made inside the same
fixed large ball. We retain only tubes meeting a fixed neighborhood of
the support, leaving a segment of fixed positive length on either side of
each point used in the tests. We need the covering property only on
$B(0,1)$. Approximating an axis by the
net changes its position there by less than $r/2$, so every $r/2$-tube
on that ball lies in a member of $\mathcal T^r$.
For distinct points $u,v$ in the support we have
\begin{equation}\label{eq:radial-multiplicity}
 \#\{T\in\mathcal T^r:u,v\in T\}\lesssim |u-v|^{-(q-1)} .
\end{equation}
In fact, the unoriented directions lie within $O(r/|u-v|)$ of the line through
$u,v$. This gives a cover by $O(|u-v|^{-(q-1)})$ balls of radius $r$ in
direction space. In any one such ball the closest points of the axes to the
origin vary by $O(r)$, since all the tubes contain $u$. Separation of the net
bounds their number there by a constant.

We use \cite[Theorem~1.8]{Ren} with ambient dimension $q$, plate parameter
$c-1$, tube exponent $\sigma$, point exponent $t$ and plate exponent $\tau$.
Here $0\le c-1<q-1$ and $0\le\sigma\le t'<t\le c$. For some $\eps>0$ and
all sufficiently small dyadic $r$ the following implication holds. Let
$\mathcal P$ be a nonempty collection of dyadic $r$-cubes in
$[0,1)^q\cap B(0,1)$. This suffices because the normalized support
has a fixed margin inside this intersection. For each $Q\in\mathcal P$
let $\mathcal T(Q)\subset\mathcal T^r$ be a nonempty
family of tubes meeting $Q$. We test containment of tubes in the fixed
bounded region. Suppose that for $r\le\rho\le1$ each ball of
radius $\rho$ meets at most a fraction $r^{-\eps}\rho^t$ of $\mathcal P$.
Suppose also that in each $\mathcal T(Q)$ the fractions of tubes contained in
any $\rho$-tube and in any $c$-plate of width $\rho$ are bounded respectively by
$r^{-\eps}\rho^\sigma$ and $r^{-\eps}\rho^\tau$. Then
\begin{equation}\label{eq:radial-incidence}
 \#\bigcup_{Q\in\mathcal P}\mathcal T(Q)\ge r^{-2\sigma-\eps}.
\end{equation}
Here one first decreases the exponent supplied by the theorem. A dyadic
cube at any test scale is covered by a bounded number of balls of
comparable radius and the converse holds as well. Fixed enlargements of
the tube and plate tests change the constants by bounded factors. These
factors are absorbed by the difference of exponents at small $r$.
We can choose $\eps$ and the upper bound on $r$ uniformly for
$\sigma\in[0,t']$. If $\eps_*$ works at $\sigma_*$, then for
$|\sigma-\sigma_*|<\eps_*/8$ we have
$\rho^\sigma\le r^{-\eps_*/8}\rho^{\sigma_*}$. Using $\eps_*/8$ in the
hypotheses therefore suffices, and the conclusion at $\sigma_*$ gives at least
$r^{-2\sigma-3\eps_*/4}$ tubes. A finite subcover gives the asserted uniformity.

For the families below we also verify the two direction bounds
\eqref{a:directions}. Thus we may instead use Proposition~\ref{prop:app-inc}
to obtain \eqref{eq:radial-incidence}, taking its uniform $\eps$ in what follows.

Let $\sigma_0=\max(0,t-1)<t'$. First choose $\gamma\in(0,1)$ with
$(q-1)\gamma<\eps$. Then choose an integer $L$ so large that
$\delta=(t'-\sigma_0)/L$ satisfies
$$
 2\delta+(q-1)\gamma<\eps,\quad (q+4)\delta<\eps,\quad
 (q+3)\delta<\gamma(t-t'),\quad \delta<1/4.
$$
For a symmetric Borel set $G\subset G_0$, suppose that
\begin{equation}\label{eq:radial-step}
 \nu(G_x\cap N_\rho\ell)\lesssim D^p\rho^\sigma
 \quad(x\in\ell,\ \kappa\le\rho\le1)
\end{equation}
for all lines $\ell$, where $p\ge p_0$ and
$\sigma\in\{\sigma_0,\sigma_0+\delta,\ldots,t'-\delta\}$.
For $G_0$ this holds with $p=p_0$ and $\sigma=\sigma_0$ by covering a tube
on the support by $O(\rho^{-1})$ balls of radius $O(\rho)$ and using also
the total mass bound.

We improve $\sigma$ to $\sigma+\delta$ by removing pairs of total mass
$O_\delta(D^{-p})$. Fix a dyadic scale
$$
 2\kappa\le r\le D^{-p/\delta},\quad D^b\le D^p\le r^{-\delta}.
$$
By \eqref{eq:radial-multiplicity} each pair of $G$ belongs to at most
$C D^{p_0(q-1)}\le C r^{-(q-1)\delta}$ common tubes in $\mathcal T^r$.
For $T\in\mathcal T^r$ and $x\in T$ write $m(x,T)=\nu(G_x\cap T)$. Call $T$ heavy
at $x$ if $m(x,T)\ge r^{\sigma+\delta}$. A heavy tube at $x$ is concentrated
if some open ball of radius $2r^\gamma$ with rational center contains at least
half of this mass. Otherwise call it diffuse. These tests are Borel by integration
of Borel indicators and countability of the centers. Every ball of radius
$r^\gamma$ lies in one of the test balls. We show that for each of the two types
the set of pairs $(x,y)\in G$ with $y$ in some heavy tube of this type at $x$
has product measure at most $r^\delta$.

\medskip
\noindent\textit{Diffuse tubes.}
Suppose this measure exceeds $r^\delta$ for the diffuse tubes. By Fubini there
is a set $X$ of mass at least $r^\delta/2$ on which the corresponding fibers
have mass at least $r^\delta/2$. For $x\in X$ write $\mathcal T(x)$ for the
diffuse heavy tubes at $x$. Translating an axis to pass through $x$ and doubling
the width, we obtain $m(x,T)\lesssim D^p r^\sigma\le r^{\sigma-\delta}$
by \eqref{eq:radial-step}. Thus
$$
 \#\mathcal T(x)\gtrsim r^{-\sigma+2\delta}.
$$
Let $H$ be a $\rho$-tube or a $c$-plate of width $\rho$, $r\le\rho\le1$, and
let $\lambda$ be $\sigma$ or $\tau$, respectively. If any $T\in\mathcal T(x)$
lies in $H$, then $x\in H$. Using the multiplicity bound on $G$ followed by
\eqref{eq:radial-step} or \eqref{eq:radial-plate}, we have
$$
 \begin{aligned}
 r^{\sigma+\delta}\#\{T\in\mathcal T(x):T\subset H\}
 &\lesssim r^{-(q-1)\delta}\nu(G_x\cap H)\\
 &\lesssim r^{-q\delta}\rho^\lambda .
 \end{aligned}
$$
Here one may translate the central plane through $x$ and double the width,
using total mass if the doubled width exceeds one.
Thus the fraction in $H$ is $O(r^{-(q+3)\delta}\rho^\lambda)$. This bound
also holds for the fraction of axes with directions within $O(\rho)$ of a
fixed linear space of the indicated dimension. On the support, all such tubes
through $x$ lie in the $O(\rho)$-neighborhood of the translate of that space
through $x$.

Group the dyadic $r$-cubes $Q$ according to the size of $\nu(X\cap Q)$.
Cubes with $\nu(X\cap Q)<r^{q+2}$ carry at most $r^2$ of the mass of $X$.
Among the remaining $O(\log(1/r))$ dyadic mass classes, one collection
$\mathcal P$ carries mass at least $r^{2\delta}$ for $r$ small. The masses
differ by at most a factor of two there. A ball of radius $\rho\ge r$ meets
only cubes contained in a concentric ball of radius $O(\rho)$, so the fraction
of $\mathcal P$ it meets is at most
$C D^b r^{-2\delta}\rho^t\le C r^{-3\delta}\rho^t$.
Choose $x_Q\in X\cap Q$ for each $Q\in\mathcal P$ and set
$\mathcal T(Q)=\mathcal T(x_Q)$. As $(q+4)\delta<\eps$, all three fraction
bounds meet the hypotheses of \eqref{eq:radial-incidence} for small $r$.

For each tube $T$ in the union choose one such $x_Q$ witnessing its membership.
No ball of radius $r^\gamma$ contains more than half of $\nu(G_{x_Q}\cap T)$.
Consequently pairs $u,v$ in $T$ at distance at least $r^\gamma$ have product
measure at least $m(x_Q,T)^2/2\ge r^{2\sigma+2\delta}/2$. Counting these pairs
by \eqref{eq:radial-multiplicity} yields
$$
 \#\bigcup_{Q\in\mathcal P}\mathcal T(Q)
 \lesssim r^{-2\sigma-2\delta-(q-1)\gamma}.
$$
Since $2\delta+(q-1)\gamma<\eps$, this contradicts \eqref{eq:radial-incidence}.

\medskip
\noindent\textit{Concentrated tubes.}
Suppose now that the pairs covered by the concentrated heavy tubes have
measure greater than $r^\delta$. For each such $(x,T)$ take the first
witnessing ball in a fixed enumeration, denoted by $B(x,T)$. Let $E$ consist
of the pairs $(x,y)\in G$ with $y\in T\cap B(x,T)$ for at least one such tube.
Summing over tubes before taking the union retains at least half the original
sum of masses. Each pair occurs at most $Cr^{-(q-1)\delta}$ times, so
$$
 (\nu\otimes\nu)(E)\gtrsim r^{(q-1)\delta}r^\delta=r^{q\delta}.
$$
For each $(x,y)\in E$ the points $z$ in $G_x\cap T\cap B(x,T)$ for a witnessing
tube have mass at least $r^{\sigma+\delta}/2$ and satisfy $|z-y|\le4r^\gamma$.
Let $I$ be the $\nu^{\otimes3}$-measure of triples $(x,y,z)$ with $(x,y)\in G$,
$|z-y|\le4r^\gamma$ and all three points in a common tube of $\mathcal T^r$.
We have proved
$$
 I\gtrsim r^{\sigma+(q+1)\delta}.
$$

Conversely, fix $y,z$. If $|z-y|\ge r$, decomposing the differences parallel
and perpendicular to the tube axis gives $|(x-y)\wedge(z-y)|\lesssim r$,
since the support has diameter at most one. Hence $x$ lies within
$O(r/|z-y|)$ of the line through $y,z$. By symmetry $x\in G_y$.
Since $r/|z-y|\ge r\ge\kappa$, we may apply \eqref{eq:radial-step} at $y$,
using total mass if the width exceeds one. For $|z-y|<r$, including $z=y$,
use total mass as well. All sets here are Borel and Tonelli's theorem gives
$$
 \begin{aligned}
 I&\lesssim D^p\iint_{|z-y|\le4r^\gamma}
 \left(\frac r{\max(r,|z-y|)}\right)^\sigma\dd\nu(z)\dd\nu(y)\\
 &\lesssim D^{p+b}r^\sigma r^{\gamma(t-\sigma)}
 \le r^{\sigma-2\delta+\gamma(t-\sigma)} .
 \end{aligned}
$$
Indeed the inner ball contributes at most $CD^br^t$ to the integral in $z$,
and each outer dyadic shell of radius $u$ contributes at most
$CD^br^\sigma u^{t-\sigma}$. The sum is bounded at its largest scale since
$t-\sigma\ge t-t'>0$. The upper bound contradicts the lower bound for small
$r$ because $(q+3)\delta<\gamma(t-t')$.

\medskip
\noindent\textit{Recovering all widths.}
Delete the pairs of both types and their transposes at every tested dyadic width.
The new set $G'$ is symmetric and the total cost is at most
$$
 4\sum_{\substack{2\kappa\le r\le D^{-p/\delta}\\ r\ \mathrm{dyadic}}}r^\delta
 \lesssim_\delta D^{-p}.
$$
Given a line through $x$ and a width $\kappa\le w\le1/4$, choose a dyadic
$r$ with $2w\le r<4w$. If $r\le D^{-p/\delta}$, a tube of $\mathcal T^r$
covers the $w$-tube on the support for $x\in\supp\nu$. The covering tube either
has mass below $r^{\sigma+\delta}$ on $G_x$ or has been emptied on $G'_x$.
If $r>D^{-p/\delta}$, the old bound suffices since
$$
 D^pw^\sigma\le4^\delta D^{2p}w^{\sigma+\delta}.
$$
For $w>1/4$ use total mass. Thus \eqref{eq:radial-step} holds for $G'$ with
$\sigma+\delta$ and $3p$ in place of $\sigma$ and $p$, even when there were
no widths to test. Iterating $L$ times removes a further $o(1)$ of the mass.
This proves \eqref{eq:ren-tube} with $C_*=100\max(t',3^L)$, independently
of $g$.
\end{proof}

\subsection{Spans of sampled directions}

Write $G(E,j)$ for the Grassmannian of linear $j$-planes in a Euclidean space $E$,
and $G(m,j)=G(\R^m,j)$. We use the invariant probability measure
and the metric $\|\pi_P-\pi_{P'}\|$ on planes, and chordal distance on spheres.
The measure of a ball of radius $0<r\le 1$ in $G(m,j)$ is comparable to
$r^{j(m-j)}$. Indeed, near a fixed plane the graphs
of linear maps into its orthogonal complement give smooth coordinates with comparable
distances and bounded positive volume density, uniformly by rotation. A maximal
$r$-separated subset of $F$ thus gives
\begin{equation}\label{eq:grass-growth}
 |N_R F|\lesssim (R/r)^{j(m-j)}|N_r F|,
 \quad 0<r\le 1,\quad R\ge r,
\end{equation}
by comparing disjoint balls of radius $r/3$ with the covering by balls of radius $2R$.

The following lemma extends the induction of \cite[Lemma~3.1]{W4} from one normal to
$c$ normals. A related antecedent for quantitative avoidance of concentration near affine
flats is the thin plane theorem of Bright, Ortiz and Zakharov
\cite[Definition~3.3 and Theorem~4.4]{BOZ}. We give the argument here to track the powers
when the ball constant grows with $D$ and the width of the hyperplane bands tends to zero.

\begin{lemma}\label{lem:spans}
Let $m=j+c$, where $1\le j\le 4$ and $c\ge 1$. Fix $0<a\le 1$, $\eta>0$ and $C\ge 1$.
For all sufficiently small fixed $b,k>0$, every fixed $g>0$ and all sufficiently
large $D$, the following holds. Suppose $D^{-1}\le\kappa\le D^{-a}$ and $\mu$ is a Borel
probability on $S^{m-1}$ satisfying
\begin{equation}\label{eq:span-conditions}
 \mu(B(v,r))\le CD^b r^c\quad(\kappa\le r\le 1),
 \quad \sup_{Y\in G(m,m-1)}\mu(N_{D^{-k}}Y)\le CD^{-g}.
\end{equation}
If $F\subset G(m,j)$ and $|N_\kappa F|\le D^{-\eta}$, a set of ordered tuples of
$\mu^{\otimes j}$-measure bounded below by a positive constant satisfies
$$
 |v_1\wedge\cdots\wedge v_j|\gtrsim D^{-(j-1)k},
 \quad \dist(\Span(v_1,\ldots,v_j),F)>2\kappa.
$$
The upper bounds for $b,k$ are independent of $g$. The lower bound for $D$ may depend on $g$.
\end{lemma}

\begin{proof}
We allow the ball bound $CD^b r^t$ on $\kappa\le r\le1$, with
$c-1/4<t\le c$. On conditioning on the first direction we decrease both $m$
and $j$ by one, leaving $c$ fixed. We describe the change in the ball bound
and in the size of the exceptional set separately.

\medskip
\noindent\textit{Projection from a sampled direction.}
Suppose $j\ge2$ and fix $c-1/4<t'<t$. Cover the sphere by finitely many
bounded charts of the form $v(x)=(x,1)/|(x,1)|$ up to rotation. Restrict
$\mu$ to a chart of mass bounded below, normalize and denote the coordinate
measure on $\R^{m-1}$ by $\nu$. Since the chart is bi-Lipschitz, the ball
bound for $\nu$ holds with a fixed change in the constant. A band of width
$D^{-k}$ about an affine hyperplane with equation $\zeta\cdot x+\zeta_0=0$,
$|\zeta|=1$, maps into the band of the same width about the linear hyperplane
with normal $(\zeta,\zeta_0)$. Thus $\nu$ satisfies the hypotheses of
Lemma~\ref{lem:finite-radial} with $q=m-1\ge c+1$.

By that lemma and Markov's inequality, $\nu(G_x)\ge1/2$ outside a set of
$\nu$-measure $o(1)$. For such $x$ write $v=v(x)$ and
$$
 \Pi_v(v')=\frac{\pi_{v^\perp}v'}{|\pi_{v^\perp}v'|}.
$$
For $y\in G_x$ we have $y\ne x$, and
$\pi_{v^\perp}(y,1)=\pi_{v^\perp}(y-x,0)$. Since
$|\pi_{v^\perp}(u,0)|\ge|v_m||u|$ and $|v_m|\gtrsim1$ on the chart, the
linear map $u\mapsto\pi_{v^\perp}(u,0)$ followed by normalization induces a
uniformly bi-Lipschitz map of unit spheres. It sends $(y-x)/|y-x|$ to
$\Pi_v(v(y))$. The preimage of a cap of radius $r$ therefore lies in an
$O(r)$-tube through $x$ on the bounded chart. For every unit $e\in v^\perp$
we also have
$$
 |e\cdot v'|=|\pi_{v^\perp}v'|\,|e\cdot\Pi_v(v')|\le |e\cdot\Pi_v(v')|.
$$
Consequently for a set of $v$ of $\mu$-mass bounded below, we can restrict
$\mu$ to a set of mass bounded below, project it by $\Pi_v$ and normalize.
The resulting probability on $S^{m-1}\cap v^\perp$ has ball bound
$CD^{C_*(b+k)}r^{t'}$ for $\kappa\le r\le1$ by \eqref{eq:ren-tube}, and
its hyperplane band bound is still $CD^{-g}$ at width $D^{-k}$.

\medskip
\noindent\textit{Averages over sections.}
Still assuming $j\ge2$, let $E\subset G(m,j)$ be closed and write
$$
 G_v=\{P\in G(m,j):v\in P\},\quad
 h_E(v)=|N_\kappa^{G_v}(E\cap G_v)|.
$$
The section $G_v$ is isometric to $G(v^\perp,j-1)$ under $P\mapsto P\cap v^\perp$.
The function $h_E$ is Borel. Indeed, requiring a plane in $E\cap G_v$ within distance
$\kappa$ of a given plane in $G_v$ gives a countable union of projections of compact
sets, using closed radii increasing to $\kappa$. Integration in local orthonormal frames
of $v^\perp$ gives measurability.

For a fixed unit vector $v$ and a Haar plane $P\in G(m,j)$,
$\Pr(\dist(v,P)\le r)\sim r^c$ for $0<r\le 1$. This follows by considering the last
$c$ coordinates of a uniform point on $S^{m-1}$. Conditional on
$\dist(v,P)\le\kappa$, the plane $P'=(P\cap v^\perp)\oplus\R v$ is uniform on $G_v$
by invariance under rotations fixing $v$, and $\|\pi_P-\pi_{P'}\|\le\kappa$ since
the common $(j-1)$-plane is fixed. Therefore
$$
 h_E(v)\lesssim \kappa^{-c}
 \int_{N_{3\kappa}E}\one_{\{\dist(v,P)\le\kappa\}}\dd P .
$$

For later use, the same argument applies in any dimension $m=j+c$ with
$j\ge2$, without an upper bound on $j$. If $e\perp v$ is a unit vector and
$0<r\le u\le 1$, then
\begin{equation}\label{eq:two-projections}
 \Pr\{\dist(v,P)\le r,\ \dist(e,P)\le u\}\lesssim r^c u^c .
\end{equation}
For $r<1/2$, conditional on the first event, the second implies that
$e$ has distance at most $u+r$ from $P\cap v^\perp$, which is Haar in
$G(v^\perp,j-1)$. The codimension is still $c$. For $r\ge 1/2$ the bound follows
from total mass one. We may allow fixed multiples of the two radii in this estimate.

Let $H(P)=\mu\{v:\dist(v,P)\le\kappa\}$. For $v,v'$ with
$\theta=|v\wedge v'|>10\kappa$, write $v'=(v'\cdot v)v+\theta e$ with $e$ as above.
If both vectors are within $\kappa$ of $P$, then $\dist(e,P)\le 2\kappa/\theta$.
For $\theta\le 10\kappa$ use just the first distance condition. Tonelli's theorem
and \eqref{eq:two-projections} give
$$
 \|H\|_2^2\lesssim
 \iint\frac{\kappa^{2c}}{\max(\kappa,|v\wedge v'|)^c}\dd\mu(v)\dd\mu(v')
 \lesssim D^b\kappa^{c+t}\log(2D).
$$
Indeed $\theta\sim\min(|v-v'|,|v+v'|)$, so each dyadic range $\theta\sim r\ge\kappa$
costs at most $CD^b\kappa^{2c}r^{t-c}$ and the range $\theta<\kappa$ costs at most
$CD^b\kappa^{c+t}$. If $|N_\kappa E|\le D^{-\eta'}$, Cauchy--Schwarz and
\eqref{eq:grass-growth} yield
$$
 \int h_E\dd\mu
 \lesssim\kappa^{-c}|N_{3\kappa}E|^{1/2}\|H\|_2
 \lesssim D^{(b+c-t-\eta')/2}\sqrt{\log(2D)} .
$$
Here $\kappa\ge D^{-1}$. If $b+c-t<\eta'/4$, then $h_E(v)\le D^{-\eta'/4}$
outside a set of $\mu$-measure $o(1)$.

\medskip
\noindent\textit{Induction on the number of directions.}
For the original set $F$ take
$$
 E=\{P:\dist(P,F)\le 2\kappa\}.
$$
This is closed even for arbitrary $F$, and \eqref{eq:grass-growth} gives
$|N_\kappa E|\le |N_{4\kappa}F|\lesssim D^{-\eta}\le D^{-\eta/2}$ for large
$D$. Set $\eta'_l=4^{-l}\eta/2$ for $0\le l\le j-1$ and choose
$$
 c=t_0>t_1>\cdots>t_{j-1}>c-1/4,\quad c-t_l<\eta'_l/8.
$$
To use Appendix~\ref{app:planar} we also take $c-t_l<1/(2c)$ for every $l$.
These choices are compatible since only finitely many exponents are needed.
For $0\le l<j-1$ take $C_{*,l}$ from Lemma~\ref{lem:finite-radial} or,
when using planar slicing, from Proposition~\ref{prop:planar-radial},
with $q=m-l-1$, $t=t_l$ and $t'=t_{l+1}$.
Starting with $\beta_0=b$ define $\beta_{l+1}=C_{*,l}(\beta_l+k)$.
As there are at most three projections, we can take $b,k$ small enough,
independently of $g$, that $\beta_l<\eta'_l/8$ throughout.

At level $l$ we seek a positive proportion of independent $(j-l)$-tuples
whose span avoids a closed set with $\kappa$-neighborhood of measure at most
$D^{-\eta'_l}$. Here the ambient dimension is $m-l$, the ball bound is
$CD^{\beta_l}r^{t_l}$ on $[\kappa,1]$ and the hyperplane bound is unchanged
up to a fixed factor. When $j-l=1$, a maximal $\kappa$-separated subset of
the closed set has cardinality $O(\kappa^{-c}D^{-\eta'_l})$. Each covering
ball lifts to two caps of radius $O(\kappa)$ on $S^c$, so the probability
of a line in the closed set is $O(D^{\beta_l+c-t_l-\eta'_l})=o(1)$.

When $j-l\ge2$, the section estimate applies since
$\beta_l+c-t_l<\eta'_l/4$. A positive proportion of first directions $v$
satisfy both the projection conclusion and the section estimate with exceptional
exponent $\eta'_{l+1}$. For each such $v$ apply the induction hypothesis on
$v^\perp$ to the normalized projected restriction and the corresponding closed
section. Adjoining $\R v$ to the span of the projected directions recovers
the span of the original tuple. The lower bound on the mass of the restriction
gives a uniform positive lower bound for the conditional probability under the
original product measure. The event of linear independence and avoidance is
Borel by continuity of the span on independent tuples. Fubini thus gives the
desired lower bound without a measurable choice of the restrictions.

At level zero we obtain a positive proportion of tuples whose span has distance
greater than $2\kappa$ from $F$. Discard tuples for which a direction after
the first has distance strictly less than $D^{-k}$ from the span of its
predecessors. For fixed
predecessors that span lies in a hyperplane, so the cost is $O(jD^{-g})$.
Gram--Schmidt gives the stated wedge bound on the remaining tuples.
\end{proof}

\subsection{Projection onto a random subspace}

We now assume nonconcentration near planes of dimension $s+2$ in $\R^N$.
Projecting onto a random $(s+3)$-plane will give the hyperplane bound of
Lemma~\ref{lem:spans}. The determinant of $s+3$ samples controls all the
hyperplane bands in the projected space at once.

\begin{lemma}\label{lem:escape}
Set $m=c+4=s+3\le N$ and $B_N=6m+8$. Fix $0<a\le 1$, $\eta>0$ and $C\ge 1$.
For all sufficiently small fixed $b,k>0$, every fixed $g>0$ and all sufficiently
large $D$, the following holds. Suppose $D^{-1}\le\kappa\le D^{-a}$ and a Borel
probability $\mu$ on $S^{N-1}$ satisfies
\begin{equation}\label{eq:escape-tests}
 \mu(B(v,r))\le CD^b r^c\quad(\kappa\le r\le 1),
 \quad \sup_{Y\in G(N,s+2)}\mu(N_{D^{-k}}Y)\le CD^{-g}.
\end{equation}
If $F\subset G(N,c)$ is Borel and $|N_\kappa F|\le D^{-\eta}$, then
\begin{equation}\label{eq:escape}
 \int_{G(N,c)\setminus F}\int
 \one_{\{|v_1\wedge\cdots\wedge v_4|\ge D^{-B_N k}\}}
 \prod_{h=1}^4\one_{\{|\pi_W v_h|\le 2\kappa\}}
 \dd\mu^{\otimes 4}(\mathbf v)\dd W
 \gtrsim \kappa^{4c}.
\end{equation}
The upper bounds on $b,k$ are independent of $g$ and the implicit lower bound is
uniform in $D,\mu,F$. In \eqref{eq:escape-tests} one may equally prescribe a fixed
multiple of $D^{-k}$ as the band width.
\end{lemma}

\begin{proof}
It suffices to consider width $D^{-k}$. Indeed, in an affine chart as in
Lemma~\ref{lem:spans}, the band about a linear $(s+2)$-plane meeting the chart lies
in an $O(D^{-k})$-neighborhood of an affine $(s+1)$-plane. To see this, the last
coordinate has norm bounded below as a linear functional on the given plane, since
it is bounded below on the spherical patch and the band meets the patch. Project
$(x,1)$ to the plane and correct the last coordinate to one within that plane,
moving by $O(D^{-k})$. Subdividing in the $c$ transverse coordinates and
homogenizing the translated affine planes therefore covers the band by a bounded
number of bands of any prescribed smaller fixed multiple of the width.

Let $E\in G(N,m)$ be Haar and set $q_E(v)=\pi_Ev/|\pi_Ev|$ where defined.
The event $\pi_E v=0$ has measure zero for the joint distribution of $E,v$.
For orthonormal $e_1,e_2$ we have
$$
 \Pr_E\{|\pi_E e_1\wedge\pi_E e_2|\le r\}\lesssim r^{m-1}.
$$
Indeed $\Pr_E\{|\pi_E e_1|\le u\}\lesssim u^m$. Conditional on the first length,
$E\cap e_1^\perp$ is Haar among $(m-1)$-planes in $e_1^\perp$ by rotation invariance,
and the second Gram--Schmidt factor is $|\pi_{E\cap e_1^\perp}e_2|$.
The first length contributes $O(r^m)$ below $r$. Summing over its dyadic
ranges above $r$ gives
$$
 \sum_{r\le u\le 1}Cu^m(r/u)^{m-1}\lesssim r^{m-1}.
$$
For $m=N$ the projection is the identity and the same bound holds.
Writing $\theta=|v\wedge v'|$, we obtain
$$
 \Pr_E\{|q_E(v)-q_E(v')|\le r\}\lesssim\min(1,(r/\theta)^{m-1}),
$$
with bound one if $\theta=0$, since the unnormalized projected wedge has norm at most
$r$ on this event. Apply the preceding estimate to an orthonormal basis of the span.
For fixed $v$ the ball bounds at $v$ and $-v$ and $m-1>c$ yield
$$
 \mathbb E_E\,\mu\{v':|q_E(v)-q_E(v')|\le r\}
 \lesssim D^b r^c\quad(\kappa\le r\le 1).
$$
In fact the range $\theta\sim 2^l r$ contributes at most
$CD^b r^c 2^{-l(m-1-c)}$ for $l\ge 0$.

Delete points $v$ where this inner mass exceeds $D^{2b}r^c$ at any dyadic radius
in $[\kappa,1]$ or at either endpoint. Delete also the points with $|\pi_Ev|<D^{-k}$.
By Markov's inequality and integration in $v$, the expected deleted mass is
$O(D^{-b}\log(2D)+D^{-mk})$. With probability $1-o(1)$
at least half of $\mu$ remains. Project the restriction by $q_E$ and normalize to
obtain a probability $\mu_E$. Its ball bound is $CD^{2b}r^c$ for $\kappa\le r\le 1$,
by centering at any retained image in the ball and increasing to the next admissible
radius above $2r$, or using mass one when $2r>1$.

To control all hyperplane bands simultaneously, take $m$ independent samples. Each
successive span before the last sample has dimension at most $m-1=s+2$, so by
\eqref{eq:escape-tests} and Gram--Schmidt,
$$
 \mu^{\otimes m}\left\{\left|\bigwedge_{i=1}^m v_i\right|\le D^{-mk}\right\}
 \lesssim D^{-g}.
$$
For a fixed orthonormal $m$-frame $(e_i)$ the $i$th Gram--Schmidt factor of the projected
columns is the length of the projection of $e_i$ onto
$E\cap\Span(e_1,\ldots,e_{i-1})^\perp$. This is almost surely an $(m-i+1)$-plane
with invariant distribution in the $(N-i+1)$-dimensional orthogonal complement.
Indeed the rank can drop only on a null set, as seen by using independent Gaussian
columns to span $E$, and the distribution is invariant under rotations fixing the
first $i-1$ vectors. The spherical measure bound in this complement gives
probability $O(D^{-(m-i+1)k})$ for a factor below $D^{-k}$. The union over $i$
costs $O(D^{-k})$. For an arbitrary independent tuple, the projected volume
is its volume times the projected volume of an orthonormal
basis of its span. Normalization of the projections only increases the volume, whence
$$
 \mathbb E_E\,\mu^{\otimes m}
 \left\{\left|\bigwedge_{i=1}^m q_E(v_i)\right|\le D^{-2mk}\right\}
 \lesssim D^{-g}+D^{-k}.
$$
For a set of $E$ of probability $1-o(1)$, the corresponding probability for $\mu_E$
is $O(D^{-\min(g,k)/2})$, by Markov and the bound $2^m$ for renormalization.
If a hyperplane band in $E$ of width $D^{-(2m+1)k}$ has $\mu_E$-mass $z$, then
all $m$ samples lie in it with probability $z^m$. Their determinant is bounded by
$mD^{-(2m+1)k}$ by expansion along the normal row. Hence
$z^m\lesssim D^{-\min(g,k)/2}$, uniformly in the hyperplane.

Given $E$, choose $W\in G(E,c)$ with invariant probability. By rotation invariance
its marginal law is Haar on $G(N,c)$. For $F_E=F\cap G(E,c)$ we have
$$
 N_\kappa^{G(E,c)}F_E\subset G(E,c)\cap N_\kappa F.
$$
The right hand side has conditional measure at most $D^{-\eta/2}$ for all but
$O(D^{-\eta/2})$ of the planes $E$, by Markov. Take such an $E$ satisfying the
preceding bounds, and pass to orthogonal complements in $E$, an isometry from
$G(E,c)$ to $G(E,4)$. Apply Lemma~\ref{lem:spans} with ball loss $2b$, width exponent
$(2m+1)k$, hyperplane mass exponent $\min(g,k)/(2m)$ and exceptional exponent
$\eta/2$. Its smallness requirements on $b,k$ are independent of $g$.

For a positive proportion of the original four samples, all projection lengths are
at least $D^{-k}$, their normalized projected wedge has norm $\gtrsim D^{-3(2m+1)k}$,
and the orthogonal complement $W_0$ of their projections in $E$ has distance
greater than $2\kappa$ from $F_E$. Since orthogonal projection contracts volumes,
$$
 |v_1\wedge\cdots\wedge v_4|
 \gtrsim D^{-(4+3(2m+1))k}=D^{-(B_N-1)k}.
$$
This exceeds $D^{-B_N k}$ for large $D$. The ball of radius $\kappa$ about
$W_0$ in $G(E,c)$ has measure $\gtrsim\kappa^{4c}$.
Every plane $W$ in it lies outside $F$ and satisfies $|\pi_W v_i|\le\kappa$ for
all four vectors. Integrate the indicator in \eqref{eq:escape} in the
joint law of the four samples and the nested planes $W\subset E$.
For each good $E$ the conditional integral is bounded below by a constant
times $\kappa^{4c}$. The indicator is Borel, and the test on $E$ above
uses the conditional measure of the ambient open set $N_\kappa F$.
Thus Tonelli's theorem applies without any choice of tuples depending
measurably on $E$. The marginal law of $W$ gives the result.
\end{proof}

\subsection{Exclusions on a tree of cubes}

We describe the tree used below, following \cite[\S 3.2]{W4}.
For a fixed time strip take a tree of dyadic space-time cubes of depth at most
$C_*\log_2(2D)$ in a single chart, with $C_*$ a fixed depth constant.
Occurrences of the same cube in different strips belong to separate trees.
Fix the finite list of available labels and their nonnegative weights $a_T$
before any exclusions. Write
$z_P=(x_P,t_P)$ for the center of a cube and $x_T(t)$ for the spatial position
of a ray. With $C_v$ a uniform speed bound, choose $C_{\rm hit}$ so large that
$C_{\rm hit}\ge 4C_N(1+C_v)$, where $C_N\ell(P)$ bounds the displacement of
the center of any descendant from $z_P$. We use
$$
 T\sim P\quad\text{if}\quad |x_T(t_P)-x_P|\le C_{\rm hit}\ell(P).
$$
A ray meeting a child meets its parent because
$C_{\rm hit}/2+C_N(1+C_v)\le C_{\rm hit}$. At the root take all available labels
meeting it. At any other cube $P$ the entering list is
$$
 \{T\in\mathcal T_{\widetilde P}:T\sim P\},
$$
where $\widetilde P$ is its parent and $\mathcal T_P$ denotes the list retained at
$P$ after the exclusions. Set $M_P=\sum_{T\in\mathcal T_P}a_T$.

Fix $D^{-1}\le\kappa\le D^{-a}$. Cover the bounded slope domain by
$O(D^{d C_1 k})$ boxes of diameter $O(D^{-C_1k})$ and bounded overlap,
where $C_1>B_N+2$ is fixed. Assign each label to one box containing its slope
and choose one slope representative per box. Different labels of the same slope
may be assigned to different boxes. All assignments are fixed throughout the tree.
Choose $C_1 k<c_0$, with $c_0$ from Lemma~\ref{lem:charts}. Use the representative
directions at a single base point of the chart throughout the tree. Their distance
from the corresponding actual directions at any other point of the chart is
$O(D^{-C_1 k}+D^{-c_0})=o(D^{-k})$.

Divide the depths into consecutive blocks of length $\lfloor b_0\log_2 D\rfloor$,
allowing a shorter last block. Number the blocks from $i=1$. Here $b_0>0$
determines their length and $b_i$ for $i\ge1$ are the cap exponents.
For a cube in block $i$, perform the following tests with the current mass $M$.
\begin{enumerate}
\item If the boxes whose representatives are within $C D^{-k}$ of some linear
$(s+2)$-plane have total current mass greater than $D^{-g}M$, delete all labels
in these boxes. The constant $C$ is fixed and at least two.
\item At each dyadic width $\kappa\le u\le 1$, use a grid of closed slope caps
of diameter $C' u$, possibly cubical, with bounded overlap and such that each ball of radius $u$
is contained in a test cap. If the labels with slopes in such a cap have current
mass greater than $D^{b_i}u^c M$, delete them.
\end{enumerate}
Repeat both tests after each deletion. Stop when no test requires a deletion,
or when the mass is zero. If at any stage, including entry, it falls below
$D^{-B_0}$ times the initial mass, declare this cube and its descendants negligible
and give them empty lists. Here $B_0$ is any fixed large constant and the initial
mass is the entering mass at the root or any fixed upper bound for it. Since
incidences pass to ancestors, at each descendant the mass missed after accounting
for the recorded exclusions is at most the same threshold. We estimate this error
separately.

If each operation of a given type removes a fraction greater than $q_0\in(0,1)$
of the current mass, then after $l$ such operations along a path the mass is at most
$e^{-l q_0}$ times the initial one. All but possibly the last operation leave at
least the threshold on a continuing path. For $q_0\ge 1$ the test never requires a
deletion. Thus on a path there are at most
\begin{equation}\label{eq:path-exclusions}
 \LL D^g\ \text{bands},\quad
 \LL D^{-b_i}u^{-c}\ \text{caps of width $u$ in block $i$}.
\end{equation}
Over all blocks we may replace $b_i$ by $b_*=\min_i b_i>0$. A recorded band
is contained, on replacing representatives by the actual directions at any one
point of the chart, in a band of width $(C+1)D^{-k}$. The precise boxes and labels
deleted remain fixed on the tree.

For $T\sim U$ the line frozen at $z_U$ has spatial position
$$
 x_T^{U}(t)=x_T(t_U)+(t-t_U)v_{z_U}(\omega_T).
$$
For $|t-t_U|\le\ell(U)$, the ray stays within
$O((1+C_{\rm hit}+C_v)\ell(U))$ of $z_U$. Integrating the base point derivative
bound on $v_z$ from Lemma~\ref{lem:charts} yields
\begin{equation}\label{eq:slice-freezing}
 |x_T(t)-x_T^{U}(t)|\lesssim (1+C_{\rm hit}+C_v)D^{-c_0}\ell(U)^2 .
\end{equation}

\begin{proposition}\label{prop:slice}
Fix $0<a\le 1$ and $\xi_0>0$. One can choose $b_0$, the positive exponents $b_i$
and then a sufficiently small $k>0$, independently of $g>0$, so that the following
holds simultaneously on the tree for all sufficiently large $D$. For each
fixed $g>0$ the lower bound on $D$ may depend on $g$.
Let $U$ be a cube and let $V$ range over distinct descendants at a common depth,
with
$$
 H=\ell(U)/\ell(V),\quad \tau=H^{-1},\quad
 D^{-1}\le\kappa\le\tau\le D^{-a}.
$$
Suppose that for every $T\in\mathcal T_U$ the freezing error on the time interval
of $U$ is at most $C_{\rm fr}\ell(V)$ with $C_{\rm fr}$ fixed. Assume that both
tests have been completed at each $V$ of positive mass and that on each such path
\begin{equation}\label{eq:slice-path}
 M_P\le L M_U\left(\frac{\ell(P)}{\ell(U)}\right)^c,
 \quad U\supseteq P\supseteq V,\quad L\ge 1.
\end{equation}
At intermediate cubes one may omit the exclusions, retaining all entering labels,
provided \eqref{eq:slice-path} holds for these actual lists. Then
\begin{equation}\label{eq:slice}
 \sum_V M_V^{4/3}\lesssim D^{\xi_0}H^{-c/3}L^{1/3}M_U^{4/3}.
\end{equation}
The implicit constant is independent of $H,L$ and the weights. One may use any
common upper bound for $M_U$ in \eqref{eq:slice-path} and \eqref{eq:slice}.
\end{proposition}

\subsection{Averages along a path}

\begin{proof}[Proof of Proposition~\ref{prop:slice}]
For $c=1$ the bound corresponds to estimate (A) of
\cite[Proposition~3.2]{W4}. We adapt the
averaging over normals of \cite[\S\S 3.2.1--3.2.2]{W4} to normal $c$-planes.
Ignore cubes of zero mass. Translate and dilate $U$ to the unit cube, writing
$r_P=\ell(P)/\ell(U)$ for the rescaled side. In these coordinates denote the centers
again by $z_P$ and use
$$
 \nu_T=g_{z_U}(\omega_T),\quad q_T=(x_T(t_U),t_U)
$$
for the frozen unit direction and the rescaled point on the line at the central time.
The subscript of $g$ refers to the original center. In particular $|q_T-z_V|\lesssim 1$
for $T\in\mathcal T_U$. At any $V$ in block $i$,
$$
 \mu_V=M_V^{-1}\sum_{T\in\mathcal T_V}a_T\delta_{\nu_T}
$$
satisfies \eqref{eq:escape-tests} with $b=b_i$. Indeed, a ball of radius $r\ge\kappa$
in the frozen directions pulls back into a ball of radius $O(r)$ on slopes by
Lemma~\ref{lem:charts}. The latter lies in a test cap of comparable width, or we may
use total mass one if $r$ is bounded below by a fixed constant. The representative
test gives the other bound since its error is $o(D^{-k})$. All subsequent tests at
width $\kappa$ use the very same frozen map $g_{z_U}$, even when $D^{-c_0}>\kappa$.

Choose $b_0,\xi'>0$ with $cb_0/3+\xi'<\xi_0/4$. The number of blocks is now
bounded independently of $D$. Choose $\eta_1>0$ with $6\eta_1<\xi_0/4$ and then
$b_1$ sufficiently small in Lemma~\ref{lem:escape} for $a,\eta_1$. For each
successive $i$ take
$$
 0<\eta_i<\min\left(\eta_1,\tfrac14\min_{l<i}b_l\right)
$$
and choose $b_i$ admissible for $a,\eta_i$. Take $k$ below all the resulting upper
bounds and small enough that $C_1k<c_0$ and $B_N k<a/2$. A further upper bound
on $k$ below will depend only on $N,C_1$ and $\xi_0$.

For $W\in G(N,c)$ partition $W$ into half-open cubes $S$ of side $\tau$ in an
orthonormal frame. Frames can be chosen on a finite cover by coordinate patches,
using the first applicable patch, so the partitions are Borel in $W$. We say $V$
belongs to layer $S$ if $\pi_W z_V\in S$. A label is nearly tangent if
$|\pi_W \nu_T|\le 2\kappa$. Assign each such label at $U$ to all layers $S$ with
$\dist(\pi_W q_T,S)\le C_6\tau$. If the label meets $V$, then
$$
 z_V=q_T+\lambda_T \nu_T+O((C_{\rm hit}+C_{\rm fr})\tau),
 \quad |\lambda_T|\lesssim 1,
$$
by the freezing hypothesis and bounded speed. For a nearly tangent label,
projection gives $|\pi_W(q_T-z_V)|\lesssim\tau$ since $\kappa\le\tau$. Thus
we may fix $C_6$ so that each such label meeting $V$ is assigned to its layer.
Each label is assigned to $O(1)$ layers.

Write $j(T)$ for the angular box of $T$, and $I_V$ for the boxes with positive
retained mass at $V$. Define
$$
 \begin{aligned}
 b_{V,j}(W)&=\sum_{\substack{T\in\mathcal T_V,\ j(T)=j\\|\pi_W \nu_T|\le 2\kappa}} a_T,
 & B_V(W)&=\sum_j b_{V,j}(W),\\
 A_V(W)&=\sum_{\substack{T\in\mathcal T_U,\ j(T)\in I_V\\
 |\pi_W \nu_T|\le 2\kappa,\ |\pi_W(q_T-z_V)|\le C_7\tau}} a_T,
 & C_7&=C_6+2\sqrt c .
 \end{aligned}
$$
In particular $A_V$ counts every nearly tangent label at $U$ in an active box
assigned to the layer of $V$, even if it misses $V$. Invariant measure gives
\begin{equation}\label{eq:slice-B}
 \int B_V(W)\dd W\lesssim\kappa^c M_V .
\end{equation}

On the path from $U$ to $V$ take all caps deleted in blocks strictly earlier than
$i$. Let $F_{\rm old}$ be the set of $W$ for which the image of one of these caps
under $g_{z_U}$ contains a nearly tangent direction. We may use the closure of
the slope domain in this test. Each cap of width $u$ has image of diameter
$O(u)$, so by testing just one direction it excludes measure
$O((u+\kappa)^c)=O(u^c)$. By \eqref{eq:path-exclusions} and summation over widths,
$$
 |F_{\rm old}|\lesssim \LL\sum_{l<i}D^{-b_l}.
$$

To estimate $A_V$ we group the frozen lines by their distance from $z_V$
and use the list at a suitable ancestor for each group. For
$T\in\mathcal T_U$ define
$$
 y_T=\pi_{\nu_T^\perp}(q_T-z_V),\quad l_T=|y_T|.
$$
Split the labels into $l_T\le\tau$ and dyadic shells $l<l_T\le 2l$ for
$l=2^j\tau$, $j\ge 0$. In the inner shell write $l=\tau$.
The two projection conditions for $A_V$ imply $|\pi_W y_T|\lesssim\tau$ because
$|q_T-z_V|\lesssim 1$ and $\kappa\le\tau$. For each label in a shell the measure
of such $W$ is at most
\begin{equation}\label{eq:slice-prob}
 C\kappa^c(\tau/l)^c .
\end{equation}
For the inner shell use just near tangency. Otherwise apply \eqref{eq:two-projections}
to $P=W^\perp$ in $\R^N$ and the orthogonal vectors $\nu_T,y_T/l_T$.
Here $l\lesssim 1$, so $\tau/l\gtrsim\kappa$ and fixed changes in the radii are allowed.

Among the cubes on the path from $U$ to $V$ in blocks preceding $i$,
let $P_0$ be the deepest. If there is none, set $P_0=U$.
Thus $r_{P_0}\lesssim D^{b_0}\tau$. For each shell take the smallest ancestor $P$
on the path with $r_P\ge\max(r_{P_0},C_8 l)$, taking $P=U$ if this is impossible.
Dyadic nesting gives
$$
 r_P\lesssim\max(D^{b_0}\tau,l).
$$
We choose $C_8$ after $C_{\rm hit}$ and $C_{\rm fr}$. Indeed, the point on the
frozen line closest to $z_V$ differs from $z_V$ in both space and time by at most
$2l$. Returning on this line to time $t_V$ and using the freezing error, we find
$$
 |x_T(t_P)-x_P|\le
 2(1+C_v)l+C_{\rm fr}\tau+C_N(1+C_v)r_P
$$
in rescaled coordinates. When $P\ne U$, it suffices to take
$C_8\ge 2(2(1+C_v)+C_{\rm fr})/C_{\rm hit}$ to ensure $T\sim P$.
For $P=U$ the label is already on its list.

For $W\notin F_{\rm old}$ every label of this shell counted in $A_V(W)$ belongs
to $\mathcal T_P$. It meets all ancestors of $P$. Its box lies in $I_V$, so no
whole-box exclusion on the path removed it. When $P\ne U$, all cap deletions
through $P$ occurred before block $i$, and a deleted cap containing this slope
would force $W\in F_{\rm old}$. Finally, no node on the path was declared
negligible since $M_V>0$. We may therefore bound the shell integral using
\eqref{eq:slice-prob} on the fixed list $\mathcal T_P$. By \eqref{eq:slice-path},
$$
 \kappa^c(\tau/l)^c M_P
 \lesssim \kappa^c(\tau/l)^c L M_U\max(D^{b_0}\tau,l)^c
 \lesssim D^{cb_0}\kappa^c\tau^c L M_U .
$$
Summing over the $O(\log(2D))$ shells gives
\begin{equation}\label{eq:slice-A}
 \int_{G(N,c)\setminus F_{\rm old}} A_V(W)\dd W
 \lesssim \log(2D)D^{cb_0}\kappa^c\tau^c L M_U.
\end{equation}

Define the thresholds
$$
 B_{\rm cut}=D^{2\eta_i}\kappa^c M_V,\quad
 A_{\rm cut}=\log(2D)D^{2\eta_i+cb_0}\kappa^c\tau^c L M_U
$$
and let $F_V$ be the union of $F_{\rm old}$, $\{B_V>B_{\rm cut}\}$ and
$\{A_V>A_{\rm cut}\}$. The bounds for $F_{\rm old}$, \eqref{eq:slice-B}
and \eqref{eq:slice-A} persist with fixed enlargements of the two projection tests,
provided we use the enlarged tangency test for the old caps as well. Denote the
enlarged quantities by a superscript $+$. Moving $W$ by at most $\kappa$ changes
the projected lengths by $O(\kappa)$, since $|q_T-z_V|\lesssim 1$. Thus we can choose
these enlargements so that
$$
 N_\kappa F_V\subset F_{\rm old}^+\cup\{B_V^+>B_{\rm cut}\}
 \cup\left(\{A_V^+>A_{\rm cut}\}\setminus F_{\rm old}^+\right).
$$
Apply Markov on the whole Grassmannian for the second set and only outside
$F_{\rm old}^+$ for the last. The choice of $\eta_i$ gives
$$
 |N_\kappa F_V|\lesssim\LL\sum_{l<i}D^{-b_l}+D^{-2\eta_i}\le D^{-\eta_i}
$$
for sufficiently large $D$.

Let $\mathcal J$ consist of ordered quadruples of boxes for which every choice of one
frozen direction from each box has wedge of norm at least $\tfrac12 D^{-B_N k}$.
Since the directions have diameter $O(D^{-C_1 k})$ in each box and $C_1>B_N$,
every tuple counted by \eqref{eq:escape} has its boxes in $\mathcal J$ for large $D$.
Applying Lemma~\ref{lem:escape} to $\mu_V$ and $F_V$ and expanding the products gives
$$
 \int_{G(N,c)\setminus F_V}
 \sum_{(j_1,\ldots,j_4)\in\mathcal J}
 \prod_{h=1}^4 b_{V,j_h}(W)\dd W
 \gtrsim\kappa^{4c}M_V^4 .
$$
On this domain $b_{V,j}(W)\le B_{\rm cut}$, so
$b_{V,j}(W)^{1/3}\ge b_{V,j}(W)B_{\rm cut}^{-2/3}$. We obtain
\begin{equation}\label{eq:slice-lower}
 \int_{G(N,c)\setminus F_V}
 \sum_{(j_1,\ldots,j_4)\in\mathcal J}
 \prod_{h=1}^4 b_{V,j_h}(W)^{1/3}\dd W
 \gtrsim D^{-16\eta_i/3}\kappa^{4c/3}M_V^{4/3}.
\end{equation}

\medskip
\noindent\textit{The four-linear estimate in a layer.}
Fix $W$, a layer $S$ and a quadruple in $\mathcal J$. Write $A_h$ for the mass
of nearly tangent labels in $\mathcal T_U$ assigned to $S$ in box $j_h$.
We show that
\begin{equation}\label{eq:one-layer}
 \sum_{V:\,\pi_W z_V\in S}\prod_{h=1}^4 b_{V,j_h}(W)^{1/3}
 \lesssim_{\xi'}D^{(s+2)B_N k+\xi'}\prod_{h=1}^4 A_h^{1/3}.
\end{equation}
If a family has zero mass, the left hand side vanishes by the layer assignment.
Otherwise choose one nearly tangent direction from each family and project them onto
$W^\perp$, of dimension $s+2$. Each direction moves by at most
$2\kappa$. By multilinearity the wedge changes by $O(\kappa)$, so its norm
remains $\gtrsim D^{-B_N k}$ since $B_N k<a/2$. Complete the projections to
a basis by adjoining an orthonormal basis of the orthogonal complement of
their span in $W^\perp$. The matrix of this basis
has bounded norm and inverse norm $O(D^{B_N k})$, by its determinant. Apply its
inverse to the projected centers and frozen lines. In these coordinates the directions
of family $h$ differ from the $h$th coordinate vector by $O(D^{-(C_1-B_N)k})$.
Fix a large integer $A_0$ and take $D$ large enough that the angles are at most $1/A_0$.

Let $r=D^{B_N k}\tau$. Thicken each transformed line to a tube of radius $C r$,
where $C$ is fixed independently of $A_0$. Every original incidence with a nearly
tangent label in the layer gives a transformed center lying in the corresponding
tube, by the freezing bound. For a cube of side $r$ in the transformed space,
the original centers mapping into it lie in a product of a set of diameter $O(r)$
in $W^\perp$ and a cube of side $\tau$ in $W$. These centers are $\tau$-separated.
Comparing disjoint balls of radius $\tau/3$ with an enlargement of that product
bounds their number by
$$
 C(r/\tau)^{s+2}=C D^{(s+2)B_N k}.
$$

The transformed centers have diameter $O(D^{B_N k})$. Choose a top cube containing
them, of side $r A_0^l$ with $0\le l\le 1+\log_{A_0}(C H)$.
For each cube $Q$ in its successive subdivisions, including the top cube,
let $m_h(Q)$ be the mass of tubes of family $h$ meeting $Q$. Subdivide any
parent of side $A_0 u$, $u\ge r$, into children
$Q_{\mathbf i,\mathbf j}$ of side $u$, where $\mathbf i$ indexes the first four
coordinates and $\mathbf j$ the remaining $s-2$ coordinates. For family $h$,
the part of a tube in the parent projects onto the coordinates other than $h$
with diameter $O(u)$, since its length inside is $O(A_0u)$, the angle is at
most $1/A_0$ and its radius is $O(r)$. Write
$f_h(\mathbf i_{\widehat h},\mathbf j)$ for the mass of tubes whose portions in
the parent have projections meeting the indicated projected child. Here
$\mathbf i_{\widehat h}$ omits the $h$th index. Thus
$$
 m_h(Q_{\mathbf i,\mathbf j})\le f_h(\mathbf i_{\widehat h},\mathbf j),
 \quad \sum_{\mathbf i_{\widehat h},\mathbf j} f_h(\mathbf i_{\widehat h},\mathbf j)
 \lesssim m_h(Q),
$$
with a constant independent of $A_0$, because each projected portion meets a bounded
number of projected children.

For each fixed $\mathbf j$, the discrete Loomis--Whitney inequality \cite{LW} gives
$$
 \sum_{\mathbf i}\prod_{h=1}^4 f_h(\mathbf i_{\widehat h},\mathbf j)^{1/3}
 \le \prod_{h=1}^4 F_h(\mathbf j)^{1/3},
 \quad F_h(\mathbf j)=\sum_{\mathbf i_{\widehat h}} f_h(\mathbf i_{\widehat h},\mathbf j).
$$
For completeness, the functional inequality in $l$ indices with powers $1/(l-1)$
follows by induction from equality in two indices. Sum in the last index, using
H\"older with $l-1$ equal exponents on the factors other than the last. Denote the
corresponding sums of $f_h$ in that index by $g_h$, $h<l$. Separating the last
factor by H\"older in the remaining indices gives the bound
$$
 \left(\sum f_l\right)^{1/(l-1)}
 \left(\sum_{i_1,\ldots,i_{l-1}}\prod_{h<l}g_h^{1/(l-2)}\right)^{(l-2)/(l-1)}.
$$
The induction hypothesis on the second sum proves the inequality. For the remaining
$s-2$ coordinates, H\"older with four equal exponents yields
$$
 \sum_{\mathbf j}\prod_{h=1}^4 F_h(\mathbf j)^{1/3}
 \le\prod_{h=1}^4\left(\sum_{\mathbf j}F_h(\mathbf j)^{4/3}\right)^{1/4}
 \le\prod_{h=1}^4\left(\sum_{\mathbf j}F_h(\mathbf j)\right)^{1/3}.
$$
For $s=2$ there is a single empty common index. Thus at each subdivision the sum of
the products of the cube roots of the four child masses is at most
$C_9\prod_h m_h(Q)^{1/3}$, with $C_9$ independent of $A_0$. Iterating with the same
coordinates down to side $r$ costs at most
$C_9^{1+\log_{A_0}(CH)}\lesssim D^{\xi'}$ on choosing $A_0$ large, since $H\le D$.
The bound on the number of centers per finest cube gives \eqref{eq:one-layer}.

\medskip
\noindent\textit{Summation.}
To bound the sum over $V$ of the left side of \eqref{eq:slice-lower}, use
\eqref{eq:one-layer} only when the layer contains some $V$ with $W\notin F_V$
and all four masses $b_{V,j_h}(W)$ positive. For this $V$ all four boxes belong
to $I_V$. Every label assigned to $S$ satisfies
$|\pi_W(q_T-z_V)|\le (C_6+\sqrt c)\tau$.
Hence $A_h\le A_V(W)\le A_{\rm cut}$ for each $h$, and
$$
 \prod_{h=1}^4 A_h^{1/3}
 \le A_{\rm cut}^{1/3}(A_2+A_3+A_4)/3 .
$$
The threshold $A_{\rm cut}$ is common to all targets since they have the same
depth. For each fixed quadruple, summing the linear terms in the layers counts a
label only a bounded number of times. Integration in $W$ then costs at most
$C\kappa^c M_U$ by the probability of near tangency. There are at most
$C D^{4dC_1 k}$ ordered quadruples. Comparing with \eqref{eq:slice-lower} gives,
for $C_{10}=(s+2)B_N+4d C_1$,
$$
 D^{-16\eta_i/3}\kappa^{4c/3}\sum_V M_V^{4/3}
 \lesssim D^{C_{10}k+\xi'}A_{\rm cut}^{1/3}\kappa^c M_U.
$$
Inserting the threshold cancels $\kappa^{4c/3}$ and yields
$$
 \sum_V M_V^{4/3}
 \lesssim (\log(2D))^{1/3}
 D^{C_{10}k+\xi'+6\eta_i+cb_0/3}
 \tau^{c/3}L^{1/3}M_U^{4/3}.
$$
Taking $C_{10}k<\xi_0/4$ leaves room for the logarithm and proves \eqref{eq:slice}.
Only the path bound and the final linear sum used $M_U$ as an upper bound, so the
same proof permits a common majorant in both places.
\end{proof}

\section{Sampling on sparse sets}\label{sec:sampling}

Write $x$ for a space-time point and $x_t$ for its time coordinate. In this section $D$ is
the reciprocal of the mesh of the marked points. We write $T\sim x$ when $T$ meets the cube
of side $D^{-1}$ centered at $x$, with the convention of Section~\ref{sec:slices}.
The following estimate will be used on the sparse part of a collection of marked cubes.

\begin{proposition}\label{prop:sparse}
Fix $\eps_{\rm sp}>0$. For all sufficiently small $\alpha'>0$ there are
$b_*,\eta_{\rm sp}>0$ such that the following holds for all sufficiently small $k>0$ and
then all sufficiently small $g>0$, for all sufficiently large $D$.
Let the ray family be finite, with weights $a_T\ge0$ and total mass
$W_*=\sum_T a_T\lesssim1$. Assume the estimates of Lemma~\ref{lem:charts}
at scale $D$, in particular the variation and approximation bounds in (ii)
with a fixed $c_0>0$. In the application $D\le\sqrt R$. Suppose the ray
weights satisfy \eqref{eq:density} down to $D^{-1}$ and $1\le J\le D^{\eta_{\rm sp}}$.
For each of $O(J)$ time strips let $X_i$ consist of distinct grid centers of mesh comparable
to $D^{-1}$. Suppose that
\begin{equation}\label{eq:sp-balls}
\#(X_i\cap B(x,H/D))\lesssim D^{\alpha'}H^{s+1}
\quad (1\le H\le D)
\end{equation}
and $x_t-y_t\ge c'/J$ whenever $x\in X_i$, $y\in X_j$ and $i\ge j+2$, with $c'>0$
fixed. We count $(i,x)$ as one record and set $\mathcal N=\sum_i\#X_i$.
Any prescribed set of pairs $(T,i)$ may be unavailable.

One can assign at most three strips to each ray and make the following exclusions at each
record. One may exclude at most $\LL D^g$ bands of the form
$$
\{\omega:\dist(g_x(\omega),L)\le C D^{-k}\},
\quad L\subset\R^N\ \text{linear},\quad \dim L=s+2,
$$
and at most $\LL D^{-b_*}u^{-c}$ slope caps of width $Cu$ for each dyadic
$D^{-1}\le u\le1$. Let $\mathcal R$ consist of the triples $(i,x,T)$ with $x\in X_i$,
$T\sim x$, $(T,i)$ available, $i$ unassigned to $T$ and $\omega_T$ outside the exclusions
at $(i,x)$. Then
\begin{equation}\label{eq:sp-total}
\sum_{(i,x,T)\in\mathcal R}a_T
\lesssim \LL J^{C_s}(\mathcal N W_*D^{-s+\eps_{\rm sp}})^{1/2}.
\end{equation}
\end{proposition}

Following Wang \cite[version 2, \S\S4.1--4.5]{W4}, we construct angular weights in
increasing order of frequency. At each frequency we control a real pairing on the
marked points. The monotonicity of the weights will then give a lower bound for
the sum of the kernels after a rotation determined by the signature. This is where
we use the order of the time strips.

The induction for the pairing involves a count of possible centers of a given
tuple of neighbors. The five neighbors in \cite[\S4.2]{W4} constrain all coordinates
of a center there. Here four neighbors constrain four coordinates in a projection of
dimension $s+2$. To count the centers we keep the projection fixed over successive
scales and estimate how many points can project into a small ball at each scale.
The resulting gain depends on the growth of the point counts. We will incorporate
it into the exponent of the induction and use Proposition~\ref{prop:slice} on the
scales where the gain is small.

\subsection{Angular weights and the real pairing}

In this section $b$ denotes a small lower frequency exponent. Choose $b,\eps'>0$
sufficiently small and use the frequencies
$$
\mathcal F=\{D2^{-j}:j\in\Z,\ j\ge0,\ D2^{-j}\ge D^b\}.
$$
Thus $D$ itself is always present. We choose $b$ independently of the cap exponents in
Section~\ref{sec:slices}. We first work with a single point set $X$ satisfying
\eqref{eq:sp-balls}. Use a fixed compact frequency patch with $r$ in a compact subinterval
of $(0,\infty)$ and with room to enlarge the slope patch and the radial interval. By
homogeneity we can include the fixed radial support used below. Let
$$
E_\Lambda f(x)=\int_{\R^n} e^{i\Lambda\varphi(x,\xi)} f(\xi)\dd\xi,
\quad \xi=r\wh\omega.
$$
For data in $L^2$ supported in the patch this integral converges absolutely.
Choose $0\le\varpi\le1$ by the flat cutoff construction in the next
two subsections. It is smooth, equals one on a neighborhood of the geometric
slopes and has support in the interior of the angular patch. The choice of the
transition is used in the relative derivative bound below.

For fixed $X$ and $D$ we will specify a finite family of arrays of smooth angular
weights $(m_{\Lambda,x})_{\Lambda\in\mathcal F,\,x\in X}$ before the data are given.
For every collection $(f_\Lambda)_{\Lambda\in\mathcal F}$ of $L^2$ data on the patch,
one array from this family will satisfy
\begin{equation}\label{eq:sp-pair-root}
\left(\Re\sum_{x\in X}E_\Lambda(m_{\Lambda,x}f_\Lambda)(x)\right)_+
\lesssim \LL D^{\eps'+C_s\alpha'}(\#X)^{1/2}
D^{(s+1)/2}\Lambda^{-(s+1/2)/2}\|f_\Lambda\|_2
\end{equation}
for all $\Lambda\in\mathcal F$. Here $a_+=\max(a,0)$. In each choice the weights take
values in $[0,1]$, are nonincreasing in $\Lambda$ at every slope, and equal $\varpi$
off the exclusions in Proposition~\ref{prop:sparse}. The numbers of exclusions there
count the whole family of frequencies together at each point. For some $a_*>0$ and
every fixed $B>0$ we will also have
\begin{equation}\label{eq:sp-relative}
|\partial_\omega^\beta m_{\Lambda,x}|
\lesssim_{\beta,B}\LL\Lambda^{(1/2-a_*)|\beta|}(m_{\Lambda,x}+D^{-B}).
\end{equation}
The array that gives \eqref{eq:sp-pair-root} may depend on the whole collection
of data. In the last part of the proof we will take a convex combination with
the same coefficients at every frequency. This preserves monotonicity and
\eqref{eq:sp-relative}. We count exclusions only for individual arrays.

\subsection{Point counts on a common grid}

Take $\Delta$ to be a small negative power of two. Use nested half-open dyadic cubes
of side comparable to $D^{v-1}$ at the recorded levels $v=0,\Delta,\ldots,1$, rounding
to the nearest dyadic scale. We use a bounded number of root cubes if necessary.
As in \cite[\S4.1.1]{W4}, first separate the points according to the colors of their cubes
at all recorded levels, coloring by the integer coordinates modulo three. Distinct
occupied cubes at a given level in one group have distance at least a constant times
their side. Starting at the bottom, divide each group by the dyadic sizes of the
numbers of points in the parents, keeping the entire selected subtree of each parent
together. This takes at most $(C\log(2D))^{1+1/\Delta}$ groups since a cube contains
at most $O(D^N)$ points. The partition remains fixed at all frequencies.

Retain the notation $X$ for one nonempty group in one root cube. Every occupied cube
at level $v$ contains a number of points comparable to $D^{d(v)}$, where $d(v)$ is
the base $D$ logarithm of the largest such count. We can set $d(0)=0$ since bottom
counts are bounded. We distinguish the function $d(v)$ from the slope dimension $d$.
By \eqref{eq:sp-balls} and nesting,
$$
d(v)\le (s+1)v+\alpha_0,\quad
0\le d(v')-d(v)\le N(v'-v)+o(1)\quad(v'\ge v),
$$
where $\alpha_0=2\alpha'$ absorbs fixed constants. Indeed a larger cube contains at most
$C D^{N(v'-v)}$ smaller ones. All $o(1)$ terms below tend to zero as $D$ tends to infinity
with the parameters fixed. Interpolate $d(v)$ linearly, so that $0\le d'\le N+1$ for
large $D$.

We need a scale at which the sum of the deviations of $d$ from its chords is small.
Given $A_{\max},\chi>0$, we can specify $A_{\min}>0$ before taking $\Delta$ sufficiently
small so that for each group there is a dyadic length $A\in[A_{\min},A_{\max}]$ with
the following property. For the partition of $[0,1]$ into intervals $I=[u,u+A]$, let
$\beta_I=(d(u+A)-d(u))/A$. Then
\begin{equation}\label{eq:sp-chords}
\sum_I e_I\le\chi,\quad
e_I=\sup_{v\in I}|d(v)-d(u)-\beta_I(v-u)|.
\end{equation}
To see this, write $p_j$ for the averages of $d'$ on the dyadic intervals of length
$2^{-j}$. Choose $M$ with $2(N+1)2^{-M}\le\chi/2$, and start with $2^{-j_0}\le A_{\max}$.
The differences $p_{j+M}-p_j$, $j=j_0,j_0+M,\ldots$, are orthogonal in $L^2[0,1]$ and
the sum of their squared norms is at most $(N+1)^2$. Among a fixed sufficiently large
number of them one has $L^1$ norm at most $\chi/2$. For this $j$ take $A=2^{-j}$.
At the endpoints of the finer intervals the deviation on $I$ is bounded by
$\int_I |p_{j+M}-p_j|$. Between endpoints the extra cost is at most
$2(N+1)2^{-M}|I|$. Summation proves \eqref{eq:sp-chords}. The finite range of $j$
determines $A_{\min}$, and we take $\Delta$ to resolve all the finer endpoints.
Fix one such $A$ for this group. Its grid of cubes, its function $d$ and its
partition into intervals of length $A$ will be used at every frequency. This
allows us to compare a cutoff chosen at a lower frequency with the size of the
cube under consideration at a higher frequency.

For $\Lambda\in\mathcal F$, round $1-\log_D\Lambda$ up to the next recorded level $z$,
allowing equality. The letter $z$ here is a scalar. For a cube $U$ at level $z+t$ let
$n_U=\#(X\cap U)$ and $S_U=\Lambda\ell(U)$. Thus $D^t\lesssim S_U\lesssim D^{t+\Delta}$.
Define
$$
\begin{gathered}
d_z(t)=d(z+t)-d(z),\quad m_z=(s+1)z+\alpha_0-d(z),\\
P_z(t)=\max_{0\le w\le t}\{d_z(w)-cw\},\quad
G_z(t)=\int_z^{z+t}\min\{4,(\beta_{I(v)}-s+2)_+\}\dd v ,
\end{gathered}
$$
where $I(v)$ is the interval of length $A$ containing $v$. At recorded endpoints the
maximum may be taken over recorded levels. In this section $G_z(t)$ with scalar $z,t$
is a function of the point counts. We use the exponent
\begin{equation}\label{eq:sp-budget}
\mathcal B_z(t)=d(z)+\frac34m_z+\frac14\min\{P_z(t),G_z(t)\}.
\end{equation}
Both functions in the minimum are nondecreasing. Since
$d_z(w)\le (s+1)w+m_z$ and $s+1-c=2$, we have $P_z(t)\le 2t+m_z$.
In particular,
$$
\mathcal B_z(1-z)\le(s+1)z+\alpha_0+(1-z)/2
\le s+1-(s+1/2)\log_D\Lambda+\alpha_0+O_s(\Delta).
$$
This is the exponent required in the square of \eqref{eq:sp-pair-root}.
For a descent from $t$ to $a\le t$, let $F$ be either $P_z$ or $G_z$ attaining
the minimum at $t$. Then
$$
 4\left(\mathcal B_z(t)-\mathcal B_z(a)\right)
 = F(t)-\min\{P_z(a),G_z(a)\}\ge F(t)-F(a).
$$
Thus the change in the exponent controls the increment of the function chosen
at the parent, even if the other function is smaller at the child.

\subsection{Choices along a path and bounds for the derivatives}

Let $t_0>0$, $0<\eta_1<1/20$ and set
$$
\gamma=\tfrac12+\eta_1,\quad \gamma_1=\tfrac12+3\eta_1/2.
$$
We take $A_{\max}\ll_s\min(c_0,\eta_1 t_0)$, choose a small dyadic number $\omega_0>0$,
and set $h=\omega_0 A$ and $b_0=\omega_0 A_{\min}$. Here $b_0$ bounds the length
of a complete packet step from below. We denote the independent block parameter
of Section~\ref{sec:slices} by $b_{\rm block}$ in this section.
Take $\Delta$ dividing all possible values of $h$ and $b_0$.
Stop for $t\le t_0$. At the other nodes use the following rules.

\begin{enumerate}
\item If $G_z(t)<P_z(t)$, use a wave packet decomposition with target level $z+t-h$.
\item If $P_z(t)\le G_z(t)$ and $P_z(t)>m_z+2\gamma_1t$, choose a recorded
$a\in[0,t-b_0]$ maximizing $d_z(a)-ca$ there. Use a wave packet decomposition with
target level $z+a$.
\item If $P_z(t)\le G_z(t)$ and $P_z(t)\le m_z+2\gamma_1t$, use a Gram matrix
estimate and pass to the next recorded level $z+t-\Delta$.
\end{enumerate}

In (ii) the increment bound gives
\begin{equation}\label{eq:sp-max}
m_z+2a\ge d_z(a)-ca=P_z(t-b_0)
\ge P_z(t)-(N-c)b_0-o(1)\ge m_z+2\gamma t,
\end{equation}
provided $(N-c)b_0<\eta_1 t_0/2$. In particular $a\ge\gamma t$.
The interval between the starting and target levels of (i) or (ii) will also include the
intermediate dyadic cubes. Assign their level indices by linear interpolation in the
dyadic depth. Earlier stops can occur at recorded levels, as specified below.

Use a nonnegative smooth partition $\sum_j\psi_j=\varpi$ into boxes of diameter
$O(D^{-C_1 k})$, with bounded overlap even after a fixed enlargement. The constant $C_1$
is as in Section~\ref{sec:slices}. Use the same boxes at every frequency. A band
exclusion sets a scalar factor to zero on entire boxes, using their representative
directions and allowing a fixed enlargement of the band. A cap exclusion multiplies
every component $j$ by a smooth function in $[0,1]$ which vanishes on a fixed dilation
of the cap and is one outside a larger dilation. We use cubical caps from fixed grids.
We will specify the flat cutoffs for these operations below. The resulting weights are
$$
m_{\Lambda,x}(\omega)=
\sum_j\psi_j(\omega)\prod_{\substack{\lambda'\in\mathcal F\\ \lambda'\le\Lambda}}
h_{\lambda',x,j}(\omega),
$$
where $h_{\lambda',x,j}$ is the product of the new factors selected at frequency
$\lambda'$ for $x,j$. We fix these factors before proceeding to any higher frequency.

For (i) and (ii) each new factor is attached to a dyadic cube and applies uniformly to
all points of the group in that cube. A cap of width $D^{-e}$ in (ii) must be attached
at level $v\ge z+a$ with $e\le t-a+o(1)$. In (i) we use $e\le h+o(1)$.
In (iii) factors may be chosen separately for each point, with $e\le A+o(1)$.
The $o(1)$ in the width restrictions allows fixed dilations and dyadic rounding.
A selection can cease at any node, retaining the factors already chosen. Within a single
packet decomposition, once a grid cap has been removed on a path it need not be removed
again there. At a new decomposition or frequency one may have to apply the same cap
anew. We distinguish occurrences by their frequency, decomposition, cube or point, and
grid index. In every test we impose the bounds for the numbers of bands and caps
proved by the relative mass reductions in Section~\ref{sec:slices}, or by their counting
measure version below. These bounds allow the factors $\LL$ for the numbers of levels,
decompositions and frequencies on a path. At each slope, only $\LL$ transition regions
occur, since at a given width the grid has bounded overlap after fixed dilation.

For each prescribed history we admit all continuations obeying these rules on
levels, supports and numbers of exclusions along each path. We include all
permitted stopping patterns. The tests on packet masses below will select a
continuation for given data. Their outcomes impose no further restriction on
the family used for a different test vector. Indeed, the grids of caps are finite
and the smooth cutoff for each grid cap is fixed. A plane enters the multiplier
only through a subset of the finite set of boxes. There are finitely many paths,
frequencies and factor occurrences, so the family is finite. Once the common
ancestors have been fixed, any permitted choices below distinct stopping cubes
can be made simultaneously, since each path visits at most one of these cubes.

At each frequency start with the product of all earlier factors on the path to
$x$. On entry into $U$ multiply the data by every factor attached to $U$ or
an ancestor that has yet to be absorbed at this frequency. Each occurrence is
absorbed once. During a single packet decomposition we defer this multiplication
until the stopping cube, where we include all the common factors along the
passage. Pointwise box indicators can be included in scalar coefficients.
Smooth factors chosen at individual points stay inside the integral. For any
continuation write $h_{U,x,j}$ for the remaining product, including the factors
still to be chosen at the current frequency. We need derivative bounds uniform
over these continuations, since the packet decomposition precedes the choices
in the stopping cubes.

Consider any remaining cap from a step of type (ii), with parameters $z',t',a'$
at its origin. Increasing frequency gives $z'\ge z$. The cube carrying the cap
contains $x$ and has level at least $z'+a'$. If it strictly contained $U$, the
factor would already have been absorbed. The grids are nested, so
$z\le z'+a'\le z+t$. This also holds for any new cap chosen within $U$.
We may therefore test the maximum defining $P_z(t)$ at $w=z'-z+a'$.
Using the same $d$ at both frequencies and \eqref{eq:sp-max} at the origin gives
$$
\begin{aligned}
P_z(t)&\ge d(z'+a')-d(z)-c(z'-z+a')\\
&=d_{z'}(a')-ca'+m_z-m_{z'}+2(z'-z)\\
&\ge m_z+2(z'-z)+2\gamma t'.
\end{aligned}
$$
Since $a'\ge\gamma t'$ and $e\le t'-a'+o(1)$, every such cap satisfies
\begin{equation}\label{eq:sp-history}
e\le (1-\gamma)t'+o(1)
\le\frac{1-\gamma}{2\gamma}(P_z(t)-m_z)+o(1).
\end{equation}
The bound is needed only if such a cap occurs. In (iii) the last expression is at most
$(1-\gamma)\gamma_1t/\gamma+o(1)$, where
$$
\frac12-\frac{(1-\gamma)\gamma_1}{\gamma}
=\frac{\eta_1/4+3\eta_1^2/2}{\gamma}\ge\eta_1/2.
$$
In (ii), subtracting \eqref{eq:sp-history} from the lower bound on $a$ in
\eqref{eq:sp-max} yields
$$
a-e\ge\frac{2\gamma-1}{2\gamma}(P_z(t)-m_z)
-\tfrac12(N-c)b_0-o(1)\ge\eta_1t.
$$
In (i), $P_z(t)-m_z\le2t$ gives $e\le(1-\gamma)t/\gamma+o(1)<t-h-\eta_1t$.
All caps from (i) and (iii) have $e\le A_{\max}+o(1)$ at every use.
Taking $C_1k,\Delta\ll_s\eta_1 t_0$ absorbs the costs of the box cutoffs, the fixed
constants and powers of $\log D$. In (iii) we may therefore use
$D^{(1/2-\eta_1/4)t}$ per angular derivative. In (i) and (ii), writing $a=t-h$ also
in (i), we may use $D^{a-\eta_1t/2}$, even after including a frequency window of
width $S_U^{-1/2}$. These estimates hold to every fixed order by the product rule.

For the relative bound \eqref{eq:sp-relative}, take $a_*=\eta_1/2$. At the frequency
where a cap is chosen, $t\le\log_D\Lambda$, so in (ii)
$e\le(1/2-\eta_1)\log_D\Lambda+o(1)$. In (i) and (iii) use
$t>t_0$ and $A_{\max}\ll\eta_1t_0$. The bound remains valid at later frequencies.
Take $C_1k\ll ba_*$. Following \cite[\S4.4]{W4}, form smooth steps using
$$
\frac{\rho(v)}{\rho(v)+\rho(1-v)},\quad
\rho(v)=e^{-1/v}\ \ (v>0),\quad \rho(v)=0\ \ (v\le0).
$$
Use translates and dilates of products of steps for the partition and for $\varpi$.
The normalizing denominator of the partition is bounded below on the required region.
Each derivative $\rho^{(l)}(v)$ for $v>0$ is $\rho(v)$ times a polynomial in $1/v$.
For $v\ge1/(C_B\log D)$ this costs only a power of $\log D$ relative to the function,
and for smaller $v$ the derivative is $O_{l,B}(D^{-B})$ if $C_B>B+1$.
The same estimates apply to the step and its complement in the scaled variable.
For a cap multiplier $1-\prod_i h_i$ with coordinate cutoffs $h_i$, use the relative
bound for $1-h_i$ on one differentiated factor and $1-h_i\le 1-\prod_i h_i$.
The other derivatives may be estimated absolutely. For products of multipliers,
relative estimates keep the product, and if any factor uses the error term one may
estimate the remaining factors absolutely. Bounded overlap of the partition and the
transition count above now prove \eqref{eq:sp-relative}.

\subsection{The induction and angular stationary phase}

At the root begin with $\psi_j f_\Lambda$ in component $j$. Their squared norms sum to
at most $\|f_\Lambda\|_2^2$. At $U$ let $f_{U,j}$ be the data after absorption and let
$E_U=\sum_j\|f_{U,j}\|_2^2$. Allow $O(1/\Delta)$ nested support enlargements with total
angular margin $O(D^{-C_1k})$ and a fixed small radial margin. For every fixed earlier
selection, every family of data allowed at entry and all complex scalars
$|c_{x,j}|\le1$, we seek subsequent choices for which
\begin{equation}\label{eq:sp-induction}
\left(\Re\sum_{x\in X\cap U}\sum_j c_{x,j}
 E_\Lambda(h_{U,x,j}f_{U,j})(x)\right)_+^2
\le R_U D^{\mathcal B_z(t)} n_U E_U .
\end{equation}
As in \cite[(8)]{W4}, we take the positive part after summing. The coefficients $R_U$
will be bounded uniformly in the data and earlier choices. We estimate their growth
towards the root below. Zero data require no choices. For $t\le t_0$ Cauchy--Schwarz
and compact frequency support give the bound $C D^{O_s(C_1k)} n_U^2 E_U$ with no
further factors. Since $n_U\lesssim D^{d(z)+Nt_0+o(1)}$ and $\mathcal B_z(t)\ge d(z)$,
one may take $R_U\lesssim D^{Nt_0+O_s(C_1k)+o(1)}$ there.

We record the oscillatory estimate needed both in (iii) and for the final kernel.
Write
$$
f_{xy}(\omega)=\varphi(x,\wh\omega)-\varphi(y,\wh\omega),\quad
L=|x_t-y_t|,\quad P=\Lambda L .
$$
Suppose $|x-y|\le C L$, $L>0$, and there is a critical point $\omega_c$ in the enlarged
patch. Write $f=f_{xy}(\omega_c)$, $\sigma_t=\sgn(x_t-y_t)$. By Lemma~\ref{lem:charts}
the angular Hessian divided by the signed time difference has fixed inertia and is
uniformly close to a fixed nonsingular symmetric matrix $C_*$. For $v=\omega-\omega_c$,
$$
\frac{f_{xy}(\omega)-f}{x_t-y_t}=\tfrac12 v^\top B(v)v,\quad
B(v)=2\int_0^1(1-u)\frac{f_{xy}''(\omega_c+uv)}{x_t-y_t}\dd u.
$$
Let $S=\diag(I_{d_+},-I_{d_-})$ with $d_++d_-=d$ and $d_+-d_-=\iota$. Choose
$M_0^\top S M_0=C_*$ and write $B'=M_0^{-\top}B M_0^{-1}$. Using an orthogonal
diagonalization and the square roots of the absolute eigenvalues in $M_0$, we have
$\|SB'-\Id\|<1/2$ by the divided Hessian bound. The real power series
$R=(SB')^{1/2}$ about $\Id$ satisfies $R^\top S=SR$ and $R^\top SR=B'$.
Hence $v\mapsto R(v)M_0v$ gives the quadratic form with matrix $S$. It is a
diffeomorphism on a fixed small ball by uniform bounds on the inverse derivative at
zero and the second derivatives there and nearby.

Let $a(r,\omega)$ be a smooth compactly supported amplitude, with
$|\partial_r^l\partial_\omega^\beta a|\lesssim_{l,\beta} A_1^{|\beta|}$, $A_1\ge1$.
Localize to this ball by a smooth cutoff equal to one near the critical point. For $P\ge1$
the angular integral with phase $\Lambda r f_{xy}$ has leading term
\begin{equation}\label{eq:sp-leading}
e^{i\Lambda rf+i\sigma_t\pi\iota/4}
\left(\frac{2\pi}{Pr}\right)^{d/2}
|\det(f_{xy}''(\omega_c)/L)|^{-1/2}a(r,\omega_c).
\end{equation}
After removal of $e^{i\Lambda rf}$, the term of order $l$ is bounded by
$C_l P^{-d/2}(A_1^2/P)^l$, also after a fixed number of radial derivatives. It uses
only angular derivatives of orders at most $2l$ at the critical point. After the terms
$l=0,\ldots,m-1$, the error has modulus at most
\begin{equation}\label{eq:sp-remainder}
C_m P^{-d/2}(A_1^2/P)^m A_1^{d+1}.
\end{equation}
Indeed, let $\widetilde a$ include the Jacobian and cutoff in the new coordinates.
By Fourier inversion in these coordinates the Gaussian integral contributes the factor
$$
(2\pi)^{d/2}(Pr)^{-d/2}e^{i\sigma_t\pi\iota/4}
\exp\left(-\frac{i\sigma_t\zeta^\top S\zeta}{2Pr}\right).
$$
This follows by inserting a positive Gaussian damping in each variable and letting it
tend to zero. Compact support suffices on the physical side and
$C(Pr)^{-d/2}|\wh{\widetilde a}(r,\zeta)|$ dominates on the Fourier side.
Taylor expansion of the last exponential gives derivatives at zero by Fourier inversion.
The error follows from
$$
\int |\zeta|^{2m}|\wh{\widetilde a}(r,\zeta)|\dd\zeta
\lesssim_m A_1^{2m+d+1},
$$
by integration by parts $2m+d+1$ times for $|\zeta|\ge1$. Outside the ball the
normalized angular gradient has a fixed positive lower bound by Lemma~\ref{lem:charts}.
The same holds throughout the support if there is no critical point in the enlarged
patch, by the margin of the support. Integration by parts then costs $O(A_1/P)$ per
step. When spatial separation exceeds a large constant times $L$, the spatial mixed
derivative bound gives $|F_x-F_y|\gtrsim|x-y|$. Integration by parts in all frequency
variables costs $O(A_1/(\Lambda|x-y|))$ per step in that case.

\subsection{Four neighbors and the number of possible centers}

We first treat (iii). In the Gram matrix for distinct children, angular
stationary phase leaves pairs whose critical values are small. We count the
pairs that remain after exclusions at the first point of each pair.
Different occupied children of $U$ at level $z+t-\Delta$ have
separation at least a constant times $D^{-\Delta}\ell(U)$. For $x\in X\cap U$ call
$y\in X\cap U$ a candidate neighbor if it belongs to a different child,
$|x-y|\le C|x_t-y_t|$, there is an angular critical point $\omega_{xy}$ in the
enlarged patch, and
$$
|f_{xy}(\omega_{xy})|\le D^{z-1+10\Delta}.
$$
Here $C$ is the large comparison constant just used. For these neighbors define
$$
v(x,y)=\Sigma_x(\omega_{xy})/|\Sigma_x(\omega_{xy})|,\quad \kappa=D^{-A}.
$$
We count neighbors with multiplicity in the slope variable. Apply the two tests of
Section~\ref{sec:slices} at each $x$, using the directions $v(x,y)$ for the band test
and the original slopes for caps, down to width comparable to $\kappa$.
More explicitly, while a band of width $C D^{-k}$ about an $(s+2)$-plane contains more
than $D^{-g}$ of the current count, remove the corresponding neighbors and switch off
all boxes meeting the band. In this intersection test we use the full reserved
enlargement of each box, mapped by $\omega\mapsto\Sigma_x(\omega)/|\Sigma_x(\omega)|$,
and a fixed enlargement of the band. While a grid cap of width
$u\gtrsim\kappa$ contains more than $D^{b_f}u^c$ of the count, remove the neighbors
in its core and apply a smooth cap factor to every component at $x$. Restart both
tests after each removal. Here $b_f>0$ is chosen for Lemma~\ref{lem:escape}. By the
uniform linear comparison in Lemma~\ref{lem:charts}, the image of the plane under the
corresponding invertible map gives an $(s+2)$-plane in the $g_x$ coordinates, with an
$O(D^{-k})$ band covering all the switched boxes. We use $k<c_0$ and enlarge the
band by a fixed factor. Choose the boxes switched off and the cap cutoffs so that
each removed critical point has a neighborhood where the corresponding amplitudes
vanish in every component, including on the enlarged component supports.

Each removal gives the indicated relative decrease. The counts begin at $O(D^N)$ and
are integers. Hence there are $O(D^g\log D)$ band removals and
$O(D^{-b_f}u^{-c}\log D)$ cap removals at width $u$. Denote the remaining count by
$q_x$. If $q_x>0$, the probability measure $\mu_x$ assigning mass $1/q_x$ to the
direction of each remaining neighbor satisfies
$$
\mu_x(B(v,r))\lesssim D^{b_f}r^c\quad(\kappa\le r\le1),\quad
\sup_{L\in G(N,s+2)}\mu_x(N_{C D^{-k}}L)\lesssim D^{-g}.
$$
For the first bound we used the uniform bi-Lipschitz equivalence of slope and normalized
covector direction and a bounded covering by grid caps. These tests concern the discrete
list. Any extra vanishing due to the wider zero sets of the smooth factors only reduces
the subsequent estimate.

For $j_0=N-c=s+2$, take $W\in G(N,c)$ with Haar probability and write $V=W^\perp$.
For a full interval $I=[u,u+A]\subset[z,z+t]$ in \eqref{eq:sp-chords} let $Q_I(x)$
be the level $u+A$ cube containing $x$. Count the points
$$
Z_{x,I}(W)=\#\{x'\in X\cap Q_I(x):|\pi_V(x'-x)|\le C_N D^{u-1}\},
$$
where $C_N$ exceeds the sum of two unit radii and the diameter bound for a level $u$
cube in units of $D^{u-1}$. Then
\begin{equation}\label{eq:sp-fiber}
\int Z_{x,I}(W)\dd W\lesssim_\Delta
D^{d(u)+(\beta_I-j_0)_+A+2e_I+O_s(\Delta)}.
\end{equation}
Indeed, a ball of radius $C D^{w-1}$ meets boundedly many cubes at level $w$, so
contains $O(D^{d(w)})$ points. For the shell with upper level $w$ and lower level
$w-\Delta$ the probability of the projection condition is at most
$C D^{-j_0(w-u)+O_s(\Delta)}$, by the distribution of the first $j_0$ coordinates of
a uniform unit vector. Inside radius $C D^{u-1}$ take probability one. Summing over the
recorded shells and bounding $d(w)$ by the chord plus $e_I$ gives \eqref{eq:sp-fiber}.

Let $\mathfrak F_x$ consist of the planes for which some such count exceeds its bound
in \eqref{eq:sp-fiber} by a factor $D^{\eta_f}$, where $\eta_f>0$ is small. Moving $W$
by $C'\kappa$ changes the projection of any of these differences by
$O(\kappa D^{u+A-1})=O(D^{u-1})$. Applying Markov's inequality with a fixed enlargement
of $C_N$ gives $|N_{C'\kappa}\mathfrak F_x|\lesssim_{A,\Delta}D^{-\eta_f}
\le D^{-\eta_f/2}$. This is a separate estimate for each $x$. The exceptional set is Borel
since the tests use only finitely many continuous projection lengths.

For an ordered quadruple $\mathbf y=(y_1,\ldots,y_4)$ let $\mathcal C(\mathbf y,W)$
consist of centers $x\in X\cap U$ with all four neighbors on the remaining list,
$W\notin\mathfrak F_x$, and, for $v_i=v(x,y_i)$,
$$
|v_1\wedge\cdots\wedge v_4|\ge D^{-B_N k},
\quad |\pi_Wv_i|\le 2\kappa\quad (1\le i\le4).
$$
Here $B_N$ is the dimensional constant from Lemma~\ref{lem:escape}.
Apply \eqref{eq:escape} with $a=A_{\min}/2$, $\eta=\eta_f/2$ to each
nonempty list with its own exceptional set $\mathfrak F_x$. In fact
$D^{-1}\le D^{-A}\le D^{-A_{\min}/2}$ and the two tests give
\eqref{eq:escape-tests} for $\mu_x$. Multiplication by $q_x^4$ turns the
integral against $\mu_x^{\otimes4}$ into an ordered count. Repeated directions
give zero exterior product. Summing in $x$, including the zero contribution
of empty lists, we obtain
\begin{equation}\label{eq:sp-quadruples}
\kappa^{4c}\sum_{x\in X\cap U}q_x^4
\lesssim\sum_{\mathbf y\in(X\cap U)^4}
 \int\#\mathcal C(\mathbf y,W)\dd W .
\end{equation}

Fix $\mathbf y$. If $x,x'$ both satisfy the candidate conditions for $y_i$, comparison
of their two angular critical points gives
\begin{equation}\label{eq:sp-move}
\begin{aligned}
|\omega_{xy_i}-\omega_{x'y_i}|+|v(x,y_i)-v(x',y_i)|
 &\lesssim D^\Delta |x'-x|/\ell(U),\\
|v(x,y_i)\cdot(x'-x)|
 &\lesssim D^{z-1+10\Delta}+D^{2\Delta}|x'-x|^2/\ell(U).
\end{aligned}
\end{equation}
In fact the gradients at a common slope differ by $O(|x'-x|)$. Separation of
the children gives $|x_t-(y_i)_t|\gtrsim |x-y_i|\gtrsim D^{-\Delta}\ell(U)$
and the same lower bound holds with $x'$ in place of $x$. Thus the lower
Lipschitz constant for each gradient is $\gtrsim D^{-\Delta}\ell(U)$ by
Lemma~\ref{lem:charts}. For the second inequality expand the phase in the center
variable at $x$ with slope $\omega_{xy_i}$ fixed. Changing this slope to $\omega_{x'y_i}$
in $f_{x'y_i}$ costs $O(\ell(U)|\omega_{xy_i}-\omega_{x'y_i}|^2)$ by criticality at
the latter slope. Use the two critical value bounds and $|\Sigma_x|\sim1$.

Take $\Delta\ll A_{\min}$ and $B_N k\ll A_{\min}$. Since $t>t_0$ and
$3A<t_0$, we can descend from $z+t$ by an amount in $[2A,3A]$ to an endpoint
of the partition of length $A$. Group the centers into cubes $Q_*$ at that
level. Before integrating in $W$, fix in each $Q_*$ one center $x_*$ satisfying
the four candidate conditions and the exterior product bound. If none exists,
the cube contributes zero for every $W$.
By \eqref{eq:sp-move} the four directions change by $O(D^{\Delta-2A})=o(\kappa)$
within this cube. Thus for $\mathcal C(\mathbf y,W)\cap Q_*$ to be nonempty the
four directions at the chosen center must have projections onto $W$ of length
at most $3\kappa$. The measure of these planes is at most
\begin{equation}\label{eq:sp-plane-volume}
C D^{O_s(k)}\kappa^{4c}.
\end{equation}
Indeed, the four unit rows $v(x_*,y_i)$ have singular values bounded above
by two and product at least $D^{-B_Nk}$. Orthonormalizing the rows thus costs
$O(D^{B_N k})$. Denote the resulting matrix by $L_*$ and sample an orthonormal
basis of $W$ successively. Each basis vector must satisfy
$|L_*e_j|\le\epsilon_*=C D^{B_Nk}\kappa$. Conditional on the preceding vectors
satisfying this bound, the projection $\Pi$ onto their orthogonal complement obeys
$$
 L_*\Pi L_*^\top
 = I_4-\sum_{j\ {\rm preceding}}(L_*e_j)(L_*e_j)^\top
 \succeq (1-c\epsilon_*^2)I_4.
$$
Since $B_N k\ll A_{\min}$, the restricted map has least singular value at
least $1/2$. In the complement, of dimension $q\ge N-c+1=s+3\ge5$, the first
four coordinates of a uniform unit vector have density proportional to
$(1-|v|^2)^{(q-6)/2}$ on the unit ball. This density is bounded near zero
even for $q=5$. The conditional probability is therefore $O(\epsilon_*^4)$
at each draw. Multiplying the $c$ bounds proves \eqref{eq:sp-plane-volume}.

Now keep $W$ fixed throughout the count in $Q_*$. For each full interval
$I=[u,u+A]$ below its top level and above $z$, consider one cube $Q\subset Q_*$
at level $u+A$ containing a center $x\in\mathcal C(\mathbf y,W)$. For all other
such centers $x'\in Q$, \eqref{eq:sp-move} gives
$$
|\pi_V v(x,y_i)\cdot\pi_V(x'-x)|\lesssim D^{u-1+O_s(\Delta)}
\quad(1\le i\le4).
$$
Indeed $u\ge z$ and $\ell(Q)/\ell(U)\lesssim D^{-2A}$, so the quadratic
error and the contribution of the $W$ component satisfy
$$
 D^{2\Delta}\frac{|x'-x|^2}{\ell(U)}
 \lesssim D^{2\Delta-2A}D^{u+A-1}\le D^{u-1+2\Delta},
 \quad 2\kappa |x'-x|\lesssim D^{u-1}.
$$
The four projected rows in $V$ have exterior
product at least $\tfrac12D^{-B_Nk}$, since each has moved by at most $2\kappa$.
Solving in their four-dimensional span confines those four coordinates to a ball of
radius $D^{u-1+O_s(k+\Delta)}$ up to fixed factors. The other $j_0-4$ coordinates
range over a ball of radius $C D^{u+A-1}$. The projected centers therefore admit a
cover by $O(D^{(j_0-4)A+O_s(k+\Delta)})$ balls of radius $D^{u-1}$.

For each covering ball containing a projected center choose
$x_0\in Q\cap\mathcal C(\mathbf y,W)$ projecting into that ball. Here $W$ is
already fixed, and $Q_I(x_0)=Q$. If a level $u$ subcube $Q'\subset Q$ contains
such a center $x'$, then every $p\in X\cap Q'$ satisfies
$$
 |\pi_V(p-x_0)|\le |p-x'|+|\pi_V(x'-x_0)|
 \le \diam(Q')+2D^{u-1}\le C_N D^{u-1}.
$$
Thus a single count $Z_{x_0,I}(W)$ includes all the points in all these
subcubes. Each contributes $\gtrsim D^{d(u)}$ points and the subcubes are
disjoint. Since $W\notin\mathfrak F_{x_0}$, the threshold from
\eqref{eq:sp-fiber} applies at $x_0$. Dividing by the lower point count
and summing over the covering balls gives at most
$$
C_\Delta D^{(j_0-4)A+(\beta_I-j_0)_+ A+2e_I+\eta_f+O_s(k+\Delta)}
$$
level $u$ cubes containing centers in $Q$. There are also at most $C D^{\beta_I A}$
occupied cubes there. Taking the smaller estimate saves in the exponent, up to the
displayed errors,
$$
(\beta_I-(j_0-4)-(\beta_I-j_0)_+)_+ A
=\min\{4,(\beta_I-s+2)_+\} A .
$$
Multiply over the full intervals in descending order. The terms $\beta_I A$ telescope
by the definition of the chord slopes. Keep all points in the bottom cubes and allow
all branches in the skipped top and bottom intervals, whose total length is at most
$4A$. Since the integrand defining $G_z$ is at most four, \eqref{eq:sp-chords} yields
$$
\begin{aligned}
\#(\mathcal C(\mathbf y,W)\cap Q_*)&\lesssim_{A,\Delta}
\#(X\cap Q_*)D^{-G_z(t)+\mathfrak e},\\
\mathfrak e&=C_s\left(A_{\max}+\chi+
\frac{\eta_f+k+\Delta}{A_{\min}}\right).
\end{aligned}
$$
The bound \eqref{eq:sp-plane-volume} enters once for each $Q_*$, since all
the subcube counts used the same $W$. Hence
$$
 \int\#\mathcal C(\mathbf y,W)\dd W
 \lesssim_{A,\Delta}
 D^{O_s(k)}\kappa^{4c}D^{-G_z(t)+\mathfrak e}
 \sum_{Q_*}\#(X\cap Q_*)
 =D^{O_s(k)}\kappa^{4c}D^{-G_z(t)+\mathfrak e}n_U .
$$
In \eqref{eq:sp-quadruples} the factor
$\kappa^{4c}$ cancels. With at most $n_U^4$ choices of $\mathbf y$ we obtain, by
increasing $C_s$ in $\mathfrak e$,
\begin{equation}\label{eq:sp-neighbors}
\sum_x q_x^4\lesssim_{A,\Delta} n_U^5 D^{-G_z(t)+\mathfrak e},\quad
\sum_x q_x\lesssim_{A,\Delta} n_U^2 D^{-G_z(t)/4+\mathfrak e/4},
\end{equation}
where the second inequality is H\"older's inequality.

\subsection{The Gram matrix of the children}

We use the real Hilbert direct sum of copies of $L^2(\R^n)$ indexed by $j$, with pairing
$\langle f,A\rangle_{\R}=\Re\sum_j\int f_j\overline{A_j}\dd\xi$.
Fix the choices at $U$ just made. For each $j$ let $0\le\chi_{U,j}\le1$ be a smooth
cutoff equal to one on the allowed support at entry, contained in the next enlargement.
Each angular derivative costs $O_\Delta(D^{C_1k})$ and the radial derivatives cost
$O_\Delta(1)$. For a child $V$ consider the finite set of vectors, indexed by the
allowed subsequent choices in $V$, with components
\begin{equation}\label{eq:sp-dual}
A_{V,j}(\xi)=\chi_{U,j}(\xi)
\sum_{x\in X\cap V}\overline{c_{x,j}}e^{-i\Lambda\varphi(x,\xi)}
h_{U,x,j}(\omega).
\end{equation}
Thus $\langle f_U,A_V\rangle_{\R}$ is exactly the real contribution of $V$ in
\eqref{eq:sp-induction}. In particular $h_{U,x,j}$ includes the factors just chosen
at $x$ and all factors to be absorbed on entry into $V$.

Denote this finite set by $\mathcal A(V)$. The history, the choices at $U$
and the scalars $c_{x,j}$ are fixed throughout the following argument.
Let $\overline A_V$ denote the vector nearest zero in the convex hull of
$\mathcal A(V)$, as in \cite[\S4.2.1]{W4}. For any unit $H=(H_j)_j$, apply the induction in $V$
starting with $\chi_{U,j}H_j$ and absorbing only the factors common to $V$.
This input has energy at most one. Factors previously fixed at individual
points remain inside their integrals. The cutoff, the earlier factors and the
set of permitted continuations are fixed before $H$ is chosen. The continuation
selected by induction may depend on $H$. Thus for every such $H$ there is an
$A_V\in\mathcal A(V)$ with
$$
\langle H,A_V\rangle_{\R}
\le (R_V D^{\mathcal B_z(t-\Delta)}n_V)^{1/2}.
$$
The set $\mathcal A(V)$ is independent of $H$. If $\overline A_V\ne0$, we can
therefore test with $H=\overline A_V/\|\overline A_V\|$. The right derivative
of the squared norm on the segment from $\overline A_V$ to any $A_V\in\mathcal A(V)$
is nonnegative at the initial point, so
$\langle H,A_V\rangle_{\R}\ge\|\overline A_V\|$ for every choice.
This bounds $\|\overline A_V\|$ by the preceding right hand side, also valid
for the zero vector. The diagonal part of the Gram matrix thus satisfies
$$
 \sum_V\|\overline A_V\|^2
 \le D^{\mathcal B_z(t-\Delta)}\sum_V R_V n_V
 \le (\max_V R_V)D^{\mathcal B_z(t)}n_U .
$$

For different children we may estimate each pair of individual choices before taking
convex combinations. In their inner product a pair $x,y$ contributes integrals with
phase $\pm\Lambda r f_{xy}(\omega)$ and amplitudes containing $\chi_{U,j}^2$ and the
two remaining multipliers. In the region $|x-y|\le C L$ we have $P\gtrsim D^{t-\Delta}$.
Using $A_1=D^{(1/2-\eta_1/4)t}$ gives $A_1^2/P\lesssim D^{-\eta_1 t/2+\Delta}$.
Thus \eqref{eq:sp-remainder} is $O_M(D^{-M})$ for any prescribed $M$ by taking the
expansion far enough. The nonstationary bounds above give the same decay without
a critical point or for dominant spatial separation. If the critical value is too
large, $\Lambda|f|\ge D^{10\Delta}$ and repeated radial integration by parts in each
coefficient gives this decay as well. Every critical coefficient vanishes for a
neighbor removed at $x$. The remaining pairs cost at most
$C D^{-(s-1/2)t+O_s(\Delta+C_1k)}$ each, including the sum over boxes.
The number of pairs is polynomial in $D$, so the total discarded error can be made
$O(D^{-10})$.

By \eqref{eq:sp-neighbors}, after division by $n_U$ the principal exponent for the
off-diagonal sum is $d(z)+d_z(t)-(s-1/2)t-G_z(t)/4$. Subtracting
$\mathcal B_z(t)$ and using the two conditions of (iii), we have
$$
\begin{aligned}
d_z(t)-(s-1/2)t-G_z(t)/4-3m_z/4-P_z(t)/4
&\le P_z(t)/2-t/2-3m_z/4\\
&\le 3\eta_1t/2-m_z/4.
\end{aligned}
$$
Here $d_z(t)\le ct+P_z(t)$. For the original $f_U$ choose in each child
an individual $A_V$ with real pairing at most the convex average. The histories
agree at $U$, so these choices are compatible. Taking the positive part of
the total pairing gives
$$
 \left(\sum_V\langle f_U,A_V\rangle_{\R}\right)_+^2
 \le\left(\left\langle f_U,\sum_V\overline A_V\right\rangle_{\R}\right)_+^2
 \le E_U\left\|\sum_V\overline A_V\right\|^2 .
$$
Combining the diagonal and off-diagonal estimates proves \eqref{eq:sp-induction} with
\begin{equation}\label{eq:sp-add}
R_U\le \max_V R_V+C_{A,\Delta}D^{O_s(\eta_1+\mathfrak e+\Delta+C_1k)}.
\end{equation}
The coefficient of $\max_V R_V$ is exactly one. This allows us to sum the
off-diagonal errors over all levels of type (iii).

\subsection{Transferring the data by wave packets}

In (i) and (ii) we use one expansion throughout the passage from $U$ to the stopping
cubes. Write $a=t-h$ in (i) and retain $a$ from \eqref{eq:sp-max} in (ii).
Set $S=S_U$ here. We give the details of the transfer in \cite[\S4.3]{W4}
because the data can carry factors from several earlier frequencies and from (iii).

For each component first multiply by $M_U^0=e^{i\Lambda\varphi(z_U,\cdot)}$, where
$z_U$ is the center of $U$. Take real smooth windows $\chi_\theta$ supported in the
interiors of frequency boxes $P_\theta$ of side comparable to $S^{-1/2}$ in all
$n$ variables. Their squares sum to one on the allowed support, and at most one
everywhere. To see this, take a lattice of smooth translated bumps
$\beta_\theta$ at this scale with bounded overlap and with squared sum bounded
above and below by positive constants. First normalize by
$\chi_\theta=\beta_\theta(\sum_{\theta'}\beta_{\theta'}^2)^{-1/2}$.
Then discard the windows disjoint from the allowed support. Each derivative
costs $O(\sqrt S)$. Use the orthonormal Fourier basis
$|P_\theta|^{-1/2}e^{-iv_T\cdot\xi}$ of each box to expand
$\chi_\theta M_U^0 f_{U,j}$. Denote this analysis by $\mathcal A_U$ and its adjoint
by $\mathcal S_U$. In synthesis the Fourier sums are multiplied by $\chi_\theta$,
summed and multiplied by $(M_U^0)^{-1}$. Parseval gives
$$
\|\mathcal A_U\|\le1,\quad \|\mathcal S_U\|\le1,\quad
\mathcal S_U\mathcal A_U f_{U,j}=f_{U,j}.
$$
The expansions converge in $L^2$, which suffices for evaluation of $E_\Lambda$ after
any bounded multiplier on the fixed compact frequency support. The support of a
partial synthesis enlarges by $O(S^{-1/2})$. As $t>t_0$, the sum of these enlargements
over all passages on a path is $O_\Delta(D^{-t_0/2})=o(D^{-C_1k})$.

In this decomposition a label $T$ records $j$, the window with center slope
$\omega_T$, and $v_T$. Its mass is the squared modulus of the coefficient. The total
mass is at most $E_U$. The labels in each component remain assigned to that angular
box, including its reserved margin. This is a partition of the labels even when two
components contain the same slope. In the slicing tests one uses only the diameter
and number of these boxes and the unique assignment of each label. The phase in the
evaluation of its packet is
$$
\Lambda(\varphi(x,\xi)-\varphi(z_U,\xi))-v_T\cdot\xi .
$$
For $|v_T|\le C_0 S$ with $C_0$ fixed sufficiently large, its ray is given by
$$
F_z(\omega_T)=F_{z_U}(\omega_T)+v_T/\Lambda .
$$
This equation is solvable on the required enlarged chart by Lemma~\ref{lem:charts},
since $|v_T|/\Lambda\lesssim\ell(U)$. For larger $|v_T|$ we estimate the packet
directly, without extending the ray.

If the ray misses any cube containing $x$ along the path as far as the target, its
distance at time $x_t$ from the spatial part of $x$ is bounded below by a constant
times that cube's side, by the choice of $C_{\rm hit}$ and bounded speed. The gradient
length $w_T$ of the displayed phase at the center of the window is thus
$\gtrsim\Lambda D^{z+a-1}\gtrsim D^a$. For $|v_T|>C_0S$ we have $w_T\gtrsim |v_T|$.
The modulation makes all derivatives of order at least two $O(S)$, by the mean value
theorem in the base variable. The gradient varies by $O(\sqrt S)=o(D^a)$ on the
window. Its component in the direction of the central gradient has magnitude
$\gtrsim w_T$ there. Let $A_2=D^{a-\eta_1t/2}$, which bounds the cost per derivative
of the window and the full product $h_{U,x,j}$ by \eqref{eq:sp-history} and the
bounds following it. Integrating by parts $l$ times in that direction bounds the
normalized packet by
\begin{equation}\label{eq:sp-packet-tail}
C_l S^{-n/4}\left(\frac{A_2}{w_T}+\frac S{w_T^2}\right)^l .
\end{equation}
Indeed the square root of the window volume is $O(S^{-n/4})$. For a directional
derivative of order $j'\ge1$ of the reciprocal phase derivative the cost relative
to that reciprocal is at most $C_{j'}\sum_{i=1}^{j'}(S/w_T)^i$. Combined with the
$j'$ inverse derivatives from the integrations by parts this is bounded by a sum of
$w_T^{-(j'-i)}(S/w_T^2)^i$, giving \eqref{eq:sp-packet-tail}.

Since $a\ge\gamma t$ in (ii) and $a=t-h$ with $h\ll\eta_1t_0$ in (i),
$$
 \frac{A_2}{w_T}\lesssim D^{-\eta_1t/2},\quad
 \frac{S}{w_T^2}\lesssim D^{t+\Delta-2a}\le D^{\Delta-2\eta_1t}.
$$
Both ratios save a fixed power of $D$ as $\Delta\ll\eta_1t_0$.
There are $O(S^{n/2})$ windows per component and
$O(2^{rn}S^{n/2})$ positions of size at most $C_0 2^r S$ per window for integers
$r\ge0$. On the outer annuli $w_T\gtrsim 2^rS$, giving additional decay
$O(2^{-rl})$. The series $\sum_{r\ge0}2^{r(n-2l)}$ converges for $2l>n$.
Taking $l$ large enough to absorb the remaining powers of $S$,
squaring \eqref{eq:sp-packet-tail}, summing and applying Cauchy--Schwarz
against the coefficients gives error $O_M(D^{-M})\|f_{U,j}\|_2$ for any prescribed $M$.
This is uniform in all later choices.

Along this passage retain only labels meeting all the cubes on their path and passing
the new tests specified below. The actual packet slopes are used for the cap tests.
A new cap has width at least a constant times $D^{a-t}$. The ratio to the window
width is $\gtrsim D^{a-t}\sqrt S\gtrsim D^{a-t/2}\ge D^{\eta_1t}$.
Its multiplier therefore vanishes on the whole window
of every center removed by the core test. A band removes an entire component. Keep
labels in transition regions unless the discrete tests remove them. No unabsorbed
factor from an earlier decomposition or frequency removes a label from the current
list. Such factors remain in the integrals.

For a stopping cube $P$ let $\mathcal I_{P,j}$ be the retained indices in component $j$
and let $M_P$ be the sum of their masses over $j$. For $x\in P$ factor
$h_{U,x,j}=a_{U\to P,j}h_{P,x,j}$, where $a_{U\to P,j}$ contains exactly the common
factors newly absorbed at entry into $P$. Then
\begin{equation}\label{eq:sp-transfer}
\begin{aligned}
f_{P,j}&=a_{U\to P,j}\mathcal S_U\one_{\mathcal I_{P,j}}\mathcal A_U f_{U,j},
\quad E_P\le M_P,\\
E_\Lambda(h_{U,x,j}f_{U,j})(x)
&=E_\Lambda(h_{P,x,j}f_{P,j})(x)+O_M(D^{-M})\|f_{U,j}\|_2 .
\end{aligned}
\end{equation}
Indeed, contraction of synthesis and $|a_{U\to P,j}|\le1$ give
$$
 E_P\le\sum_j\|\one_{\mathcal I_{P,j}}\mathcal A_U f_{U,j}\|_{\ell^2}^2=M_P .
$$
For removed centers the full product vanishes on their windows. For a missed cube
the preceding tail bound applies with $h_{U,x,j}$, including all later factors.
Each new analysis begins a fresh list with the data in \eqref{eq:sp-transfer}.

If the retained mass falls below $D^{-B_0}E_U$, cease the selection on that branch
and evaluate with the factors chosen so far. This rule also applies at intermediate
dyadic cubes between recorded levels. A packet missing any cube up to this stop
misses a cube of side at least the target side, so the same lower bound on $w_T$
and the same tail estimate hold. No further decomposition is made on this branch.
Let $\mathcal I_{P,j}^-$ be the indices still present just before the list
is declared empty and let $M_P^-$ denote their combined mass. Apply
\eqref{eq:sp-transfer} with these indices and the choices made up to this
stop. The synthesized data have energy at most $M_P^-<D^{-B_0}E_U$.
Compact frequency support and Cauchy--Schwarz bound their contribution per
point by $C D^{O_s(C_1k)-B_0/2}\sqrt{E_U}$. We include this contribution
in the error separately from the missed packets and then set $M_P=0$ in the
sums over continuing branches. With $B_0$ large compared with $N$ and
$n_U\lesssim D^N$, the
square of the total of these errors and the tails is at most $D^{-10}n_U E_U$.
Indeed each point belongs to at most one stopping cube, and summing over
components by Cauchy--Schwarz costs at most $O(D^{dC_1k/2})$.
After squaring and dividing by $n_U E_U$ the two errors together are bounded by
$C D^{N+O_s(C_1k)}(D^{-B_0}+D^{-2M})$. We fix $B_0$ and $M$ before taking
$D$ large.
This also justifies using $E_U$ as the initial majorant in the threshold rule of
Section~\ref{sec:slices}. We omit these branches from the sums of masses below.

\subsection{The stopping cubes and the losses in the induction}

For each class of stopping cubes $P$ at a common level $z+t_P$, induction and
\eqref{eq:sp-transfer} bound the sum of the positive parts by
$$
(\max_P R_P)^{1/2}D^{\mathcal B_z(t_P)/2}
\sum_P\sqrt{n_P M_P}
\le (\max_P R_P)^{1/2}D^{\mathcal B_z(t_P)/2}
\left(n_U\sum_P M_P\right)^{1/2}.
$$
We used disjointness of the stopping cubes. Thus a bound for $\sum_P M_P/E_U$
with exponent $\mathcal B_z(t)-\mathcal B_z(t_P)$ suffices, up to the losses we
record. There are only $O(1/\Delta)$ classes in a passage.

First consider a passage with $t-a\le c_0/2$ in which both directional tests are
used. This includes all such passages in (ii) and the ones specified below in (i).
At the starting cube $U$ take all labels of the current expansion with
$|v_T|\le C_0 S$ meeting $U$, with no new directional exclusions at $U$.
Its mass $M_U$ is at most $E_U$. Labels missing $U$ and those with
$|v_T|>C_0S$ were estimated in \eqref{eq:sp-packet-tail}. If the list
is negligible, the preceding error bound ends this passage. Otherwise
choose $\kappa$ to be a small fixed multiple of the ratio of the target side to
$\ell(U)$. Test incidence and perform the two exclusions of Section~\ref{sec:slices}
at every intermediate dyadic level and at the target. Use the fixed boxes for the
bands throughout this decomposition. Their images at the individual records lie
in the allowed bands by the drift estimate of Lemma~\ref{lem:charts}. At recorded
levels only, stop at the first cube $P$ where
\begin{equation}\label{eq:sp-peak}
M_P\ge D^{p_1}H_P^{-c}E_U,\quad H_P=\ell(U)/\ell(P),
\end{equation}
with $\Delta\ll p_1\ll b_0$. Otherwise stop at the target. We call a stop satisfying
\eqref{eq:sp-peak} a peak, including equality at the target. Since $M_P\le E_U$,
a peak requires a level decrease at least $p_1/(2c)$ for large $D$.

The freezing error \eqref{eq:slice-freezing} is $O(D^{-c_0}\ell(U)^2)$, smaller
than the target side. In Proposition~\ref{prop:slice} we can use a minimum exponent
less than $\min(p_1/(4c),b_0/2)$. Indeed $D^{-1}\le\kappa\le H_P^{-1}$ and both
types of stop have the required separation in scale. For each cube $P$ after the
start, let $P^-$ be its ancestor at the last strictly preceding recorded level.
Until and including the stopping cube, $P^-$ has not reached the threshold.
By inheritance and $H_P/H_{P^-}\lesssim D^\Delta$ we have
$$
 M_P\le M_{P^-}\le D^{p_1}H_{P^-}^{-c}E_U
 \lesssim D^{p_1+c\Delta}H_P^{-c}E_U .
$$
This includes a peak at $P$ itself. Thus \eqref{eq:slice-path} holds with
$L\lesssim D^{p_1+c\Delta}E_U/M_U$ if the actual
root mass $M_U$ is positive. In \eqref{eq:slice} we use
$(E_U/M_U)^{1/3}M_U^{4/3}\le E_U^{4/3}$. A root of zero mass needs no estimate.
For a common ratio $H_P$, substitution into \eqref{eq:slice} yields
$$
 \sum_P M_P^{4/3}\lesssim
 D^{\xi_0+(p_1+c\Delta)/3}H_P^{-c/3}E_U^{4/3}.
$$
At a peak, division by the cube root of the threshold cancels both
$D^{p_1/3}$ and $H_P^{-c/3}$. Thus at a fixed level
$$
\sum_{P\ {\rm peak}} M_P
\le (D^{p_1}H_P^{-c}E_U)^{-1/3}\sum_{P\ {\rm peak}}M_P^{4/3}
\lesssim D^{\xi_0+O_s(\Delta)}E_U .
$$
For these stops use monotonicity of $\mathcal B_z$. There are at most
$C D^{d_z(t)-d_z(a)}$ target cubes $V$ reached without a peak, by the lower point
count at level $z+a$. Since $H_V\sim D^{t-a}$, applying H\"older's inequality
in the form $\sum_V M_V\le(\#\{V\})^{1/4}(\sum_V M_V^{4/3})^{3/4}$ and
using \eqref{eq:slice} gives
\begin{equation}\label{eq:sp-terminal}
\sum_V M_V
\lesssim D^{O_s(\xi_0+\Delta+p_1)}
 D^{(d_z(t)-d_z(a)-c(t-a))/4}E_U.
\end{equation}
In (ii), $P_z(a)=d_z(a)-ca$ by the maximizing property. The second exponent in
\eqref{eq:sp-terminal} is at most $(P_z(t)-P_z(a))/4$, which is at most
$\mathcal B_z(t)-\mathcal B_z(a)$ because the minimum in \eqref{eq:sp-budget} at the
parent equals $P_z(t)$.

For (ii) with $t-a>c_0/2$, use the curved rays and perform only cap tests at the
target cubes $V$, with minimum width comparable to $D^{a-t}$ and mass threshold
$D^{b_{\rm long}}u^c$ times the current mass. This cap exponent is chosen
separately from the block exponents in Section~\ref{sec:slices}. All these
cubes use the same packet coefficients.
Let $M(V,V')$ be the mass of labels retained in both. If the centers have distance
$l\ell(V)$, the two-ball conclusion of Lemma~\ref{lem:charts} confines common slopes
to a cap of width $O(1/l)$ for large $l$. Since $l\lesssim D^{t-a}$, this gives
$$
M(V,V')\lesssim D^{b_{\rm long}}(1+l)^{-c}M_V,
$$
using $M_V$ itself for bounded $l$. For a fixed $V$ the number of occupied target
cubes within distance $l\ell(V)$, $l\ge1$, is at most
$$
C D^{(N-c)b_0+O_s(\Delta)+o(1)}l^c .
$$
Indeed round $a+\log_D l$ up to a recorded $w\le t$, using $w=t$ if it exceeds $t$.
A bounded number of cubes at level $z+w$ cover the relevant portion of $U$. Their
point counts give at most $C D^{d_z(w)-d_z(a)}$ targets. For $a\le w\le t-b_0$ the
maximization gives $d_z(w)-d_z(a)\le c(w-a)$. On the last interval of length $b_0$
the increment bound costs at most $(N-c)b_0+o(1)$ in addition. Cauchy--Schwarz in
the label masses, applied to the number of cubes retaining each label, now gives
$$
\begin{aligned}
\left(\sum_V M_V\right)^2
&\le E_U\sum_{V,V'}M(V,V')\\
&\lesssim\LL D^{b_{\rm long}+(N-c)b_0+O_s(\Delta)+o(1)} E_U\sum_V M_V ,
\end{aligned}
$$
after summing in dyadic distance shells. Dividing when the sum is positive and using
monotonicity of $\mathcal B_z$ suffices.

It remains to decide which tests to use for (i). The step has length $h=\omega_0 A$.
If its interior meets a boundary of the intervals of length $A$, or if the step lies
in an interval $I$ with $\beta_I\ge s+2$, keep all meeting labels up to the target
without new exclusions. A ray meets boundedly many spatial cubes in each target
time interval by bounded speed. Thus $\sum_V M_V\lesssim D^h E_U$.
A path crosses at most $1/A$ boundaries in the interiors of these disjoint steps,
so the total cost of the crossing steps in the exponent is at most $\omega_0$.
In the case $\beta_I\ge s+2$ the integrand defining $G_z$ equals four, and
$\mathcal B_z(t)-\mathcal B_z(t-h)\ge h$.

If the step lies in an interval $I$ with $\beta_I<s+2$, use both tests with the
peak rule \eqref{eq:sp-peak}. For the targets without a peak the second exponent in
\eqref{eq:sp-terminal} satisfies
$$
\begin{aligned}
\frac{d_z(t)-d_z(t-h)-ch}{4}
&\le\frac{(\beta_I-c)h}{4}+\frac{e_I}{2}\\
&\le\frac{G_z(t)-G_z(t-h)}4+\frac{e_I}{2}\\
&\le\mathcal B_z(t)-\mathcal B_z(t-h)+\frac{e_I}{2}.
\end{aligned}
$$
The last inequality uses the minimum at the parent, regardless of the minimum at the
child. Only steps reaching the target without a peak incur this chord error.
Along one path their interiors are disjoint and each has length $\omega_0 A$,
so at most $1/\omega_0$ lie in any $I$. By \eqref{eq:sp-chords} the sum of
the last errors is at most $\chi/(2\omega_0)$.

We now sum the losses over the induction. Take the coefficients $R_U$ at
least one. For a packet passage, add the bounds for the classes of stops and
the error in \eqref{eq:sp-transfer}, then square. Since there are $O(1/\Delta)$
classes, the result is bounded by a fixed constant times the largest square,
with the negligible error absorbed in the constant. Thus we may follow a child
maximizing the product of its coefficient and its own loss factor. If every
branch is negligible, the error estimate alone suffices and we stop.

Write $U_0,\ldots,U_r$ for a maximizing path, using \eqref{eq:sp-add} at
levels of type (iii). For $j<r$ write $R_{U_j}\le L_j R_{U_{j+1}}+E_j'$, where
$E_j'=0$ at packet steps and $L_j=1$ at Gram steps. Iteration gives
$$
 R_{U_0}\le
 \left(\prod_{j<r}L_j\right) R_{U_r}
 +\sum_{i<r}\left(\prod_{j<i}L_j\right) E_i',\quad r\le1/\Delta .
$$
Each summand contains at most one error from \eqref{eq:sp-add}. The packet losses multiply,
but a long passage decreases the level by more than $c_0/2$, a complete short
passage without a peak by at least $b_0$, and a peak stop by at least $p_1/(2c)$.
These three counts are therefore at most $2/c_0$, $1/b_0$ and $2c/p_1$,
respectively. All fixed constants together cost $D^{o(1)}$.
Including the terminal bound, the exponent of $D$ in the root coefficient
is at most
\begin{equation}\label{eq:sp-loss}
\begin{aligned}
&C_s\left(t_0+\eta_1+A_{\max}+\omega_0+\frac{\chi}{\omega_0}
+\frac{\eta_f+C_1k+\Delta}{A_{\min}}\right)\\
&\quad+C_s\left(\frac{b_{\rm long}+b_0+\Delta}{c_0}
+\frac{\xi_0+\Delta+p_1}{b_0}
+\frac{\xi_0+\Delta}{p_1}\right)+o(1).
\end{aligned}
\end{equation}

First take $t_0,\eta_1,\omega_0$ sufficiently small in terms of $\eps'$ and $s$.
Take $\chi\ll_s\omega_0\eps'$ and $A_{\max}\ll_s\min(c_0\eps',\eta_1t_0,\eps')$.
This fixes the lower bound $A_{\min}$ and hence $b_0$. Next take
$\eta_f\ll_s A_{\min}\eps'$ and $p_1\ll_s b_0\eps'$, then
$\xi_0,\Delta\ll_s p_1\eps'$ with the required divisibility and resolution for
\eqref{eq:sp-chords}. Choose $b_f$ for Lemma~\ref{lem:escape} with exceptional
exponent $\eta_f/2$ and minimum scale exponent $A_{\min}/2$. Choose the block
length parameter $b_{\rm block}$ of Proposition~\ref{prop:slice} independently of $b_0$ above,
and then its cap exponents. For the long passage take $b_{\rm long}\ll_s c_0\eps'$.
Take $b_*$ smaller than $b_f$ and all these cap exponents. By \eqref{eq:path-exclusions}
and the counts for (iii), the total numbers of exclusions per point satisfy
Proposition~\ref{prop:sparse} after all frequencies. Finally take $k>0$ sufficiently
small for both results of Section~\ref{sec:slices}, for \eqref{eq:sp-loss}, and for
all the support and derivative bounds above. The upper bounds for $k$ and the choice
of $b_*$ are independent of $g>0$. All parameters being fixed, take $D$ sufficiently
large.

This makes \eqref{eq:sp-loss} and the rounding cost in the root exponent together
less than $2\eps'$. With $c_{x,j}=1$ at the root, \eqref{eq:sp-induction} gives
\eqref{eq:sp-pair-root} for one group. Use the choices of that group at each of its
points. Summing the positive parts over all groups costs at most $\LL$ by
Cauchy--Schwarz on the square roots of the group sizes. The argument applies to
every fixed history, so successive application in increasing order of $\Lambda$
proves \eqref{eq:sp-pair-root} simultaneously for the prescribed data.

\subsection{A lower bound for the kernel}

We follow the radial construction and Abel summation in \cite[\S4.4]{W4}. For
$0<\nu<1$ we need an even, nonnegative $\psi\in C_c^\infty(\R)$, nonincreasing on
the positive half-line and equal to one near zero, such that
$$
\wh{|r|^{-\nu}\psi}(\tau)\gtrsim_\nu (1+|\tau|)^{\nu-1}.
$$
Take a nonzero smooth compactly supported even nonnegative function nonincreasing on
the positive half-line. Let $\zeta$ be its self-convolution normalized by $\zeta(0)=1$.
It is nonincreasing there by writing the original function as a superposition of
indicators of centered intervals and measuring their overlaps under translation.
Also $\wh\zeta$ is nonnegative and positive near zero. In tempered distributions,
$$
\wh{|r|^{-\nu}}(\tau)=
2\Gamma(1-\nu)\sin(\pi\nu/2)|\tau|^{\nu-1}.
$$
Indeed insertion of $e^{-\epsilon|r|}$ gives $2\Gamma(1-\nu)\Re(\epsilon+i\tau)^{\nu-1}$
by the Gamma integral. The limit against Schwartz functions follows by domination
by $|r|^{-\nu}$ and $C|\tau|^{\nu-1}$ times the respective test functions.
Convolving with $\wh\zeta$ and restricting to a neighborhood of zero in its variable
gives the desired lower bound with $\zeta$ in place of $\psi$.

For a smooth even cutoff $0\le\chi_1\le1$, nonincreasing on the positive half-line,
compactly supported and equal to one near zero, set
$\psi=\zeta+(1-\zeta)\chi_1(\cdot/\epsilon)$.
Monotonicity follows by factoring $1-\psi$. Since $1-\zeta(r)=O(r^2)$ and
$\zeta'(r)=O(|r|)$, the correction multiplied by $|r|^{-\nu}$ has $L^1$ norm
$O(\epsilon^{3-\nu})$, continuous first derivative at zero and second weak derivative
of $L^1$ norm $O(\epsilon^{1-\nu})$. Its Fourier transform is bounded by
$C\min(\epsilon^{3-\nu},\epsilon^{1-\nu}|\tau|^{-2})$, at most
$C\epsilon^2(1+|\tau|)^{\nu-1}$ by splitting at $|\tau|=\epsilon^{-1}$.
Fixing $\epsilon$ sufficiently small proves the required lower bound.

Set
$$
w(r)=r^{-\nu}(\psi(r)-\psi(2r)),\quad
c_\Lambda(f)=\Lambda^{1-\nu}\int_0^\infty w(r)\cos(\Lambda rf)\dd r .
$$
The function $w$ is smooth, nonnegative and supported in a fixed compact subinterval
of $(0,\infty)$. For $L_0\in\mathcal F$, extend the progression down to zero.
Changing variables $r\mapsto\ell r$ in each integral and telescoping gives
$$
\sum_{\ell\le L_0}c_\ell(f)=
\tfrac12 L_0^{1-\nu}\wh{|r|^{-\nu}\psi}(L_0 f)
\gtrsim_\nu\sum_{\ell\le L_0}\ell^{1-\nu}(1+\ell|f|)^{-3}.
$$
The absolute integrals sum to $O_\nu(L_0^{1-\nu})$. The last comparison follows
by splitting the geometric sums at $\ell|f|=1$. For any nonincreasing sequence
$0\le M_\Lambda\le1$, extend it below the first frequency by that first value.
The partial sums in Abel summation have coefficients $M_D$ and
$M_\ell-M_{2\ell}\ge0$. Removing the missing low frequencies at absolute cost
$O_\nu(D^{b(1-\nu)})$ thus gives
\begin{equation}\label{eq:sp-abel}
\sum_{\Lambda\in\mathcal F} M_\Lambda c_\Lambda(f)
\ge c_\nu\sum_{\Lambda\in\mathcal F} M_\Lambda\Lambda^{1-\nu}(1+\Lambda |f|)^{-3}
-C_\nu D^{b(1-\nu)}.
\end{equation}

Consider weights at $x$ and $y$ satisfying monotonicity, \eqref{eq:sp-relative}
and the angular support conditions. Define
$$
\begin{aligned}
U_{x,\Lambda}(r\wh\omega)&=m_{\Lambda,x}(\omega) r^{-d/4}w(r)^{1/2}
e^{i\Lambda\varphi(x,r\wh\omega)},\\
K_\Lambda(x,y)&=\int_{\R^n} U_{x,\Lambda}\overline{U_{y,\Lambda}}\dd\xi .
\end{aligned}
$$
Take $\eta_{\rm sp}=a_* b/8$. For $J\le D^{\eta_{\rm sp}}$ and $x_t-y_t=L\ge c'/J$,
we will show
\begin{equation}\label{eq:sp-positive}
\begin{aligned}
&\sup_{T\sim x,y}m_{D,x}(\omega_T)m_{D,y}(\omega_T)\\
&\quad\le C_\nu\Re\left(e^{-i\pi\iota/4}
 \sum_{\Lambda\in\mathcal F}D^{\nu-1}\Lambda^{s+1/2-\nu}K_\Lambda(x,y)\right)\\
&\quad\phantom{\le{}}+C'_\nu J^{C_s}D^{-1+\nu+b}.
\end{aligned}
\end{equation}
The supremum over the empty set is zero. For reversed time order interchange $x,y$,
which conjugates the kernel.

In the stationary region let $\omega_c,f$ be as in \eqref{eq:sp-leading} and set
$M_\Lambda=m_{\Lambda,x}(\omega_c)m_{\Lambda,y}(\omega_c)$. This product is
nonincreasing in frequency. The Jacobian $r^d$, product of the two radial powers
$r^{-d/2}$ and factor $r^{-d/2}$ in angular stationary phase cancel. Since
$s+1/2-d/2=1$, after rotation and taking the real part the sum of the leading terms is
$$
(2\pi)^{d/2}|\det f_{xy}''(\omega_c)|^{-1/2}
D^{\nu-1}\sum_{\Lambda\in\mathcal F}M_\Lambda c_\Lambda(f).
$$
For positive time difference the rotation cancels $e^{i\pi\iota/4}$ before
we take the real part, leaving the cosine in $c_\Lambda(f)$. The determinant
in absolute value is comparable to $L^d$. Thus \eqref{eq:sp-abel} bounds the
rotated real part of the leading sum from below by
$$
 L^{-d/2}D^{\nu-1}
 \left(c'_\nu\sum_{\Lambda\in\mathcal F}
 M_\Lambda\Lambda^{1-\nu}(1+\Lambda|f|)^{-3}
 -C'_\nu D^{b(1-\nu)}\right).
$$
We compare the higher terms with the positive sum in this expression.

The term of order $l\ge1$ involves at most $2l$ angular derivatives of the product
of the two weights. By \eqref{eq:sp-relative} these derivatives at $\omega_c$ cost
at most $C_l\LL\Lambda^{(1-2a_*)l}(M_\Lambda+D^{-B})$. The radial integral has
amplitude $r^{-l}w(r)$, so three integrations by parts give decay
$C_l(1+\Lambda |f|)^{-3}$. Including the coefficient in \eqref{eq:sp-positive},
the resulting bound is
$$
C_l\LL L^{-d/2}D^{\nu-1}
\Lambda^{1-\nu}(1+\Lambda|f|)^{-3}
(M_\Lambda+D^{-B})(J\Lambda^{-2a_*})^l .
$$
Here $J\le D^{a_*b/8}\le\Lambda^{a_*/8}$. For each fixed number of terms the part containing
$M_\Lambda$ can be absorbed in half the positive sum from \eqref{eq:sp-abel},
since $\LL\Lambda^{-15a_*/8}=o(1)$ uniformly on $\mathcal F$. For the remainder
use \eqref{eq:sp-remainder} with $A_1=\Lambda^{1/2-a_*}$ and a power of $\log D$
depending on the order. Including the coefficient, the bound is
$$
C_m\LL D^{\nu-1}L^{-d/2}
\Lambda^{1-\nu+(d+1)(1/2-a_*)}(J\Lambda^{-2a_*})^m .
$$
Choose $m$ so that the net exponent of $\Lambda$ after using $J\le\Lambda^{a_*/8}$
in the last factor is less than $-2$. Then choose $B$ so large that the terms
containing $D^{-B}$ are negligible. In the nonstationary cases the integration by
parts cost is at most $C\LL J\Lambda^{-1/2-a_*}$ per step. Thus all these errors,
as well as $O_\nu(L^{-d/2}D^{\nu-1+b(1-\nu)})$ from the missing low frequencies,
are bounded by $C'_\nu J^{C_s}D^{-1+\nu+b}$. This proves the required lower bound
when the points have no common incident ray.

If $T\sim x,y$, bounded speed gives $|x-y|\lesssim L$, and
$|F_x(\omega_T)-F_y(\omega_T)|\lesssim D^{-1}$. By homogeneity this controls both
$|f_{xy}(\omega_T)|$ and $|\nabla f_{xy}(\omega_T)|$. Lemma~\ref{lem:charts}
gives an interior critical point with $|\omega_T-\omega_c|\lesssim 1/(DL)$.
Taylor expansion about it yields $|f|\lesssim D^{-1}+D^{-2}/L\lesssim D^{-1}$.
By \eqref{eq:sp-relative} the variation along the slope segment satisfies
$$
 \left|\log\frac{m_{D,x}(\omega_T)+D^{-B}}
                     {m_{D,x}(\omega_c)+D^{-B}}\right|
 \lesssim\LL D^{1/2-a_*}|\omega_T-\omega_c|
 \lesssim\LL JD^{-1/2-a_*}=o(1).
$$
The same bound holds at $y$, with the same two slopes.
Thus the product at $\omega_T$ is bounded by $C M_D+O(D^{-B})$. The term $\Lambda=D$
in the positive comparison sum multiplied by $D^{\nu-1}L^{-d/2}$ dominates a
constant times $M_D$ since $L$ is bounded above. This proves \eqref{eq:sp-positive}
for all pairs.

\subsection{Simultaneous selection and the strip assignments}

\begin{proof}[Proof of Proposition~\ref{prop:sparse}]
We follow \cite[\S4.5]{W4} in taking one convex combination before choosing the
time assignments. Assume $\mathcal N>0$ and write
$B_\Lambda=\mathcal N^{1/2}D^{(s+1)/2}\Lambda^{-(s+1/2)/2}$.
Use the real Hilbert direct sum over $(i,\Lambda)$ of copies of $L^2(\R^n)$.
For each individual family of choices at all strips and frequencies form a vector
with components
$$
V_{i,\Lambda}=B_\Lambda^{-1}\sum_{x\in X_i}U_{x,\Lambda}.
$$
Here and below the weights at $x$ include the strip index of the record.
For a unit test vector $H$ take
$f_{i,\Lambda}=\chi_0(\omega)r^{-d/4}w(r)^{1/2}\overline{H_{i,\Lambda}}$,
where $\chi_0$ is a smooth angular cutoff equal to one on $\supp\varpi$.
The radial square root acts only as a bounded multiplier of the data in
\eqref{eq:sp-pair-root}. Applying that estimate in each strip for all its frequencies
gives an individual family for which
$$
\begin{aligned}
\langle V,H\rangle_{\R}
&\lesssim \LL D^{\eps'+C_s\alpha'}
\sum_{i,\Lambda}\left(\frac{\#X_i}{\mathcal N}\right)^{1/2}
\|H_{i,\Lambda}\|_2\\
&\lesssim\LL D^{\eps'+C_s\alpha'}(\#\mathcal F)^{1/2}.
\end{aligned}
$$
The last step uses $\sum_{i,\Lambda}\#X_i/\mathcal N=\#\mathcal F$.
All these tests use the same finite set of vectors. If the vector nearest zero
in its convex hull is nonzero, take its unit direction for $H$. As in the
argument following \eqref{eq:sp-dual}, the preceding estimate bounds its norm.
This also holds if the nearest vector is zero. Write its convex coefficients
as $\theta_\ell$, indexed by the individual families. By linearity the nearest
vector is realized by
$$
 m_{\Lambda,x}=\sum_\ell\theta_\ell m^{(\ell)}_{\Lambda,x},
 \quad \theta_\ell\ge0,\quad \sum_\ell\theta_\ell=1 ,
$$
with the same coefficients at every strip and frequency. Since
$\#\mathcal F=O(1+\log D)$, each component of this vector satisfies
\begin{equation}\label{eq:sp-vector}
\left\|\sum_{x\in X_i}U_{x,\Lambda}\right\|_2
\lesssim\LL D^{\eps'+C_s\alpha'}B_\Lambda
\quad\text{for all }i,\Lambda .
\end{equation}
The kernel in \eqref{eq:sp-positive} now uses the product of two averaged
weights. Each is nonincreasing in $\Lambda$. The triangle inequality in
\eqref{eq:sp-relative} preserves the relative bound, since the error averages
to $\sum_\ell\theta_\ell D^{-B}=D^{-B}$.

For available pairs let $c_{iT}=\sum_{x\in X_i:T\sim x}m_{D,x}(\omega_T)$ and set
$c_{iT}=0$ for unavailable pairs. Assign a maximizing strip $i_T$ and its two neighbors
to $T$, and let $c'_T$ be the sum outside these strips. Then
$$
(c'_T)^2\le4\sum_{|i-j|\ge2}c_{iT}c_{jT}.
$$
Indeed multiply $c'_T$ by the original total. The nearby terms are bounded by
$3c_{i_T T}c'_T$, and $c_{i_T T}c'_T$ is part of the separated sum.

For $i\ge j+2$, $x\in X_i$ and $y\in X_j$, the total mass of rays incident to
both is at most $C(J/D)^{2s}$. Their slopes lie in a cap of radius $u=CJ/D$ by
Lemma~\ref{lem:charts}. The parameters $b_T$ are within $O(D^{-1})$ of
$F_x(\omega_T)$, so their diameter is $O(u)$. For the center slope of the cap,
subdivide the short coordinate of \eqref{eq:density} into $O(u^{-1})$ intervals
of length $u^2$. Each box has mass $O(u^N)$, giving the bound since $N-1=2s$.

Denote the entire right hand side of \eqref{eq:sp-positive} by $K(x,y)$.
It is nonnegative even for a pair with no common ray. Hence
$$
 \sum_{\substack{T\sim x,y\\(T,i),(T,j)\ {\rm available}}}
 a_T m_{D,x}(\omega_T)m_{D,y}(\omega_T)
 \le K(x,y)\sum_{T\sim x,y}a_T\le C(J/D)^{2s} K(x,y).
$$
We can now sum over all points of the two strips. The kernel sum at a fixed frequency is
the inner product of the two sums in \eqref{eq:sp-vector}. By Cauchy--Schwarz,
summing over the $O(J^2)$ strip pairs gives
$$
\begin{aligned}
&\sum_T a_T(c'_T)^2\\
&\quad\lesssim\LL J^{C_s}D^{-2s+2\eps'+C_s\alpha'}
\left(D^{\nu-1}\sum_{\Lambda\in\mathcal F}\Lambda^{s+1/2-\nu} B_\Lambda^2
+D^{-1+\nu+b}\mathcal N^2\right)\\
&\quad\lesssim\LL J^{C_s}D^{-s+2\eps'+C_s\alpha'+\nu+b}\mathcal N.
\end{aligned}
$$
Indeed $D^{-2s}D^{\nu-1}D^{s+1}=D^{-s+\nu}$ in the first term, leaving the
bounded sum of $\Lambda^{-\nu}$. In the second use
$\mathcal N\lesssim JD^{s+1+\alpha'}$ from \eqref{eq:sp-balls}, increasing $C_s$.

Cauchy--Schwarz bounds $(\sum_T a_T c'_T)^2$ by $W_*\sum_T a_T(c'_T)^2$.
Keep the strips assigned using the averaged weights fixed. For each family
$\ell$ evaluate $c_T^{\prime(\ell)}$ outside these same strips. Then
$$
 \sum_T a_T c'_T
 =\sum_\ell\theta_\ell\sum_T a_T c_T^{\prime(\ell)} .
$$
Choose one $\ell$ whose inner sum is at most the left hand side. This single
family applies to all records. Exclude the supports of $1-h$ for its cap factors $h$
and the supports of $\psi_j$ for all boxes it switches off, using the covering bands
above. The highest frequency weight is one at every remaining geometric slope.
Thus $\sum_{(i,x,T)\in\mathcal R}a_T\le\sum_T a_T c_T^{\prime(\ell)}$.
For the prescribed $\eps_{\rm sp}>0$, first take $\eps',\nu,b>0$ with
$0<\nu<1$ and $2\eps'+\nu+b<\eps_{\rm sp}/2$, then take $\alpha'>0$ so small
that $2\eps'+C_s\alpha'+\nu+b<\eps_{\rm sp}$. These choices precede those in
\eqref{eq:sp-loss}. In particular $\eta_{\rm sp}=a_*b/8$ and $b_*$ are
positive and fixed before $k$ and $g$. Taking square roots proves
\eqref{eq:sp-total}.
\end{proof}

\section{The square sum of ray masses}\label{sec:geometry}

\begin{theorem}\label{thm:geometry}
Work in the normalized charts of Lemma~\ref{lem:charts} at $D_0=\sqrt R$.
Let a finite family of rays have slopes $\omega_T$, parameters $b_T$ and nonnegative
weights $a_T$. Suppose that $W_*=\sum_T a_T\lesssim1$ and that for all centers
$(\omega,b)$ and $D_0^{-1}\le u\le1$,
\begin{equation}\label{eq:density}
 \sum_{\substack{|\omega_T-\omega|\le u,\ |(b_T-b)'|\le u\\
              |\wh\omega\cdot(b_T-b)|\le u^2}}a_T\lesssim u^N.
\end{equation}
For every $\eps_g>0$, every sufficiently small fixed $\eta>0$ and all sufficiently
large $D_0$, let $J=\lceil D_0^\eta\rceil$. Divide a bounded time interval into
consecutive strips $I_i$ of length $J^{-1}$, extending the end strips if necessary
to use full grid intervals. For each $i$ take the cubes $Q$ of a grid of mesh
$D_0^{-1}$ in the observation region with $\dist(t_Q,I_i)\le 1/(10J)$.
Here $z_Q=(x_Q,t_Q)$ denotes the center. The notation $T\sim Q$ means
$|x_T(t_Q)-x_Q|\le C_{\rm hit}\ell(Q)$, where $z_T(t)=(x_T(t),t)$.

Any set of pairs $(T,i)$ may be declared unavailable in advance. One can assign
to each ray a set $\mathcal D_T$ of at most $C(1+\log D_0)^C$ strip indices so that
\begin{equation}\label{eq:square}
 \sum_{i,Q}\left(
 \sum_{\substack{T\sim Q,\ (T,i)\ {\rm available}\\i\notin\mathcal D_T}}a_T
 \right)^2\lesssim_{\eps_g,\eta} D_0^{-s+\eps_g} W_* .
\end{equation}
The constants are uniform in the unavailable pairs and the translation of the grid.
\end{theorem}

The proof has two parts. We first work with estimates in which the set of omitted
directions depends on the cube. All choices of strips will be made before recovering
these directions. A direction excluded at one cube can contribute at a different
cube, so we keep both the incident ray and the original strip index in every count.

We adapt the argument of Wang \cite[Proposition~1.2 and \S5]{W4}. We first make
the strip assignments needed at coarser scales. A test on marked cubes then gives
an estimate with some directions excluded at each cube. The dense part of this test
uses a stopping rule for the masses along a path. To restore the excluded directions
we will need velocity averaging on sections which can have just one curvature
bounded away from zero.

\subsection{The induction and angular rescaling}

Fix $0<\sigma<\min(1/4,\eps_g/3)$ and write
$$
 \beta=s-\sigma,\quad \delta=D^{-1},\quad h=D^{-k},
 \quad \rho=\delta/h,\quad D'=\rho^{-1}.
$$
Here $D$ is the current inverse mesh, initially $D_0$, and $0<k<1/5$.
All choices of small exponents are specified below. The strip indices and $J$
are kept fixed. We count a cube and its index as one record and include the index
in sums over cubes. In particular each $W_*$ counts the rays in the current family
once, regardless of availability. Discard rays meeting no root record.
For every remaining ray, incidence at one such center and Lemma~\ref{lem:charts}
give $|b_T|\lesssim1$. This only decreases $W_*$. We can assume $W_*>0$.

We seek the bound $B\delta^\beta W_*$ for the square sum at this node, with the
same $B\ge1$ at every node. We suppose \eqref{eq:density} down to $\delta$.
Fix $0<\lambda_*<1$ with $\lambda_*(1+\beta)<\eps_g/3$.
At depth $r$, starting at zero, allow the center times to have distance at most
\begin{equation}\label{eq:geom-margin}
 \frac{1}{10J}+rD_0^{-\lambda_*/2}
\end{equation}
from their strips. When $D\le D_0^{\lambda_*}$, take the entire bounded time
domain for every index. Each ray meets $O(D)$ cubes per index by bounded speed.
If $m_Q$ denotes the available mass at $Q$, then
$$
\sum_Q m_Q^2\le W_*\sum_Q m_Q\lesssim JD W_*^2
 \lesssim JD W_*\le B\delta^\beta W_*,
 \quad B=C J D_0^{\lambda_*(1+\beta)}
$$
with $C$ sufficiently large. This terminates the induction without assigning
further strips.

At every other node group the $\delta$-cubes by the half-open $\rho$-cubes $P$
containing their centers, preserving the index. For each index pair adjacent
intervals in each coordinate up to a side in $(1/2,1]$. There are boundedly many
top cubes per index. Choose $C_{\rm hit}$ sufficiently large in terms of the velocity
bound and the dimension. Then meeting a cube implies meeting its parent, since the
center displacement is $O(\ell({\rm parent}))$ and the ratio of the sides is at
most $1/2$. This also applies to the first grouping for large $D$.

We use induction at all levels of this tree from $\rho$ upwards, before making
any choices of directions or marked sets. The other uses of induction are at
prescribed angular widths. To describe them let $M_{Q_l,\theta_u}$ be the mass
meeting a cube of side $l$ with slope in a cap $\theta_u$ of a fixed grid at
width $u$, using all directions still available for its strip. At each width use
caps of radius a small fixed multiple of $u$ with bounded overlap and centers
separated at scale $u$. A cap of radius $Cu$ can be covered by boundedly many
of these caps. For $\delta\le l\le u\le1$ we will use
\begin{equation}\label{eq:geom-caps}
 \sum_{Q_l,\theta_u} M_{Q_l,\theta_u}^2
 \lesssim B u^{2s-1}(l/u)^\beta W_*
\end{equation}
only when $u/l$ is smaller than $D$ by a fixed power. The sum in
\eqref{eq:geom-caps} includes the inherited strip index. If the child
is nonterminal we count only records whose sample times, after passage
to the new grid, satisfy \eqref{eq:geom-margin} at depth $r+1$.
For $u=1$ use the original chart at mesh $l$. We give the two multiplicity
estimates in the rescaling argument of \cite[\S5.3.1]{W4} since both
affect the exponent.

For each cap centered at $\omega$, partition $b_T$ by boxes of widths $u$ in
$b_T'$ and $u^2$ in $\wh\omega\cdot b_T$. For a nonempty box take a ray $T^0$
in the group and $z_b=z_{T^0}(0)$. Define
$$
 M\xi=(u\xi'+\omega\xi_n,\xi_n),\quad
 Y_x=u^{-2}M^\top(F_z(\omega)-F_{z_b}(\omega)),\quad Y_t=t .
$$
The phase $u^{-2}(\varphi(z,M\xi)-\varphi(z_b,M\xi))$ in $Y$ has ray parameters
$$
 \widetilde\omega_T=(\omega_T-\omega)/u,\quad
 \widetilde b_T=u^{-2}M^\top(b_T-F_{z_b}(\omega_T)).
$$
These formulas follow by differentiating in $\xi$. By Lemma~\ref{lem:charts}
the phase stays in the normalized family. The parameters become $Ru^2,\la u^2$,
so their ratio is unchanged and $u/l\le uD\le \sqrt{Ru^2}$, with $R,\la$ here
the parameters at the current node. Homogeneity gives
$\wh\omega^\top\partial_\omega F_z(\omega)=0$, whence
\begin{equation}\label{eq:geom-taylor}
 |F_z(\omega')-F_z(\omega)|\lesssim|\omega'-\omega|,\quad
 |\wh\omega\cdot(F_z(\omega')-F_z(\omega))|\lesssim|\omega'-\omega|^2 .
\end{equation}
Comparing with $F_{z_b}(\omega_{T^0})=b_{T^0}$ gives $|\widetilde b_T|\lesssim1$.

Use weights $C^{-1}u^{-N}a_T$ in this group. A test of width $v\ge l/u$
centered at $(\zeta,\widetilde b)$ in the new variables pulls back to a test
of width $O(uv)$ centered at
$$
 \alpha_0=\omega+u\zeta,\quad b_0=F_{z_b}(\alpha_0)+u^2M^{-\top}\widetilde b .
$$
Indeed the transverse bounds follow from \eqref{eq:geom-taylor}, and
$$
 \wh\alpha_0\cdot(b_T-b_0)
 =\wh\alpha_0\cdot(F_{z_b}(\omega_T)-F_{z_b}(\alpha_0))
   +u^2\wh\zeta\cdot(\widetilde b_T-\widetilde b)=O((uv)^2).
$$
One can first recenter a nonempty test at a slope in the test. Changing the
slope by $O(v)$ changes the short coordinate of a displacement with transverse
part $O(v)$ by $O(v^2)$. The same observation at width $uv$ allows subdivision
of any fixed enlargement into boundedly many tests of width $uv\ge\delta$.
The whole group has mass $O(u^N)$ before normalization by the width $u$ test.
Thus one fixed divisor $C$ suffices for both density and total mass.

For a fixed $Q_l$ and cap, map the points $z_T(t_{Q_l})$ of the incident rays.
By \eqref{eq:geom-taylor}, their parameters $b_T$ are within $O(u+l)$ transversely
and $O(u^2+l)$ in the short coordinate of $F_{z_{Q_l}}(\omega)$. Hence there
are $O(1+l/u^2)$ boxes. Within each box the images have transverse diameter
$O(l/u)$ and short diameter $O(\min(1,l/u^2))$, using boundedness of the new
rays as well. At mesh $l/u$ the number of pairs of a box and a new cube is
at most
$$
 C(1+l/u^2)\left(1+\frac{\min(1,l/u^2)}{l/u}\right)\lesssim u^{-1}.
$$
Each image ray meets the cube containing its image point by bounded speed.
Conversely, a new cube in one box meets $O(u^{-1})$ original time intervals.
Within each such interval the time difference is $O(l)$ and
$\|u^2M^{-\top}\|\lesssim u$, so the differences of $F_z(\omega)$ are $O(l)$.
The inverse bound in $x$ gives only boundedly many original spatial cubes.
Cauchy--Schwarz in the forward count, then the reverse count, and induction
give \eqref{eq:geom-caps}. In fact the two counts cost $u^{-2}$, undoing the
normalization in the square costs $O(u^{2N})$ and the sum of normalized masses
is $O(u^{-N}W_*)$. Their product gives $u^{N-2}=u^{2s-1}$.

The grids, boxes and charts for these bounds are fixed in advance. Each coarser
problem inherits the unavailable pairs. We take the union of its assignments
with those of all the other coarser problems before proceeding. Any further
assignment decreases the masses in all these estimates. The list of widths,
the time shifts used in \eqref{eq:geom-caps} and the depth of the resulting
induction will be checked at the end of the proof. For each mesh we
fix a product grid in an enlarged region. We keep each required sample
with its inherited index, even if its time crosses a strip boundary.
Only a terminal child uses the full time interval for every index.

\subsection{Marked cubes and the dense part}

In each tree perform the exclusions of Section~\ref{sec:slices} at every node.
Keep the lists and their masses $M_P$ fixed throughout the tests on marked sets,
even when additional strips are assigned. For this application fix small positive
$\alpha,\gamma,\xi_0$ with $2\gamma<c_0$, take $\kappa$ a sufficiently small
constant times $D^{-1/2-\gamma}$ rounded down dyadically and use
$0<a<\gamma/3$ in Proposition~\ref{prop:slice}. We modify the decomposition
in \cite[\S5.1]{W4} by including a factor $D^{s\alpha}$ in the counting threshold
and estimating the mass at the first segment where the path bound with $L=1$
may fail for the intended length.

Let $X$ consist of $\mathcal N$ marked $\rho$-cube records. In each tree, work
from the leaves upwards. If the number $n_U$ of remaining marked leaves in $U$
satisfies
\begin{equation}\label{eq:geom-stop}
 n_U>D^{s\alpha}H^{s+1},\quad H=\ell(U)/\rho,
\end{equation}
take all these leaves as $X_U$ and remove them. These sets are disjoint.
Since $n_U\le H^N$, necessarily $H>D^\alpha$. Every strict descendant $P$ of
$U$ contains at most $D^{s\alpha}(\ell(P)/\rho)^{s+1}$ members of $X_U$, by the
test already performed there. For $P=U$ the same bound holds up to a dimensional
constant by summing over the children. The leaves left over in any ball of radius
$H\rho$, $1\le H\le D'$, number at most $C D^{s\alpha}H^{s+1}$ per strip. Indeed
the ball meets boundedly many cubes of comparable side, or we use all top cubes
when the radius exceeds their side. This is \eqref{eq:sp-balls} at $D'$ with
$\alpha'=2s\alpha$ since $k<1/5$.

We show for each selected $U$ that
\begin{equation}\label{eq:geom-one-dense}
 \sum_{V\in X_U}M_V
 \lesssim \LL D^{s\alpha/4+O_s(\gamma+\xi_0/\gamma)}H^{1/2}M_U .
\end{equation}
Number the depths from zero at the top, with $j_0$ the depth of $U$ and $j_1$
the depth of the leaves. Thus $H=2^{j_1-j_0}$ and $j_1\le T_0=\log_2 D$.
For $V\in X_U$ of positive mass write $P_i$ for its ancestor at depth $i$.
Starting at $j=j_1$, stop if $j-j_0\le4\gamma T_0$. Otherwise let
$$
 u=\max(j_0,\lceil j/2-\gamma T_0\rceil),\quad
 v=\min\arg\max_{u\le i\le j}2^{ci}M_{P_i}.
$$
If $v\le j-\gamma T_0$, record $[v,j]$, replace $j$ by $v$ and repeat.
The maximality at $v$ gives \eqref{eq:slice-path} with $L=1$ on $[v,j]$.
If $v>j-\gamma T_0$, stop and keep $u,v,j$ for a separate estimate on $[u,v]$.
There are $O(1/\gamma)$ recorded segments. Grouping the leaves according to their
depth sequences and the way they stop costs only $\LL$.

For both types of segment the freezing error divided by the final side is at most
$$
 C D^{-c_0}2^{j-2u}\lesssim D^{2\gamma-c_0}
$$
by \eqref{eq:slice-freezing}. Their side ratios are at most
$2^{j-u}\le D^{1/2+\gamma}$. A recorded segment has length at least $\gamma T_0$.
In the separate estimate, $v-u>3\gamma T_0$ if $u=j_0$, and otherwise
$v-u>j/2-1\ge 2\gamma T_0-1$. Thus all these segments are admissible for
\eqref{eq:slice}.

Fix a group and a stopping cube $P_j$, and write $T_1=2^{j_1-j}$. Iteration of
\eqref{eq:slice} over the recorded segments below $P_j$ gives
$$
 \sum_{\substack{V\subseteq P_j\\ V\ {\rm in\ the\ group}}}M_V^{4/3}
 \lesssim D^{O_s(\xi_0/\gamma)} T_1^{-c/3}M_{P_j}^{4/3}.
$$
Indeed, at each step sum over distinct end cubes below each initial cube and
then sum over the initial cubes. The side ratios multiply to $T_1$. The empty
sequence gives the same bound with $T_1=1$. By H\"older and the descendant count,
$$
 \sum_{\substack{V\subseteq P_j\\ V\ {\rm in\ the\ group}}}M_V
 \lesssim D^{s\alpha/4+O_s(\xi_0/\gamma)}
 T_1^{(s+1-c)/4}M_{P_j}
 =D^{s\alpha/4+O_s(\xi_0/\gamma)}T_1^{1/2}M_{P_j}.
$$

If $j-j_0\le4\gamma T_0$, then
$$
 \sum_{P_j\subseteq U}M_{P_j}\lesssim 2^{j-j_0}M_U
 \le D^{2\gamma}2^{(j-j_0)/2}M_U,
$$
since each inherited ray meets boundedly many cubes per time interval.
In the other case, for each $P_u$ group the distinct cubes $P_v$ by
$$
 L\le 2^{c(v-u)}M_{P_v}/M_{P_u}<2L,\quad L\ge1\ \text{dyadic}.
$$
There are $O(1+\log D)$ possibilities by inheritance. The maximality defining
$v$ gives \eqref{eq:slice-path} with $2L$ on $[u,v]$. For each group,
$$
 \begin{aligned}
 \sum_{P_v}M_{P_v}
 &\le (L2^{-c(v-u)}M_{P_u})^{-1/3}\sum_{P_v}M_{P_v}^{4/3}\\
 &\lesssim (L2^{-c(v-u)}M_{P_u})^{-1/3}
 D^{\xi_0}2^{-c(v-u)/3}L^{1/3}M_{P_u}^{4/3}
 = D^{\xi_0}M_{P_u}.
 \end{aligned}
$$
Summing in $L$ and counting cubes met by one ray on the segments $[j_0,u]$
and $[v,j]$ gives
$$
 \sum_{P_j\ {\rm in\ the\ group}}M_{P_j}
 \lesssim \LL D^{\xi_0}2^{u-j_0+j-v}M_U
 \lesssim \LL D^{\xi_0}2^{(j-j_0)/2}M_U .
$$
For $u=j_0$ use $j-v<\gamma T_0<(j-j_0)/4$. Otherwise use
$u\le j/2-\gamma T_0+1$ and $j_0\ge0$. In both cases multiplication by
$T_1^{1/2}$ and summation over the depth sequences give \eqref{eq:geom-one-dense}.

For fixed $H$ there are at most $\mathcal N D^{-s\alpha}H^{-s-1}$ selected
cubes. Also $\sum_U M_U^2\le B(H\rho)^\beta W_*$ at this level by the coarser
assignment, since the tree lists are subfamilies. By Cauchy--Schwarz,
$$
 \sum_{U:\ell(U)=H\rho}\sum_{V\in X_U}M_V
 \lesssim \LL (B\mathcal N\rho^\beta W_*)^{1/2}
 D^{-s\alpha/4+O_s(\gamma+\xi_0/\gamma)}H^{-\sigma/2}.
$$
Choose $\gamma$ sufficiently small in terms of $s,\alpha,c_0$ and $\xi_0$
sufficiently small in terms of $s,\gamma,\alpha$ so that the exponent of $D$
is at most $-s\alpha/8$. Sum over $H$. At each of these leaves exclude every
direction removed on its path, covering the deleted boxes by the corresponding
bands at the leaf center. By \eqref{eq:path-exclusions} the numbers obey the
stated path bounds. If the list was declared negligible, the mass remaining
after these exclusions is at most $D^{-B_0}W_*$. For $B_0>4(N+1)$ the total
error $\mathcal N D^{-B_0}W_*$ is absorbed in the preceding bound after summing
in $H$, since $\mathcal N\lesssim JD^N$, $J\le D$ and $W_*\lesssim1$.

\subsection{A single choice for all cubes}

Apply Proposition~\ref{prop:sparse} once to the remaining marked sets for all
indices. We use inverse mesh $D'$, band exponent $k/(1-k)$ and count exponent
$g$, so that $(D')^{-k/(1-k)}=h$ and $(D')^g\le D^g$. The density and the
chart bounds persist at $D'$. We check the time separation and the upper bound
on $J$ below. Take $b_*>0$ smaller than half of every cap exponent in this
application and in the geometric trees. Combining the two parts, we can assign
strips and exclude at each $P$ at most $\LL D^g$ bands of width $Ch$ about
linear $(s+2)$-planes in the directions $g_{z_P}$, and at most
$\LL D^{-b_*}u^{-c}$ slope caps of radius $Cu$ at each dyadic width
$\delta\le u\le1$. If $b_P$ denotes the remaining mass meeting $P$, we have
\begin{equation}\label{eq:geom-test}
 \begin{aligned}
 \sum_{P\in X}b_P &\lesssim \LL J^{C_s}(\mathcal N W_*)^{1/2} Z,\\
 Z&= B^{1/2}\rho^{\beta/2}D^{-s\alpha/8}+(D')^{(-s+\eps_{\rm sp})/2}.
 \end{aligned}
\end{equation}
We need no direction exclusions on the unmarked records.

We give the selection argument of \cite[\S5.2]{W4}. For a nonnegative unit
vector $f$ in $\ell^2$ of the records, apply \eqref{eq:geom-test} separately
to the sets $X_j=\{P:2^{-j-1}<f_P\le2^{-j}\}$ down to $D^{-B_0}$ and take the
union of the choices. This costs at most an extra logarithm in the counts and
can only decrease each retained mass. Since
$$
 \sum_j 2^{-j}(\#X_j)^{1/2}
 \lesssim (1+\log D)^{1/2}\left(\sum_j2^{-2j}\#X_j\right)^{1/2}
 \lesssim (1+\log D)^{1/2},
$$
there is a choice with $\langle f,b\rangle\lesssim\LL J^{C_s}W_*^{1/2} Z$.
The smaller entries contribute $O(D^{-B_0}JD W_*)$ by counting incidences
along one ray. Each ray has been assigned at most $\LL$ additional strips.

The admissible choices with these enlarged counts give finitely many distinct
mass vectors, as both records and labels are finite. Let $a$ be a point of
least Euclidean norm in their convex hull. If $a\ne0$, use $f=a/\|a\|_2$.
The right derivative of the squared norm on the segment from $a$ to $b$
gives $\langle f,b\rangle\ge\|a\|_2$ for every choice. Thus a finite probability
distribution on choices representing $a$ satisfies, also for $a=0$,
$$
 \sum_P(\mathbb E b_P)^2
 \lesssim \LL J^{C_s}W_*
 \left(B\rho^\beta D^{-s\alpha/4}+(D')^{-s+\eps_{\rm sp}}\right).
$$
Here and below $C_s$ may increase. The square is outside the expectation.

Round each direction exclusion outwards to the union of the slope cells of
mesh $D^{-3}$ meeting it. The preceding bound persists, and a fixed enlargement
of the original caps and bands covers the rounded sets by the Lipschitz bound
on $g_{z_P}$. Assign deterministically every additional pair $(T,i)$ assigned
with probability at least $1/4$. This multiplies the per-ray bound by at most
four, by summing the probabilities over $i$. Take $C\log D$ independent draws
and use only the union of their direction exclusions. There are
$O(JD^{N+3d})$ pairs of a record and a slope cell. A pair excluded with
probability at least $1/4$ is missed with probability at most $(3/4)^{C\log D}$.
A union bound gives a realization covering all such pairs. Each remaining
incident label therefore survives a single random choice with probability
at least $1/2$ by the union bound for the two types of exclusion. Its weight
contributes at least half its value to the expectation. The resulting mass
at each $P$ is at most $2\mathbb E b_P$.

At most $O(h^{-N})$ fine cubes have a given parent. For the mass outside the
rounded exclusions the square sum on the fine cubes, divided by
$B\delta^\beta W_*$, is consequently bounded by
\begin{equation}\label{eq:geom-outside}
 C\LL J^{C_s}
 \left(D^{(N+\beta)k-s\alpha/4}
       +D^{(N+s)k-\sigma+(1-k)\eps_{\rm sp}}\right).
\end{equation}
To restore the caps, cover them at each width by prescribed grid caps and
remove repetitions. Cauchy--Schwarz at each fine cube and \eqref{eq:geom-caps}
at $l=\delta$ give the relative bound at that width
$$
 C\LL D^{-b_*}u^{-c}u^{2s-1-\beta}=C\LL D^{-b_*}u^\sigma.
$$
Summation over widths costs at most logarithms. A width with even one excluded
cap must satisfy $u\le\LL D^{-b_*/c}$. In these estimates only strip assignments
are retained when taking the masses in \eqref{eq:geom-caps}.

\subsection{Sections of the velocity surface}

Number the bands separately at each $P$ and fix one index. The plane $L_P$
may vary with $P$. At a fine cube $Q$ assigned to $P$ let $b_Q$ be the mass
of rays meeting $Q$, available after the strip assignments, for which
$$
 \dist((v_{z_P}(\omega_T),1),L_P)\le Ch .
$$
This includes the rounded band after a fixed enlargement since
$|G_{z_P}|\sim1$. Take $b_Q=0$ if the index is absent. The parameters $A$ and $G$ below
are local to the estimates for these bands. In particular $A$ is independent of the angular magnification of the phase.
Write
$$
 A=D^{e_0},\quad G=D^e,\quad w=G^{-1},\quad
 0<e_0\ll e\sigma,\quad e\ll k\sigma .
$$
We shall prove
\begin{equation}\label{eq:geom-band}
 \sum_Q b_Q^2\lesssim
 \LL B\delta^\beta W_*
 \left(A^{-1-\sigma}+A^C w^\sigma+(AG)^C h^\sigma\right).
\end{equation}
The exponents $C$ here and in the proof of this estimate depend only on
dimension and the fixed orders of differentiation. We adapt the velocity
averaging argument in \cite[\S\S5.3.2--5.3.3]{W4}. For general signs the
sections need not have a definite second fundamental form. We separate the
directions near the normal of each section before applying the averaging estimate.

Freeze at $z_P$ and use the spatial covector slope $\zeta'/\zeta_n=\vartheta$
of Lemma~\ref{lem:charts}. Suppressing the subscript on $h_{z_P}$ by denoting
this function by $H_P$, write the velocity as
$$
 V(q)=(q,f(q)),\quad q=-\nabla H_P(\vartheta),\quad
 f(q)=-H_P(\vartheta)+\vartheta\cdot\nabla H_P(\vartheta).
$$
Then $\nabla f=-\vartheta$ and $f''=(H_P'')^{-1}$. The change from the original
slope to $q$ is uniformly bi-Lipschitz. On a slightly enlarged convex patch
$f''$ differs from a fixed symmetric invertible $H_0$ by less than one tenth
of its least singular value. We may use boundedly many such patches with
fixed margins. There is an $s$-dimensional subspace on which $H_0$ is uniformly
positive definite since $m\ge s$. We use the dimension of this positive subspace to find one
nonzero curvature on each regular section. Freezing the ray through $x_T(t_P)$ on $|t-t_P|\le C\rho$
costs $O(D^{-c_0}\rho^2)=o(\delta)$ by the proof of \eqref{eq:slice-freezing}.

Choose orthonormal rows $(L,b,a)$ spanning $L_P^\perp$, where $b,a$ are each
one column. Then the band condition is
$$
 |Lq+b f(q)+a|\le Ch .
$$
For a nonempty band the spatial matrix $B_x=(L,b)$ has least row singular
value bounded below. Indeed for a unit row $\gamma$,
$1=|\gamma B_x|^2+|\gamma a|^2$ and at one point of the band
$|\gamma a|\lesssim|\gamma B_x|+h$. Rotate the rows so that only the first
entry of $b$ can be nonzero. The last $s-2$ spatial rows have a uniform
lower singular value bound. Their equations therefore determine the
orthogonal projection of $q$ onto their row span up to $O(h)$. Use an
orthonormal basis of this span for the coordinates $q_0$ and write $E$
for its orthogonal complement. Moving $q_0$ to its exact solution
$\bar q_0$ changes the first equation by $O(h)$ since $\nabla f$ is
bounded. The remaining coordinate $q_1$ lies in the $(s+1)$-space $E$
and satisfies
$$
 |\ell(q_1)|\lesssim h,\quad
 \ell(q_1)=l\cdot q_1+b_1 f(\bar q_0,q_1)+a_0,\quad |l|+|b_1|\gtrsim1 .
$$
For the last inequality subtract the projection of the first spatial row
onto the span of the other spatial rows. When $s=2$ there are no coordinates
$q_0$ to fix.

If $|b_1|$ is sufficiently small the gradient of $\ell$ is bounded below.
Otherwise $\pi_E H_0|_E$ has at least three singular values bounded below by
the least singular value of $H_0$. In fact
$$
 \dim(E\cap H_0^{-1}E)\ge2(s+1)-(2s-1)=3,
$$
and on this intersection $|\pi_E H_0 v|=|H_0 v|$. Take three corresponding
orthogonal eigenvectors of the compression and let $E_3$ be their span.
Among points where $|\nabla\ell|\le2/A$, fix the other $s-2$ coordinates
of $E$ in a cube of side $A^{-1}$. The $E_3$ components then differ by
$O(A^{-1})$. To see this, integrate the Hessian between two such points
and project the gradient difference onto $E_3$. The matrix acting on the
$E_3$ difference is within $|b_1|$ times the above perturbation of
$b_1\pi_{E_3}H_0|_{E_3}$, and the contribution of the other coordinates
is $O(A^{-1})$. The inverse is uniformly bounded. Thus this part of the band,
including the original $O(h)$ error in $q_0$, is covered by $O(A^{s-2})$
original slope caps of width $A^{-1}$. Cauchy--Schwarz and
\eqref{eq:geom-caps} with $l=\delta$ give a relative bound
$$
 C A^{s-2} A^{-(2s-1-\beta)}=C A^{-1-\sigma}.
$$

At the remaining points move $O(Ah)$ along the gradient direction to the
exact level set $\ell=0$. This is possible by the second derivative bound
and $A^2h=o(1)$, which keep the directional derivative at least $1/A$
along the required segment. The resulting velocities lie in
$\Pi=\{X:B_xX+a=0\}$, an affine $(s+1)$-plane, and form locally a smooth
$s$-dimensional hypersurface of $\Pi$. Its tangent space pulled back to $q$
has dimension $s$ in $\R^{2s-1}$, so it meets the positive $s$-space above
in a nonzero direction. For a unit vector $u$ in the intersection and a
curve $q(\tau)$ on the section with $q'(0)=u$,
$$
 (-\nabla f,1)\cdot\left.\frac{\mathrm d^2}{\mathrm d\tau^2}
 V(q(\tau))\right|_{\tau=0}=u^\top f''u\gtrsim1 .
$$
The restriction of this covector to $\ker B_x$ annihilates the tangent
space of the section and is nonzero by this identity. Its norm and $|DV u|$
are bounded above. Hence the section has a normal curvature bounded away
from zero.

Project velocities orthogonally onto $\ker B_x$, which identifies $\Pi$
isometrically with this space. After rotations within it, assign the corrected
velocities to $O(A^C)$ graphs
$$
 v(\theta)=(\theta,F(\theta)),\quad \theta\in\R^s,\quad
 |\nabla F|\le1,\quad |\partial_{11} F|\gtrsim1 .
$$
Indeed a partial derivative of $\ell$ has size at least $1/(C A)$ at a
corrected point. Solving for this coordinate on a ball of radius $A^{-C}$
gives bounds $O(A^C)$ for every required fixed order of differentiation,
by implicit differentiation. Projection onto the tangent space at the center
is invertible on the parametrized surface there, with inverse bounded since
$|DV u|\ge |u|$. Use the curved direction as first axis and decrease the
radius by a further fixed power of $A$ to preserve the displayed inequalities
on an enlarged disk. A mesh of sufficiently small side $A^{-C}$ in the bounded
parameter domain gives the asserted count with room for these enlargements.
Choose only one correction and graph per participating label in each parent.

For a unit vector $\nu\in S^s$ consider on one graph the condition
\begin{equation}\label{eq:geom-normal}
 \min_\pm |N_v(\theta)\pm\nu|\le10w,\quad
 N_v(\theta)=\frac{(-\nabla F(\theta),1)}{(1+|\nabla F(\theta)|^2)^{1/2}}.
\end{equation}
Its original slopes are covered by $O(A^C w^{-(s-1)})$ grid caps of width $w$.
Indeed $|\nu_{s+1}|\gtrsim1$ whenever the set is nonempty, so $\partial_1F$
ranges over an interval of length $O(w)$. In any $w$-cube for the other
$s-1$ coordinates the variation in $\theta_1$ is then $O(A^C w)$, by
monotonicity and the bounds for the mixed derivatives. We can align the
other coordinates within the enlarged disk since $w\ll A^{-C}$ for the
fixed power needed here. The inverse Lipschitz bound for the original velocity
and $Ah=o(w)$ give the stated count.

\subsection{Fourier directions near the normals}

In each $P$ group the fine cubes into layers by the $\delta$-grid in the
$c$ coordinates $B_x x_Q+a t_Q$. Use the original rays for this grouping.
On $|t-t_P|\le C\rho$ their displacement in these coordinates is
$O(\rho h)+o(\delta)=O(\delta)$ by the band condition and the freezing error.
Each ray therefore participates in boundedly many layers. In a fixed layer
and graph use the orthogonal coordinates of $\ker B_x$ for the spatial
projection. Subtract the center of $P$ and divide space and time by $\rho$.
The lines with corrected velocity in these coordinates have the form
$$
 X=y_T+\tau v(\theta_T),\quad |\tau|\le C ,
$$
where $y_T$ is the normalized projected position of the original ray at $t_P$.
The error from the actual projected ray is $O(Ah)$ in these variables.
Include each available ray participating in this group once, and set
$$
 \mu=\sum_T a_T\delta_{(y_T,\theta_T)},\quad
 \mathcal T_\tau\mu=(y+\tau v(\theta))_\#\mu .
$$
Let $K$ be a nonnegative Schwartz function on $\R^{s+1}$ bounded below near zero
and with Fourier transform supported in the unit ball, obtained by squaring
the modulus of a suitable band limited function. Write
$K_l(X)=l^{-(s+1)}K(X/l)$ with $l=C A h$ for a sufficiently large constant.
Throughout an $O(h)$-ball about the projected space-time center of $Q$,
$K_l*\mathcal T_\tau\mu$ is at least a constant times $l^{-(s+1)}$ times
the contribution $b_{Q,{\rm graph}}$ to $b_Q$ in this group. The balls have
bounded overlap within a layer. Indeed the free projection, time and layer
coordinates together recover the original coordinates with bounded inverse
by the row bound for $B_x$. The ball volume is comparable to $h^{s+2}$, giving
\begin{equation}\label{eq:geom-layer}
 \sum_{Q\ {\rm in\ the\ layer}}b_{Q,{\rm graph}}^2
 \lesssim A^C h^s
 \int_{|\tau|\le C}\|K_l*\mathcal T_\tau\mu\|_2^2\dd\tau .
\end{equation}
Here $2(s+1)-(s+2)=s$. Combining the graphs by Cauchy--Schwarz costs
another factor $O(A^C)$.

Partition the Fourier directions in $S^s$ into disjoint sectors of diameter
at most $w$ with centers $\nu$ separated at scale $w$. For each sector split
$\mu=\mu_{\nu,0}+\mu_{\nu,1}$ according as \eqref{eq:geom-normal} holds or fails.
This splitting is independent of the radial frequency. Apply Plancherel to
\eqref{eq:geom-layer} and bound each squared Fourier transform in its sector
by twice the sum of the squares for the two parts.

For $\mu_{\nu,0}$ discard the sector restriction. Cover the bounded time interval
by intervals of length $h$ about times $\tau_j$ obtained from the original
$\delta$-grid centers, including an extra interval at each endpoint if
needed. The bounds on the rays and their corrections hold on this fixed
enlargement. Each sample keeps the index of its parent. Group the rays by
their actual normalized projected
positions at $\tau_j$ in spatial $h$-cubes indexed by $m\in\Z^{s+1}$, with
masses $m_{j,m}$. For $X$ in cube $m'$ and $\tau$ in the corresponding time
interval, the convolution is bounded by
$$
 C_M\sum_m l^{-(s+1)}(1+h|m-m'|/l)^{-M}m_{j,m},
$$
since the velocity is bounded and the correction costs $O(l)$.
The kernel has $\ell^1$ norm $O(h^{-(s+1)})$ for $M>s+1$ since $l\ge h$.
Discrete Young's inequality gives
$$
 h^s\int_{|\tau|\le C}\|K_l*\mathcal T_\tau\mu_{\nu,0}\|_2^2\dd\tau
 \lesssim \sum_{j,m}m_{j,m}^2,
$$
using $h^s h^{s+2} h^{-2(s+1)}=1$.

Within this layer the actual normal coordinates at each sampled time differ
by $O(\delta)$, so each $m_{j,m}$ splits among boundedly many original
$\delta$-cubes. Split also by the prescribed slope caps of width $w$, assigning
each ray to one such cap. By \eqref{eq:geom-normal} and the covering estimate
following it, Cauchy--Schwarz in these pieces costs $O(A^C w^{-(s-1)})$.
Conversely, fix an original cube, cap and strip index. Each contributing
parent lies within $O(\rho)$ of that cube by bounded speed, so there are
boundedly many parents. In each parent a label occurs in boundedly many layers
and just one graph. Its graph normal is within $10w$ of at most boundedly many
of the signed sector centers. Thus the sum of all portions assigned to the
fixed record and cap is at most a constant times $M_{Q_\delta,\theta_w}$.
The sum of their squares is bounded by the square of this sum. After summing
over the groups and sectors, \eqref{eq:geom-caps} gives at most
$$
 C A^C w^{-(s-1)} B w^{2s-1}(\delta/w)^\beta W_*
 = C A^C w^\sigma B\delta^\beta W_* .
$$
In particular the number of Fourier sectors has not entered this bound.

\subsection{Averaging away from the normals}

Let $P_{L,\nu}$ denote Fourier restriction in $X$ to the sector at $\nu$
and $L/2<|\xi|\le L$, for dyadic $L>1$. Include $|\xi|\le1$ at $L=1$.
Only $L\le 1/h$ are needed by the support of $\wh K_l$ and the choice of $l$.
For $\mu_{\nu,1}$ divide $(y,\theta)$-space of dimension $N=2s+1$ into
half-open cubes $I$ of side $1/L$ and set $m_I=\mu_{\nu,1}(I)$. We prove
\begin{equation}\label{eq:geom-averaging}
 \int_{|\tau|\le C}\|P_{L,\nu}\mathcal T_\tau\mu_{\nu,1}\|_2^2\dd\tau
 \lesssim (AG)^C L^{2s}\sum_I m_I^2 .
\end{equation}

For nonzero $\xi$ in the sector let $\omega'=\xi/|\xi|$. On the selected
parameters the distance from $\omega'$ to either signed unit normal is at least
$9w$. Hence $|\nabla_\theta(\omega'\cdot v(\theta))|\gtrsim w$, since the
least singular value of $Dv$ is at least one. Choose a smooth cutoff
$\chi_\nu(\theta)$ equal to one on the selected parameters, supported on the
enlarged graph with this gradient bound for every $\omega'$ in the sector.
Use smooth functions of $|N_v\pm\nu|^2/w^2$, supported where both
distances are at least $8w$ and equal to one where both are at least $10w$,
together with a spatial cutoff
within the graph margin. The required derivatives are $O((AG)^C)$.
For fixed $\omega'$ cover the support by $O((AG)^C)$ convex boxes on each
of which one partial derivative of the height has constant sign and modulus
at least a constant times $w$. This follows by taking the box size a small
multiple of $w$ divided by a bound for the second derivatives, decreasing
it to respect the graph margin. Integration along lines in this coordinate
shows that every interval of length $r$ has height preimage in the support
of measure at most $C(AG)^C r$.

Choose $\psi\in C_c^\infty(\R)$ equal to one for $|\tau|\le C$, with fixed
compact support. For smooth densities $f(y,\theta)$ consider
$$
 S f(\tau,\xi)=
 \psi(\tau)\one_{\Omega_{L,\nu}}(\xi)
 \int e^{-i\xi\cdot(y+\tau v(\theta))}\chi_\nu(\theta)f(y,\theta)
 \dd y\dd\theta ,
$$
where $\Omega_{L,\nu}$ is the frequency set just defined.
After Fourier transformation in $y$ and expansion of the square, integration
in $\tau$ gives a kernel bounded by
$$
 C_M(1+|\xi\cdot(v(\theta)-v(\theta'))|)^{-M}.
$$
For $L>1$ the height estimate bounds each row and column integral over the
support by $C(AG)^C L^{-1}$, by summing on the ranges where the absolute
phase difference is at most one or comparable to $2^j$, $j\ge0$. For $L=1$
use bounded volume. Schur's test and Plancherel in $y$ now give
$$
 \|S f\|_2\lesssim (AG)^C L^{-1/2}\|f\|_2 .
$$
The same proof permits fixed powers of $\tau$ multiplying $\psi$, bounded
factors depending on $\xi/L$, and smooth factors in $\theta$ bounded by
$(AG)^C$ on the same support. In particular the time integrals for all
these bounds use the fixed compact cutoff.

To pass to the atomic measure, differentiate the adjoint acting on a test
function $F_1(\tau,\xi)$. Each derivative in $(y,\theta)$ either differentiates
the cutoff or contributes factors from $\xi$, $\tau$ and derivatives of $v$.
By the preceding bounds, for $|\alpha|\le N$,
$$
 \|\partial^\alpha S^*F_1\|_2
 \lesssim (AG)^C L^{|\alpha|-1/2}\|F_1\|_2 .
$$
On a unit cube the supremum of a smooth function is bounded by the sum of
the $L^2$ norms of its mixed derivatives of order at most one in each
coordinate. This follows by iterating
$|f(x)|\le\int_0^1(|f|+|f'|)$ and using Cauchy--Schwarz. Scaling each cube
$I$ to unit size and summing squares yields
$$
 \begin{aligned}
 \left(\sum_I\sup_I|S^*F_1|^2\right)^{1/2}
 &\lesssim L^{N/2}\sum_{\alpha\in\{0,1\}^N}
 L^{-|\alpha|}\|\partial^\alpha S^*F_1\|_2\\
 &\lesssim (AG)^C L^s\|F_1\|_2 .
 \end{aligned}
$$
For $F_1$ smooth and compactly supported, the adjoint integral defines
a continuous function. The finite sum over the atoms satisfies
$$
 \left|\int S^*F_1\dd\mu_{\nu,1}\right|
 \le \left(\sum_I m_I^2\right)^{1/2}
      \left(\sum_I\sup_I|S^*F_1|^2\right)^{1/2}.
$$
Thus no evaluation of an $L^2$ equivalence class at an atom is needed.
Since $\chi_\nu=1$ on the selected parameters and $\psi=1$ on the
required time interval, the estimate extends by density in the test
function. Duality and Plancherel give \eqref{eq:geom-averaging}.

Take $u=L^{-1}$ and $l_1=\rho u$, so $h\le u\le1$. In one parameter cube
the original slopes differ by $O(A^C u)$, by the inverse Lipschitz bound,
the correction of size $O(Ah)$ and the bounded derivative of the graph.
Indeed the corrected velocities lie in the same affine plane and their
free projections determine them isometrically. On $|t-t_P|\le C\rho$ the
actual free positions differ by $O(A^C\rho u)$ and the normal coordinates
by $O(\delta)$ within the layer. Hence the spatial diameter is $O(A^C l_1)$.
Take $\sim1/u$ distinct center times of the original $l_1$-grid in this
interval, retaining the strip index of $P$ even across a strip boundary.
At each time split $m_I$ by the original cubes containing the ray positions
and by the prescribed slope caps at width $u$. There are $O(A^C)$ choices.
Apply Cauchy--Schwarz, sum over these times and divide by their number.
For a fixed sector index this gives
$$
 \begin{aligned}
 \sum_{P,\,{\rm layer},\,{\rm graph},\,I}m_I^2
 &\lesssim A^C u\sum_{Q_{l_1},\theta_u}M_{Q_{l_1},\theta_u}^2\\
 &\lesssim A^C B u^{2s}\rho^\beta W_* .
 \end{aligned}
$$
For the first inequality, a given record and cap see only parents within
$O(\rho)$, and each contributing label occurs in boundedly many layers and
one graph, parameter cube and time for each such layer. Thus we can sum
the portions before squaring, as in the preceding subsection. The second
inequality uses \eqref{eq:geom-caps} at $l_1/u=\rho$.

The multiplier $\wh K_l$ is bounded. Combining \eqref{eq:geom-layer} and
\eqref{eq:geom-averaging} and summing over the $O(G^s)$ sectors costs at most
$$
 C(AG)^C B h^s L^{2s}u^{2s}\rho^\beta W_*
 = C(AG)^C h^\sigma B\delta^\beta W_*
$$
at each $L$. The logarithmic sum over $L$, the estimate near the normals
and the small gradient estimate prove \eqref{eq:geom-band}.

\subsection{Completion of the induction}

\begin{proof}[Proof of Theorem~\ref{thm:geometry}]
The square of the full mass after the strip assignments is bounded by three
times the sum of the squares for the directions outside the exclusions, the
caps and the bands. There are at most $\LL D^g$ band indices at each parent.
By Cauchy--Schwarz in the index and summation of \eqref{eq:geom-band} over
indices, the relative bound for all bands is
$$
 C\LL D^{2g}
 \left(D^{-(1+\sigma)e_0}+D^{Ce_0-e\sigma}
             +D^{C(e+e_0)-k\sigma}\right).
$$
We detail the order of the choices and the induction calls, following
\cite[\S5.4]{W4}.

With $\sigma,\lambda_*$ as above, take $\eps_{\rm sp}<\sigma/4$ and then
$\alpha>0$ so small that Proposition~\ref{prop:sparse} applies for
$\alpha'=2s\alpha$. Choose $\gamma,\xi_0,a$ as in the dense estimate, and
fix the block and cap exponents of Proposition~\ref{prop:slice} and the
common $b_*$ used in \eqref{eq:geom-test}. These choices precede $k,g$.
Take $k<1/5$ small enough for Proposition~\ref{prop:slice} at $k$ and
Proposition~\ref{prop:sparse} at $k/(1-k)$, and small enough to make both
exponents in \eqref{eq:geom-outside} negative. Fix $C_v'$ large enough
to dominate the powers of $A,G$ above, including the powers needed for
the graph margins. Taking $e$ small compared with $k\sigma/C_v'$, then
$e_0$ small compared with $e\sigma/C_v'$ and finally $g>0$ sufficiently
small gives a positive minimum $\chi$ of the six numbers
$$
 \begin{aligned}
 &s\alpha/4-(N+\beta)k,\quad \sigma-(N+s)k-(1-k)\eps_{\rm sp},\quad b_*,\\
 &(1+\sigma)e_0-2g,\quad e\sigma-C_v'e_0-2g,\quad
 k\sigma-C_v'(e+e_0)-2g .
 \end{aligned}
$$

At each nonterminal node we require the following coarser square sums.
\begin{enumerate}
\item Use the original chart at $\rho$ and every dyadic ancestor level.
\item Use \eqref{eq:geom-caps} at $l=\delta$ for $u=A^{-1},w$ and for all
possible dyadic cap widths $\delta\le u\le\LL D^{-b_*/c}$. We may enlarge
the last upper limit to $D^{-b_*/(2c)}$ for large $D$.
\item Use \eqref{eq:geom-caps} at $l=\rho u$ for $u=1/L$, $1\le L\le1/h$
dyadic. At $u=1$ this is included in the first family.
\end{enumerate}
All these grids can be fixed before the trees are pruned, independently
of the planes and the test sets. The graphs and layers were used only inside
a parent. Each sample in their estimates keeps that parent's strip index,
even if its time lies just outside the strip. The angular calls at $l=\rho u$ have
inverse mesh $D'$, even at the smallest widths. In the other angular calls
it is $uD$. Thus every new inverse mesh is at most $D^{1-\chi_0}$ for
$0<\chi_0<\min(k,e_0,e,b_*/c)/2$. The depth is at most
$1+\lceil\log\lambda_*/\log(1-\chi_0)\rceil$. Each ray enters boundedly
many problems per width or level, hence only $O(1+\log D)$ children at
any node. Taking unions of the strip assignments over this bounded depth
costs only a fixed power of $1+\log D_0$ per ray.

The normalized time coordinate does not change under the angular maps.
The displacement to the parent center and the additional sampling in its
time interval cost $O(\rho)$ in total. Passing to any nonterminal child
center costs at most $O(D_0^{-\lambda_*})$ more, also for the ancestor levels.
Since $\rho\le D_0^{-(1-k)\lambda_*}$, the total is
$o(D_0^{-\lambda_*/2})$ and fits in \eqref{eq:geom-margin} at the next
depth. For a terminal child there is no restriction relative to the strip.
We use fixed enlargements of the bounded time domain for these last centers.
The spatial bounds can likewise be fixed uniformly. If $|b_T|\le C_b$
at a node, the inverse spatial bound gives $|z_b|\lesssim 1+C_b$.
The angular derivatives of $F_{z_b}$ in \eqref{eq:geom-taylor} are
$O(1+C_b)$ by integration from the origin. Hence the next bound for
$|\widetilde b_T|$ is at most $C(1+C_b)$. Iterating this bound only to the
fixed depth gives a fixed spatial enlargement. In the original coordinates
each change of base point costs $O(R/\la)$, with the ratio unchanged by
angular rescaling. The changes of slope center are summable since each
nontrivial magnification is at least two. Thus the margins in
Lemma~\ref{lem:charts} suffice for large root scale.

Let $C_J\ge1$ dominate the exponents of $J$ in the relative estimates.
Choose any fixed $\eta>0$ so small that
$$
 \eta<\min\{\lambda_*/2,(1-k)\lambda_*\eta_{\rm sp},
                      \lambda_*\chi/(2C_J)\},
 \quad \sigma+\lambda_*(1+\beta)+\eta<\eps_g .
$$
At each nonterminal node $D'\ge D_0^{(1-k)\lambda_*}$, so
$J=\lceil D_0^\eta\rceil\le(D')^{\eta_{\rm sp}}$ and $J\le D$ for large
$D_0$. The margin for the $\rho$-centers is at most $1/(10J)+o(1/J)$,
so centers with indices differing by at least two have the required ordered
time separation of at least $1/(2J)$. This verifies all the strip conditions
in the sparse estimate.

Starting at the terminal nodes, the combined estimates at each nonterminal
node now give a square sum at most
$$
 C\LL J^{C_J}D^{-\chi}B\delta^\beta W_*\le B\delta^\beta W_* .
$$
Indeed $J^{C_J}\lesssim D^{\chi/2}$ and any fixed power of $1+\log D_0$
is absorbed uniformly since $D>D_0^{\lambda_*}$. At the root,
$B D_0^{-\beta}\lesssim D_0^{-s+\sigma+\lambda_*(1+\beta)+\eta}
\le D_0^{-s+\eps_g}$, as required in \eqref{eq:square}.
\end{proof}

\section{Local smoothing}\label{sec:proof}

\subsection{The critical estimate in dimension two}

When $n=2$ we have $s=m=1$, $b=B_\iota=0$ and $p_\iota=4$.
We first prove \eqref{eq:target} at $p=4$ for a fixed phase. We will interpolate
in all dimensions once the critical estimates in higher dimensions are available.

After a finite subdivision, choose two independent rows of $\phi_{z\xi}$ as the
spatial rows on each patch. This permutation preserves the space-time norm.
By \eqref{eq:rank} and \eqref{eq:curvature} the phase now satisfies the two
conditions of the local smoothing theorem in $2+1$ dimensions of
Gao, Liu, Miao and Xi \cite[Theorem~1.4 of the preprint]{GLMX}. A smooth cutoff
in the base point and direction, equal to one near the projected support, allows
us to extend the phase homogeneously to all nonzero frequencies. For
$0<\eps<1/4$ the cited theorem gives an $L^4$ bound for each fixed symbol in
$S^{-\eps}_{1,0}$ supported in this patch and vanishing at low frequencies.
Indeed, the input Sobolev order there is $-\eps+1/4-\sigma=0$ for
$\sigma=1/4-\eps$.

Suppose that $\Lambda^{-\mu-\eps}\|T_\Lambda\|_{L^4\to L^4}$ were unbounded
for symbols with the prescribed uniform bounds. On bounded frequency ranges
integration by parts in $\xi$ gives a uniform integrable kernel bound in the
input variable, and the outputs have fixed compact support. Thus we could
choose $\Lambda_j\to\infty$ along which this ratio tends to infinity, with
the supporting annuli disjoint even after fixed enlargements. Then
$$
 A(z,\xi)=\sum_j\Lambda_j^{-\mu-\eps}A_{\Lambda_j}(z,\xi)
 \in S^{-\eps}_{1,0}
$$
by the symbol bounds and disjointness. Let $P_j$ be a smooth frequency cutoff
equal to one on the $j$th annulus and supported in its enlargement. Its kernel
has uniformly bounded $L^1$ norm by dilation. The operator with symbol $A$
satisfies $T_A P_j=\Lambda_j^{-\mu-\eps}T_{\Lambda_j}$, contradicting
the fixed-symbol bound. This argument requires no uniformity in the phase.

\subsection{The ball estimate and the two changes of scale}

For the ball estimate assume $n\ge3$. We return to the wavelength coordinates
of Section~\ref{sec:packets} and take $s=\lfloor n/2\rfloor$, $d=n-1$ and
$N=n+1$. Write $m\ge b$ for the curvature counts, so that $m+b=d$ and
$m-b=\iota$. Set
$$
 p=p_\iota=2+\frac4{s+m},\quad q=2+\frac4m,\quad
 a_p=p/2-1,\quad A_p=da_p .
$$
The geometric estimates below depend on the parity of $n$. The exponent $q$
in Lemma~\ref{lem:weighted} depends on the larger curvature count, even when
the signs are mixed.

\begin{proposition}\label{prop:ball}
For every $\eps>0$ the operators in Section~\ref{sec:packets} satisfy
\begin{equation}\label{eq:ball}
 \int_{B_R}|Ug|^p
 \le C_{\rm ind} R^{A_p+\eps} W_R(g)^{p-2}\|g\|_2^2
 \quad (1\le R\le\la^{1/(1+\eps_0)}).
\end{equation}
The constant is uniform over the charts reached from the initial patches by the
changes of center and angle above. It can depend on $\eps,\eps_0,\upsilon$.
\end{proposition}

\begin{proof}
If the density vanishes the reconstruction vanishes. Otherwise normalize it to one
and use the active labels in \eqref{eq:active}. At bounded scales the estimate follows
by summing \eqref{eq:packet-decay} first using the pointwise coefficient bound and
then using Cauchy--Schwarz. More precisely, on any bounded range of radii the sum
of the decay factors is bounded uniformly in position. Thus the wave is bounded
both by a constant times $W_R(g)$ and by a constant times $\|g\|_2$.
We argue by induction using only radii at most $R/2$. The tails discarded below on
the active set can be bounded, before taking powers, by $\rd(R)\sqrt E$.
In fact, $E^{p/2}\lesssim R^{n(p/2-1)}E$ by \eqref{eq:active}, so even after
integration and a polynomial number of summations these errors are $\rd(R)E$.
For the original inactive labels the two bounds following \eqref{eq:active} give
$\rd(R)\min(1,\|g\|_2)^p\le\rd(R)\|g\|_2^2$ for the integrated error.
The $L^p$ triangle inequality for this tail costs at most a fixed factor. This also handles $E=0$.

Let $K$ be a dyadic number comparable to $R^\zeta$, where $\zeta>0$ is small.
Take consecutive strips of length $R/J$ in time, with $J=\lceil D_0^\eta\rceil$ and $D_0=\sqrt R$.
Write $I_i^{\rm time}$ for the corresponding intervals of length $1/J$ in
normalized time. Cover $[-2,2]$ by full grid intervals. We choose $\eta$ small
after $\zeta$, so that $K^2\ll D_0\ll R/J$ and both $K$ and $J$ are at most
$R^{1/4}$ for large $R$. We first record two consequences of the induction
hypothesis.

If $I_i$ is any subfamily of $\mathcal T$ used on the $i$th strip, then
\begin{equation}\label{eq:strip}
 \sum_i\int_{B_R\cap\{Z_t/R\in I_i^{\rm time}\}}|Ug_{I_i}|^p
 \lesssim C_{\rm ind} R^{A_p+\eps+C_n\delta_{\rm tr}}J^{-\eps}
                  \sum_i e(I_i)
\end{equation}
up to negligible tails. Cover a strip by balls of radius $S=2R/J$ with centers $Z_c$ on a spatial
net of mesh comparable to $R/J$ at its midpoint. Keep in each ball only the labels satisfying
$|v_T-\Phi_\xi(Z_c,\wh\omega_T)|\le C R/J$ for a sufficiently large constant $C$.
By the spatial inverse estimate each label occurs in boundedly many balls per
strip. The others have $d_T\gtrsim\sqrt R/J$ on the ball. Use
Lemma~\ref{lem:transfer} with $L=1$ and $J_0=J/2$.
By \eqref{eq:normal-coordinates} we have $\Phi_\xi(Z,e_n)=Z_x$ in the centered
chart. Thus \eqref{eq:rescale} with $\alpha=0$ and $L=1$ is translation by $-Z_c$.
Modulating the input gives the recentered operator, and the density cost
$J_0^{da_p}$ cancels $J_0^{-A_p}$. This proves \eqref{eq:strip} for large $R$.

For a subfamily $I$ in a single cap of width $c'/K$ the other consequence is
\begin{equation}\label{eq:capind}
 \int_{2B_R}|Ug_I|^p\lesssim C_{\rm ind}
 R^{C_n\delta_{\rm tr}} K^2(R/K^2)^{A_p+\eps}e(I).
\end{equation}
Use \eqref{eq:rescale} with $L=K$ and $S=R/K^2$. Write $M=M_{\alpha,K}$ for this
change at the cap center $\alpha$. Group the labels according to
the $S$-cube containing $M^\top v_T$. On the transformed cap the frequency
gradient of $\Phi(Z,M\xi)$ is $X+O(S)$ in the coordinates with $Z_c=0$.
Indeed, in the new variables the remainder after subtracting the linear term at
the central angle, together with its first derivatives, is $O(R/K^2)$ by
Taylor's formula. For the position discrepancy
$r_T=\Phi_\xi(Z,\wh\omega_T)-v_T$ and the new slope
$\theta_T=K(\omega_T-\alpha)$ we have
$$
 |(M^\top r_T)'|\le\sqrt S\,d_T(Z),\quad
 |\wh{\theta_T}\cdot M^\top r_T|
   =|\wh\omega_T\cdot r_T|\le d_T(Z).
$$
Hence for groups at distance greater than $CS$ from $X$, with $C$ large,
$d_T(Z)\gtrsim\sqrt S$. By \eqref{eq:packet-decay} only boundedly many
groups contribute up to negligible errors at each point. For a fixed group
its remaining output region has diameter
$O(S)$ since the time range is $O(S)$. Cover it by a bounded number of balls
of radius $S$ centered in the image and apply Lemma~\ref{lem:transfer} at their
preimages. The product of the volume and energy factors is $K^N K^{-d}=K^2$.
For each position group $I_\kappa$ the angular cutoff of the new operator
is one on its transformed windows, and $m_0$ in Lemma~\ref{lem:transfer}
supplies the original angular cutoff. At a given point only boundedly many
groups remain. Taking the $p$th power there costs a fixed factor, and summing
the bounds for the groups uses $\sum_\kappa e(I_\kappa)=e(I)$. This proves
\eqref{eq:capind}. In both changes of scale $S^{1+\eps_0}$ is bounded by
the new phase parameter.

\subsection{Assigning time strips to the packets}

Cover $B_R$ by balls $B$ of radius $K^2$ with centers $Z_B\in B_R$ separated at
scale $K^2$. Record $(B,i)$ once for each strip $i$ meeting $B$, so a ball
occurs at most twice. On each record we will integrate over the entire ball
using the data for its strip. For every $r=(B,i)$ form the set
$$
 \mathcal I_r=\{T\in\mathcal T:\ d_T(Z)\le R^{5\nu_1}
                           \text{ for some } Z\in 2B\},
 \quad 0<\nu_1<1/100 .
$$
Write $w(I)=\sum_{T\in I}w_T$. By \eqref{eq:packetdensity} and
\eqref{eq:active},
$$
 w_T\le1,\quad w(\mathcal T)=D_0^{-d}E\lesssim R^{N/2}.
$$
Use $b_T=v_T/R$ as the normalized ray parameter. On each strip assign
a set $I_i$ of labels to \eqref{eq:strip} and keep $U_i=\mathcal T\setminus I_i$ fixed throughout
that strip.

For even $n=2s\ge4$, give each ray the weight
$a_T=R^{-n}e_T=D_0^{-N}w_T$. Then \eqref{eq:packetdensity} implies
\eqref{eq:density} with $W_*=R^{-n}E\lesssim1$. Apply
Theorem~\ref{thm:geometry} with all pairs available on a fixed enlargement
of the observation region containing all the neighboring cubes used in
\eqref{eq:enlarged} below. For this single assignment set
$I_i=\{T:i\in\mathcal D_T\}$. We have $\sum_i e(I_i)\lesssim(1+\log R)^C E$.
We will use \eqref{eq:square} for the remaining labels in the estimate of
the transverse contribution.

For odd $n=2s+1$ we use a selection over all directions at once. Its purpose
is to find, for many of the packets incident to a given ball, a second ball
at a separated time through which they pass. This is the geometry of the
two-ends argument of Gan, He, Li and Wu \cite[\S5.2 and \S8]{GHLW}.
Here the second ball will be fixed for a whole family of labels before we
choose any pair of caps.

Start with $V=\mathcal T$. As long as $\max_r w(V\cap\mathcal I_r)\ge1$,
choose a record $r'_k=(B'_k,i'_k)$ attaining this maximum. Form the batch
$\mathcal B_k=V\cap\mathcal I_{r'_k}$ of weight $a_k=w(\mathcal B_k)$ and
remove it from $V$. The batches are disjoint and their weights are
nonincreasing. Assign every label of $\mathcal B_k$ to the strips
$|i-i'_k|\le2$, and leave the final set $V$ unassigned. Thus
$$
 I_i=\bigcup_{k:\,|i-i'_k|\le2}\mathcal B_k,\quad
 \sum_i e(I_i)\le5E.
$$
For $M_0\ge2$ let $\mathcal G_{M_0}$ be the union of the batches of weight
at least $M_0/2$. Then
\begin{equation}\label{eq:batch-mass}
 w(\mathcal I_r\setminus\mathcal G_{M_0})<M_0/2\quad\text{for every }r,
 \quad
 \#\{k:a_k\ge M_0/2\}\le\frac{2D_0^{-d}E}{M_0}.
\end{equation}
Indeed, just after these batches have been removed, the largest remaining
weight at a record is less than $M_0/2$, whether or not the selection continues.
The second bound follows by summing the weights of the disjoint batches.
In particular, any subset of $\mathcal I_r\cap U_i$ of weight at least
$M_0$ has weight at least $M_0/2$ in $\mathcal G_{M_0}$. For a label in
this intersection the strip of its selected record satisfies $|i-i'_k|\ge3$.

\subsection{Choice of caps and the narrow contribution}

In both cases apply \eqref{eq:strip} to the entire sum over $I_i$.
To estimate the remaining sum, partition the slope centers by a regular grid
of half-open cubes of side $c'/(\sqrt d\,K)$. The cap centers are separated
at scale $K^{-1}$ and the caps have diameter $c'/K$. Identify a cap $\tau$
with the labels whose slope centers belong to it, and write
$$
 F_{\tau,i}=Ug_{U_i\cap\tau},\quad
 \sum_{i,\tau}e(U_i\cap\tau)\lesssim JE .
$$
Order the caps on each record by their $L^p(B)$ norms. Take the first $L=\lceil C K^b\rceil$ as the
narrow part. If fewer caps occur we use them all. Denote the next largest norm by
$A(B,i)$ or set it to zero if there is no such cap.

At the center of the current chart choose coordinates in the spatial covector
slopes so that $h_z''$ is close to a fixed form positive on the first $m$ and
negative on the last $b$ coordinates. Given two central slopes in these coordinates
write their difference as $(\Delta_+,\Delta_-)$. When
$|\Delta_+|\ge C'(|\Delta_-|+K^{-1})$, with $C'$ sufficiently large, the two
corresponding caps satisfy
\begin{equation}\label{eq:transverse}
 |\Sigma_z(\omega_\sigma)\cdot G_z(\omega_\tau)|\gtrsim K^{-2}
\end{equation}
in either order. Here $\omega_\sigma,\omega_\tau$ range over the enlarged
caps containing the actual windows, and $z$ ranges over the fixed enlargement
of the observation region.
Indeed, in spatial covector slopes $\theta,\tilde\theta$ the pairing is
a radial factor comparable to one times
$$
 h_z(\theta)-h_z(\tilde\theta)-\nabla h_z(\tilde\theta)\cdot(\theta-\tilde\theta).
$$
Let $H_*$ be the fixed form in Lemma~\ref{lem:charts} and $\lambda_0$
its least singular value. For the actual slope difference $v=(v_+,v_-)$
in the two eigenspaces of signs $+$ and $-$ we have, all along the segment,
$$
 v^\top h_z''v\ge\lambda_0|v_+|^2-\|H_*\||v_-|^2
                         -(\lambda_0/10)|v|^2.
$$
The windows extend by $O(D_0^{-1})$ beyond their caps. The variation of
the slope map in the base is $O(R/\la)=o(K^{-2})$ when $2\zeta<\eps_0$.
Thus $|v-\Delta|\lesssim K^{-1}$ for $\Delta=(\Delta_+,\Delta_-)$.
By increasing $C'$ we ensure $|v_+|\gtrsim K^{-1}$ and
$(\|H_*\|+\lambda_0)|v_-|^2\le(\lambda_0/4)|v_+|^2$.
The integral Taylor remainder is therefore $\gtrsim K^{-2}$ in either order.
If there is no such pair, subdivision of the last $b$ coordinates into $K^{-1}$
cubes leaves only boundedly many cap centers in each cube by separation and
the lower Lipschitz bound. Thus the first $L+1$ caps contain a transverse pair
if $A(B,i)>0$. Indeed there are only $O(K^b)$ cubes, and $C$ in the definition of $L$ is
chosen after $C'$. For $b=0$ we use a single cube.

On each ball sum the narrow terms by the following estimate for any family
$\mathcal A$ of at most $L$ caps,
$$
 \int_B\left|\sum_{\tau\in\mathcal A} F_{\tau,i}\right|^p
 \lesssim L^{p-2}\sum_{\tau\in\mathcal A}
 \int_{2B_R}|F_{\tau,i}|^p(1+|Z-Z_B|/K^2)^{-10N}\dd Z+\rd(R)E^{p/2}.
$$
Use the polynomial approximation in the proof of \eqref{eq:freeze} with
$H=K$. Here $R^{\nu_1}B\subset 2B_R$ and
$K^4R^{2\nu_1}/\la\lesssim R^{-\nu_1}$ if $4\zeta+3\nu_1<1$. The frozen supports have
bounded overlap in the spatial covector slopes. Insert smooth projections onto these enlarged
angular sets with a compact radial cutoff. Their kernels are measures
of uniformly bounded total variation by dilation and shear in the spatial
frequency variables. The sum of these projections on separate inputs
has bounded $\ell^2(L^2)$ to $L^2$ norm and norm $O(L)$ from $\ell^\infty(L^\infty)$
to $L^\infty$. Interpolation gives the factor $L^{1-2/p}$ in norm from
$\ell^p(L^p)$ to $L^p$. For each fixed $\tau,i$ the wave is independent of the ball, and the sum
of the weights over all the balls in the strip is bounded. Thus the cost is at most
$C L^{p-2}\sum_{i,\tau}\int_{2B_R}|F_{\tau,i}|^p$ up to negligible tails.
Applying \eqref{eq:capind} and summing the energies gives a cost relative
to \eqref{eq:ball} of at most
\begin{equation}\label{eq:narrowcost}
 C J R^{C_n\delta_{\rm tr}} K^{b(p-2)+2-2A_p-2\eps}.
\end{equation}
The exponent before $-2\eps$ is $2-m(p-2)=2(s-m)/(s+m)\le0$.

\subsection{A transverse covering}

The triangle inequality bounds the remaining contribution by
$C K^{dp}\sum_{B,i} A(B,i)^p$. For each record $r=(B,i)$ with
$A(B,i)>0$ choose a transverse pair among the first $L+1$ caps.
Let $\sigma$ be the one for which $w(\mathcal I_r\cap U_i\cap\sigma)$ is
larger, breaking ties arbitrarily, and call the other cap $\tau$. Group the
records by $i,\tau,\sigma$ and the dyadic number $M_0$ satisfying
$$
 M_0\le w(\mathcal I_r\cap U_i\cap\sigma)<2M_0
$$
when the weight is at least two. Below this threshold we take $M_0=1$.
Since \eqref{eq:active} bounds the total weight by a fixed power of $R$,
there are $O(JK^{2d}\log(2R))$ groups.

Fix one group and let $Y$ be the union of its whole balls. The function
$F_{\tau,i}$ is the same on every record in the group. The mass in
\eqref{eq:localmass} for $U_i\cap\tau$ is at most $2M_0$ throughout $Y$
since incidence was tested on $2B$. Lemma~\ref{lem:weighted}, with the
original density $W_R(g)=1$, therefore gives
\begin{equation}\label{eq:largeq}
 \int_Y |F_{\tau,i}|^q\lesssim R^{1+b/m+\chi+C_n\nu_1} M_0^{2/m} E.
\end{equation}
For the $L^2$ estimate set
$$
 H=R^{(d-s)/2},\quad
 \ell=\begin{cases}1&\text{if }n=2s,\\2&\text{if }n=2s+1.\end{cases}
$$
We will show that
\begin{equation}\label{eq:smallq}
 \int_Y |F_{\tau,i}|^2
 \lesssim (KJ)^{C_n}R^{C_n\nu_1+\eps_g}
 R\min\{1,(H/M_0)^\ell\}E ,
\end{equation}
where $\eps_g$ is the loss in Theorem~\ref{thm:geometry} for even $n$
and is zero for odd $n$. By the fixed-time estimate in the proof of
\eqref{eq:packet-decay} and the synthesis bound, the integral is at most
$C R e(U_i\cap\tau)\le C RE$. This suffices for $M_0=1$.

Suppose $M_0\ge2$. We adapt the transverse covering of X.~Wang
\cite[Lemma~3.2 and \S3.3]{XW}, using \eqref{eq:transverse} in place of positive
curvature. Assign the balls in the group to the cubes $Q$ of a grid of side
$D_0$ containing their centers. Write $Z_Q=(X_Q,t_Q)$ for the center of $Q$,
$u_Q=t_Q/R$, and $Y_Q$ for the union of the balls assigned to $Q$.
In particular $Y_Q$ lies in a fixed enlargement $C Q$. Use the sets
$$
 \begin{aligned}
 \mathcal S_Q&=\{S\in U_i\cap\tau:
                 |R x_S(u_Q)-X_Q|\le C D_0 R^{6\nu_1}\},\\
 H_Q&=\bigcup_{r=(B,i):\,Z_B\in Q}
             (\mathcal I_r\cap U_i\cap\sigma\cap\mathcal G_{M_0}),
 \end{aligned}
$$
where the union is over the current group and $\mathcal G_{M_0}=\mathcal T$
for even $n$. Each $T\in H_Q$ is counted only once in this cube.
For $r=(B,i)$ with $Z_B\in Q$ and $S\in\mathcal I_r$ the two terms of $d_S$ give
$|\Phi_\xi(Z,\wh\omega_S)-v_S|\lesssim D_0R^{5\nu_1}$ at an incidence point
in $2B$. By the spatial inverse estimate and the speed bound in
Lemma~\ref{lem:charts}, its ray passes the spatial test defining $\mathcal S_Q$
at time $u_Q$. This applies both to the covering labels in $H_Q$ and to the
incident labels of $\tau$. Thus, with $F_Q=Ug_{\mathcal S_Q}$ and
$E_Q=e(\mathcal S_Q)$, \eqref{eq:packet-decay} gives
$$
 F_{\tau,i}=F_Q+O(\rd(R)\sqrt E)\quad\text{on }Y_Q .
$$

For $T\in H_Q$ take the slab $\mathcal L_{T,Q}$ given by
$$
 \left|\Phi(Z_Q,\wh\omega_T)-v_T\cdot\wh\omega_T+
 \partial_Z\Phi(Z_Q,\wh\omega_T)\cdot(Z-Z_Q)\right|
 \le C(K^2+R^{5\nu_1}).
$$
It contains every ball in $Y_Q$ to whose record $T$ is incident. Indeed,
Euler's identity bounds $|\Phi(Z,\wh\omega_T)-v_T\cdot\wh\omega_T|$
by $R^{5\nu_1}$ at the incidence point. The variation over $2B$ is
$O(K^2)$ and the linearization error over $C Q$ is $O(D_0^2/\la)$.
The definition of $M_0$ in even dimensions and \eqref{eq:batch-mass} in
odd dimensions now give
$$
 \tfrac12 M_0\one_{Y_Q}\le
 \sum_{T\in H_Q}w_T\one_{\mathcal L_{T,Q}\cap C Q}.
$$

We give the slab estimate for the present frequency windows, following
Gan, He, Li and Wu \cite[Lemma~3.17]{GHLW}. Let $\pi$ project orthogonally
onto the hyperplane perpendicular to
$\partial_Z\Phi(Z_Q,\wh\omega_T)=\Sigma_{Z_Q/R}(\omega_T)$.
The differential of $\xi\mapsto\pi\partial_Z\Phi(Z_Q,\xi)$ on the
input frequency windows of $F_Q$ has least singular value $\gtrsim K^{-2}$.
In fact the unprojected differential has a uniform lower bound, and on
its image the least singular value of $\pi$ is the absolute inner product
of the unit normals to the two hyperplanes. Both normals before normalization
have length comparable to one, so \eqref{eq:transverse} applies.

Split the input of $F_Q$ into pieces of angular width $c''K^{-2}$.
The projected differential is homogeneous of degree zero and varies by at most
$O(c''K^{-2}+D_0/\la)$ on each enlarged piece over $C Q$. Since
$D_0/\la=o(K^{-2})$, taking $c''$ sufficiently small and integrating
along a segment in the enlarged subcone gives
$$
 |\pi(\partial_Z\Phi(Z_Q,\xi)-\partial_Z\Phi(Z_Q,\tilde\xi))|
 \ge c_1K^{-2}|\xi-\tilde\xi|
$$
on each piece. On each parallel slice of the slab use a smooth cutoff to the
enlarged cube. After dilation by $D_0$, integrate by parts in the direction of
the projected difference at the cube center. For $\xi\ne\tilde\xi$ the
directional derivative is bounded below by
$(c_1/2)D_0K^{-2}|\xi-\tilde\xi|$ and the derivatives of positive order
are $O_j(D_0|\xi-\tilde\xi|)$. The Gram kernel is therefore bounded by
$$
 C_L K^{O(L)}D_0^n(1+D_0|\xi-\tilde\xi|)^{-L}.
$$
Schur's test with fixed $L>n$, integration across the thickness of the
slab and Cauchy--Schwarz over the pieces yield
$$
 \int_{\mathcal L_{T,Q}\cap C Q}|F_Q|^2
 \lesssim K^{C_n}R^{C_n\nu_1} E_Q ,
$$
where we used $\|g_{\mathcal S_Q}\|_2^2\le E_Q$.
Integrating the covering inequality against $|F_Q|^2$ and summing in $Q$ gives
\begin{equation}\label{eq:cover-sum}
 M_0\int_Y|F_{\tau,i}|^2
 \lesssim K^{C_n}R^{C_n\nu_1}\sum_Q E_Q\,w(H_Q)+\rd(R)E.
\end{equation}

\subsection{Counting the covering labels}

When $n=2s\ge4$, let $B_{Q,i}$ be the sum of $w_T$ over all $T\in U_i$
satisfying the spatial test in $\mathcal S_Q$, without the cap restriction.
Then $w(H_Q)\le B_{Q,i}$ and $E_Q\le D_0^d B_{Q,i}$. We have
\begin{equation}\label{eq:enlarged}
 \sum_{Q,i} B_{Q,i}^2
 \lesssim R^{C_n\nu_1}D_0^{N-s+\eps_g}\sum_{T\in\mathcal T} w_T .
\end{equation}
Here the sum is over cube and strip pairs carrying records. At such a cube
$\dist(u_Q,I_i^{\rm time})\lesssim D_0^{-1}+K^2/R<1/(10J)$.
In normalized coordinates cover the enlarged spatial test at this same
time by $O(R^{6n\nu_1})$ neighboring grid cubes of side $D_0^{-1}$.
By Cauchy--Schwarz the square of the enlarged mass costs this factor times
the sum of the squares of the neighboring masses. Each neighbor occurs at
most $O(R^{6n\nu_1})$ times per strip. Applying \eqref{eq:square} with
$a_T=D_0^{-N}w_T$ proves \eqref{eq:enlarged}. Hence
$$
 \sum_Q E_Q\,w(H_Q)\lesssim
 R^{C_n\nu_1}D_0^{N-s+\eps_g}E .
$$
Since $D_0^{N-s}=R H$, \eqref{eq:cover-sum} gives the second bound in
\eqref{eq:smallq} for even $n$.

Suppose now that $n=2s+1\ge3$. We write
$$
 \sum_Q E_Q\,w(H_Q)
 =\sum_{S\in U_i\cap\tau} e_S
 \sum_{k:\,a_k\ge M_0/2}
 \sum_{Q:\,S\in\mathcal S_Q} w(H_Q\cap\mathcal B_k).
$$
For each fixed $S$ and $k$ in this sum we will prove
\begin{equation}\label{eq:batch-count}
 \sum_{Q:\,S\in\mathcal S_Q} w(H_Q\cap\mathcal B_k)
 \lesssim (KJ)^{C_n}R^{C_n\nu_1}.
\end{equation}
This is a weighted form of the hairbrush count in
\cite[Lemma~5.4]{GHLW}. For mixed signs angular separation alone does
not imply the required transversality. We use the pairing
\eqref{eq:transverse} only for $S$ and the labels actually entering
$H_Q\cap\mathcal B_k$.

Write $z'=(x',t')=Z_{B'_k}/R$ for the normalized center of the ball
selected for this batch, and $z_S(u)=(x_S(u),u)$ for the normalized ray
of $S$. Consider a cube with $S\in\mathcal S_Q$ and a label
$T\in H_Q\cap\mathcal B_k$. Set
$$
 \theta=\omega_T,\quad u=u_Q,\quad \delta=D_0^{-1}R^{6\nu_1}.
$$
The current and selected strips differ in index by at least three.
Since $u$ and $t'$ lie within $O(D_0^{-1}+K^2/R)$ of their respective
strips, we have
$$
 |u-t'|\ge 2/J-O(D_0^{-1}+K^2/R)\gtrsim J^{-1}.
$$
We take $6\nu_1+\eta/2<1/2$, so $\delta=o(J^{-1})$.
At the incidence points for the selected ball and the current ball,
$|\Phi_\xi(Z,\wh\theta)-v_T|\lesssim D_0R^{5\nu_1}$. Moving from the
first point to $Rz'$ costs $O(K^2)$ in this bound. The second point is
within $O(D_0R^{6\nu_1})$ of $Rz_S(u)$ by the spatial test for $S$.
Dividing by $R$ gives
$$
 |F_{z'}(\theta)-v_T/R|+|F_{z_S(u)}(\theta)-v_T/R|\lesssim\delta .
$$
Thus the ray of $T$ is within $O(\delta)$ of both points at their respective
times. Its bounded speed gives
$|z_S(u)-z'|\lesssim |u-t'|+\delta\lesssim |u-t'|$.

With $S,z'$ fixed, define
$$
 \begin{aligned}
 P(\theta,u)&=F_{z_S(u)}(\theta)-F_{z'}(\theta),\\
 f(\theta,u)&=\varphi(z_S(u),\wh\theta)-\varphi(z',\wh\theta).
 \end{aligned}
$$
All the pairs under consideration satisfy $|P(\theta,u)|\lesssim\delta$.
The top $d$ rows of $P_\theta$ form the matrix $f_{\theta\theta}$, whose
least singular value is $\gtrsim |u-t'|$ by Lemma~\ref{lem:charts}(iii).
Homogeneity and $z_S'(u)=G_{z_S(u)}(\omega_S)$ give
$$
 \wh\theta^\top P_\theta=0,\quad
 \wh\theta^\top P_u=
 \Sigma_{z_S(u)}(\theta)\cdot G_{z_S(u)}(\omega_S).
$$
Adding the first $d$ rows of $DP$ with coefficients $\theta_j$ to its
last row, we obtain
$$
 \begin{aligned}
 |\det DP|
 &=|\det f_{\theta\theta}|\,
   |\Sigma_{z_S(u)}(\theta)\cdot G_{z_S(u)}(\omega_S)|\\
 &\gtrsim J^{-d}K^{-2}
 \end{aligned}
$$
by \eqref{eq:transverse}. The estimate is needed only at the pairs being
counted.

Let $\gamma=J^{-d}K^{-2}$. The phase and ray bounds in
Lemma~\ref{lem:charts} give $\|DP\|+\|D^2P\|\lesssim1$, so the least
singular value of $DP$ at each such pair is at least $c\gamma$.
Cover the bounded parameter domain by $O(\gamma^{-n})$ convex boxes
of diameter at most $c_0'\gamma$. In a box containing a pair $p_0$ we
have $\|DP-DP(p_0)\|\le c\gamma/2$ for sufficiently small $c_0'$.
Integrating on the segment from $p_1$ to $p_2$ and comparing with
$DP(p_0)(p_2-p_1)$ gives
$$
 |P(p_2)-P(p_1)|\ge(c\gamma/2)|p_2-p_1|
$$
in this box. The pairs in it therefore have diameter $O(\delta/\gamma)$.
Distinct slope centers and distinct grid times are each separated at scale
$D_0^{-1}$. The number of distinct pairs $(\theta,u)$ is at most
$$
 C\gamma^{-n}(1+D_0\delta/\gamma)^n
 \lesssim\gamma^{-2n}R^{6n\nu_1}.
$$

For fixed $u$ there are $O(R^{6n\nu_1})$ spatial cubes passing the test
for $S$. For fixed $\theta$ every label of this slope in the batch is
incident to $B'_k$. In the lattice coordinates
$(v_T'/D_0,\wh\theta\cdot v_T)$ its position differs from the corresponding
coordinates of $\Phi_\xi(Rz',\wh\theta)$ by at most
$C(R^{5\nu_1}+K^2/D_0)$ transversely and $C(R^{5\nu_1}+K^2)$ in the
short coordinate. Since $w_T\le1$, the total weight of these positions
is $O((1+K^2)^nR^{5n\nu_1})$. Consequently the bound for a fixed $S,k$
is at most
$$
 C\gamma^{-2n}R^{6n\nu_1}\cdot R^{6n\nu_1}\cdot (1+K^2)^nR^{5n\nu_1}.
$$
The three factors count the pairs $(\theta,u)$, the cubes at a given time
and the lattice positions at a given slope. Since $\gamma=J^{-d}K^{-2}$,
this gives \eqref{eq:batch-count}.

Using the number of batches in \eqref{eq:batch-mass}, we conclude from
\eqref{eq:cover-sum} that
$$
 \begin{aligned}
 \int_Y|F_{\tau,i}|^2
 &\lesssim (KJ)^{C_n}R^{C_n\nu_1}
          \frac{D_0^{-d}E^2}{M_0^2}+\rd(R)E\\
 &\lesssim (KJ)^{C_n}R^{C_n\nu_1}
          \frac{R^{N/2}}{M_0^2}E .
 \end{aligned}
$$
Here $M_0\le D_0^{-d}E\lesssim R^{N/2}$. One factor $M_0^{-1}$ comes
from the covering by slabs and the other from the number of batches.
The same power of the multiplicity occurs in the positive curvature
estimate of \cite[\S3.3]{XW}.
Since $R^{N/2}=RH^2$ for odd $n$, this completes \eqref{eq:smallq}.

\subsection{Interpolation and completion of the induction}

As in the odd-dimensional positive curvature argument of
\cite[\S3.4]{XW}, we combine the global $L^2$ estimate, the transverse
covering and refined decoupling. Here the exponent in \eqref{eq:largeq}
and the decay in $M_0$ in \eqref{eq:smallq} depend on different parameters.
Set $\theta=m/(s+m)$, so $p=2(1-\theta)+q\theta$. By H\"older's inequality
the factor multiplying $E$ in the bound for $\int_Y|F_{\tau,i}|^p$,
apart from the small losses, is
$$
 \left[R\min\{1,(H/M_0)^\ell\}\right]^{1-\theta}
 \left[R^{1+b/m}M_0^{2/m}\right]^\theta .
$$
It increases up to $M_0=H$ and is nonincreasing thereafter, since
$$
 2\theta/m-\ell(1-\theta)=\frac{2-\ell s}{s+m}\le0 .
$$
Equality holds for $n=3,4$. At $M_0=H$ the exponent of $R$ is
$$
 1+\frac{\theta}{m}(b+d-s)=\frac{2d}{s+m}=A_p.
$$
Since $A(B,i)\le\|F_{\tau,i}\|_{L^p(B)}$, bounded overlap within the
group allows us to sum the $p$th powers. Including the number of groups
and the initial triangle inequality, we get at most
$$
 C(KJ)^{C_n}\log(2R)\,R^{A_p+\chi+C_n\nu_1+\eps_g}E .
$$

Fix $\eps,\eps_0,\upsilon>0$. Choose $\chi,\nu_1,\zeta$ and, in even
dimensions, $\eps_g$ positive and small enough that
$$
 \begin{aligned}
 C_n(\zeta+\nu_1)+\chi+\eps_g&<\eps/2,\quad 2\zeta<\eps_0,\\
 4\zeta+3\nu_1&<1,\quad \nu_1<1/100,\quad \zeta<1/4 .
 \end{aligned}
$$
We use $C_n$ large enough to cover all the preceding losses. Next take
$\eta>0$ sufficiently small for Theorem~\ref{thm:geometry} in even
dimensions and so that in either parity
$$
 C_n\eta/2<\eps/4,\quad
 \eta/2<\min\{\zeta\eps/2,1/4\},\quad
 6\nu_1+\eta/2<1/2 .
$$
Finally choose $\delta_{\rm tr}>0$ with
$C_n\delta_{\rm tr}<\min\{\eta\eps/8,\zeta\eps/2\}$.
The contributions of \eqref{eq:strip} and \eqref{eq:narrowcost} relative
to the induction bound are at most
$$
 C(1+\log R)^C R^{C_n\delta_{\rm tr}}J^{-\eps}
 \quad\text{and}\quad
 C J R^{C_n\delta_{\rm tr}} K^{2-m(p-2)-2\eps},
$$
respectively. Both tend to zero even when $m=s$, while the transverse
bound is $O(R^{A_p+\eps}E)$ independently of $C_{\rm ind}$.
Increasing the starting radius and then $C_{\rm ind}$ proves
\eqref{eq:ball}.
\end{proof}

\subsection{From a ball to the original operator}

\begin{lemma}\label{lem:input}
Let $Q_0$ be real and homogeneous of degree one, with all required frequency derivatives
bounded by $C_j\Lambda$ on a fixed enlarged compact patch. If $a_0$ is a fixed
smooth cutoff inside this patch, then for any $\delta_1>0$ and
$u\in L^2\cap L^\infty$,
$$
 W_R(e^{iQ_0}a_0\wh u)^2
 \lesssim_{\delta_1} R^{n\delta_1}(1+\Lambda/R)^n\|u\|_\infty^2 .
$$
\end{lemma}
\begin{proof}
Using a smooth angular cutoff equal to one near the directions in
$\supp a_0$, extend $Q_0$ homogeneously to a convex slope neighborhood
of all relevant window centers. This preserves $e^{iQ_0}a_0$ and changes
the derivative bounds by fixed factors.
Fix a density test in \eqref{eq:packetdensity}. The kernels defining its
coefficients are centered at $v_T+\nabla Q_0(\wh\omega_T)$.
By the argument in \eqref{eq:translation}, their centers lie in one translate
of the test box enlarged by $C(1+\Lambda/R)$. If the center of the test lies
outside the chart we can use the center of a nonempty window in the test and
increase the widths by fixed factors. Enlarge the resulting box by $R^{\delta_1}$
and split $u$ into its parts inside and outside it. The inside part costs at most
the new volume times $\|u\|_\infty^2$ by the analysis bound and Plancherel.
In window coordinates the derivatives of the phase remaining after removal
of the central linear term are $O_j(\Lambda/R)$. At displacement $y$ from
the center, integration by parts bounds the coefficient kernel by
$$
 C_L D_0^{-d/2}
 \left(1+\frac{|y'|/D_0+|\wh\omega_T\cdot y|}{1+\Lambda/R}\right)^{-L}.
$$
Indeed the derivative of order $j$ of the modulating exponential is
$O_j((1+\Lambda/R)^j)$. Outside the enlarged box the ratio in the display
is at least a fixed positive multiple of $R^{\delta_1}$ because $R\rho\ge D_0$,
$R\rho^2\ge1$ and $\rho D_0\le R\rho^2$. The tail integral is bounded by
$C_L D_0^{d/2}(1+\Lambda/R)^n R^{-(L-n)\delta_1}$.
For the squared estimate with no polynomial upper restriction on $\Lambda/R$,
one can improve this last bound by integrating by parts in the full phase.
In fact, outside the box, write $L_y=|y'|/D_0+|\wh\omega_T\cdot y|$.
The gradient in the window coordinates has length at least $c L_y$, since
the remainder costs $O(\Lambda/R)$ and $L_y\gtrsim R^{\delta_1}(1+\Lambda/R)$.
All derivatives of order at least two cost $O_j(\Lambda/R)$.
For large $R$, each integration by parts now costs $O(L_y^{-1})$ and the
kernel is bounded by $C_L D_0^{-d/2}(1+L_y)^{-L}$. For bounded $R$ we use
a sufficiently large fixed enlargement to ensure the same domination.
There are polynomially many indices in a test, uniformly in its translate,
so summing the squared tails costs $O_L(R^{-L})\|u\|_\infty^2$ for
arbitrarily large $L$ after increasing the number of integrations by parts.
Dividing by the test volume $R^n\rho^N$ gives the stated estimate.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}, upper bound]
First let $n\ge3$ and $p=p_\iota$ as in \eqref{eq:crit}.
Take initial magnification $A_0=\Lambda^\upsilon$ with
$\upsilon>0$ small. Subdivide the angular patch into $O(A_0^d)$ caps of width
$c'/A_0$ with smooth cutoffs on this scale. On each piece use
$\xi_{\rm old}=\Lambda M_{\omega,A_0}\xi$. The normalized radial coordinate is
$\xi_n=(\xi_{\rm old})_n/\Lambda$ in every cap. We choose the interval on which
$\beta_0=1$ to contain this fixed compact radial range, with a margin to the
ends of the larger annulus. This choice precedes the changes of scale and is
preserved by them.
All required derivatives of the transformed amplitude, divided by $\Lambda^\mu$,
are bounded uniformly in the new frequency variables. Extend it by zero
and expand in a Fourier series on a fixed box containing $\supp\beta$
in its interior. The coefficients depend on $z$ but are bounded uniformly
by $C_L(1+|j|)^{-L}$ for every $L$. Multiplication by $\beta$ selects the
original copy of the amplitude, since $\beta=1$ on the transformed support.

For $|f|\le\one_V$, $|V|<\infty$, the input for each term is, up to translation,
$$
 u(y)=f(\Lambda^{-1}M_{\omega,A_0}^{-\top}y),\quad
 \wh u(\xi)=\Lambda^n A_0^{-d}\wh f(\Lambda M_{\omega,A_0}\xi).
$$
In particular $\|u\|_2^2\le\Lambda^n A_0^{-d}|V|$.
Take $R=(\Lambda/A_0^2)^{1/(1+\eps_0)}$. Cover the original output patch
by $O((\Lambda/R)^N)$ balls of radius $c_2R/\Lambda$ for a sufficiently small fixed $c_2>0$.
Each image in the coordinates \eqref{eq:normal-coordinates} based at that ball's center lies
in $B_R$.
The inverse volume factor is $O(A_0^N\Lambda^{-N})$. At the new center the
input modulation $Q_0(\xi)=\Lambda\phi(y_0,M_{\omega,A_0}\xi)$ satisfies the
bounds in Lemma~\ref{lem:input}. An extra fixed compact cutoff equal to one
on $\supp\beta$ makes that lemma applicable to the translated data.
Proposition~\ref{prop:ball}, summation over the balls, and the triangle inequality
for Fourier series and caps give
$$
 \|T_\Lambda f\|_p^p
 \lesssim \Lambda^{p\mu-1} A_0^{dp+2}
 (1+\Lambda/R)^{N+na_p} R^{A_p+\eps+n\delta_1 a_p}|V|.
$$
Here the loss $\eps$ in the ball estimate is still free. Since
$(A_p-1)/p=d/2-n/p$, we can make the excess in the exponent arbitrarily
small by first choosing $\upsilon,\eps_0$ small, then $\eps,\delta_1$ small.
All constants are then fixed before letting $\Lambda$ tend to infinity.

For $\|f\|_p=1$ restrict first to a fixed large ball in the input.
Outside it $\partial_\xi\phi-y$ has length comparable to $|y|$. Repeated
integration by parts in the rescaled frequency gives an error of arbitrary
negative order in $\Lambda$ with integrable decay in $y$. Inside the ball split
$\Lambda^{-B}\le |f|\le\Lambda^B$ into dyadic levels. The preceding estimate
on each level and H\"older cost $O_B((1+\log\Lambda)^{1-1/p})$ in norm.
The two extreme levels have $L^1$ norms bounded by $C\Lambda^{-B}$ and
$\Lambda^{-B(p-1)}$. Use the kernel bound $O(\Lambda^{n+\mu})$ there with
$B$ sufficiently large. This proves \eqref{eq:target} at $p_\iota$.

For $n\ge3$ this argument is uniform on families of phases with common
compact patches, fixed margins to their boundaries, uniform smooth bounds
and uniform positive lower bounds for the nonzero singular values in
\eqref{eq:rank} and \eqref{eq:curvature}. Indeed, a mixed minor bounded
away from zero can be selected on each of a bounded number of smaller
patches, using the derivative bounds. The same bounds give a common size
for the patches on which the angular Hessians in Lemma~\ref{lem:charts}
are close to their central values. The chart enlargements, the lower
threshold for $\Lambda$ and the constants of Proposition~\ref{prop:ball}
can then be chosen uniformly. Only finitely many derivative bounds are
needed for a fixed loss. In the estimates denoted by $\rd(R)$ we fix the
decay order large enough to absorb the polynomial factors at one induction
step. At this step the number of weight iterations and the depth of the
geometric recursion are bounded in terms of the fixed small parameters.
The same choice is used at every smaller radius. Frequencies below
the threshold are covered by integration by parts in the kernel.

We now have the critical estimate for all $n\ge2$. At $p=2$,
\eqref{eq:rank} gives the lossless bound
$$
 \|T_\Lambda f\|_{L^2(\R^N)}
 \lesssim\Lambda^\mu\|f\|_{L^2(\R^n)} .
$$
In fact on a sufficiently small convex conic patch the mixed matrix is
uniformly close to one fixed injective matrix. Integration along a frequency
segment gives
$$
 |\partial_z\phi(z,\xi)-\partial_z\phi(z,\tilde\xi)|
 \gtrsim|\xi-\tilde\xi|.
$$
All higher $z$-derivatives of the phase difference are
$O_j(|\xi-\tilde\xi|)$ by homogeneity. Integrating by parts in $z$ bounds
the Gram kernel on the frequency side by
$C_L\Lambda^{2\mu}(1+|\xi-\tilde\xi|)^{-L}$. Schur's test for $L>n$
and Plancherel prove the bound.

At each output point split the annulus into $O(\Lambda^{d/2})$ angular
sectors of width $\Lambda^{-1/2}$. On each sector subtract the linear term
of the phase at its center. The remainder has bounded derivatives in sector
coordinates by homogeneity and the two angular factors in Taylor's formula.
The subtracted term translates the kernel. By integration by parts in the
rescaled variables its $L^1$ norm in the input variable is $O(\Lambda^\mu)$
per sector. Summing gives the $L^\infty$ bound with power $\mu+d/2$.

By \eqref{eq:beta} and $d-B_\iota=(s+m)/2$ we have
$$
 \frac d2-\frac np-B_\iota\left(\frac12-\frac1p\right)
 =\frac{s+m}{4p}(p-p_\iota).
$$
For each $\Lambda$ apply the Riesz--Thorin theorem to the same linear
operator $T_\Lambda:L^p(\R^n)\to L^p(\R^N)$, interpolating in $1/p$.
Between $2$ and $p_\iota$
the power apart from the loss is $\mu+B_\iota(1/2-1/p)$, and between
$p_\iota$ and $\infty$ it is $\mu+d/2-n/p$. Since the critical loss can
be taken arbitrarily small, these are precisely the two bounds in
\eqref{eq:target}. We prove sharpness in Section~\ref{sec:examples}.
\end{proof}

\subsection{Sobolev norms and the invariant estimate}\label{sec:mapping}

\begin{proof}[Upper bounds in Theorem~\ref{thm:intrinsic} and
Corollary~\ref{cor:sob}]
First consider the local operator. Composing on the right with $J_y^{-h}$
changes the symbol order to $\nu=\mu-h$. Let $U_\Lambda=T_\Lambda J_y^{-h}$
be a term of its smooth dyadic decomposition for $\Lambda\ge1$.
For every $2\le p<\infty$ the bound for this term is
$C_\eps\Lambda^{\nu+\beta_\iota(p)+\eps}$ by Theorem~\ref{thm:main}.

To control an output multiplier let $w=z$ for the full space-time norm and
$w=x$ for the spatial norm under the additional hypothesis in
Corollary~\ref{cor:sob}. We have $|\phi_w|\sim|\xi|$ on the high frequency
support. For $w=z$ this follows from $\phi_z=\phi_{z\xi}\xi$ and
\eqref{eq:rank}. Write $Q_\Lambda^w$ for a smooth annular projection equal
to one on a fixed enlargement of all values of $\phi_w$ on the support at
this scale. If $\zeta$ lies outside that enlargement, the $w$-gradient of
$\phi-w\cdot\zeta$ has length at least $c(\Lambda+|\zeta|)$.
After applying any prescribed derivatives in $\xi$ and $\zeta$, integration
by parts in $w$ gives arbitrary decay in $\Lambda+|\zeta|$ for the partial
Fourier transform of the oscillatory factor times its amplitude. Indeed
all higher $w$ derivatives of the phase cost $O(\Lambda)$, and the base
support is compact. Frequency differentiation of a fixed order costs at
most a fixed power of $\Lambda+|\zeta|$. The same decay thus holds after
multiplication by $(1+|\zeta|^2)^{a/2}$ and the complementary cutoff.
Inverting in $\zeta$ and integrating by parts in $\zeta,\xi$ gives a kernel
bound
$$
 C_L\Lambda^{-L}(1+|w|+|y|)^{-L}
$$
for $J_w^a(1-Q_\Lambda^w)U_\Lambda$, supported in a fixed compact time interval
if $w=x$. On the annulus the convolution norm of $J_w^a Q_\Lambda^w$ is
$O(\Lambda^a)$ by rescaling. We have proved
\begin{equation}\label{eq:nonvertical}
 \|J_w^a U_\Lambda f\|_p
 \lesssim_\eps\Lambda^{\nu+a+\beta_\iota(p)+\eps}\|f\|_p .
\end{equation}
When $h>\mu+a+\beta_\iota(p)$ we can choose $\eps$ so that the sum over
$\Lambda$ converges in operator norm. For $p=2$ and $h=\mu+a$, take no
loss in Theorem~\ref{thm:main}. The output annuli of $Q_\Lambda^w$ and
the input annuli each have bounded overlap. Take an input annular cutoff
$P_\Lambda$ equal to one on the input support and set
$V_\Lambda=J_w^a Q_\Lambda^w U_\Lambda$. For every finite set of scales,
$$
 \left\|\sum_\Lambda V_\Lambda f\right\|_2^2
 \lesssim\sum_\Lambda\|V_\Lambda P_\Lambda f\|_2^2
 \lesssim\sum_\Lambda\|P_\Lambda f\|_2^2\lesssim\|f\|_2^2.
$$
When $w=x$, the first step uses Plancherel in $x$ at each time and
integration in $t$. The last sum has vanishing tails by Plancherel in
the input, and the complementary errors are summable in operator norm.

For input frequencies below one, on the annulus $|\xi|\sim2^k$, $k<0$,
rescale $\xi=2^k\eta$. All derivatives of the amplitude times the exponential
in $\eta$ and $z$ are uniformly bounded on a fixed annulus by homogeneity
and the support assumptions. The kernel and its derivatives of any fixed
order in the output are bounded by
$C_L 2^{kn}(1+2^k |y|)^{-L}$ on the compact output support. H\"older's
inequality in $y$ gives a summable cost $O(2^{kn/p})$ since $p<\infty$.
For arbitrary real output order one can take a nonnegative even integer
above it and then convolve with an integrable Bessel kernel.
Such a kernel of order $-2b_0<0$ is the integral of heat kernels against
the probability density $e^{-u}u^{b_0-1}/\Gamma(b_0)$ on $(0,\infty)$.
This proves Corollary~\ref{cor:sob}.

Now localize the kernel of $F$ by the two cutoffs of
Theorem~\ref{thm:intrinsic}. Use the coordinates of Lemma~\ref{lem:relation}
in each of the finitely many pieces and apply the preceding argument with
$h=a=0$. If $\mu<-\beta_\iota(p)$, the high frequency terms are bounded
by a constant times $\Lambda^{(\mu+\beta_\iota(p))/2}$ upon choosing
$\eps=-(\mu+\beta_\iota(p))/2$. The estimates on smooth remainders follow
from compact support and H\"older's inequality. Coordinate Jacobians and
their inverses are bounded on the compact patches. For test functions the
series agrees with the operator by rapid decay of the localized input
Fourier transform. Approximation in $L^p$ with support in a fixed slightly
larger compact set proves \eqref{eq:global}.
\end{proof}

\section{Spatial Sobolev estimates}\label{sec:spatial}

\subsection{Coordinates near a vertical covector}

We prove the upper bounds in Theorem~\ref{thm:slice}. Keep the time coordinate in
\eqref{eq:spatial} fixed. For $2\le p<\infty$ write
$$
\gamma=\beta_\iota(p),\quad \nu=\mu-h,\quad
S_\Lambda=\Lambda^{-\nu}T_\Lambda J_y^{-h}.
$$
Thus $\gamma\ge0$ by \eqref{eq:beta}, and the amplitude $c_\Lambda$ of $S_\Lambda$
satisfies the order zero estimates on $|\xi|\sim\Lambda$. We also use this notation
for the terms of a smooth dyadic decomposition of $TJ_y^{-h}$, with the same
normalization. The proof of Corollary~\ref{cor:sob} treats the low input
frequencies. On patches where $|\phi_x|\gtrsim|\xi|$, \eqref{eq:nonvertical}
bounds the norm of $J_x^a S_\Lambda$ by $C_\eps\Lambda^{a+\gamma+\eps}$.

Suppose $\phi_x=0$ at the center of a patch. By Euler's identity,
$\phi_{z\xi}\xi=\phi_z$. Thus \eqref{eq:rank} gives $\phi_t\ne0$ there, and
$\phi_{x\xi}$ has rank $d=n-1$ with kernel $\R\xi$. Select $d$ independent
spatial rows, write $u$ for the corresponding variables and $v$ for the remaining
one, and set $w=(u,t)$. Rotate the input so that the central direction is $e_n$.
The matrices $\phi_{w\xi}$ and $\phi_{u\xi'}$ are invertible at the center.
By the implicit function theorem there is a smooth $\alpha(z)\in\R^d$ such that,
with $\wh\theta=(\theta,1)$,
\begin{equation}\label{eq:verticalchart}
\begin{aligned}
&\phi_u(z,\wh\alpha(z))=0,\quad
|\phi_u(z,\wh\theta)|\sim|\theta-\alpha(z)|,\\
&|\det\phi_{w\xi}(z,\xi)|\gtrsim1,\quad
|\phi_t(z,\xi)|\sim|\xi|,\quad \xi_n\sim|\xi|.
\end{aligned}
\end{equation}
Here and below $\wh\alpha(z)=(\alpha(z),1)$. For the comparison in the first line,
shrink the patch so that $\partial_\theta\phi_u(z,\wh\theta)$ stays close to a
fixed invertible matrix and integrate along the segment from $\alpha(z)$ to
$\theta$. We work inside slightly larger convex neighborhoods of the base points
and slopes on which these bounds hold. A finite number of such patches covers the
vertical set in the compact set of base points and directions. Outside these
neighborhoods the spatial lower bound holds by compactness.

Let $\Delta_K^x$ be a smooth dyadic partition in spatial frequency, supported in
$K/2\le|\zeta_x|\le2K$ for $K>1$ and in $|\zeta_x|\le2$ for $K=1$. Choose
$\vartheta\in C_c^\infty(\R^d)$ equal to one on the ball of radius $2$ and
let $P_L^u$ have multiplier $\vartheta(\zeta_u/L)$. In particular
$$
\Delta_K^x P_L^u=\Delta_K^x\quad\text{if }K\le L.
$$
We split
\begin{equation}\label{eq:verticalparts}
\mathcal A_\Lambda=P_{\sqrt\Lambda}^u S_\Lambda,\quad
\mathcal R_\Lambda=S_\Lambda-\mathcal A_\Lambda.
\end{equation}
For $\sqrt\Lambda\le K\le\Lambda$ the restriction $|\phi_u|\lesssim K$
selects slopes in a ball of radius $O(K/\Lambda)$ at each base point. Rescaling
this ball reduces the frequency parameter to $K^2/\Lambda$. At $K=\sqrt\Lambda$
the reduced parameter is one. Proposition~\ref{prop:verticalsum} sums the
$\mathcal A_\Lambda$ at $\nu=0$ by combining concentration in time frequency
with a mean oscillation estimate.

\subsection{An estimate on a cap}

\begin{lemma}\label{lem:verticalcap}
Let $n\ge3$, $\Lambda^{-1/2}\le\delta\le1$, and
$M\eta=(\delta\eta'+\omega\eta_n,\eta_n)$ for a slope $\omega$ in the patch.
Consider \eqref{eq:introop} with amplitude $c$ on this patch, supported where
$\xi=\Lambda M\eta$ with $\eta_n\sim1$ and $|\eta'|\lesssim1$.
Suppose $c(z,\Lambda M\eta)$ is measurable in $z$ with uniformly bounded
derivatives in $\eta$, including order zero. Then the operator has norm from
$L^p_y$ to $L^p_z$ at most
$$
C_\eps(\Lambda\delta^2)^{\gamma+\eps}.
$$
Only finitely many of the indicated bounds are needed.
\end{lemma}

\begin{proof}
Write $H=\Lambda\delta^2$. We first suppose $\delta$ is sufficiently small.
Use the coordinates
$$
F(z)=\phi_\xi(z,\wh\omega),\quad L=\delta^{-2}M^\top,\quad
X=LF(z),\quad Y=Ly,
$$
retaining $v$ as the last output variable. By \eqref{eq:verticalchart},
$(F,v)$ is a system of coordinates with Jacobian bounded above and below.
We can arrange this uniformly in $\omega$ by shrinking the patch. Since
$$
|\det L|=\delta^{d-2n}=\delta^{-N},\quad
\Lambda^n|\det M|\,|\det L|^{-1}=H^n,
$$
the transformed operator on $f(L^{-1}Y)$ has kernel
$$
\left(\frac H{2\pi}\right)^n
\int e^{iH(\Psi(X,v,\eta)-Y\cdot\eta)}c(z,\Lambda M\eta)\dd\eta,\quad
\Psi=\delta^{-2}\phi(z,M\eta).
$$
The factors $|\det L|^{1/p}$ from the input and output norms cancel.

Write $z=z(X,v)$ and $C(z)=\partial_{\omega\omega}^2\phi(z,\wh\omega)$.
Homogeneity and Taylor's formula in the slopes give
$$
\Psi=X\cdot\eta+Q(X,v,\eta),\quad
Q=\frac{\eta'{}^\top C(z)\eta'}{2\eta_n}+O_{C^k}(\delta)
$$
for any required finite $k$. In fact the slope increment is $\delta\eta'/\eta_n$,
and the constant and linear terms together are $\delta^{-2}F(z)\cdot M\eta$.
The inverse map for $(F,v)$ has bounded derivatives and $\|L^{-1}\|\lesssim\delta$.
Consequently derivatives of $z(X,v)$ involving at least one $X$ derivative are
$O(\delta)$. This also gives the asserted bounds on the differentiated Taylor
remainder.

Let $D=\partial_X\partial_\eta\Psi$ with row index $X$, and let
$b_0=\nabla_\eta\partial_v\Psi$ be a column. Then $D=I+O(\delta)$,
$b_0=O(1)$, and $g=(-D^{-\top}b_0,1)$ is a normal to the new cone with
$1\le |g|\lesssim1$. At a point of the section $\eta_n=1$, freeze $g$ at that
point when taking the Hessian. We obtain
$$
\partial_{\eta'\eta'}^2
\left(\frac{g}{|g|}\cdot\nabla_{X,v}\Psi\right)
=\frac{(\partial_v z\cdot\nabla_z)C(z)+O(\delta)}{|g|}.
$$
At fixed $X$, $\phi_{z\xi}(z,\wh\omega)^\top\partial_v z=0$ and the $v$
component of $\partial_v z$ is one. Hence $\partial_v z$ is a normal of length
comparable to one at the original direction. The coordinate plane of the
$\xi'$ variables is uniformly transverse to $\R\wh\omega$. By
\eqref{eq:curvature} the leading matrix is uniformly invertible with absolute
signature $\iota$. The same holds for the displayed Hessian when $\delta$ is
small, and homogeneity extends the conclusion to $\eta_n\sim1$.

Partition $X$ and $Y$ into unit cubes indexed by $j,l\in\Z^n$, respectively.
The image of the support in $(F,v)$ can be taken inside a product box with a
fixed margin in the inverse coordinate chart. For an $X$ cube meeting the
support, enlargement by a fixed factor changes $F$ by $O(\delta)$. Thus on
each such cube, with $v$ in a fixed bounded interval, we have room for smooth
cutoffs in a larger chart. If $|j-l|\le C_0$, translate $X$ and $Y$ by the
same $j$. The affine term in the kernel phase becomes
$(X-j-(Y-j))\cdot\eta$. After translation the output phase has uniform smooth
bounds on a fixed box and satisfies the two rank conditions just verified.

To use Theorem~\ref{thm:main}, expand the amplitude in $\eta$ in a fixed
box with room around the support. Multiply the series by a smooth frequency
cutoff equal to one on the support and vanishing near the boundary of the box.
We may use a finite partition to keep these cutoffs inside the enlarged chart.
The coefficient of index $k\in\Z^n$ is bounded by $C_q(1+|k|)^{-q}$ uniformly
in the output point, by integration by parts. It multiplies the output, and
the exponential translates the input by a vector of size $O(|k|/H)$. Apply
\eqref{eq:target} at frequency $H$ with the fixed smooth cutoffs, including
an output cutoff equal to one on the cube and interval in question. Indeed,
the phase at frequency $H\eta$ equals $H$ times the phase at $\eta$ by
homogeneity. This bounds each neighboring pair by $C_\eps H^{\gamma+\eps}$
in operator norm after summing in $k$. The estimate also holds for bounded
$H\ge1$ by integration of the smooth frequency kernel.

For $|j-l|>C_0$ with $C_0$ sufficiently large,
$|\Psi_\eta-Y|\gtrsim |j-l|$ since $Q_\eta$ is bounded. Integration by parts
in $\eta$ with the original amplitude bounds the kernel by
$$
C_q H^n(1+H|j-l|)^{-q}.
$$
This bounds the norm for the pair of cubes up to a fixed factor by
H\"older's inequality. Taking $q>n$ and applying Young's inequality on
$\Z^n$ to the input cube norms proves the estimate. For $\delta$ bounded
below the frequency change $M$ and its inverse have bounded norms. The same
Fourier series argument in $\xi/\Lambda$ on the original patch gives
$C_\eps\Lambda^{\gamma+\eps}$, which suffices since $H\sim\Lambda$.
\end{proof}

\subsection{Intermediate spatial frequencies}

\begin{lemma}\label{lem:verticalmid}
On a patch as in \eqref{eq:verticalchart}, for $\sqrt\Lambda\le K\le\Lambda$
and every $\eps>0$,
\begin{equation}\label{eq:verticalmid}
\|P_K^u S_\Lambda f\|_{L^p_z}
\lesssim_\eps\Lambda^\eps(K^2/\Lambda)^\gamma\|f\|_{L^p_y}.
\end{equation}
\end{lemma}

\begin{proof}
Write $k_K(u-u_1)=K^d k(K(u-u_1))$ for the kernel of $P_K^u$, with
$k$ a fixed Schwartz function, and set $z_1=(u_1,v,t)$. In the integral
before convolution, group the amplitude according to the size of
$\phi_u(z_1,\xi)$. Use a smooth cutoff to $|\phi_u|\lesssim K$ for $j=0$
and smooth annular cutoffs to $|\phi_u|\sim2^jK$ for $j\ge1$, forming a
partition of unity. In group $j$ let
$$
U=2^jK,\quad \delta=U/\Lambda,\quad H=\Lambda\delta^2=2^{2j}K^2/\Lambda.
$$
Only $\delta\lesssim1$ occurs. Partition the slopes smoothly at scale $\delta$
using caps with $\delta$-separated centers $\omega$ and bounded overlap.
When $\delta$ is bounded below, a fixed number of caps suffices. At a given $z_1$
every contributing cap satisfies $|\omega-\alpha(z_1)|\lesssim\delta$ by
\eqref{eq:verticalchart}, so only a bounded number contribute.

For $j\ge1$ integrate by parts in $u_1$. In the coordinates of
Lemma~\ref{lem:verticalcap} write
$$
B=\frac{\phi_u(z_1,\Lambda M\eta)}{U}
=\frac{\eta_n}{\delta}
\phi_u\left(z_1,\left(\omega+\frac{\delta\eta'}{\eta_n},1\right)\right).
$$
The last phase derivative is $O(\delta)$ on the support of the group, and
each positive order $\eta$ derivative of that factor is $O(\delta)$ by the
chain rule. A derivative in $u_1$ can remove this small factor. In particular
$$
|\partial_{u_1}^\ell\partial_\eta^\kappa B|
\lesssim_{\ell,\kappa}\delta^{-|\ell|}.
$$
This holds for the group cutoff and, since $|B|\sim1$, for $B/|B|^2$ as
well. The cap cutoff has bounded derivatives in $\eta$. Apply the transpose
of $(iU)^{-1}(B/|B|^2)\cdot\nabla_{u_1}$ to the product of the kernel and
the amplitude $q$ times. There are no boundary terms by compact base support.
If $l$ derivatives fall on the kernel, divide that derivative of the kernel
by $K^l$ to give it bounded $L^1$ norm. The remaining amplitude, with any
fixed number of $\eta$ derivatives, is bounded by
$$
C_q U^{-q}K^l\delta^{-(q-l)}\lesssim_q 2^{-jq},
$$
since $\delta^{-1}\le K$ by $K^2\ge\Lambda$. These calculations also hold
with fixed coordinate cutoffs when $1\le\delta\lesssim1$, with constants
enlarged by fixed factors. Group zero needs no integration by parts. Its
cutoff has bounded $\eta$ derivatives by the same formula for $B$.

Suppose first that $n\ge3$. For each cap insert an input multiplier $E_\omega$
equal to one on its frequency support and supported on a slightly larger cap
and annulus. These multipliers have kernels of uniformly bounded $L^1$ norm,
as is seen by the linear change $\xi=\Lambda M\eta$. Their enlarged supports
have bounded overlap. Thus Plancherel and the kernel bound give the $L^2$
and $L^\infty$ bounds for $f\mapsto(E_\omega f)_\omega$ with counting measure
in $\omega$. Interpolation gives
$$
\sum_\omega\|E_\omega f\|_p^p\lesssim\|f\|_p^p.
$$
For one of the finitely many terms obtained above let $V_\omega$ be the cap
operator in $z_1$ after removal of the normalized convolution kernel. The
pointwise overlap bound at $z_1$ and Lemma~\ref{lem:verticalcap} give
$$
\begin{aligned}
\left\|\sum_\omega V_\omega E_\omega f\right\|_{L^p_{z_1}}
&\lesssim\left(\sum_\omega\|V_\omega E_\omega f\|_{L^p_{z_1}}^p\right)^{1/p}\\
&\lesssim_{\eps,q}2^{-jq}H^{\gamma+\eps}
\left(\sum_\omega\|E_\omega f\|_p^p\right)^{1/p}.
\end{aligned}
$$
For $\delta\ge1$ the last part of the cap proof applies since $H\sim\Lambda$.
Convolving in $u_1$ after this estimate costs a constant by Young's inequality.
Since $H\lesssim\Lambda$, for $q>2\gamma+1$ we have
$$
\sum_j 2^{-jq}H^{\gamma+\eps}
\lesssim\Lambda^\eps(K^2/\Lambda)^\gamma
\sum_{j\ge0}2^{-j(q-2\gamma)}.
$$
This proves \eqref{eq:verticalmid} when $n\ge3$.

When $n=2$, apply Theorem~\ref{thm:main} at $p=4$ to the original phase.
Since $\beta_\iota(4)=0$ and the $L^1$ norm of the convolution kernel
of $P_K^u$ is independent of $K$, this gives
$$
\|P_K^u S_\Lambda\|_{4\to4}\lesssim_\eps \Lambda^\eps .
$$
The constant here may depend on the fixed phase. We do not use a
uniform estimate over rescaled phases in dimension two.

For the $L^\infty$ bound use the preceding integration by parts in each
group. Subdivide each contributing cap into $O(1+\delta\sqrt\Lambda)$
windows of aperture $\rho=\Lambda^{-1/2}$, since $d=1$. For a window
centered at $\theta$ use $\xi=\Lambda(\rho\eta'+\theta\eta_n,\eta_n)$.
The map from these normalized variables to those of the larger cap has
bounded derivatives since $\rho\le\delta$ and $|\theta-\omega|\lesssim\delta$.
After subtracting $\phi_\xi(z_1,\wh\theta)\cdot\xi$ from the phase, the
remainder has bounded derivatives in these variables by Taylor's formula
and $\Lambda\rho^2=1$. Hence each window kernel has $L^1_y$ norm
$O_q(2^{-jq})$. Indeed the inverse Fourier transform in the window variables
decays as $C_{q,M}2^{-jq}(1+|\cdot|)^{-M}$ by integration by parts, and
translation and the linear frequency change preserve the kernel norm.
Counting the contributing caps at $z_1$ before convolution, we obtain
$$
\|P_K^u S_\Lambda\|_{\infty\to\infty}
\lesssim_q\sum_{j\ge0}2^{-jq}(1+2^jK/\sqrt\Lambda)
\lesssim K/\sqrt\Lambda\quad(q>1).
$$
For $p\ge4$, interpolation gives the factor
$(K/\sqrt\Lambda)^{1-4/p}=(K^2/\Lambda)^{1/2-2/p}$ with loss at most
$\Lambda^\eps$. For $2\le p\le4$ interpolate the $L^4$ estimate with
the lossless $L^2$ bound in \eqref{eq:target} followed by $P_K^u$.
In dimension two $\gamma=\max\{0,1/2-2/p\}$, proving the lemma.
\end{proof}

\subsection{The kernel at the square root scale}

Fix $v$ and write $\mathcal A_{\Lambda,v}$ for $\mathcal A_\Lambda$ as an
operator from functions of $y$ to functions of $w=(u,t)$. Set
$$
\rho=\Lambda^{-1/2},\quad \Omega(z)=\wh\alpha(z),\quad
Y(z)=\phi_\xi(z,\Omega(z)).
$$
For $e=(e',e_n)\in\R^n$ define
$$
\mathcal D_{r,\theta}e=\left(\frac{e'}r,\frac{\wh\theta\cdot e}{r^2}\right).
$$
Then $|\det\mathcal D_{r,\theta}|=r^{-N}$ with
$N=d+2$. Choose a common smooth cutoff $\chi$ equal to one on a neighborhood
of the base support and supported inside the larger chart in
\eqref{eq:verticalchart}.

\begin{lemma}\label{lem:verticalkernel}
For $z$ in the larger chart the kernel $\mathcal K_{\Lambda,v}(w,y)$ of
$\mathcal A_{\Lambda,v}$ satisfies
\begin{equation}\label{eq:verticalkernel}
|\partial_u^\ell\partial_t^j\mathcal K_{\Lambda,v}(w,y)|
\lesssim_{M,\ell,j}
\rho^{-N-|\ell|-2j}
\left(1+|\mathcal D_{\rho,\alpha(z)}(y-Y(z))|\right)^{-M}.
\end{equation}
The same estimate holds for the kernel multiplied by $\chi(z)$. Furthermore,
for every $q>0$,
$$
\|(1-\chi)\mathcal A_{\Lambda,v}\|_{\infty\to\infty}\lesssim_q\rho^q
$$
uniformly in $v$.
\end{lemma}

\begin{proof}
In the convolution formula differentiate first in $u$ on the low frequency
kernel $\rho^{-d}k((u-u_1)/\rho)$. After taking out $\rho^{-|\ell|}$ this
only replaces $k$ by another Schwartz function. A $t$ derivative on the
original operator costs at most $\Lambda$, since $\phi_t$ is homogeneous
of degree one. After division by $\Lambda^j$ the differentiated amplitude
again satisfies the order zero bounds. It therefore suffices to estimate
the undifferentiated kernel with these replacements allowed.

Fix $z$ and abbreviate $\Omega=\Omega(z)$ and $Y=Y(z)$. Change variables by
$$
u_1=u+\rho\mathbf h,\quad z_{\mathbf h}=(u+\rho\mathbf h,v,t),\quad
\xi=\rho^{-2}(\tau\Omega+\rho(\beta,0)).
$$
Here $\mathbf h,\beta\in\R^d$ and $\tau\sim1$ on the support.
The frequency Jacobian is $\rho^{-N}$. By $\Omega\cdot Y=\phi(z,\Omega)$
the kernel becomes
$$
\frac{\rho^{-N}}{(2\pi)^n}
\int e^{i(\tau\Omega\cdot(Y-y)/\rho^2+\beta\cdot(Y'-y')/\rho)}
b_\rho(z,\beta,\tau)\dd\beta\dd\tau,
$$
where
$$
\begin{aligned}
b_\rho(z,\beta,\tau)
&=\int k(-\mathbf h)e^{iE}c_\Lambda(z_{\mathbf h},\xi)\dd\mathbf h,\\
E&=\rho^{-2}\left[
\phi(z_{\mathbf h},\tau\Omega+\rho(\beta,0))
-\tau\phi(z,\Omega)-\rho Y'\cdot\beta\right].
\end{aligned}
$$
We show that for all fixed $\kappa,l,q$,
\begin{equation}\label{eq:verticaldecay}
|\partial_\beta^\kappa\partial_\tau^l b_\rho(z,\beta,\tau)|
\lesssim_{\kappa,l,q}(1+|\beta|)^{-q}.
\end{equation}
Since the frequency change was made after differentiation in $u,t$, no
derivative of the moving center enters this calculation.

Consider the Taylor expansion of
$\phi((u+U,v,t),\tau\Omega+(B,0))$ at $(U,B)=(0,0)$. Its linear part is
$\tau\phi_u(z,\Omega)\cdot U+Y'\cdot B=Y'\cdot B$. Thus $E$ is a sum of
quadratic monomials in $(\mathbf h,\beta)$ times integrals of second
derivatives along $(U,B)=\sigma\rho(\mathbf h,\beta)$, $0\le\sigma\le1$.
These segments remain in the enlarged chart on the support of the
amplitude and its derivatives. In particular all fixed mixed derivatives
of $E$ in $\mathbf h,\beta,\tau$ are bounded by
$C(1+|\mathbf h|+|\beta|)^2$. Pure $\mathbf h$ derivatives of order
$k\ge2$ are bounded by $C_k\rho^{k-2}$ directly from the formula for $E$.
The amplitude in these variables has bounded derivatives by the order zero
estimates.

Differentiate the integral for $b_\rho$ first in $\beta,\tau$, leaving
$e^{iE}$ as the oscillatory factor. For each fixed $\kappa,l$ the remaining
factors and their $\mathbf h$ derivatives are bounded by
$$
C_{L,j}(1+|\mathbf h|)^{-L}(1+|\mathbf h|+|\beta|)^{2(|\kappa|+l)}
$$
for $j$ derivatives in $\mathbf h$ and any $L$. These bounds justify the
differentiations and give \eqref{eq:verticaldecay} for $|\beta|\le1$.
When $|\beta|>1$, use a smooth cutoff supported in
$|\mathbf h|\le c|\beta|$, equal to one for $|\mathbf h|\le c|\beta|/2$.
On the support of this cutoff
$$
\begin{aligned}
|\nabla_{\mathbf h}E|
&=\rho^{-1}\tau
\left|\phi_u\left(z_{\mathbf h},
\left(\alpha(z)+\rho\beta/\tau,1\right)\right)\right|\\
&\gtrsim\rho^{-1}\tau|\alpha(z)+\rho\beta/\tau-\alpha(z_{\mathbf h})|
\gtrsim|\beta|.
\end{aligned}
$$
The last step uses $|\alpha(z)-\alpha(z_{\mathbf h})|\lesssim\rho|\mathbf h|$
and a sufficiently small fixed $c$. The coefficients of
$\nabla_{\mathbf h}E\cdot\nabla_{\mathbf h}/(i|\nabla_{\mathbf h}E|^2)$
and all their fixed $\mathbf h$ derivatives are $O(|\beta|^{-1})$ by the
higher derivative bounds. Integrating by parts more than
$q+2(|\kappa|+l)$ times gives the required decay. The complementary part has
$|\mathbf h|\ge c|\beta|/2$, where the arbitrarily large power $L$ in the
Schwartz bound gives the same decay. This proves \eqref{eq:verticaldecay}.
Since $\tau$ lies in a fixed compact subset of $(0,\infty)$, Fourier decay
in $(\beta,\tau)$ proves \eqref{eq:verticalkernel}. Multiplication by $\chi$
preserves that estimate by the product rule.

If $1-\chi(z)\ne0$ and $z_1=(u_1,v,t)$ meets the original support, then
$|u-u_1|$ is bounded below by a positive constant. The original kernel
of $S_\Lambda$ has $L^1_y$ norm bounded by a fixed power of $\Lambda$
uniformly in $z_1$. For example, integrating by parts in $\xi$ gives a bound
$C_M\Lambda^n(1+|y|)^{-M}$ since the positive order frequency derivatives
of the phase are bounded on this band. The $L^1$ tail of the convolution
kernel at the indicated distance is $O_L(\rho^L)$ for any $L$, proving the
last assertion.
\end{proof}

\subsection{Summation at fixed \texorpdfstring{$v$}{v}}

\begin{proposition}\label{prop:verticalsum}
For any finite set $\mathcal J$ of dyadic $\Lambda\ge1$ and any fixed $v$,
\begin{equation}\label{eq:verticalsum}
\left\|\sum_{\Lambda\in\mathcal J}\mathcal A_{\Lambda,v} f\right\|_{L^p_w}
\lesssim_p\|f\|_{L^p_y},\quad 2\le p<\infty.
\end{equation}
The constant is independent of $v$ and $\mathcal J$.
\end{proposition}

\begin{proof}
We first prove the $L^2$ estimate. Write $S_{\Lambda,v}$ for $S_\Lambda$
at fixed $v$. By shrinking the patch we can ensure that on each line segment
between two frequencies in the patch the matrix $\phi_{w\xi}$ stays close
to the same invertible matrix. Indeed the slopes along the segment stay in
the chosen convex set, and $\phi_{w\xi}$ is homogeneous of degree zero.
Thus
$$
|\phi_w(z,\xi)-\phi_w(z,\widetilde\xi)|\gtrsim|\xi-\widetilde\xi|.
$$
All higher $w$ derivatives of the phase difference are $O(|\xi-\widetilde\xi|)$.
In the frequency representation of $S_{\Lambda,v}^* S_{\Lambda,v}$,
integration by parts in $w$ therefore bounds the kernel by
$C_q(1+|\xi-\widetilde\xi|)^{-q}$. Schur's test with $q>n$ gives the
uniform $L^2$ bound for $S_{\Lambda,v}$.

Choose a smooth time frequency cutoff $Q_\Lambda^t$ to $|\tau|\sim\Lambda$
equal to one on a fixed relative neighborhood of all the values of $\phi_t$
on the support. This is possible by \eqref{eq:verticalchart}. On the support
of the complementary multiplier $|\phi_t-\tau|\gtrsim\Lambda+|\tau|$.
Integration by parts in $t$ bounds the kernel of $(I-Q_\Lambda^t)S_{\Lambda,v}$
from $\xi$ to $(u,\tau)$ by $C_q(\Lambda+|\tau|)^{-q}$. Since $u$ ranges
over a compact set and $|\xi|\sim\Lambda$, its Hilbert--Schmidt norm is
$O_q(\Lambda^{(n+1)/2-q})$. These errors are summable after applying
$P_{\sqrt\Lambda}^u$. For the other terms this multiplier commutes with
$Q_\Lambda^t$. Inserting a smooth input annular cutoff $E_\Lambda$ equal
to one on the frequency support of $S_{\Lambda,v}$, Plancherel and bounded
overlap give
$$
\left\|\sum_{\Lambda\in\mathcal J}Q_\Lambda^t\mathcal A_{\Lambda,v} f
\right\|_2^2
\lesssim\sum_{\Lambda\in\mathcal J}
\|Q_\Lambda^t\mathcal A_{\Lambda,v}E_\Lambda f\|_2^2
\lesssim\sum_{\Lambda\in\mathcal J}\|E_\Lambda f\|_2^2
\lesssim\|f\|_2^2.
$$
This proves \eqref{eq:verticalsum} for $p=2$, also for every subset of
$\mathcal J$. We can now multiply any such sum by the common cutoff $\chi$.

For the mean oscillation estimate write
$S f=\chi\sum_{\Lambda\in\mathcal J}\mathcal A_{\Lambda,v} f$.
Let $B$ denote a box in $w$ with sides $r$ in $u$ and $r^2$ in $t$, and
let $g_B=|B|^{-1}\int_B g$. We will prove
\begin{equation}\label{eq:verticalbmo}
\sup_B\frac1{|B|}\int_B |Sf-(Sf)_B|\dd w\lesssim\|f\|_\infty.
\end{equation}
This is the bound into parabolic $\mathrm{BMO}$. We need only consider
boxes meeting the support of $\chi$. Take $r\le r_0$ with $r_0$ small
enough that such a box lies in the larger chart, and use a subscript zero
for the values at its center $z_0=(u_0,v,t_0)$.

For the total derivative of $Y(z)=\phi_\xi(z,\Omega(z))$ we have
$$
\Omega(z)^\top\partial_{u_i}Y(z)
=\phi_{u_i}(z,\Omega(z))+
\Omega(z)^\top\phi_{\xi\xi}(z,\Omega(z))\partial_{u_i}\Omega(z)=0.
$$
Here the first term vanishes by \eqref{eq:verticalchart}, and the second
by homogeneity. Taylor expansion at $z_0$ with $\Omega_0$ held fixed in
the pairing gives, throughout $B$,
$$
|\alpha-\alpha_0|+|Y-Y_0|\lesssim r,\quad
|\Omega_0\cdot(Y-Y_0)|\lesssim r^2.
$$
In the second estimate the linear time increment is already $O(r^2)$.
Consequently the single input set
$$
B^*=\{y:|\mathcal D_{r,\alpha_0}(y-Y_0)|\le C_0\}
$$
has volume comparable to $r^N=|B|$ for fixed $C_0$ and controls the kernel
tails for all $\rho=\Lambda^{-1/2}\le r$. In fact
$|(\Omega_0-\Omega)\cdot(y-Y)|\lesssim r|(y-Y)'|$, whence
$$
|\mathcal D_{r,\alpha_0}(y-Y_0)|
\lesssim 1+\frac\rho r|\mathcal D_{\rho,\alpha}(y-Y)|.
$$
The coefficient of the short coordinate on the right can be enlarged
from $(\rho/r)^2$ to $\rho/r$. This argument needs no invertibility of $Y$.
For sufficiently large $C_0$, every $y\notin B^*$ therefore satisfies
$|\mathcal D_{\rho,\alpha}(y-Y)|\gtrsim r/\rho$. Changing variables
by $\mathcal D_{\rho,\alpha}$ in \eqref{eq:verticalkernel} with $M>n+q$ gives
$$
\sup_{w\in B}\int_{(B^*)^c}|\chi(z)\mathcal K_{\Lambda,v}(w,y)|\dd y
\lesssim_q(\rho/r)^q.
$$
For the local input apply the $L^2$ estimate to the entire indicated
subset at once. By Cauchy--Schwarz,
$$
\frac1{|B|}\int_B
\left|\chi\sum_{\substack{\Lambda\in\mathcal J\\\rho\le r}}
\mathcal A_{\Lambda,v}(f\one_{B^*})\right|\dd w
\lesssim |B|^{-1/2}|B^*|^{1/2}\|f\|_\infty\lesssim\|f\|_\infty.
$$
Together with the tail estimate this bounds the absolute average of the
sum over $\rho\le r$, hence its mean oscillation up to a factor of two.
For $\rho>r$, integration of the first derivative bounds in
\eqref{eq:verticalkernel} over $y$ and the mean value theorem bound the
oscillation of the corresponding term on $B$ by
$$
C\left(\frac r\rho+\frac{r^2}{\rho^2}\right)\|f\|_\infty.
$$
Both sums converge geometrically since consecutive values of $\rho$
have ratio $2^{-1/2}$. If $r>r_0$, use a fixed large input ball containing
all the $Y(z)$ for $z\in\supp\chi$ with a margin of one. The $L^2$ bound
on the input inside the ball suffices since $|B|\ge r_0^N$. Outside,
$|\mathcal D_{\rho,\alpha}(y-Y)|\gtrsim\rho^{-1}$ since $\rho\le1$ and
$\alpha$ is bounded. The resulting $O_q(\rho^q)$ tails are summable.
This proves \eqref{eq:verticalbmo}.

We give the sharp function argument of Fefferman and Stein \cite{FS} for
the grid used here. Take dyadic boxes with $u$ sides $2^{-k}$ and $t$
side $2^{-2k}$, $k\in\Z$, with endpoints at integer multiples of the side
lengths. Each parent has $D=2^N$ children of equal measure. Define
$$
M_{\rm d}g(w)=\sup_{B\ni w}(|g|)_B,\quad
g^\#(w)=\sup_{B\ni w}(|g-g_B|)_B
$$
with suprema over this grid. Disjoint maximal boxes give the weak $(1,1)$
bound for $M_{\rm d}$ with constant one, hence its strong $L^p$ bound for
$1<p<\infty$ by interpolation with $L^\infty$. The averages differentiate
$L^p$ functions almost everywhere by approximation by compactly supported
continuous functions and this maximal bound. For $g\in L^2\cap L^\infty$
the averages of $|g|$ along increasing ancestors tend to zero. Each maximal
box $B$ of $\{M_{\rm d}g>\lambda\}$ thus has $|g_B|\le D\lambda$ by the
parent bound. If $B$ meets $\{g^\#\le\eta\lambda\}$, then
$\int_B|g-g_B|\le\eta\lambda |B|$. At a point of $B$ where
$M_{\rm d}g>(D+1)\lambda$, some subbox has average of $|g-g_B|$ larger
than $\lambda$. The weak $(1,1)$ bound applied to $(g-g_B)\one_B$, summed
over the maximal boxes, gives
$$
|\{M_{\rm d}g>(D+1)\lambda,\ g^\#\le\eta\lambda\}|
\le\eta|\{M_{\rm d}g>\lambda\}|.
$$
For $2<p<\infty$ all the norms below are finite since $g\in L^2\cap L^\infty$
and $g^\#\le2M_{\rm d}g$. Integrating against $p\lambda^{p-1}\dd\lambda$
gives
$$
(D+1)^{-p}\|M_{\rm d}g\|_p^p
\le\eta^{-p}\|g^\#\|_p^p+\eta\|M_{\rm d}g\|_p^p.
$$
Choosing $0<\eta<(D+1)^{-p}/2$ and using differentiation yields
$\|g\|_p\le\|M_{\rm d}g\|_p\lesssim_p\|g^\#\|_p$.

The map $f\mapsto(Sf)^\#$ is sublinear. Its strong $L^2$ bound follows
from $(Sf)^\#\le2M_{\rm d}(Sf)$ and its strong $L^\infty$ bound from
\eqref{eq:verticalbmo}. By interpolation
$\|(Sf)^\#\|_p\lesssim_p\|f\|_p$ for $2<p<\infty$. For Schwartz input
and a finite sum we have $Sf\in L^2\cap L^\infty$, so the preceding
inequality for $g=Sf$ gives the required $L^p$ bound. The sum multiplied by
$1-\chi$ has a uniform $L^\infty$ bound by Lemma~\ref{lem:verticalkernel}
and a uniform $L^2$ bound by the beginning of this proof. Interpolation and
addition of the two parts prove \eqref{eq:verticalsum} for the original
operators, first on Schwartz functions and then by density.
\end{proof}

\subsection{Summation in the spatial Sobolev norm}

\begin{proof}[Proof of the upper bounds in Theorem~\ref{thm:slice}]
First let $p=2$ and set $a_+=\max\{a,0\}$. For the full dual variable
$\zeta=(\zeta_x,\tau)$ we have
$\langle\zeta_x\rangle^a\le\langle\zeta\rangle^{a_+}$.
By Plancherel and the space-time estimate of Corollary~\ref{cor:sob} at
equality,
$$
\|J_x^a Tf\|_2\le\|J_z^{a_+}Tf\|_2
\lesssim\|J_y^{\mu+a_+}f\|_2.
$$
The two weak inequalities on $h$ are precisely $h\ge\mu+a_+$ since
$\beta_\iota(2)=0$. Applying \eqref{eq:nonvertical} with $w=z$ and order
$a_+$ gives \eqref{eq:sliceband} with $\eps=0$.

Let $2<p<\infty$. On each vertical patch use \eqref{eq:verticalparts}.
Since the $u$ convolution preserves the bounded $v$ support, integration
of \eqref{eq:verticalsum} in $v$ gives
\begin{equation}\label{eq:verticalall}
\left\|\sum_{\Lambda\in\mathcal J}\mathcal A_\Lambda f\right\|_{L^p_{x,t}}
\lesssim_p\|f\|_p.
\end{equation}
We now apply multipliers involving all the spatial variables, including
$v$. The cutoff $\chi$ used in the kernel proof is absent from
\eqref{eq:verticalall}, so the multiplier identity
$$
\Delta_K^x\mathcal R_\Lambda=0\quad(K\le\sqrt\Lambda)
$$
holds exactly. For $\sqrt\Lambda<K\le\Lambda$,
$$
\Delta_K^x\mathcal R_\Lambda
=(I-P_{\sqrt\Lambda}^u)\Delta_K^x P_K^u S_\Lambda.
$$
The kernel of $J_x^a\Delta_K^x$ has $L^1$ norm $O_a(K^a)$ by rescaling
the smooth multiplier, also for the block $K=1$. Lemma~\ref{lem:verticalmid}
therefore yields, for any $\eps_1>0$,
$$
\|J_x^a\Delta_K^x\mathcal R_\Lambda\|_{p\to p}
\lesssim_{\eps_1}\Lambda^{\eps_1-\gamma}K^{a+2\gamma}.
$$
The same bound holds when $\Lambda<K\le C\Lambda$ by \eqref{eq:target}
and $K\sim\Lambda$, with $C$ fixed.

For $K>C\Lambda$ choose $C$ so large that
$|\phi_x-\zeta_x|\gtrsim K$ on the support of the spatial frequency block.
As in the proof of Corollary~\ref{cor:sob}, integration by parts in $x$
before spatial Fourier inversion gives arbitrary decay in $K$, including
after fixed numbers of derivatives in $\xi,\zeta_x$. Integration by parts
in these variables then bounds the kernel of $J_x^a\Delta_K^x S_\Lambda$
by $C_L K^{-L}(1+|x|+|y|)^{-L}$ for any $L$, on a fixed bounded $t$ set.
The polynomial costs from the Bessel multiplier and the two frequency
volumes are absorbed by taking sufficiently many $x$ integrations.
Applying $P_{\sqrt\Lambda}^u$ or its complement preserves the resulting
operator norm bound by commutation and Young's inequality. Consequently
$$
\begin{aligned}
\|J_x^a\mathcal R_\Lambda\|_{p\to p}
&\lesssim_{\eps_1,L}
\Lambda^{\eps_1-\gamma}
\sum_{\sqrt\Lambda<K\le C\Lambda}K^{a+2\gamma}+\Lambda^{-L}\\
&\lesssim_{\eps_1,L}
\Lambda^{\eps_1}\log(2\Lambda)
\max\{\Lambda^{a/2},\Lambda^{a+\gamma}\}+\Lambda^{-L}.
\end{aligned}
$$
Here the dyadic sum is bounded by its number of terms times the larger
endpoint value, including when $a+2\gamma=0$.

For $a\le0$ the multiplier $J_x^a$ is bounded on $L^p_{x,t}$, so
\eqref{eq:verticalall} bounds $J_x^a\mathcal A_\Lambda$ uniformly.
For $a>0$ use the single term of \eqref{eq:verticalall} and sum the
costs $K^a$ for $K\le C\Lambda$, obtaining $O_a(\Lambda^a)$, with the
remaining tail estimated above. Since
$$
\max\{0,a,a/2,a+\gamma\}=\max\{0,a+\gamma\},
$$
we obtain \eqref{eq:sliceband} by taking $\eps_1<\eps$, absorbing the
logarithm and restoring $\Lambda^\nu$.

Under \eqref{eq:slicefull} we have $\nu\le0$ and $\nu+a+\gamma<0$.
If $\nu<0$, then $\nu+\max\{0,a+\gamma\}<0$, and \eqref{eq:sliceband}
is summable in operator norm for sufficiently small $\eps$. If $\nu=0$,
then $a<-\gamma\le0$. Both $a/2$ and $a+\gamma$ are strictly negative.
Taking $\eps_1<\min\{-a/2,-a-\gamma\}$ makes the bounds for the
$J_x^a\mathcal R_\Lambda$ summable. For the other terms apply $J_x^a$
to the entire sum in \eqref{eq:verticalall}. These sums converge in
$L^p_{x,t}$ for every $f\in L^p_y$. Indeed, for $\Lambda\ge L$ one may
insert a common smooth high frequency cutoff on the input which is one
on $|\xi|\ge cL$ and zero for $|\xi|\le cL/2$, with $c$ small and fixed.
The resulting input tends to zero in $L^p_y$ as $L\to\infty$ by the
approximate identity property of the complementary cutoff. Thus
\eqref{eq:verticalall} gives the Cauchy criterion for the tails.

For Schwartz input the sum agrees with $J_x^a TJ_y^{-h}$ after adding
the low frequencies, by rapid decay of the input Fourier transform and
continuity of the Bessel multiplier on tempered distributions. Summing
the finite partition of the high frequency support and using density
proves \eqref{eq:spatial} under \eqref{eq:slicefull}.
\end{proof}

\section{Examples and necessary conditions}\label{sec:examples}

\subsection{The effect of a prescribed slicing}

We first give a test that uses only the definitions of the two norms.

\begin{proposition}\label{prop:literal}
For each $n\ge2$, each admissible signature and each $\mu\in\R$, there
is an operator \eqref{eq:introop} of symbol order $\mu$ satisfying
\eqref{eq:rank} and \eqref{eq:curvature} uniformly on its normalized
high frequency support, with compact base support in $1<t<2$, and
Schwartz inputs $f_\Lambda$ with $\|f_\Lambda\|_p$ constant in $\Lambda$
such that for every $a\in\R$ and $2\le p<\infty$,
$$
 \|J_x^a Tf_\Lambda\|_{L^p(\R^n\times[1,2])}\gtrsim_{a,p}\Lambda^\mu .
$$
In particular, for $\mu>0$ the spatial norm in \cite[(30)]{BHS} cannot be
bounded by the input $L^p$ norm under (H1) and (H2) alone.
\end{proposition}

\begin{proof}
Write $x=(u,v)\in\R^d\times\R$ and let $H=\diag(I_m,-I_b)$.
On a cone around $e_n$ take
\begin{equation}\label{eq:verticalexample}
 \phi(x,t,\xi)=u\cdot\xi'+t\xi_n+
                 v\frac{\xi'{}^\top H\xi'}{2\xi_n}.
\end{equation}
Use a smooth degree zero cutoff on the quadratic term alone, supported
in $\xi_n>0$ on the unit sphere and equal to one in a smaller cone.
This gives a smooth homogeneous phase for all $\xi\ne0$. The rows of
$\phi_{(u,t)\xi}$ form the identity. On the smaller cone, after placing
the $v$ component last, the frequency parametrization of the output
covector is $(\xi,Q(\xi))$ with $Q(\xi)=\xi'{}^\top H\xi'/(2\xi_n)$.
Its normal is proportional to $(-\nabla Q,1)$. For $a_0=(a_0',a_{0,n})\in\R^n$
the Hessian satisfies
$$
 a_0^\top Q''(\xi)a_0=\xi_n^{-1}
 (a_0'-a_{0,n}\xi'/\xi_n)^\top H(a_0'-a_{0,n}\xi'/\xi_n).
$$
It has kernel $\R\xi$ and indices $(m,b)$. The two rank conditions thus
hold uniformly on the compact set of directions used below. At the
direction $(0,\ldots,0,1)$ the spatial covector is zero and the time
covector is one.

Multiply $\xi_n^\mu$ by a smooth high frequency cutoff, an angular cutoff
supported inside the smaller cone and equal to one near the last unit
vector $e_n$, and a function $\chi\in C_c^\infty(\R^n\times(1,2))$.
This defines a single symbol in $S^\mu_{1,0}$, independent of $\Lambda$.
For $f_\Lambda(y)=e^{i\Lambda y_n}g(y)$ with $\wh g$ smooth and compactly
supported near the origin, change variables $\xi=\Lambda e_n+\eta$.
Then
$$
 \Lambda^{-\mu}e^{-i\Lambda t}Tf_\Lambda(x,t)
 \longrightarrow \chi(x,t)g(u,t)
$$
with all derivatives on a common compact support. Indeed, after removal
of the modulation the last term of \eqref{eq:verticalexample} and each of
its base derivatives are $O(\Lambda^{-1})$ on this support, and
$(\xi_n/\Lambda)^\mu$ tends uniformly to one.
Choose $\chi,g$ with nonzero limit. The input norm is $\|g\|_p$.
The convergence above holds in the Schwartz space after demodulation.
Since $J_x^a$ is an automorphism of that space and commutes with the time
modulation, we have
$$
 \Lambda^{-\mu}\|J_x^a Tf_\Lambda\|_{L^p(\R^n\times[1,2])}
 \longrightarrow \|J_x^a(\chi(x,t)g(u,t))\|_{L^p_{x,t}}>0.
$$
The spatial multiplier preserves the time support. In particular the
conclusion applies to $a=-\mu-\bar s_p+\sigma$ for every $\sigma<1/p$.
\end{proof}

For these same inputs and all real $a,h$ we have
$$
 \|J_x^a Tf_\Lambda\|_p\gtrsim_a\Lambda^\mu,\quad
 \|J_y^h f_\Lambda\|_p\lesssim_h\Lambda^h .
$$
The second inequality follows by scaling a smooth annular multiplier.
This proves the necessity of $h\ge\mu$ at any spatial order. In particular
no amount of smoothing in $x$ compensates for $\mu>0$ with $h=0$.
Taking the same symbol times a smooth annular cutoff which is one on the
input support gives the power $\mu-h$ in \eqref{eq:sliceband}.
In the examples below the same directional extension may be applied
to the nonlinear term of each phase.

The distinction also enters the reduction preceding \cite[(83)]{BHS}.
With the fixed spatial norm of Definition~25, the same example applies
even in the range $p\ge 2(n+1)/(n-1)$ of Theorem~26 there. The estimate
in (83), like \cite[Theorem~1.2]{BHSW}, concerns the unweighted output
and assumes $\mu<-\bar s_p+1/p$. It does not yield the prescribed
spatial estimate at positive orders. Indeed the modulation in the
example has time frequency $\Lambda$ and commutes with every spatial
Bessel potential. In the full space-time norm the same modulation
is detected by the frequency localization in Section~\ref{sec:mapping}.
\subsection{Compression with both signs}

The next examples have $|\phi_x|=|\xi|$. The lower powers agree with those
suggested by the oscillatory integral tests of \cite[\S4.2]{BHS} and
\cite[\S2]{HI}. We use the two blocks in \cite[\S6.6]{Wfirst}, now allowing
every value of $m$ in odd dimensions as well.

\begin{proposition}\label{prop:necessary}
For each signature and every $2\le p<\infty$ there is a fixed operator
of symbol order $\mu$ and a sequence of inputs supported in frequency
at $|\xi|\sim\Lambda$ for which
\begin{equation}\label{eq:sharpinput}
 \|Tf_\Lambda\|_p\gtrsim
 \Lambda^{\mu+\beta_\iota(p)}\|f_\Lambda\|_p .
\end{equation}
The operator may be chosen with $\phi_x=\xi$ and with output supported
in $1<t<2$. Hence $\mu\le-\beta_\iota(p)$ is necessary for
\eqref{eq:global} in this class. In \eqref{eq:spatial} it is necessary
that $h\ge a+\mu+\beta_\iota(p)$.
\end{proposition}

\begin{proof}
For the two constructions below take $Z=\R^n\times(1,2)$ when discussing
the canonical relation. Cut the symbols off smoothly near zero frequency
and extend the compactly supported outputs by zero.
We first obtain the second term of \eqref{eq:beta}. Write
$$
 j=m-s,\quad l=2s+1-n,\quad d=2b+2j+l,\quad m=b+2j+l.
$$
For the duration of the construction write
$\xi=(w,z,r,\xi_n)$ with $w=(u,v)\in\R^b\times\R^b$,
$z\in\R^{2j}$ and $r\in\R^l$. The letters $z$ and $h_0$ in this computation
refer to frequency variables. We use the corresponding subscripts on $x$.
A grid in dimension zero consists of one point and all factors in an empty
set of variables are understood to be one.

For $1<t<2$ let $A_t$ be the symmetric matrix with
$w^\top A_t w=|u+tv|^2$. On $\R^{2j}$ take the direct sums
$$
 C_t=\bigoplus_{i=1}^j
 \begin{pmatrix}t&\sqrt{1+t^2}\\\sqrt{1+t^2}&t\end{pmatrix},
 \quad
 B=\bigoplus_{i=1}^j\begin{pmatrix}0&1\\-1&0\end{pmatrix}.
$$
Use the phase $x\cdot\xi+P_t(\xi)$ on $\xi_n>0$, where
\begin{equation}\label{eq:blockphase}
 P_t(\xi)=
 \frac{w^\top(I+A_t)w+z^\top C_t z+(1+t)|r|^2}{2\xi_n}.
\end{equation}
The spatial mixed derivative is the identity. The cone has equation
$\tau=\partial_tP_t(\xi)$. Each two-dimensional block of $A_t'$ has
determinant $-1$, while each block of $C_t'$ has eigenvalues
$1\pm t/\sqrt{1+t^2}$. The angular indices are therefore
$(b+2j+l,b)=(m,b)$. The relation is closed off the total zero section.
Indeed, writing $H_t$ for the matrix of the numerator in
\eqref{eq:blockphase}, we have $y'-x'=H_t\xi'/\xi_n$ on the relation.
Since $H_t$ has bounded inverse, convergent base points force
$|\xi'|/\xi_n$ to stay bounded. If $\xi_n$ tends to zero, all input and
output covectors tend to zero.

Take a fixed symbol equal to $\xi_n^\mu$ at high frequencies in a small
cone around $e_n$, cut off smoothly to a slightly larger cone in $\xi_n>0$.
We also use a smooth compact space-time cutoff equal to one on a large
fixed ball in $x$ for $5/4\le t\le7/4$. Two compression identities are
$$
 \rank A_t=b,\quad \rank(C_t-B)=j.
$$
The second follows since each block has determinant
$t^2-(\sqrt{1+t^2}-1)(\sqrt{1+t^2}+1)=0$ and is nonzero.

Set $\rho=\Lambda^{-1/2}$, $\alpha=w/\Lambda$, $\zeta=z/\Lambda$
and $h_0=r/\Lambda$. In a small fixed cube in $\R^{2j}$ take a grid
$\Theta$ of spacing $\rho$. Fix nonzero smooth cutoffs $\chi,\psi,\psi_0$
of small compact support about the origin, with $\psi_0$ supported in
the ball of radius $1/4$. Define
$$
 \begin{aligned}
 \wh f_\Lambda(\xi)
 &=\Lambda^{-d/2}\chi(\xi_n-\Lambda)\psi(\alpha,h_0)
 e^{-i\Lambda(|\alpha|^2+|h_0|^2)/2}\\
 &\quad\times\sum_{\theta\in\Theta}
 \psi_0((\zeta-\theta)/\rho)e^{-i\Lambda B\theta\cdot(\zeta-\theta)} .
 \end{aligned}
$$
All the windows lie in the cone on which the symbol equals $\xi_n^\mu$.
Only the input has a longitudinal frequency window of width one.
Disjointness and $\#\Theta\sim\rho^{-2j}$ give $\|f_\Lambda\|_2\sim1$.
In the inverse transform, quadratic stationary phase in $(\alpha,h_0)$
cancels the factor $\Lambda^{(2b+l)/2}$ uniformly in $x$.
In the $\zeta$ integral the factor $\Lambda^j\rho^{2j}$ is one.
Integration by parts in each rescaled window bounds the remaining sum by
$$
 C_M\sum_{\theta\in\Theta}(1+|x_z-B\theta|/\rho)^{-M}\lesssim1
 \quad(M>2j),
$$
since $B$ is orthogonal. The longitudinal integral is bounded as well, so
$\|f_\Lambda\|_p\lesssim1$ for $p\ge2$.

Before the space-time cutoff let $g_t$ be the inverse Fourier transform of
$(\xi_n/\Lambda)^\mu e^{iP_t(\xi)}\wh f_\Lambda(\xi)$.
Then $\|g_t\|_2\sim1$. Write $\Pi_t$ and $\mathcal P_t$ for the orthogonal
projections onto $\ker A_t$ and $\operatorname{ran}(C_t-B)^\perp$,
respectively. Differentiation in frequency and Plancherel give
\begin{equation}\label{eq:secondmoment}
 \||x|g_t\|_2\lesssim1,\quad
 \||\Pi_t x_w|g_t\|_2\lesssim\Lambda^{-1},\quad
 \||\mathcal P_t x_z|g_t\|_2\lesssim\rho .
\end{equation}
Indeed $\Lambda/\xi_n=1+O(\Lambda^{-1})$. The $w$-gradient of the combined
phase is $A_t\alpha+O(\Lambda^{-1})$, and the $z$-gradient in the window
at $\theta$ is
$$
 (C_t-B)\theta+C_t(\zeta-\theta)+O(\Lambda^{-1}).
$$
The projections annihilate the respective first terms. Derivatives of
the cutoffs cost $O(\Lambda^{-1})$ in $w$ and
$O((\Lambda\rho)^{-1})=O(\rho)$ in $z$. The other first derivatives
of the phase and cutoffs are bounded. The squared norms add over the
disjoint windows, proving \eqref{eq:secondmoment}.

For a sufficiently large fixed $M_0$, a fixed positive amount of squared
$L^2$ norm lies in
$$
 \Omega_t=\{x:|x|\le M_0,\ |\Pi_t x_w|\le M_0/\Lambda,\
                 |\mathcal P_t x_z|\le M_0\rho\}
$$
by Chebyshev's inequality. Take the space-time cutoff equal to one there
for $5/4\le t\le7/4$. We have $|\Omega_t|\lesssim\Lambda^{-b}\rho^j$ since
the projections have ranks $b$ and $j$ and act on disjoint variables.
H\"older's inequality on $\Omega_t$ and integration in $t$ show that
$$
 \|T f_\Lambda\|_p\gtrsim
 \Lambda^{\mu+(b+j/2)(1/2-1/p)} .
$$

Since $b+j/2=B_\iota$ and $\|f_\Lambda\|_p\lesssim1$, this proves
\eqref{eq:sharpinput} for $2\le p\le p_\iota$.

\medskip
\noindent\textit{Concentration at a point.}
For the other term of \eqref{eq:beta} let
$$
 Q(\xi)=|\xi'|^2/(2\xi_n),\quad
 P(\xi)=(|\xi_+|^2-|\xi_-|^2)/(2\xi_n),
 \quad \xi'=(\xi_+,\xi_-)\in\R^m\times\R^b .
$$
Set $t_0=3/2$ and use $x\cdot\xi+Q(\xi)+(t-t_0)P(\xi)$ for $1<t<2$,
with the same type of symbol and a cutoff equal to one near $(0,t_0)$.
The spatial mixed derivative is again the identity, the signature is
unchanged and the numerator matrix for $Q+(t-t_0)P$ is uniformly invertible.
As before, the graph relation is closed off the total zero section.
Take $\wh f_\Lambda=e^{-iQ}\beta_*(\xi/\Lambda)$ with
$\beta_*\in C_c^\infty$ nonnegative, nonzero and supported in a small
annular patch inside the cone.
Plancherel gives $\|f_\Lambda\|_2\lesssim\Lambda^{n/2}$.
Quadratic stationary phase in the $d$ angular variables at each rescaled
radius gives $\|f_\Lambda\|_\infty\lesssim\Lambda^{n-d/2}$ uniformly in the
linear term. Thus $\|f_\Lambda\|_p\lesssim\Lambda^{(n+1)/2-1/p}$.
For $|x|+|t-t_0|\le c'/\Lambda$ with $c'$ sufficiently small, the remaining
phase has absolute value less than $1/2$, so the output has size
$\gtrsim\Lambda^{n+\mu}$. Comparing norms gives the power
$\mu+d/2-n/p$ in \eqref{eq:sharpinput}.

\medskip
\noindent\textit{Spatial orders and compact inputs.}
A smooth frequency cutoff equal to one on the input support gives a
dyadic operator of the required class in both examples. The part of the
output outside a fixed enlarged spatial annulus is bounded, even after
$J_x^a$, by $C_L\Lambda^{-L}\|f_\Lambda\|_p$ for every $L$, as in the
proof of Corollary~\ref{cor:sob}. On that annulus the smooth inverse
multiplier $J_x^{-a}$ has convolution norm $O(\Lambda^{-a})$. Hence
\eqref{eq:sharpinput} gives the lower bound
$$
 \frac{\|J_x^a Tf_\Lambda\|_p}{\|J_y^h f_\Lambda\|_p}
 \gtrsim \Lambda^{\mu-h+a+\beta_\iota(p)} .
$$
In combination with \eqref{eq:verticalexample} this proves sharpness of
the exponent in \eqref{eq:sliceband}. For $a=0$ it yields the sharpness
assertion of Theorem~\ref{thm:main}.

To restrict the inputs to a common compact set, let $\psi$ be a fixed
smooth compactly supported function equal to one on a sufficiently large
input ball. Wherever $1-\psi$ is nonzero and the output lies in the
amplitude support, $|\phi_\xi-y|\gtrsim 1+|y|$. Integration by parts at
rescaled frequency on annuli of radius $H\ge1$ gives
$C_L H^{n+\mu-L}(1+|y|)^{-L}$ for each kernel, with a further fixed
power of $H$ after any prescribed number of base derivatives. Summing
shows that the kernel of $T(1-\psi)$ is uniformly Schwartz in $y$
with all output derivatives, and has compact output support.
Since $f_\Lambda$ is unchanged by a smooth annular projection at
$\Lambda$, transfer this projection to the kernel. Its Schwartz
seminorms are then $O_L(\Lambda^{-L})$ for any $L$, by the rapid decay
of its Fourier transform and derivatives. Consequently
$$
 \|J_x^a T((1-\psi)f_\Lambda)\|_p\lesssim_{a,L}
 \Lambda^{-L}\|f_\Lambda\|_p.
$$
Here we may first take an even integer order larger than $\max(a,0)$
and then use an integrable Bessel kernel. The same argument applies to
\eqref{eq:verticalexample}. In \eqref{eq:global} take $a=h=0$ and use
$\|\psi f_\Lambda\|_p\lesssim\|f_\Lambda\|_p$. For general $h$ the inequality
$\|\psi f_\Lambda\|_{W^{h,p}}\lesssim\Lambda^h\|f_\Lambda\|_p$ follows by
smooth annular localization and rapid decay of $\wh\psi$ outside the
enlarged band. For example, insert the input projection and estimate
the off-band kernel of $\psi$ composed with this projection by integration
by parts in the Fourier variables, as for the output above. This proves all
the necessary conditions.
\end{proof}

\subsection{Uniformity on the high frequency support}

\begin{remark}\label{rem:compact}
The rank assumptions concern the closure of the normalized high frequency
support. They would be insufficient if they were tested only at finite
frequency points of the ordinary symbol support. We give the example of
\cite[\S1.2]{Wfirst} at general order. Unlike the obstruction in
Proposition~\ref{prop:literal}, the example here has $\phi_x=\xi$.
It concerns the interpretation of the support in (H1) and (H2).
Fix $t_0=3/2$ and $P$ as in the point concentration example. Write
$$
 q(t)=1+\int_0^{t-t_0}e^{-1/v^2}\dd v,
$$
where the integrand is defined to be zero at $v=0$.
Take $\phi=x\cdot\xi+q(t)P(\xi)$ and the symbol
$$
 A(x,t,\xi)=\chi(x)\xi_n^\mu
 \sum_{j\ge j_0}e^{-\sqrt j}\psi(j(t-t_0))\beta_0(\xi/4^j)
$$
on a small cone around $e_n$, extended by zero outside it.
Take $j_0>4$. Let $\chi$ equal one near zero and let $\psi$ be supported
in $(1,2)$ and equal to one on a nonempty subinterval. Choose $\beta_0$
supported on a small annular patch with disjoint dilates and equal to one
on a smaller open patch. All cutoffs are smooth with compact support.
As $\sup_j j^M e^{-\sqrt j}<\infty$ for every $M$, this is a
symbol of order $\mu$. Both ranks hold at each point of its ordinary
support because $q'(t)>0$ there. At the limiting base time $t_0$ the
curvature vanishes.

For $\Lambda=4^j$ choose $\wh f_j=e^{-iP}\beta_*(\xi/\Lambda)$ with
$\beta_*$ smooth, nonnegative and nonzero, supported where $\beta_0=1$.
The same angular stationary phase estimate as above gives
$\|f_j\|_p\lesssim\Lambda^{(n+1)/2-1/p}$ since the angular matrix is
invertible. On $|x|\le c'/\Lambda$ and the subinterval where
$\psi(j(t-t_0))=1$, one has
$\Lambda|q(t)-1|\le (2/j)4^j e^{-j^2/4}=o(1)$. Taking real parts
gives $|Tf_j|\gtrsim e^{-\sqrt j}\Lambda^{n+\mu}$. As $\phi_x=\xi$,
the same inverse multiplier argument as above yields, at
$a=-\mu-\bar s_p+\sigma$,
$$
 \frac{\|J_x^a Tf_j\|_p}{\|f_j\|_p}
 \gtrsim e^{-\sqrt j} j^{-1/p}\Lambda^\sigma .
$$
This diverges for every $\sigma>0$ and every real order $\mu$.
In particular one may take $0<\sigma<1/p$ in either conjecture.
The example fails the uniform curvature hypothesis used throughout
the paper.
\end{remark}

\appendix
\section{Radial projections via sum-product estimates}\label{app:sumproduct}

The proofs in the two appendices start with
the removal of pairs in heavy plates in Section~\ref{sec:radial}.
They use the same iteration and the same estimate for concentrated tubes.
They give independent estimates for diffuse tubes. Neither proof needs
the incidence theorem of Ren to deduce Lemma~\ref{lem:spans}.
Here we derive the incidence bound for the entire range of
Lemma~\ref{lem:finite-radial}. Appendix~\ref{app:planar} uses a planar
incidence theorem after a preliminary improvement of the tube exponent.

\subsection{An incidence estimate with two direction conditions}\label{a:setup}

We prove the special case of \cite[Theorem~1.8]{Ren} needed in
Section~\ref{sec:radial}, with hypotheses on the directions of the axes.
We follow the reductions to regular sets and
quasi-product sets in \cite[\S\S3--5]{Ren}. We give all three steps to specify
the passage from incidences on a subset of a Cartesian product to a bound
on an entire sumset, and to keep the covering condition at the square root
scale in the reduction to regular sets. The additive input will be the
discretized sum-product theorem of He \cite{He}.

Here $q\ge c+1$ and $c\ge1$ are integers. All point sets and line families,
including those assigned to individual cubes, are finite and nonempty.
At dyadic scale $\delta$ let $\mathcal P$ consist of dyadic $\delta$-cubes
in $[0,1)^q$ with centers $z_p$.
Each $p$ is assigned a set $\mathcal U(p)$ of affine lines at distance at
most $C\delta$ from $z_p$. The union $\mathcal U$ is separated at scale
$\delta$ in the line metric of Section~\ref{sec:radial}. Thus the separation
may be $c_0\delta$ for a fixed $c_0>0$. All constants may depend on these
fixed geometric constants. We write $\omega_L$ for either unit direction of
$L$ and use only conditions unchanged by its sign.

For $\delta\le r\le1$ the point condition with exponent $T$ and constant $K$
is
\begin{equation}\label{a:points}
 \#\{p\in\mathcal P:z_p\in B(x,r)\}\le K r^T\#\mathcal P .
\end{equation}
The direction conditions with exponents $\sigma,\tau$ and constant $K$ are
\begin{equation}\label{a:directions}
 \frac{\#\{L\in\mathcal U(p):\dist(\omega_L,V)\le r\}}{\#\mathcal U(p)}
 \le K r^\alpha
 \quad\text{for }(\dim V,\alpha)=(1,\sigma),\ (c,\tau)
\end{equation}
for every linear subspace $V$ of the indicated dimension and every $p$.
For $c=1$ we impose both conditions. Fixed dilations of a test change its
bound by a constant, using the total count for radii larger than one.

\begin{proposition}\label{prop:app-inc}
Suppose $c-1/4<t'<t\le c$ and $\tau>0$.
There are $\eps>0$ and $\delta_0>0$, uniform for $0\le\sigma\le t'$,
such that if \eqref{a:points} holds with $T=t$ and
\eqref{a:directions} holds, both with $K=\delta^{-\eps}$ and
$\delta\le\delta_0$, then
\begin{equation}\label{a:bound}
 \#\mathcal U\ge\delta^{-2\sigma-\eps}.
\end{equation}
\end{proposition}

We first work with a fixed $\sigma<t$ and $\sigma<c$.
In a contradiction argument at scales $\delta\to0$ we use
$A\lesssim_* B$ for $A\le\delta^{-o(1)}B$, and $A\sim_* B$ when
the comparison holds both ways. Thus $A\lesssim_* B$ implies
$A\le\delta^{-\xi}B$ eventually along the sequence for each fixed $\xi>0$.
The $o(1)$ is uniform in the points, lines and tests under consideration.
A fixed power of $\delta$ in place of $\delta$ gives the same convention.
For instance, failure of \eqref{a:bound} for every $\eps>0$ would give
a sequence with $K\lesssim_*1$ and $\#\mathcal U\lesssim_*\delta^{-2\sigma}$,
by taking $\eps\to0$ and then choosing successively smaller scales.

\subsection{The quasi-product estimate}\label{a:qp-section}

Write $\mathcal N_r(E)$ for the least number of balls of radius $r$
covering $E$.
In fixed dimension, multiplying the radius by a factor whose size and
reciprocal are $\lesssim_*1$ changes $\mathcal N_r(E)$ by at most such a factor,
by covering each larger ball by smaller balls.

\begin{lemma}\label{lem:qp}
Let $0\le\sigma<c$ and $b,\kappa>0$. Fix the bounds on the points and
line parameters and the incidence and separation constants $C,c_0$ below.
There is $\eta>0$ such that
the following holds at all sufficiently small scales $\delta$.
Let $D\subset[0,1]$ be a finite nonempty set and let
$X_u\subset\R^{q-1}$, $u\in D$, be uniformly bounded, $c_0\delta$-separated
sets of cardinality at least $\delta^{-\sigma+\eta}$. Suppose
$$
 \frac{\#(D\cap I)}{\#D}\le\delta^{-\eta}|I|^b,\quad
 \frac{\#\{x\in X_u:\dist(x,V)\le r\}}{\#X_u}
 \le\delta^{-\eta}r^\kappa
$$
for intervals with $\delta\le |I|\le1$, affine $(c-1)$-planes $V$ and
$\delta\le r\le1$. Suppose a family of lines $x=a+u w$ has uniformly
bounded, $c_0\delta$-separated parameters $(a,w)$, and each $(x,u)$ with
$x\in X_u$ is within horizontal distance $C\delta$ of at least
$\delta^{-\sigma+\eta}$ lines at height $u$. Then this family has at
least $\delta^{-2\sigma-\eta}$ members.
\end{lemma}

\begin{proof}
We use the three-height construction of \cite[\S3]{Ren}, retaining the
relation on endpoint pairs until we have extracted two sets with a small
full sumset. To finish the argument we average a sum with several scalar
coefficients.

Suppose there are counterexamples with $\eta\to0$ and $\delta\to0$.
Set $N=\delta^{-\sigma}$ locally in this proof. Write $\mathcal T$ for the
lines and $\mathcal T(u)$ for those incident to some point at height $u$.
A line meets $O(1)$ points at this height by separation. Hence
$$
 \#X_u\sim_*N,\quad
 \#\mathcal T(u)\sim_*\#\mathcal T\sim_*N^2,\quad
 \#\mathcal T(u)/\#\mathcal T\gtrsim\delta^{3\eta}.
$$
With independent uniform heights $u_1,u_2,u$, the expected number of
common lines is
$$
 \sum_{L\in\mathcal T}\Pr\{L\in\mathcal T(u)\}^3
 \gtrsim \delta^{9\eta}\#\mathcal T
$$
by Jensen's inequality. Choose $C_1 b>11$ and set
$\rho=\delta^{C_1\eta+1/\sqrt{\log(1/\delta)}}$.
Eventually $\rho\ge\delta$, and triples with two heights at distance
less than $\rho$ contribute at most
$C\delta^{-\eta}\rho^b\#\mathcal T=o(\delta^{9\eta}\#\mathcal T)$.
We can therefore fix $u_1,u_2$ and a set $D_1\subset D$ of size
$\gtrsim_*\#D$ such that, for each $u\in D_1$, the three heights are
pairwise at distance at least $\rho$ and have $\gtrsim_*N^2$ common
lines. Indeed, first fix two heights preserving the lower bound for the
average and then discard values below half that average, using
$\#\mathcal T$ as an upper bound.

Let $X=X_{u_1}$, $Y=X_{u_2}$ and
$r_u=(u-u_1)/(u_2-u)$. A common line specifies a pair $(x,y)\in X\times Y$
by choosing one incident point at each endpoint. Its multiplicity is
$\lesssim_*1$, since the two endpoints determine the parameters
within $O(\delta/\rho)$ and the parameters are separated.
Denote the resulting edge set by $G_u$. Interpolation along the lines gives
\begin{equation}\label{a:restricted}
 \#G_u\gtrsim_* N^2,\quad
 \mathcal N_\delta(\{x+r_u y:(x,y)\in G_u\})\lesssim_*N .
\end{equation}
In fact each sum on the left is within $O((1+|r_u|)\delta)$ of
$(1+r_u)X_u$, and $|r_u|+|r_u|^{-1}\lesssim_*1$.

\medskip
\noindent\textit{Extracting a rectangle.}
For clarity we give the graph argument underlying this use of the
Balog--Szemer\'edi--Gowers theorem. We use the three-edge walks of
\cite[Appendix~A]{Ren} in the setting of \cite[\S3.4]{Ren}.
Fix $u$ and let $\alpha=\#G_u/(\#X\,\#Y)$. Retain the left vertices
of degree at least $\alpha\#Y/2$, losing at most half the edges.
Call an ordered pair of retained vertices bad if they have fewer than
$\gamma\#Y$ common neighbors, where $\gamma=\alpha^5/10^5$.
Choose a right vertex uniformly and let $U$ be its retained neighbors.
With probability at least $\alpha/4$ we have $\#U\ge\alpha\#X/4$,
whereas the expected number of bad pairs in $U$ is at most
$\gamma(\#X)^2$. Thus we may choose $U$ of this size with at most
$$
 8\gamma(\#X)^2/\alpha\le\alpha(\#U)^2/64
$$
bad pairs. Remove vertices with more than $\alpha\#U/8$ bad partners
in $U$, obtaining $A_u$ of size at least $7\#U/8$. Let $B_u$ consist of
vertices of $Y$ with at least $\alpha\#U/4$ neighbors in $U$.
Counting edges out of $U$ gives $\#B_u\ge\alpha\#Y/4$.

For every $x\in A_u$ and $y\in B_u$ there are at least
$(\alpha\#U/8)\gamma\#Y\gtrsim_*N^2$ walks $x,y',x',y$ of three edges.
First choose a neighbor $x'$ of $y$ in $U$ forming a good pair with $x$,
then choose a common neighbor $y'$. Repeated vertices are allowed.
Each walk gives
$$
 x+r_u y=(x+r_u y')-(x'+r_u y')+(x'+r_u y).
$$
Cover the restricted sums in \eqref{a:restricted} by $\lesssim_*N$
balls of radius $\delta$. For fixed $x,y$, the first and last balls in
a triple of covering balls determine $y',x'$ up to $\lesssim_*1$ choices
by separation. Hence each pair uses $\gtrsim_* N^2$ distinct triples.
A triple determines the sum to within $3\delta$ of a point.
Taking a $10\delta$-separated set of sums and comparing with the
$\lesssim_*N^3$ possible triples gives
\begin{equation}\label{a:rect}
 \#A_u\sim_*\#B_u\sim_*N,\quad \mathcal N_\delta(A_u+r_u B_u)\lesssim_*N .
\end{equation}

\medskip
\noindent\textit{Common sets at many heights.}
Write $R_u=A_u\times B_u$. For independent uniform $u,v\in D_1$,
Cauchy--Schwarz on $X\times Y$ gives
$$
 \mathbb E\#(R_u\cap R_v)\ge
 \frac{(\mathbb E\#R_u)^2}{\#X\,\#Y}\gtrsim_*N^2 .
$$
Since $\#R_u\lesssim_*N^2$, we may fix $u_*\in D_1$ and a set
$D'\subset D_1$ of size $\gtrsim_*\#D$ such that, writing
$A_*=A_{u_*}$ and $B_*=B_{u_*}$, we have
$$
 \#(A_u\cap A_*)\gtrsim_*N,\quad
 \#(B_u\cap B_*)\gtrsim_*N\quad (u\in D').
$$
Indeed the product satisfies the corresponding lower bound, and each
factor is $\lesssim_*N$. We may include $u_*$ in $D'$.

We use Ruzsa's triangle inequality for covering numbers
\cite[Lemma~2.23]{Ren},
\begin{equation}\label{a:ruzsa}
 \mathcal N_\delta(U-W)\mathcal N_\delta(V)
 \lesssim \mathcal N_\delta(U-V)\mathcal N_\delta(V-W).
\end{equation}
For each member of a maximal $10\delta$-separated subset of $U-W$
fix a representation $x-z$. For every $y$ in a maximal
$10\delta$-separated subset of $V$ record the two covering balls
containing $x-y$ and $y-z$. Two identical records would give values of
$x-z$ at distance at most $4\delta$, hence the same representation,
and then values of $y$ at distance at most $2\delta$. This proves
\eqref{a:ruzsa} by packing. Only bounded sets are used.

By \eqref{a:rect} and \eqref{a:ruzsa}, taking $-r_u B_u$ as the middle
set gives $\mathcal N_\delta(A_u-A_u)\lesssim_*N$. Taking $-A_u$ as the middle
set for $r_u B_u-r_u B_u$ gives $\mathcal N_\delta(B_u-B_u)\lesssim_*N$.
Here the covering numbers of the middle sets are $\gtrsim_*N$, by
separation and the bounds for $r_u$. Using the two intersections as
middle sets now gives
$$
 \mathcal N_\delta(A_*-A_u)+\mathcal N_\delta(B_*-B_u)\lesssim_*N .
$$
For $r=r_u$ first compare $A_*+rB_u$ with $A_u+rB_u$ by taking $A_u$
as the middle set. Then replace $B_u$ by $B_*$ with middle set $-rB_u$.
Thus $\mathcal N_\delta(A_*+rB_*)\lesssim_*N$. Set $r_*=r_{u_*}$. One more use
of \eqref{a:ruzsa}, with $U=A_*$, $V=-rB_*$ and $W=(r/r_*)A_*$, gives
\begin{equation}\label{a:scalars}
 \mathcal N_\delta(A_*+aA_*)\lesssim_*N\quad
 \left(a\in E:=\{-r_u/r_*:u\in D'\}\right),
\end{equation}
since $V-W=-(r/r_*)(A_*+r_* B_*)$.

The same bound holds for $a=1$. Here are details of the small doubling
argument of Petridis \cite{Pet}. Round $A_*$ to the $\delta$-lattice
and write $A$ for the rounded set. Each lattice point has bounded
multiplicity, and $\#(A-A)\lesssim_* \#A$ by the difference bound.
Choose a nonempty $D_0\subset -A$ minimizing
$K=\#(D_0+A)/\#D_0$, so $K\lesssim_*1$. For every finite $Y_0$,
$$
 \#(D_0+A+Y_0)\le K\#(D_0+Y_0).
$$
Indeed add the translates $D_0+y$, $y\in Y_0$, one at a time. If $l$
points of a translate are already present, their sum with $A$ has at
least $Kl$ points by minimality, and is already present among the
enlarged translates. The increase on the left is at most
$K(\#D_0-l)$. Taking $Y_0=A$ gives
$\#(A+A)\le K^2\#D_0$. Undoing the rounding changes distances by
$O(\delta)$, which proves the assertion.

\medskip
\noindent\textit{A short interval of scalars.}
Take $\theta=(c-\sigma)/(5c)$ and $b_0=\min(b,1/2)$.
We apply the iterated sum-product theorem of He
\cite[Theorem~5 of the preprint]{He} in the algebra $\R$.
In the form we use, for fixed $b_0,\theta>0$ there are $\epsilon_H>0$ and
a fixed integer $h_H$ with the following property. Suppose a set in
$B(0,\delta^{-\epsilon_H})\subset\R$ contains
$-1$ and has covering numbers at least
$\delta^{\epsilon_H}R^{-b_0}$ at every radius $R\ge\delta$.
For small $\delta$, sums, differences and products of its elements
using at most $h_H$ operations give a $\delta$-net of the interval
$[0,\delta^\theta]$. Indeed we take $\epsilon_0=\theta/2$ there and
use $[0,\delta^\theta]\subset B(0,\delta^{\theta/2})$. With He's convention that subalgebras
contain the identity, $\R$ has no proper real subalgebra. Signed generators
are allowed since $1=(-1)^2$, $0=1-1$ and $-a=0-a$.

The set $E$ contains $-1$, has $|a|\lesssim_*1$ for every $a\in E$,
and satisfies $\mathcal N_R(E)\gtrsim_* R^{-b_0}$ for $\delta\le R\le1$.
Indeed
$$
 |r_u-r_v|=\frac{|u_2-u_1|\,|u-v|}{|u_2-u|\,|u_2-v|}.
$$
The preimage in $D'$ of an $R$-ball lies in an interval of length
$\lesssim_*R$ by the separation of $u_1,u_2$ and the bounds on $r_*$.
The height condition and $\#D'\gtrsim_*\#D$ give the asserted lower
bound. For $R>1$ use nonemptiness. These estimates meet the hypotheses
with the fixed $\epsilon_H$ for small enough $\delta$.

We also use He's approximate ring lemma
\cite[Lemma~30(i), (ii) and (iv) of the preprint]{He}. For a bounded set
$X_0\subset\R^{q-1}$ the relevant test on a scalar $a$ is
$$
 |a|\le\delta^{-e},\quad
 \mathcal N_\delta(X_0+aX_0)\le\delta^{-e}\mathcal N_\delta(X_0),
 \quad X_0\subset B(0,\delta^{-e}).
$$
If the identity and two scalars pass the test, their sum, difference
and product pass it with $O(e)$ in place of $e$. Perturbations of size
at most $\delta$ also preserve the test with this change. For any fixed
number $L$ of such scalars one has
$\mathcal N_\delta(X_0+\sum_{i=1}^L a_i X_0)\lesssim
\delta^{-O_L(e)}\mathcal N_\delta(X_0)$. These are the scalar multiples of the
identity in the endomorphism version of the lemma.
Apply this with $X_0=A_*$, using \eqref{a:scalars} and the doubling
bound. Given any desired exponent $\xi>0$, first fix $h_H$ and $L$,
then choose $e>0$ small enough in terms of $\xi,h_H,L,q$ and finally take
$\delta$ small. The initial exponent $e$ is independent of the fixed
tolerance $\epsilon_H$ in the sum-product theorem. The resulting loss
is at most $\delta^{-\xi}$. Fixing one summand in the translate
by $A_*$ therefore gives
\begin{equation}\label{a:manysums}
 \mathcal N_\delta\left(\sum_{i=1}^L a_i A_*\right)\lesssim_*N
 \quad(0\le a_i\le\delta^\theta).
\end{equation}
The implicit loss is uniform in all these coefficients.

\medskip
\noindent\textit{Averaging independent coefficients.}
Choose an integer $l$ with $\theta\kappa l/2>c$ and take $L=cl$.
Let $X_i,X'_i$ be independent uniform points of $A_*$ and write
$Z_i=X_i-X'_i$. For each linear subspace $V$ of dimension at most
$c-1$, conditioning on $X'_i$ and using $\#A_*\gtrsim_*\#X$ gives
$$
 \Pr\{\dist(Z_i,V)\le\delta^\theta\}
 \lesssim_*\delta^{\theta\kappa}\le\delta^{\theta\kappa/2}
$$
for small $\delta$. Partition the indices into $c$ groups of $l$.
From each group in turn choose one column $Z_i$ at distance at least
$\delta^\theta$ from the span of previously chosen columns. On
conditioning on the earlier groups the probability that all $l$ choices
fail is at most $\delta^{\theta\kappa l/2}$. Outside an event of
probability at most $c\delta^{\theta\kappa l/2}$, the chosen $c$ columns
therefore have exterior product of norm at least $\delta^{c\theta}$.

Now take the $a_i$ independently uniform on $[0,\delta^\theta]$ and
independent of the columns. On success, fix the columns and the
coefficients on unselected indices. Project onto the span of the selected
columns and change variables in the $c$ remaining coefficients. Their
density costs $\delta^{-c\theta}$ and the inverse Jacobian costs at most
$\delta^{-c\theta}$. Hence
$$
 \Pr\left\{\left|\sum_{i=1}^L a_i Z_i\right|\le2\delta\right\}
 \lesssim \delta^{\theta\kappa l/2}+\delta^{c(1-2\theta)} .
$$
Both exponents exceed $\sigma$. For each fixed coefficient
vector, partition the support of $\sum_i a_iX_i$ by the covering balls
in \eqref{a:manysums}, assigning overlaps to the first ball. The probability
that the two independent copies with these same coefficients fall in
the same piece is at least the reciprocal of the number of balls by
Cauchy--Schwarz. This gives a lower bound $\gtrsim_*\delta^\sigma$,
also after averaging the coefficients. The contradiction proves
Lemma~\ref{lem:qp}.
\end{proof}

\subsection{Splitting a configuration at one scale}\label{a:split-section}

We will need a product inequality for ratios of line counts to degrees.
Compare the decompositions in \cite{OS} and \cite[Proposition~2.13]{Ren}.
We use the separated line model of Section~\ref{a:setup}. In particular,
a line can be at a fixed multiple of the working scale from a cube center.
We distinguish the number of original lines represented by a coarse line
from the number of incidences with this coarse line in a particular cube.

\begin{lemma}\label{lem:split}
Let $0<\delta<r<1$ be dyadic. Suppose that the $\delta$-cubes $p$ are
grouped into their dyadic $r$-ancestors $Q\in\mathcal Q_0$ and that each
$Q$ contains between $K$ and $2K$ of them. Let each $p$ be assigned $M$
lines as in Section~\ref{a:setup}, with union $\mathcal U$, satisfying
\eqref{a:directions} with constant $C_1$. In this lemma $\LL$ denotes a
fixed power of $1+\log(1/\delta)$ and may increase from line to line.
There exist the following two configurations.
\begin{enumerate}
\item At scale $r$ there is a family $\mathcal Q\subset\mathcal Q_0$ with
$\#\mathcal Q\gtrsim\#\mathcal Q_0/\LL$. Each $Q\in\mathcal Q$ has
$m$ assigned lines $\mathcal H(Q)$, with union $\mathcal H$.
They are obtained by a single rounding of the original lines in the
line metric to within $O(r)$. The numbers $S_H$ of original lines
rounded to $H$ satisfy $S\le S_H<2S$ for one $S$ and all $H\in\mathcal H$.
For each $Q$ and each $H\in\mathcal H(Q)$, the number of pairs
$(p,L)$ with $p\subset Q$, $L\in\mathcal U(p)$ and $L$ rounded to $H$
is $\gtrsim KM/(m\LL)$.
\item In one of these $Q$, dilated and translated to the unit cube, there is
a family of $\gtrsim K/\LL$ of its original cubes, now at scale $\delta/r$.
Each has $M'$ assigned lines, with union $\mathcal U'$.
\end{enumerate}
Both configurations satisfy \eqref{a:directions} with constant
$O(C_1\LL)$ at the corresponding scales. The new incidence and separation
constants depend only on the original geometric constants and dimension.
Moreover
\begin{equation}\label{a:split}
 \frac{\#\mathcal H}{m}\frac{\#\mathcal U'}{M'}
 \lesssim\LL\frac{\#\mathcal U}{M}.
\end{equation}
\end{lemma}

\begin{proof}
Use a maximal $r$-separated net of lines with closest points to the
origin in a fixed ball, and round each $L\in\mathcal U$ to a nearest
net line $H$, resolving ties once for each $L$. A change of size $r$
in line space changes distance to the line on a fixed bounded set by
$O(r)$. The line families at all scales have cardinalities bounded by
a fixed power of $\delta^{-1}$. For example, the entries of the direction
projection and the coordinates of the closest point lie in fixed bounded
intervals, and separation implies a comparable separation of these vectors.
Thus each dyadic grouping by a positive integer count below uses at most
$O(1+\log(1/\delta))$ classes.

Start with the $M\#\mathcal P$ pairs $(p,L)$ with $L\in\mathcal U(p)$.
Group them by the dyadic size of $S_H$ and keep the class with the most
pairs, say $S\le S_H<2S$. Next group by the dyadic size of the number
of remaining pairs for a given $(Q,H)$. Keep a class with the most pairs
again. Each surviving $(Q,H)$ accounts for between $B$ and $2B$ pairs
for a common $B$. We still have $\gtrsim KM\#\mathcal Q_0/\LL$ pairs
and each $Q$ accounts for at most $2KM$. Discard the blocks with fewer
than half the average number of remaining pairs. A proportion
$\gtrsim1/\LL$ of the original blocks survives and each of these accounts
for $\gtrsim KM/\LL$ pairs. Group these blocks by the dyadic size of the
number of their coarse lines, keep the most numerous class and take the
same number $m$ of lines from each, retaining at least half its lines.
This yields $\mathcal Q,\mathcal H(Q)$ with
$$
 mB\gtrsim KM/\LL,\quad \#\mathcal H\le\#\mathcal U/S .
$$
For a direction test of width $u\ge r$ on $\mathcal H(Q)$, if $l$ lines
are counted then at least $lB$ original pairs have directions in the
test enlarged to width $O(u)$. On each of the at most $2K$ original
cubes the count is $O(C_1 M u^\alpha)$ for the corresponding exponent
$\alpha$. Dividing by $mB$ gives the required fraction.

Fix a surviving $Q$. Dilate it to the unit cube and round its surviving
original lines to a separated net at scale $\delta/r$. This second rounding
depends on $Q$ and the line, independently of the small cube of incidence.
The lines remain within $O(\delta/r)$ of the corresponding rescaled
centers. For each $p\subset Q$ and new line $L'$ count the surviving pairs
$(p,L)$ giving $L'$. Group the pairs by the dyadic size of this count,
retaining a class with $\gtrsim KM/\LL$ pairs in which each
nonempty $(p,L')$ has multiplicity between $B'$ and $2B'$.
Since at most $M$ pairs belong to one $p$, retaining the cubes with
at least half the average count leaves $\gtrsim K/\LL$ cubes.
Group by the number of their distinct new lines and truncate as in the
coarse step. The retained cubes have common degree $M'$ with
$M'B'\gtrsim M/\LL$. Each direction test at width $u\ge\delta/r$
counting $l$ new lines at one retained cube accounts for at least $lB'$
original lines there with directions in a band of width $O(u)$, since
the dilation preserves directions. This proves the fine direction bound.

Each distinct new line has at least $B'$ original preimages, as seen
by taking any one cube to which it is assigned. The preimages for different
new lines are disjoint because the rounding in $Q$ was fixed. All of them
were sent in the first rounding to the $m$ lines retained at $Q$.
Consequently
$$
 \#\mathcal U'\le 2mS/B',\quad
 \frac{\#\mathcal H}{m}\frac{\#\mathcal U'}{M'}
 \le\frac{2\#\mathcal U}{B'M'}
 \lesssim\LL\frac{\#\mathcal U}{M}.
$$
This proves \eqref{a:split}.
\end{proof}

\subsection{The incidence estimate for regular point sets}\label{ar:regular}

The regularity condition below gives an upper bound on the number of occupied cubes
at the intermediate scale $\Delta$. We follow the reduction to a family of transverse
sections in \cite[\S4]{Ren}. We give the counting and projection arguments for the
direction tests used here and apply Lemma~\ref{lem:qp} to the resulting sections.

\begin{lemma}\label{lem:reg-inc}
Fix $0\le\sigma<c$, $\tau>0$ and $\max(\sigma,c-1)<T_{\min}\le q$.
There is an $\eps_R>0$ such that the following holds for all sufficiently
small dyadic $\Delta$ and all $T\in[T_{\min},q]$. Consider a configuration
as in Section~\ref{a:setup} with $\delta=\Delta^2$ and
$\#\mathcal U(p)=M$ for every $p\in\mathcal P$. Suppose that
\eqref{a:points} and \eqref{a:directions} hold with $K=\delta^{-\eps_R}$
and that at most $\delta^{-\eps_R-T/2}$ dyadic $\Delta$-cubes contain
a member of $\mathcal P$. Then
$$
 \frac{\#\mathcal U}{M}\ge\delta^{-\sigma-\eps_R}.
$$
\end{lemma}

\begin{proof}
Otherwise there is a sequence of counterexamples with $\eps_R\to0$ and
$\Delta\to0$. Pass to a subsequence on which the point exponents $T_j$ converge
to $T\in[T_{\min},q]$. Replacing $T_j$ by $T$ costs at most
$\delta^{-|T_j-T|}$ in the ball and cube counts. We use $\lesssim_*$ and
$\sim_*$ along this sequence, allowing factors $\Delta^{-o(1)}$.
In particular $\#\mathcal U/M\lesssim_*\delta^{-\sigma}$. The fraction of
centers within $C\delta$ of a given line is $\lesssim_*\delta^{T-1}$, by
covering its neighborhood in the unit cube by $O(\delta^{-1})$ balls of
radius $O(\delta)$. Counting the $M\#\mathcal P$ incidences gives
$\#\mathcal U/M\gtrsim_*\delta^{1-T}$, so $T-\sigma\le1$.

\medskip
\noindent\textit{The line counts at the two scales.}
Consider a configuration at scale $h=\delta$ or $\Delta$ with the ball
and one-dimensional direction bounds of exponents $T$ and $\sigma$ up to the
allowed factors. Write $\mathcal A$ for its cubes, $\mathcal V$ for its lines
and $m$ for the common number of assigned lines per cube. We allow fixed
multiples of $h$ in the separation and incidence conditions. Set
$$
 u=\min(T,q-1),\quad \theta=\frac{u-\sigma}{q-1-\sigma}\in(0,1].
$$
We show that
\begin{equation}\label{ar:moment}
 m\gtrsim_* h^{-\sigma},\quad
 \frac{\#\mathcal V}{m}\gtrsim_* h^{-\sigma}(m h^\sigma)^\theta .
\end{equation}
The first bound follows by testing a band of width $h$ about any one assigned
direction. For $p,p'\in\mathcal A$ set $v=|z_p-z_{p'}|+h$. A line assigned to
both cubes has direction within $O(h/v)$ of the line joining the centers if
$v\ge2h$. For $v>1$ enlarge the width to at least $h$, which costs
only a fixed factor since $v\le\sqrt q+1$. This gives the first of the two bounds in
$$
 \#(\mathcal V(p)\cap\mathcal V(p'))
 \lesssim_*\min\{m(h/v)^\sigma,v^{-(q-1)}\}.
$$
For the second, cover the cap by $O(v^{-(q-1)})$ direction balls of radius $h$.
In each ball the closest points of the lines to the origin vary by $O(h)$,
since they are within $O(h)$ of the projections of $z_p$ onto the corresponding
orthogonal complements. Separation bounds the number of such lines by a constant.
For $v<2h$ use all directions and the bound $m$ for the first estimate.

Taking the two bounds with powers $1-\theta$ and $\theta$ gives an upper
bound $\lesssim_*(m h^\sigma)^{1-\theta}v^{-u}$. The ball condition gives
$\sum_{p,p'}v^{-u}\lesssim_*(\#\mathcal A)^2$ by summing $O(r^{T-u})$
up to the allowed factors over dyadic shells $v\sim r$ from $h$ to $O(1)$.
Thus Cauchy--Schwarz in the line variable gives
$$
 (m\#\mathcal A)^2
 \le\#\mathcal V\sum_{p,p'}\#(\mathcal V(p)\cap\mathcal V(p'))
 \lesssim_*\#\mathcal V\,(m h^\sigma)^{1-\theta}(\#\mathcal A)^2,
$$
which proves \eqref{ar:moment}. In particular, when $T>q-1$ we use
$\theta=1$ here and keep the exponent $T$ in the point counts below.
At $h=\delta$, the upper bound on $\#\mathcal U/M$ now implies
$$
 M\sim_*\Delta^{-2\sigma},\quad \#\mathcal U\lesssim_*\Delta^{-4\sigma}.
$$

Write $N=\#\mathcal P$ and group the occupied $\Delta$-cubes $Q$ by the
dyadic size of $K_Q=\#\{p\in\mathcal P:p\subset Q\}$. There are
$O(1+\log(1/\Delta))$ classes. Choose one, denoted by $\mathcal Q_0$,
containing the largest number of cubes $p$, and write $K$ locally for
the dyadic integer such that $K\le K_Q<2K$ in this class. The ball bound gives
$K\lesssim_*N\Delta^T$, and $\#\mathcal Q_0\lesssim_*\Delta^{-T}$ by hypothesis.
Since $K\#\mathcal Q_0\gtrsim_*N$, we have
$$
 K\sim_* N\Delta^T,\quad \#\mathcal Q_0\sim_*\Delta^{-T}.
$$
The centers $z_Q$ satisfy the ball bound of exponent $T$ at scale $\Delta$.
Indeed, the cubes $p$ in blocks with $z_Q\in B(z,r)$ have centers in
$B(z,O(r))$ for $r\ge\Delta$, and we divide their count by $K\#\mathcal Q_0$.
Within each $Q$, the fraction of points $(z_p-z_Q)/\Delta$ in any ball
of radius $r\ge\Delta$ is $\lesssim_*N(r\Delta)^T/K\lesssim_*r^T$.
Both bounds persist on subsets of relative size $\gtrsim_*1$.

Write $\mathcal U_0$ for the union of the families $\mathcal U(p)$ over
the cubes $p$ in the blocks of $\mathcal Q_0$. Apply Lemma~\ref{lem:split}
to these cubes, counting preimages of coarse lines only in $\mathcal U_0$.
Let $\mathcal Q$
be the retained blocks, $\mathcal H(Q)$ their families of $m$ coarse lines,
and $\mathcal H$ the union of these families. Write $\mathcal U'$ and $M'$
for the line family and degree in the rescaled fine configuration.
Both configurations have scale $\Delta$, the ball bound just proved and the
direction bounds from Lemma~\ref{lem:split}. Hence by \eqref{ar:moment}
both factors on the left below are $\gtrsim_*\Delta^{-\sigma}$, while
$$
 \frac{\#\mathcal H}{m}\frac{\#\mathcal U'}{M'}
 \lesssim_*\frac{\#\mathcal U}{M}\lesssim_*\Delta^{-2\sigma}.
$$
The coarse factor is therefore $\sim_*\Delta^{-\sigma}$, so \eqref{ar:moment}
gives $m\sim_*\Delta^{-\sigma}$ and $\#\mathcal H\sim_*\Delta^{-2\sigma}$.
The numbers $S_H$ of lines in $\mathcal U_0$ mapped to $H\in\mathcal H$ are
comparable and sum to at most $\#\mathcal U$. Consequently
\begin{equation}\label{ar:preimages}
 S_H\lesssim_*\Delta^{-2\sigma}\quad(H\in\mathcal H).
\end{equation}

For each $Q\in\mathcal Q$ and $H\in\mathcal H(Q)$, Lemma~\ref{lem:split}
provides $\gtrsim_* KM/m\gtrsim_* K\Delta^{-\sigma}$ pairs $(p,L)$ with
$p\subset Q$, $L\in\mathcal U(p)$ and $L$ mapped to $H$. Each $p$ contributes
$\lesssim_*M\Delta^\sigma\lesssim_*\Delta^{-\sigma}$ pairs by the
direction test, since all these lines are within $O(\Delta)$ of $H$ in line
space. Keep those $p$ contributing at least half the average over the $K_Q$
cubes. They account for at least half the pairs. Thus the resulting family
$\mathcal P_{Q,H}$ has size $\gtrsim_*K$, and each of its members has
$\gtrsim_*\Delta^{-\sigma}$ distinct assigned lines mapped to $H$.

\medskip
\noindent\textit{Projection within a block.}
Fix $Q$ and let $\mu$ be the uniform probability on the $K_Q$ points
$(z_p-z_Q)/\Delta$ in this block. Average uniformly over $H\in\mathcal H(Q)$.
Write $\pi_H$ for orthogonal projection onto $\omega_H^\perp$ and
$\nu_H=(\pi_H)_*\mu$. Set
$$
 k=c-1,\quad \beta=\tfrac12\min(\tau,T-k)>0,\quad
 V(x_0,\ldots,x_c)=\left|\bigwedge_{i=1}^c(x_i-x_0)\right|.
$$
We have
\begin{equation}\label{ar:proj}
 \begin{aligned}
 \mathbb E_H\iint(|x-y|+\Delta)^{-\sigma}\dd\nu_H(x)\dd\nu_H(y)
 &\lesssim_*1,\\
 \mathbb E_H\int (V(x_0,\ldots,x_c)+\Delta)^{-\beta}
 \dd\nu_H^{\otimes(c+1)}&\lesssim_*1 .
 \end{aligned}
\end{equation}
Indeed, for a fixed linear space $W$ and
$(\dim W,\gamma)=(1,\sigma)$ or $(c,\beta)$ the direction bounds give
$$
 \mathbb E_H(\dist(\omega_H,W)+\Delta)^{-\gamma}\lesssim_*1
$$
by dyadic summation, including the innermost band of width $\Delta$.
For $A$ bounded and nonnegative and $0\le d\le1$ we have
$(A+\Delta)(d+\Delta)\lesssim Ad+\Delta$. Taking $A=|x-y|$ and
$d=\dist(\omega_H,\R(x-y))$ gives $Ad=|\pi_H(x-y)|$. When $x=y$
use any line in place of $\R(x-y)$. Thus the first average is bounded up to the allowed
factors by the corresponding integral for $\mu$, which is $\lesssim_*1$
by the ball bound and $T>\sigma$.

For the second average take $A=V(x_0,\ldots,x_c)$ and $W$ a $c$-space
containing the differences $x_i-x_0$. Wedging the projected differences
with the unit normal $\omega_H$ gives
$$
 V(\pi_H x_0,\ldots,\pi_H x_c)
 =\left|\omega_H\wedge\bigwedge_{i=1}^c(x_i-x_0)\right|
 =A\dist(\omega_H,W).
$$
This identity also holds when $A=0$. It remains to bound the integral of
$(V+\Delta)^{-\beta}$ for $\mu$. Let $d_i$ be the distance from $x_i$ to
the affine span of $x_0,\ldots,x_{i-1}$. By Gram--Schmidt, $V=\prod_{i=1}^c d_i$,
so $\prod_{i=1}^c(d_i+\Delta)\lesssim V+\Delta$ since each $d_i$ is bounded.
For fixed earlier points, $\mu\{x_i:d_i\le r\}\lesssim_*r^{T-k}$ for
$\Delta\le r\le1$ by covering the neighborhood of the span on the support by
$O(r^{-k})$ balls of radius $O(r)$. Hence the integral of
$(d_i+\Delta)^{-\beta}$ in $x_i$ is $\lesssim_*1$ since $\beta<T-k$.
Integrating from $x_c$ back to $x_1$ proves \eqref{ar:proj}.

For each $Q$ retain the lines for which both integrals in \eqref{ar:proj}
are at most four times their respective averages. By Markov's inequality
at least half of $\mathcal H(Q)$ remain. For
each retained pair $(Q,H)$ the same bounds hold, up to the allowed factors,
when $\mu$ is restricted to the points from $\mathcal P_{Q,H}$ and normalized.
Indeed, these points have mass $\gtrsim_*1$ and both integrands are nonnegative.

\medskip
\noindent\textit{Selection of a line and heights.}
Let $F_H$ consist of the blocks $Q$ retaining $H$, and set $b=(T-\sigma)/2>0$.
For $v_{Q,Q'}=|z_Q-z_{Q'}|+\Delta$ the number of common coarse lines is
$\lesssim_*m(\Delta/v_{Q,Q'})^\sigma\lesssim_*v_{Q,Q'}^{-\sigma}$,
including $Q=Q'$. Thus
$$
 \sum_{H\in\mathcal H}\sum_{Q,Q'\in F_H}v_{Q,Q'}^{-b}
 \lesssim_*\sum_{Q,Q'\in\mathcal Q}v_{Q,Q'}^{-\sigma-b}
 \lesssim_*(\#\mathcal Q)^2
$$
by the coarse ball bound and $\sigma+b<T$. On the other hand,
$$
 \sum_{H\in\mathcal H}(\#F_H)^2
 \ge\frac{(m\#\mathcal Q)^2}{4\#\mathcal H}
 \gtrsim_*(\#\mathcal Q)^2 .
$$
Fix $H$ with $F_H\ne\varnothing$ for which
$(\#F_H)^{-2}\sum_{Q,Q'\in F_H}v_{Q,Q'}^{-b}\lesssim_*1$.
At least half of $F_H$ have
$(\#F_H)^{-1}\sum_{Q'\in F_H}v_{Q,Q'}^{-b}$ at most twice this bound.
On this subset the fraction of centers in a ball of radius $r\ge\Delta$
is $\lesssim_*r^b$, by evaluating the sum at any surviving center in the ball.

Let $o$ be the closest point of $H$ to the origin. In orthonormal coordinates
with last axis $\omega_H$ write
$$
 z=o+\xi+t\omega_H,\quad \xi\in\omega_H^\perp,\quad
 (X(z),u(z))=(\xi/\Delta,\tfrac12+\lambda t),
$$
where $\lambda>0$ is fixed small enough to put the heights of the unit cube
in $[1/4,3/4]$. Round the heights of the surviving centers to $\Delta\Z$,
keeping one block per height. These centers are within $O(\Delta)$ of $H$,
so those rounding to the same height lie in a ball of radius $O(\Delta)$.
Their number is bounded by separation. More generally those rounding into
an interval of length $r\ge\Delta$ lie in a ball of radius $O(r)$. Hence
the resulting height set $D\subset[0,1]$ satisfies
$$
 \frac{\#(D\cap I)}{\#D}\lesssim_*|I|^b\quad(\Delta\le |I|\le1).
$$

\medskip
\noindent\textit{The transverse sets and the original lines.}
For $y\in D$ let $Q$ be its block and let $\nu$ be the uniform probability
on $\mathcal P_{Q,H}$ pushed forward by $p\mapsto X(z_p)$.
This is the restricted projected measure above translated by
$\pi_H(z_Q-o)/\Delta$, a bounded vector. Both integrals in
\eqref{ar:proj} are therefore $\lesssim_*1$ for $\nu$.
Keep the points $x$ where $\int(|x-x'|+\Delta)^{-\sigma}\dd\nu(x')$
is at most twice its average and normalize again, obtaining $\nu'$.
Every grid cube of side $\Delta$ has $\nu'$-mass $\lesssim_*\Delta^\sigma$,
by testing the potential at a retained point in that cube. If an affine
$k$-plate of width $r\in[\Delta,1]$ has $\nu'$-mass $a$, then any
$c+1$ points of the support in that plate have $V\lesssim r$. Indeed,
the $c$ differences are bounded and their components parallel to the plate
span at most $c-1$ dimensions. Expanding the wedge gives the bound.
The second integral for $\nu'$ is still $\lesssim_*1$, so
$a^{c+1}r^{-\beta}\lesssim_*1$.

Of the $O(\Delta^{-(q-1)})$ grid cubes meeting the support, discard those
of mass below $\Delta^{q+1}$. The discarded mass is $O(\Delta^2)$.
Choose a dyadic mass class carrying mass $\gtrsim_*1$ and let $X_y$ consist
of its cube centers. Then $\#X_y\gtrsim_*\Delta^{-\sigma}$, and for every affine
$k$-plane $W$ we have
$$
 \frac{\#\{x\in X_y:\dist(x,W)\le r\}}{\#X_y}\lesssim_*r^\kappa,\quad
 \kappa=\frac{\beta}{c+1}>0,\quad \Delta\le r\le1 .
$$
Indeed, the cubes counted in the numerator lie within $O(r)$ of $W$ and
the masses in the class are comparable.
Each $x\in X_y$ has a witness $p\in\mathcal P_{Q,H}$ with
$|X(z_p)-x|+|u(z_p)-y|\lesssim\Delta$, since $p\subset Q$.

Use the $S_H$ lines in $\mathcal U_0$ mapped to this $H$. In the coordinates
$(\xi,t)$ each has equation $\xi=a+tv$ with $|a|+|v|\lesssim\Delta$.
In fact the direction is within $O(\Delta)$ of $\R\omega_H$ and the closest
point to the origin is within $O(\Delta)$ of $o$. The line metric is bounded
above by a fixed multiple of the Euclidean parameter distance in $(a,v)$,
since the unit direction is $(\omega_H+v)/|\omega_H+v|$ and the closest point
is the projection of $o+a$ onto its orthogonal complement. In $(X,u)$ the
equation becomes
$$
 X=A+uB,\quad (A,B)=\Delta^{-1}\left(a-\frac{v}{2\lambda},\frac v\lambda\right).
$$
The linear map in parentheses has bounded inverse. Thus the parameters are
bounded and separated by a fixed multiple of $\delta/\Delta=\Delta$.
For each witness $p$ the incident lines mapped to $H$ pass within
$O(\delta/\Delta)$ of the transformed center. The bounded slopes and the
rounding error give $|x-A-yB|\lesssim\Delta$ for each of these
$\gtrsim_*\Delta^{-\sigma}$ distinct lines.

Lemma~\ref{lem:qp} now applies at scale $\Delta$ with exponents $b,\kappa$
and $\sigma<c$. All losses above are $\Delta^{-o(1)}$ uniformly in the
chosen heights and points, so they meet its hypotheses for the fixed
$\eta>0$ of that lemma once $\Delta$ is small. It gives at least
$\Delta^{-2\sigma-\eta}$ lines, contradicting \eqref{ar:preimages}.
\end{proof}

\subsection{Selecting an interval of regular growth}\label{a:interval}

\begin{proof}[Proof of Proposition~\ref{prop:app-inc}]
We use a limiting version of the branching function method in
\cite{OS,Ren}. For the selection of intervals of approximate linearity,
compare Shmerkin \cite[Lemma~4.4]{Shm}. Here we need just one interval,
whose length can depend on the sequence in the contradiction argument.

First fix $\sigma$. A line meets the incidence test for at most a fraction
$O(\delta^{t-1-\eps})$ of the points, by \eqref{a:points} and a covering by
$O(\delta^{-1})$ balls. Each point has at least $\delta^{-\sigma+\eps}$
lines by testing \eqref{a:directions} on one of their directions.
Thus for $\sigma<t-1$, counting the pairs gives
$\#\mathcal U\gtrsim\delta^{-\sigma-(t-1)+2\eps}$, which suffices for
$3\eps<t-1-\sigma$.

Suppose henceforth that $\sigma\ge\max(0,t-1)$ and that there are
counterexamples at $\delta=2^{-n_0}\to0$ with $\eps\to0$.
Here $n_0$ is the depth of the finest grid. Group the points by the
dyadic size of the number of their assigned lines. Keep a largest class
and truncate the degrees within it to a common $M$, retaining at least
half of each family. The point bound loses at most a logarithm and the
direction bounds lose at most a factor of two. Therefore
\begin{equation}\label{a:unreg}
 M\gtrsim_*\delta^{-\sigma},\quad
 \frac{\#\mathcal U}{M}\lesssim_*\delta^{-\sigma}.
\end{equation}
We may keep $\mathcal U$ as an upper bound for the union under further
restrictions.

Record depths from $0$ to $n_0$ with gaps of at most $2\sqrt{n_0}+2$,
using $O(\sqrt{n_0})$ depths, all even except possibly the last.
Call the $\delta$-cubes leaves. Starting at the last recorded depth
before $n_0$ and proceeding towards zero, group the occupied cubes
at the current depth according to the dyadic number of surviving leaves
they contain. Keep the class accounting for the largest number of leaves
and retain all its surviving descendants. At each step the number of
classes is $O_q(n_0+1)$. Thus the retained fraction is at least
$\exp(-O_q(\sqrt{n_0}\log(n_0+1)))=\delta^{o(1)}$.
The point bound still has constant $\lesssim_*1$. At each recorded depth
all occupied cubes now contain numbers of leaves within a factor of two.
Indeed the later steps only remove whole subtrees.

Let $N_j$ count occupied cubes of depth $j$ for this last family, including
the depths between the recorded ones. At any two recorded depths $i<j$,
every occupied $i$-cube contains $\sim N_j/N_i$ occupied $j$-cubes,
by comparing the leaf counts. Define $f_{n_0}$ by linear interpolation
of the values $n_0^{-1}\log_2 N_j$ at $j/n_0$. Since
$N_j\le N_{j+1}\le 2^q N_j$, these functions are nondecreasing
and $q$-Lipschitz. They vanish at zero and
$f_{n_0}(x)\ge tx-o(1)$ uniformly, by covering the points with the
occupied cubes and using \eqref{a:points}. Pass to a uniformly convergent
subsequence with limit $f$.

Define on $[0,1]$
$$
 g(x)=f(x)-\sigma x,\quad H(x)=\min_{x\le y\le1}g(y).
$$
Then $H$ is nondecreasing and Lipschitz. In fact if $x<x'$ and $H$
increases between them, a minimizer at $x$ lies in $[x,x')$, and we can
compare $H(x')$ with $g(x')$ to bound the increase.
Since $g(0)=0$ and $g(x)\ge(t-\sigma)x$, we have $H(0)=0$ and
$H(1)\ge t-\sigma$. By absolute continuity there is a point $a\in(0,1)$
where both $H$ and $f$ are differentiable and $H'(a)>(t-\sigma)/2$.
At this point $g(a)=H(a)$, since a strict inequality would keep $H$
constant immediately to the right. Also $g'(a)=H'(a)$ since $g-H$
has a minimum there. Consequently
$$
 T=f'(a)>(t+\sigma)/2\ge t-1/2>c-1,\quad T\le q .
$$
Take $T_{\min}=(t+\sigma)/2$ in Lemma~\ref{lem:reg-inc}.
This fixes $\eps_R$ also for the geometric constants arising after
two uses of Lemma~\ref{lem:split}. We may decrease $\eps_R$ at will.

There are points $b>a$ arbitrarily close to $a$ with $g(b)=H(b)$.
For small $h>0$ choose a minimizer for $H(a+h)$. As
$H(a+2h)>H(a+h)$ by differentiability at $a$, this minimizer belongs
to $[a+h,a+2h)$ and is a contact point. Fix such a $b<1$ so close that
\begin{equation}\label{a:tangent}
 \begin{aligned}
 f(x)-f(a)&=T(x-a)+E(x),\quad |E(x)|\le
       \tfrac18\eps_R (x-a) && (a\le x\le b),\\
 f(x)-f(b)&\ge\sigma(x-b) && (b\le x\le1).
 \end{aligned}
\end{equation}
The second line uses the contact at $b$. We also have $f(x)\ge\sigma x$
on $[0,a]$. The three interval lengths are now fixed and positive.

\medskip
\noindent\textit{The three configurations.}
Take $i,j$ to be recorded depths nearest $an_0,bn_0$, respectively.
For large $n_0$ they are even with $0<i<j<n_0$. Write
$$
 r_1=2^{-i},\quad r_2=2^{i-j},\quad r_3=2^{j-n_0}.
$$
First apply Lemma~\ref{lem:split} at $2^{-i}$. At this scale the leaf
counts are comparable within a factor of two. We obtain the first
configuration and a rescaled family consisting of a fraction
$\gtrsim_*1$ of the original surviving leaves inside a particular
$i$-cube. Here and below the original surviving leaves are those counted
by $N_{n_0}$.

Group the occupied $j$-cubes in this particular cube by the dyadic
number of leaves in the rescaled family. Retain a class with the most
leaves. This preserves a fraction $\gtrsim_*1$ of all the original
surviving leaves in the $i$-cube. Each $j$-cube in the class has
$\lesssim N_{n_0}/N_j$ leaves and there are $\lesssim N_j/N_i$ such
cubes. Since the product of these two bounds is comparable to the
original leaf count in the $i$-cube, each bound must be attained up to
a factor $\delta^{-o(1)}$. We can now split this restricted configuration
at relative scale $r_2$ and obtain the last two configurations.
Writing $\mathcal P_l,\mathcal U_l,M_l$ for the cubes, lines and degrees
at scales $r_l$, the two applications of \eqref{a:split} give
\begin{equation}\label{a:three}
 \prod_{l=1}^3\frac{\#\mathcal U_l}{M_l}
 \lesssim_*\frac{\#\mathcal U}{M}.
\end{equation}
All three configurations have the direction bounds of
\eqref{a:directions} with losses $\lesssim_*1$. Each $r_l$ is a fixed
positive power of $\delta$ up to a factor $\delta^{-o(1)}$, so these
losses are also $r_l^{-o(1)}$.

For any of the intervals $[A,B]=[0,a],[a,b],[b,1]$, with corresponding
depths $i_0,i_1$ and relative scale $r_l$, the associated configuration
consists of a fraction $\gtrsim_*1$ of the occupied $i_1$-cubes in
one $i_0$-cube. This follows from the size bounds just proved and both
fraction bounds of Lemma~\ref{lem:split}. Given $r_l\le\rho\le1$, write
$x=A+(B-A)\log\rho/\log r_l$. Take $k$ to be the largest recorded
depth with $k\le i_0+\log_2(1/\rho)$. Then $k/n_0=x+o(1)$.
A ball of radius $\rho$ in the rescaled coordinates meets $O_q(1)$
cubes at this depth. Each contains at most $C N_{i_1}/N_k$ cubes at
depth $i_1$. Thus the proportion of the configuration in the ball is
\begin{equation}\label{a:ball-from-growth}
 \lesssim_* N_{i_0}/N_k\lesssim_*
 \delta^{f(x)-f(A)}.
\end{equation}
Uniform convergence, the vanishing gaps in normalized depth and the
Lipschitz bound make the error uniform over all such $\rho$.

In the first and last configurations this gives a bound
$\lesssim_*\rho^\sigma$. In the middle one it gives at most
$r_2^{-\eps_R/8-o(1)}\rho^T$ by \eqref{a:tangent}.
For the number of occupied cubes of side $\sqrt{r_2}$ in the middle
configuration, round $(i+j)/2$ up to the nearest recorded depth $k'$.
All these cubes have occupied descendants at depth $k'$, so their number
is bounded by
$$
 C N_{k'}/N_i
 \lesssim_*\delta^{-[f((a+b)/2)-f(a)]}
 \le r_2^{-T/2-\eps_R/16-o(1)}
$$
where the last comparison uses $r_2=\delta^{b-a+o(1)}$.
The bounds for the middle configuration now satisfy every hypothesis of
Lemma~\ref{lem:reg-inc}, and hence
$\#\mathcal U_2/M_2\ge r_2^{-\sigma-\eps_R}$.

For $l=1,3$ two cubes with center distance $v$ can have at most
$\lesssim_*M_l(r_l/(v+r_l))^\sigma$ common assigned lines, by the
one-dimensional direction test. This includes the diagonal by the
degree bound. Summing over dyadic distances with the ball estimate
just obtained gives
$$
 \sum_{p,p'\in\mathcal P_l}
 \#(\mathcal U_l(p)\cap\mathcal U_l(p'))
 \lesssim_* M_l r_l^\sigma(\#\mathcal P_l)^2.
$$
Cauchy--Schwarz in the line degrees gives
$\#\mathcal U_l/M_l\gtrsim_*r_l^{-\sigma}$. Combining the three lower
bounds with \eqref{a:three} and \eqref{a:unreg} yields
$$
 \delta^{-\sigma}r_2^{-\eps_R}
 \lesssim_*\#\mathcal U/M\lesssim_*\delta^{-\sigma}.
$$
This is impossible since $b-a>0$. This proves the result for each
$\sigma$. The finite covering argument following \eqref{eq:radial-incidence}
applies verbatim to \eqref{a:directions}, with the same comparison of the
exponents in the lower bound. It gives the stated uniformity on $[0,t']$.
\end{proof}

\medskip
\noindent\textit{Conclusion for radial projections.}
To prove Lemma~\ref{lem:finite-radial} by this route, follow
Section~\ref{sec:radial} through \eqref{eq:radial-plate}. In the diffuse
tube argument take the cubes $\mathcal P$ and their representatives $x_Q$
there. Each axis comes within $O_q(r)$ of $z_Q$ and the axes are separated
in line space by construction. The point test has constant $O(r^{-3\delta})$
and the direction tests have constant $O(r^{-(q+3)\delta})$,
where $\delta$ now denotes the increment of the tube exponent in
Section~\ref{sec:radial}. The direction bounds follow from the same
count of heavy tubes, since the part in the support of every tube through
$x_Q$ whose direction is close to a fixed subspace lies in the corresponding
enlarged plate through $x_Q$. Apply Proposition~\ref{prop:app-inc} at scale
$r$ with $\tau=1/16$. Use its uniform $\eps$ in the choice of $\gamma,L$
and $\delta$ preceding \eqref{eq:radial-step}, retaining all the inequalities
there. The inequality $(q+4)\delta<\eps$ absorbs the constants and
gives \eqref{eq:radial-incidence} for these families. The contradiction
from pairs of separated points in a diffuse tube, the estimate for
concentrated tubes and the summation over widths in Section~\ref{sec:radial}
are unchanged. In particular the loss in \eqref{eq:ren-tube} still has
exponent $C_*(b+k)$ with $C_*$ independent of $g$.

\section{Radial projections by planar slicing}\label{app:planar}

We derive the radial estimate needed for Lemma~\ref{lem:spans} from the
planar incidence theorem of Orponen and Shmerkin \cite{OS}. To apply it we
first obtain a tube exponent strictly greater than the number of dimensions
lost in slicing. The transverse tube
count and the use of slices of positive width are motivated by
\cite[Lemmas~5.4--5.7]{BIY}. Here the plate bound holds on a set of pairs,
and the distribution of directions may depend on the point.

\begin{proposition}\label{prop:planar-radial}
Under the hypotheses of Lemma~\ref{lem:finite-radial}, assume in addition that
$t>c-1/c$. Then there is a symmetric Borel set $G\subset(\supp\nu)^2$ disjoint
from the diagonal with $(\nu\otimes\nu)(G^c)=o(1)$ for which
\eqref{eq:ren-tube} holds. The exponent $C_*$ depends only on $q,c,t,t'$,
and the error is uniform in $\nu,\kappa$ for fixed parameters.
\end{proposition}

In the proof of Lemma~\ref{lem:spans} one can choose the decreasing sequence
from $t_0=c$ so that
$$
c-t_l<\min\{1/4,\eta'_l/8,1/(2c)\}
$$
at every level. Thus the proposition applies with $t=t_l$ and $t'=t_{l+1}$
before the choice of $b,k$. In particular, the extra restriction concerns
only the input exponent $t$.

\subsection{An initial tube exponent above the slicing codimension}

Use the normalization and the removal of pairs in heavy plates from
Section~\ref{sec:radial}. Write $p_0=100(b+k)$ and $\tau=1/16$.
For $\kappa>D^{-p_0}$ the diagonal alone has mass $O(D^{-g})$ and
$D^{p_0t'}r^{t'}\ge1$ for $r\ge\kappa$. For $\kappa\le D^{-p_0}$ the set
$G_0$ obtained there is symmetric, has complement of product measure $o(1)$
and satisfies \eqref{eq:radial-plate} and $|x-y|\ge D^{-p_0}$ on $G_0$.
Set
$$
h=c-1,\quad j=c+1,\quad a=(j-1)/j.
$$
Since $at-h=(ct-c^2+1)/(c+1)>0$ and $t'>c-1/4$, we can fix
$h<\sigma_0<\min\{t',at\}$ depending only on $c,t,t'$.

\begin{lemma}\label{b:initial}
Suppose $\kappa\le D^{-p_0}$. For some $\la>0$ depending only on $q,c,t,t'$,
there is a symmetric Borel subset of $G_0$ of product measure $1-o(1)$ on
which \eqref{eq:radial-step} holds with $\sigma=\sigma_0$ and
$p=p_0(1+\sigma_0/\la)$.
\end{lemma}

\begin{proof}
Choose an integer $J\ge3$ large and then $e>0$ small so that
$2qa/J+Je<at-\sigma_0$. Choose $\eta,u,\la>0$ successively small enough that
\begin{equation}\label{b:parameters}
\begin{aligned}
&\eta<1/J,\quad j(q-1)\eta+ju<ej/(j-1),\\
&\la<1/(2J),\quad \la+ju<\eta\tau,\quad
2qa/J+Je+a\la<at-\sigma_0.
\end{aligned}
\end{equation}
Fix a dyadic $r=2^{-N}\ge\kappa$ with $R=1/r$ and $D^{p_0}\le R^\la$.
Use half-open dyadic cubes in $[0,1)^q$ at depths $\lfloor iN/J\rfloor$,
$0\le i\le J$. We impose tests between successive depths $A,B$ starting at
$A=\lfloor 2N/J\rfloor$. In particular $2A-B\ge N/J-2$.

Fix a cube $Q$ of depth $A$ with $\nu(Q)>0$ and let $\rho=\nu|_Q/\nu(Q)$.
For its descendants $P$ at depth $B$ write $p_P=\rho(P)$. Discard those
with $p_P<R^{-q-2}$ at a cost of at most $R^{-2}$ in $\rho$ since there
are at most $R^q$ descendants. Group the rest by
$$
(2d)^{-1}<p_P\le d^{-1},\quad d\in\{1,2,4,\ldots\}.
$$
There are $O_q(\log R)$ groups. For one group let $S$ be the union of
its cubes, set $F=R^e d^{-a}$ and denote the line through $x,y$ by $\ell_{xy}$
when $x\ne y$. With $C_0$ a sufficiently large dimensional constant, set
$$
E_x=\{y\in S\cap G_{0,x}:\rho(S\cap N_{C_0 2^{-B}}\ell_{xy})>F\}.
$$
The relation $y\in E_x$ is Borel by integration of a Borel indicator away
from the diagonal. We show that
\begin{equation}\label{b:exception}
\int \rho(E_x)\dd\nu(x)\le R^{-u}.
\end{equation}

Let $z_Q$ be the center of $Q$ and $v_x=(z_Q-x)/|z_Q-x|$, with $v_{z_Q}$
defined to be the first coordinate vector. If $y\in E_x$, then
$|x-y|\ge R^{-\la}$, so $|x-z_Q|\ge R^{-\la}/2$ for large $R$.
The sine of the angle between $v_x$ and $\ell_{xy}$ is $O(2^{-A}R^\la)$.
Within $Q$ replacing $\ell_{xy}$ by the line through $y$ parallel to $v_x$
therefore costs $O(2^{-2A}R^\la)=o(2^{-B})$ in width. Partition $v_x^\perp$
into cubes of side $2^{-B}$. Each cube meeting the projection of $E_x$
has a fixed enlargement of mass greater than $F$ under the projection of
$\rho|_S$. The enlargements have bounded overlap. Hence $E_x$ is covered
by $O(F^{-1})$ tubes parallel to $v_x$ of width $O(2^{-B})$.

If \eqref{b:exception} fails, take $j$ independent points $x_i$ with law
$\nu$. By Tonelli's theorem and Jensen's inequality,
$$
\mathbb E\,\rho\left(\bigcap_{i=1}^j E_{x_i}\right)
=\int \left(\nu\{x:y\in E_x\}\right)^j\dd\rho(y)>R^{-ju}.
$$
To estimate the contribution of nearly dependent directions, fix $y$ and
the first $i-1$ points, where $2\le i\le j$. Extend the span of their
directions to a linear $c$-plane $V$. If $y\in E_{x_i}$ and $v_{x_i}$ has
distance less than $R^{-\eta}$ from the span, then
$$
\dist(x_i,y+V)\le |x_i-z_Q|R^{-\eta}+|z_Q-y|\lesssim R^{-\eta}.
$$
By symmetry $x_i\in G_{0,y}$. Since $R^{-\eta}\ge r\ge\kappa$,
\eqref{eq:radial-plate} bounds the conditional probability by
$O(R^{\la-\eta\tau})$. The distance to the span is Borel, as one can take
the infimum over rational linear combinations of the preceding directions.
Summing over $i$ and integrating in $y$ costs $o(R^{-ju})$ by
\eqref{b:parameters}. Thus by Gram--Schmidt there are points for which,
writing $v_i=v_{x_i}$ and $E=\bigcap_{i=1}^j E_{x_i}$, we have
$$
|v_1\wedge\cdots\wedge v_j|\ge R^{-(j-1)\eta},
\quad \rho(E)\ge R^{-ju}/2.
$$

As each cube in the group has mass at most $1/d$, $E$ meets at least
$dR^{-ju}/2$ cubes of depth $B$. Let $T$ have columns $v_1,\ldots,v_j$
followed by an orthonormal basis of the orthogonal complement of their
span. The determinant bound gives $\|T^{-1}\|\lesssim R^{(j-1)\eta}$,
whereas $\|T\|\lesssim1$. Let $\mathcal I\subset\Z^q$ index the cubes
of side $2^{-B}$ meeting $T^{-1}E$. Each image cube under $T$ meets only
$O_q(1)$ original cubes, so $\#\mathcal I\gtrsim dR^{-ju}$.
For the projection $\pi_i$ deleting coordinate $i\le j$, the tube cover
parallel to $v_i$ gives
$$
\#\pi_i\mathcal I\lesssim R^{(j-1)(q-1)\eta}F^{-1},
$$
since each transformed tube projects into a ball of radius
$O(2^{-B}R^{(j-1)\eta})$.
Apply the discrete Loomis--Whitney inequality \cite{LW} in the first $j$
coordinates. For $q>j$, fix the last $q-j$ coordinates, apply the inequality
in each section and sum by H\"older with $j$ equal exponents, using
$\|f\|_{\ell^{j/(j-1)}}\le\|f\|_{\ell^1}$ for each projected count.
This gives
$$
dR^{-ju}\lesssim\#\mathcal I
\le\prod_{i=1}^j(\#\pi_i\mathcal I)^{1/(j-1)}
\lesssim dR^{j(q-1)\eta-ej/(j-1)}.
$$
This contradicts \eqref{b:parameters} for large $R$, proving \eqref{b:exception}.

Remove the pairs with $y\in E_x$ and those with $y$ in discarded descendants
or in cubes of zero mass at any of the chosen depths. Remove their transposes
as well. Summing first over groups and then over $Q$ with weights $\nu(Q)$
gives a symmetric remainder $G(r)\subset G_0$ at a cost of
$O_q(JR^{-2}+J(\log R)R^{-u})$ in product measure.

Fix a line $\ell$ through $x$. Call a cube active if it meets
$G(r)_x\cap N_r\ell$. In a group containing an active cube take such a point
$y$ in that cube. For any other such point $y'$ in $Q$, we have
$$
\dist(y',\ell_{xy})\le 2r+C_q2^{-A}rR^\la\lesssim 2^{-B},
$$
since the sine of the angle between $\ell$ and $\ell_{xy}$ is at most
$r/|x-y|$. Thus the active cubes of the group lie entirely in
$N_{C_0 2^{-B}}\ell_{xy}$ for $C_0$ large enough. As $y\notin E_x$, their
conditional masses sum to at most $F$. On this group
$p_P^{1-a}\le(2d)^a p_P$, so summing over groups gives
$$
\sum_{P\text{ active in }Q}p_P^{1-a}\lesssim (\log R)R^e.
$$
Multiplying by $\nu(Q)^{1-a}$ and summing over active parents bounds the
sum of $\nu(P)^{1-a}$ at the next depth. At depth $\lfloor 2N/J\rfloor$
the sum is at most $R^{2qa/J}$ by H\"older. At depth $N$ the ball bound
gives $\nu(P)\lesssim R^{-t+\la}$. Iterating and using
$\nu(P)=\nu(P)^a\nu(P)^{1-a}$ at this last depth yields
$$
\nu(G(r)_x\cap N_r\ell)
\lesssim_J(\log R)^J R^{-a(t-\la)+2qa/J+Je}\lesssim r^{\sigma_0}
$$
by \eqref{b:parameters}.

Intersect these remainders within $G_0$ for dyadic
$\kappa\le r\le D^{-p_0/\la}$. The costs sum to $o(1)$ by geometric
summation. Round each requested width $w\ge\kappa$ up to a dyadic $r<2w$.
If $r>D^{-p_0/\la}$ then $1\le 2^{\sigma_0}D^{p_0\sigma_0/\la}w^{\sigma_0}$,
which also covers the case of no tested widths. This proves the lemma.
\end{proof}

\subsection{Incidences on slices of positive width}

For unoriented directions represented by unit vectors use the distance
$d(\theta,\phi)=|\theta\wedge\phi|$. This is the operator norm of the
difference of the projections onto their spans. A cap is a ball for this
metric. Write $\theta_\ell$ for the direction of a line $\ell$.

\begin{lemma}\label{b:incidences}
Let $q\ge h+2$ with $h\ge0$ an integer, $h<\sigma<t\le h+1$ and $C_1\ge1$.
There are $\eps,r_0>0$ depending only on these parameters with the following
property for $0<r\le r_0$. Let $\mu$ be a finitely supported probability in
$B(0,1)\subset\R^q$. At each $x\in\supp\mu$ let $\la_x$ be a probability on
a finite set of lines $\mathcal L_x$ at distance at most $C_1r$ from $x$.
Suppose that for all balls and caps of radii $r\le u\le1$,
$$
\mu(B(y,u))\le r^{-\eps}u^t,\quad
\la_x\{\ell:d(\theta_\ell,\phi)\le u\}\le r^{-\eps}u^\sigma.
$$
Then $\#\bigcup_x\mathcal L_x\ge r^{-2\sigma-\eps}$.
\end{lemma}

\begin{proof}
Write $s=\sigma-h$ and $v=t-h$, so $0<s<v\le1$. We use the planar
incidence theorem \cite[Theorem~1.3 of the preprint]{OS} in the form given
by Orponen, Shmerkin and Wang \cite[Theorem~2.7 of the preprint]{OSW}.
Let $|F|_r$ denote the covering number by balls of radius $r$.
For affine lines the metric is the sum of $d$ on directions and the distance
between the closest points to the origin. For $0<s<1$ and $s<v<2$ there
is $\eps_{\rm pl}>0$ such that for all sufficiently small $r$ the following
holds. Let $X$ be a nonempty finite subset of the planar unit ball and for
each $p\in X$ let $\mathcal F_p$ be a nonempty finite family of lines through
$p$. Suppose for every ball $U$ of radius $u\ge r$ in the respective space
that
$$
|X\cap U|_r\le r^{-\eps_{\rm pl}}u^v|X|_r,\quad
|\mathcal F_p\cap U|_r\le r^{-\eps_{\rm pl}}u^s|\mathcal F_p|_r.
$$
Then $|\bigcup_{p\in X}\mathcal F_p|_r\ge r^{-2s-\eps_{\rm pl}}$.
Here the $r$-tubes in the planar theorem have the given lines as axes.
To use a common family of tubes, one may round all axes to a single
maximal $c_2r$-separated net in the line metric, with $c_2>0$ sufficiently
small. On the unit ball each rounded tube still contains its assigned
point. The covering numbers change by bounded factors, and a ball of
radius $u\ge r$ pulls back into a ball of radius $O(u)$. Decreasing
$\eps_{\rm pl}$ absorbs these factors.

If the lemma fails, taking $\eps$ tending to zero gives examples along a
sequence $r\to0$ with both losses bounded by $r^{-o(1)}$ and
$M=\#\bigcup_x\mathcal L_x\le r^{-2\sigma-o(1)}$. We use $r^{-o(1)}$ for
a factor bounded by $r^{-\beta}$ for each fixed $\beta>0$ and all sufficiently
small $r$ in this sequence. Define $K_l(w)=\max(r,w)^{-l}$ for $w,l\ge0$.
For any probability $\omega$ on a metric space $(Z,d_Z)$ with ball bound
$r^{-o(1)}u^l$ on $[r,1]$, we have
$$
\sup_{y\in Z}\int K_l(d_Z(x,y))\dd\omega(x)\le r^{-o(1)}.
$$
Indeed the ball of radius $r$ and each of the $O(\log(1/r))$ dyadic annuli
up to radius one contribute at most $r^{-o(1)}$, and beyond radius one the
kernel is at most one. The truncation includes the full contribution of
any atom at the center.

\medskip
\noindent\textit{The random slice and projection.}
Take matrices $A:\R^q\to\R^h$ and $B:\R^q\to\R^2$ with all rows independent
and uniform in the unit ball of $\R^q$. Independently take $z$ uniform
in the ball of radius $2+\sqrt h$ in $\R^h$. For $h=0$ omit $A,z$ and
all restrictions involving them. Fix a small constant $c_0>0$ and define
$$
\begin{aligned}
\dd\mu_*(x)&=r^{-h}\one_{\{|Ax-z|\le r\}}\dd\mu(x),\\
\dd\la_{*,x}(\ell)&=r^{-h}
\one_{\{|A\theta_\ell|\le r,\ |B\theta_\ell|\ge c_0\}}\dd\la_x(\ell).
\end{aligned}
$$
Write $\|\cdot\|$ for total mass of positive measures. The mass of incidences
$I=\int\|\la_{*,x}\|\dd\mu_*(x)$ satisfies $\mathbb E I\sim1$.
Indeed, for fixed $x,A$ the probability in $z$ is comparable to $r^h$.
For a fixed unit vector $\theta$, the scalar product with one row has a
bounded density bounded below near zero, so $\Pr(|A\theta|\le r)\sim r^h$
and $\Pr(|B\theta|\ge c_0)\gtrsim1$.

Let $M_*$ count the distinct original lines occurring in these incidences.
If $\ell$ occurs, its closest point $a_\ell$ to the origin satisfies
$|Aa_\ell-z|\lesssim r$. In fact $x=a_\ell+w\theta_\ell+O(C_1r)$ with
$|w|\lesssim1$, and $|A\theta_\ell|\le r$. Testing this last condition
and then integrating in $z$ gives
\begin{equation}\label{b:line-count}
\mathbb E M_*\lesssim r^{2h}M\le r^{-2s-o(1)}.
\end{equation}

\medskip
\noindent\textit{Two moment estimates.}
Write $\overline{B\theta}$ for the direction of $B\theta$ when this vector
is nonzero. In integrals over directions, $\la_x$ and $\la_{*,x}$ denote
the images of the line measures under $\ell\mapsto\theta_\ell$.
We use $U_x(\theta)$ only when $|B\theta|\ge c_0$. Define the potentials
$$
\begin{aligned}
U_x(\theta)&=\int K_s(d(\overline{B\theta},\overline{B\phi}))
\dd\la_{*,x}(\phi),\\
V(x)&=\int K_v(|B(x-y)|)\dd\mu_*(y).
\end{aligned}
$$
We need both potentials bounded on a common set of incidences. We prove
\begin{equation}\label{b:moments}
\begin{aligned}
\mathbb E\iint U_x(\theta)\dd\la_{*,x}(\theta)\dd\mu_*(x)&\le r^{-o(1)},\\
\mathbb E\int V(x)\|\la_{*,x}\|\dd\mu_*(x)&\le r^{-o(1)}.
\end{aligned}
\end{equation}

Let $D_1=d(\theta,\phi)$. For $D_1>0$ write
$\phi=(\phi\cdot\theta)\theta+D_1 e$ with $e$ a unit vector perpendicular
to $\theta$. The coordinates of a row along $\theta,e$ have bounded joint
density since $q\ge2$. The two restrictions for one row of $A$ confine
the first coordinate to an interval of length $2r$ and the second, given
the first, to one of length at most $2r/D_1$. Using also the first
restriction alone gives
$$
\Pr(|A\theta|\le r,\ |A\phi|\le r)\lesssim r^{2h}K_h(D_1),
$$
including $D_1=0$. For the planar directions restrict to the event
$\Omega=\{|B\theta|,|B\phi|\ge c_0\}$. The pair $(B\theta,Be)$ has bounded
joint density on a bounded subset of $\R^4$. Since
$|\det(B\theta,B\phi)|=D_1|\det(B\theta,Be)|$, for fixed $B\theta$ of
length at least $c_0$ the condition
$d(\overline{B\theta},\overline{B\phi})\le u$ on $\Omega$ confines $Be$
to a strip of width $O(u/D_1)$. Thus for $D_1>0$,
$$
\Pr\{\Omega,\ d(\overline{B\theta},\overline{B\phi})\le u\}
\lesssim\min\{1,u/D_1\}.
$$
For $D_1>r$ summing over dyadic radii from $r$ to $D_1$ costs at most
$C D_1^{-1}\sum_{u\le D_1}u^{1-s}\lesssim D_1^{-s}$ since $s<1$.
On the remaining distances in this case the kernel is at most $D_1^{-s}$.
For $D_1\le r$ the kernel is at most $r^{-s}$. Consequently
$$
\mathbb E_B\left[\one_\Omega K_s(d(\overline{B\theta},\overline{B\phi}))\right]
\lesssim K_s(D_1),
$$
where the integrand is set to zero off $\Omega$. In the first integral of
\eqref{b:moments}, integrating in $z$ gives a factor $O(r^h)$.
The bound for $A$ cancels the remaining $r^{-2h}$ up to $K_h(D_1)$.
By independence of $B$ the resulting kernel is bounded by
$C K_{h+s}(D_1)=C K_\sigma(D_1)$. The cap hypothesis gives the first estimate.

For the second integral write $w=x-y$. Integration in $z$ now gives at most
$C r^h\one_{\{|Aw|\le2r\}}$. For $w\ne0$ set $D_2=d(\theta,w/|w|)$.
The one-row probability for $|A\theta|\le r$ and $|Aw|\le2r$ is bounded
by $C\min\{r,r^2/(|w|D_2)\}$ when $D_2>0$, by resolving $w$ along
$\theta$ and its orthogonal complement. Since $|w|\le2$, using $Cr$ when
either $|w|$ or $D_2$ is below $r$ gives
$$
\Pr(|A\theta|\le r,\ |Aw|\le2r)
\lesssim r^{2h} K_h(|w|)K_h(D_2).
$$
For $w=0$ take $D_2=1$, so the bound is $O(r^h)$. The two independent rows
of $B$ give $\Pr(|Bw|\le u)\lesssim\min\{1,(u/|w|)^2\}$ for $w\ne0$.
For $|w|>r$ the dyadic sum up to $|w|$ has exponent $2-v>0$, and the
contribution from larger distances is at most $|w|^{-v}$. For $|w|\le r$
use $K_v\le r^{-v}$. Thus $\mathbb E_B K_v(|Bw|)\lesssim K_v(|w|)$. We can drop
the restriction on $B\theta$ in this upper bound. All integrands are
nonnegative, so after taking expectations we may integrate first in
$\theta$ for fixed $x,y$. The integral of $K_h(D_2)$ against $\la_x$
is at most $r^{-o(1)}$ by the cap bound and $\sigma>h$. The remaining
kernel $K_{h+v}(|x-y|)=K_t(|x-y|)$ has the same integral bound against
$\mu$ by the ball hypothesis. This proves \eqref{b:moments}.

\medskip
\noindent\textit{Selection of a slice.}
Choose $H=r^{-o(1)}$ tending to infinity and dominating the two expectations
in \eqref{b:moments} and $r^{2s}\mathbb E M_*$ in \eqref{b:line-count}.
Remove incidences with $U_x(\theta_\ell)>H^2$ or $V(x)>H^2$. Their expected
mass is at most $2/H$. At any point with a remaining incidence,
$\|\la_{*,x}\|\le H^2$ since $K_s\ge1$ on directions. Also
$\|\mu_*\|\lesssim H^2$ if any incidence remains, since $|B(x-y)|$ is
bounded and $K_v$ has a fixed positive lower bound there. Thus the remaining
mass is $O(H^4)$ on every slice. The event $M_*>H^7r^{-2s}$ has probability
at most $H^{-6}$. Discarding these slices costs $O(H^{-2})$ in expectation.
Since $\mathbb E I\gtrsim1$, we can fix $A,B,z$ with $M_*\le H^7r^{-2s}$
and remaining mass bounded below by a positive constant.

Let $\widetilde\la_x$ be the remaining line measure at $x$ and put
$$
 Y=\{x\in\supp\mu_*:\|\widetilde\la_x\|\ge H^{-3}\}.
$$
Restricting to $Y$ costs at most $H^{-3}\|\mu_*\|=O(H^{-1})$ in incidence mass.
The surviving set $Y$ has $\mu_*(Y)\gtrsim H^{-2}$ since
$\|\widetilde\la_x\|\le H^2$ there. Project the normalized restriction of
$\mu_*$ to $Y$ by $x\mapsto Bx$ and, for each $x\in Y$, project the normalized
$\widetilde\la_x$ by $\ell\mapsto\overline{B\theta_\ell}$. These probabilities
assign at most $C H^4 u^v$ to planar balls and $C H^5u^s$ to direction caps,
respectively, for $u\ge r$. Indeed, choose a surviving point or direction in
the test set and double the radius about it. The bounds follow by integrating
the corresponding kernel there and using the potential bound at the chosen
center. A fixed contraction of the plane places all projected points in the
unit ball and changes the ball bound by only a constant factor.

\medskip
\noindent\textit{Passage to covering numbers.}
Partition the plane into half-open squares of side $r$ and the circle of
directions modulo sign into arcs of length comparable to $r$. For each
probability retain cells in a single dyadic mass class as follows.
There are $O(r^{-2})$ cells meeting its support, so cells of mass below
$r^4$ carry only $O(r^2)$. Among the remaining $O(\log(1/r))$ classes,
one carries mass $\gtrsim1/\log(1/r)$. Choose one representative from the
support in each cell of this class. A ball of radius $u\ge r$ meets only
cells contained in a concentric ball of radius $O(u)$. Since the chosen
cell masses differ by at most a factor of two, the fraction of representatives
in the ball is at most $O(\log(1/r))$ times the probability of the enlarged
ball. Each $r$-ball contains only $O(1)$ representatives.

First choose the point representatives $X$, keeping for each $p\in X$ a
preimage $x\in Y$ of positive $\mu_*$-mass. Then choose the direction
representatives for this $x$, keeping one original line of positive
$\widetilde\la_x$-mass per representative. The projected line after
contraction passes within $O(r)$ of $p$ and has the indicated direction.
Translate it parallel to itself to pass through $p$, obtaining the family
$\mathcal F_p$. Since the line metric dominates the direction distance,
an $r$-ball in line space contains at most $O(1)$ members of $\mathcal F_p$.
Thus the covering numbers of $X$ and each $\mathcal F_p$ are comparable
to their cardinalities. The preceding fraction estimates imply the two
planar hypotheses with losses $r^{-o(1)}$, which are at most
$r^{-\eps_{\rm pl}}$ for small $r$. All translates arising from one
original line have the same direction and their closest points to the
origin lie in an interval of length $O(r)$. The planar theorem now yields
$$
r^{-2s-\eps_{\rm pl}}
\le\left|\bigcup_{p\in X}\mathcal F_p\right|_r
\lesssim M_*\le H^7r^{-2s},
$$
a contradiction as $r\to0$.
\end{proof}

\subsection{Iteration of the tube estimate}

\begin{proof}[Proof of Proposition~\ref{prop:planar-radial}]
We may suppose $\kappa\le D^{-p_0}$. Start with the set and exponent of
Lemma~\ref{b:initial}. Use the separated net of axes in Section~\ref{sec:radial}
with its covering property and the elementary multiplicity estimate
\eqref{eq:radial-multiplicity}. In Lemma~\ref{b:incidences} take $h=c-1$
and $C_1=1$. We can use common $\eps,r_0$ for $\sigma\in[\sigma_0,t']$.
Indeed, if $\eps_*$ works at $\sigma_*$ and
$|\sigma-\sigma_*|<\eps_*/8$, then
$u^\sigma\le r^{-\eps_*/8}u^{\sigma_*}$ for $r\le u\le1$ and
$2\sigma_*+\eps_*\ge 2\sigma+3\eps_*/4$. Thus $\eps_*/8$ works throughout
this neighborhood, and a finite subcover suffices.

Choose $0<\gamma<1$ with $(q-1)\gamma<\eps$ and then $L$ large enough that
$\delta=(t'-\sigma_0)/L$ satisfies
$$
2\delta+(q-1)\gamma<\eps,\quad (q+4)\delta<\eps,\quad
(q+3)\delta<\gamma(t-t'),\quad \delta<1/4.
$$
Suppose \eqref{eq:radial-step} holds on a symmetric $G\subset G_0$ with
$p\ge p_0$ and $\sigma=\sigma_0+i\delta$, $0\le i<L$. For dyadic
$2\kappa\le r\le D^{-p/\delta}$ we have $D^b\le D^p\le r^{-\delta}$.
Use the division into diffuse and concentrated heavy tubes from
Section~\ref{sec:radial}.

If the diffuse tubes cover pairs of product measure greater than $r^\delta$,
the grouping of cubes there gives points $x_Q\in Q$ and nonempty
families $\mathcal T(x_Q)$ of diffuse heavy tubes containing $x_Q$.
Assign equal mass to the points and, at each point separately, equal mass
to the axes of its tubes. The fraction of points in a ball of radius
$r\le u\le1$ is at most $C r^{-3\delta}u^t$. To check the direction bound,
fix $x=x_Q$. The tubes with directions in one $u$-cap lie on the support in
a tube of width $O(u)$ through $x$. Every pair of $G$ lies in at most
$C r^{-(q-1)\delta}$ common tubes by separation of the pair and
\eqref{eq:radial-multiplicity}. If $N$ axes at $x$ have directions in this
cap, then \eqref{eq:radial-step} gives
$$
N r^{\sigma+\delta}\lesssim r^{-(q-1)\delta}D^pu^\sigma
\le r^{-q\delta}u^\sigma .
$$
Since $\#\mathcal T(x)\gtrsim r^{-\sigma+2\delta}$, the fraction is at most
$C r^{-(q+3)\delta}u^\sigma$. Both estimates meet the hypotheses of
Lemma~\ref{b:incidences} for large $D$. Its lower bound contradicts the
upper bound from counting pairs separated by at least $r^\gamma$ in each
diffuse tube, namely
$$
r^{-2\sigma-\eps}\le\#\bigcup_Q\mathcal T(x_Q)
\lesssim r^{-2\sigma-2\delta-(q-1)\gamma}.
$$

The concentrated tube argument in Section~\ref{sec:radial} uses only symmetry,
the multiplicity estimate, the ball bound and \eqref{eq:radial-step}.
In particular, if the covered mass exceeds $r^\delta$, its triple count
would satisfy
$$
r^{\sigma+(q+1)\delta}\lesssim I
\lesssim r^{\sigma-2\delta+\gamma(t-\sigma)},
$$
which is impossible since $(q+3)\delta<\gamma(t-t')$.
Removing both types of pairs and their transposes and recovering all widths
as in Section~\ref{sec:radial} therefore raises $\sigma$ to $\sigma+\delta$
and replaces $p$ by $3p$ at cost $O_\delta(D^{-p})$. After $L$ steps the
exponent is $t'$ and the total additional cost is $o(1)$. Including the
case $\kappa>D^{-p_0}$, we obtain \eqref{eq:ren-tube} with
$$
C_*=100\max\{t',3^L(1+\sigma_0/\la)\}.
$$
All choices determining $C_*$ depend only on $q,c,t,t'$. The dependence on
$g$ enters through the initial removal of pairs and the lower bound on $D$.
\end{proof}

\medskip
\noindent\textbf{AI disclosure.} Codex assisted in developing, checking and writing
the arguments in this research draft. The author takes full responsibility for its contents.

\medskip
\noindent\textit{I feel uncertain about the future of mathematics.}
\end{document}